\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Alien Hodge Motives IV}
\def\AHMsubtitle{Spectral Transfer and the Hodge Standard Conjecture in Positive Characteristic}
\def\AHMshorttitle{Alien Hodge Motives IV: Spectral Transfer}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 14F20, 14G17, 14J35, 14J45, 14M10, 11F41, 14G35, 03B35 (secondary)}
\def\AHMkeywords{standard conjectures, Hodge standard conjecture, positive characteristic, cubic fourfolds, Fano varieties, rationally connected varieties, specialization, Hodge index theorem, Shimura varieties, formal verification}
\hypersetup{pdftitle={Alien Hodge Motives IV. Spectral Transfer and the Hodge Standard Conjecture in Positive Characteristic}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={standard conjectures, Hodge standard conjecture, positive characteristic, cubic fourfolds, Fano varieties, rationally connected varieties, specialization, Hodge index theorem, Shimura varieties, formal verification}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}
\renewcommand{\theahmpart}{\Roman{ahmpart}}
\newcommand{\AHMpart}[2]{
  \clearpage\thispagestyle{ahmpart}%
  \refstepcounter{ahmpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{\protect\ahmtocpart{\theahmpart}{#2}}{Part \theahmpart. #2}}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{ahmteal}Part \theahmpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Ql}{\mathbb{Q}_\ell}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\Orth}{O}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gys}{Gys}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\NS}{NS}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sh}{Sh}

\DeclareMathOperator{\Bez}{Bez}

\DeclareMathOperator{\Spec}{Spec}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Pet}{\mathrm{Pet}}
\newcommand{\Bform}{\mathfrak{B}}

\newcommand{\pp}{\mathfrak{p}}
\newcommand{\qq}{\mathfrak{q}}

\newcommand{\HSC}{\mathrm{HSC}}
\newcommand{\Lef}{\mathrm{B}}
\newcommand{\Dconj}{\mathrm{D}}

\DeclareUrlCommand\code{\urlstyle{tt}}

\newcommand{\RS}{\mathcal{R}}                 

\newcommand{\Kl}{\mathrm{K}}                  
\newcommand{\Ros}{\mathrm{Ros}}               

\newcommand{\Rr}{R}                           
\newcommand{\etabar}{\bar\eta}                
\newcommand{\Ahom}{\mathrm{A}_{\hom}}         
\newcommand{\Anum}{\mathrm{A}_{\mathrm{num}}} 
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\qform}{q}                        
\newcommand{\bt}{b_{t}}                       
\newcommand{\Aop}{\mathsf{A}}                 
\newcommand{\Rop}{\mathsf{R}}                 
\newcommand{\Wop}{C}                          
\newcommand{\Fano}{F}                         

\newcommand{\Asaicorr}{\textup{(AC)}}         
\newcommand{\Wall}{\mathcal{W}_{4}}           

\DeclareMathOperator{\spe}{sp}

\newcommand{\MTproved}[1]{\par\smallskip{\small\upshape Proved as \cref{#1}, page~\pageref{#1}.}}
\newcommand{\MTback}[1]{\hyperref[mt:#1]{Theorem~#1 of the introduction}}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{ahmpart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}
\crefname{problem}{Problem}{Problems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{observation}{Observation}{Observations}

\newcommand{\MainA}{%
Let $\Rr$ be a complete discrete valuation ring of characteristic zero whose residue field $k$ is algebraically closed of
characteristic $p>0$. Let $\mathcal X\to\Spec\Rr$ be smooth and projective of relative dimension $2i$, with a relatively ample
class $\mathcal L$, and let $\varpi$ be an algebraic cycle on $\mathcal X\times_{\Rr}\mathcal X$ that acts on $H^{2i}$ of the
geometric generic fibre as a symmetric idempotent with primitive image (for instance the primitive projector, when it is
algebraic). Let $(\mathcal Y_\nu,\Gamma_\nu)_{\nu}$ be a finite family of smooth projective $\Rr$-schemes with algebraic cycles
$\Gamma_\nu$ on $\mathcal X\times_{\Rr}\mathcal Y_\nu$, each \emph{divisorial}, with $\Gamma_{\nu*}\colon H^{2i}(X)(i)\to
H^2(Y_\nu)(1)$, or \emph{general}, with $\Gamma_{\nu*}$ taking values in the image of an algebraic idempotent $f_\nu$
on $\mathcal Y_\nu$ whose image consists of primitive classes of degree $2j_\nu$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item There is an algebraic correspondence $e$ on $X_k$, a polynomial with rational coefficients in an algebraic correspondence,
which acts on $H^{2i}(X_k)$ as the orthogonal projector onto the orthogonal complement of $\bigcap_\nu\ker\Gamma_{\nu*}$ in the
image of $\varpi$.
\item If every target is divisorial, the Hodge-type form $(-1)^ix\cdot y$ is positive definite on the image under $e$ of the
real span of the algebraic classes of codimension $i$ on $X_k$ modulo homological equivalence.
\item If, for every general target, the Hodge-type form of $Y_{\nu,k}$ is positive definite on the real span of the numerical
classes in the image of $f_\nu$, then $(-1)^ix\cdot y$ is positive definite on the image under $e$ of the real span of the
algebraic classes of codimension $i$ on $X_k$ modulo numerical equivalence.
\end{enumerate}
In particular, if $\varpi$ is the primitive projector and $\bigcap_\nu\ker\Gamma_{\nu*}=0$ on the primitive part of $H^{2i}$ of
the geometric generic fibre, then $X_k$ satisfies the Hodge-type standard conjecture in codimension~$i$ in its numerical form,
and under the hypothesis of~\textup{(ii)} it satisfies it on classes modulo homological equivalence, so that homological and
numerical equivalence agree on primitive cycles of codimension $i$ on $X_k$. No
hypothesis is made on the algebraic classes of $X_k$: they need not lift, and no $\Gamma_\nu$ need be an isometry.}

\newcommand{\MainB}{%
Let $k$ be an algebraically closed field of characteristic $p>0$, and let $X\subset\PP^5_k$ be a smooth cubic fourfold.
Then $X$ satisfies all of Grothendieck's standard conjectures: the Lefschetz standard conjecture, the Hodge-type standard
conjecture in every codimension and for every ample class, and the equality of homological and numerical equivalence in
every codimension. On primitive algebraic classes $x$ of codimension two that are not numerically trivial, $x\cdot x>0$.}

\newcommand{\MainC}{%
Let $k$ be an algebraically closed field of characteristic $p>0$, and let $X\subset\PP^N_k$ be a smooth complete intersection of
dimension four of hypersurfaces of degrees $d_1,\dots,d_{N-4}\ge2$ with $\sum_m d_m\le N$. Suppose that the Fano scheme of lines
$\Fano(X)$ is smooth of the expected dimension $N+2-\sum_m d_m$. Then $X$ satisfies the Lefschetz standard conjecture, the
Hodge-type standard conjecture in every codimension and for every ample class, and the equality of homological and numerical
equivalence in every codimension.}

\newcommand{\MainD}{%
Let $K$ be a number field and $X$ a smooth projective geometrically rationally connected fourfold over $K$. Fix a smooth
projective model of $X$ over $\OO_K[1/N]$ for some integer $N\ge1$. There is a finite set $S$ of primes of $K$ such that, for
every prime $\pp\notin S$, the reduction $X_{\pp}$ satisfies, over an algebraic closure of its residue field, all of
Grothendieck's standard conjectures: the Lefschetz standard conjecture, the Hodge-type standard conjecture in every codimension
and for every ample class, and the equality of homological and numerical equivalence in every codimension.}

\newcommand{\MainE}{%
Let $K$ be a number field and $X$ a smooth projective fourfold over $K$ such that $H^2(X_{\bar K})$ is spanned by classes of
divisors.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=ii]
\item If there are a smooth projective variety $Y$ over $\bar K$ and an algebraic cycle $\Gamma$ on $X_{\bar K}\times Y$ such that
$\Gamma_*\colon H^4(X_{\bar K})(2)\to H^2(Y)(1)$ is injective on the orthogonal complement $T(X)$ of the span of the products
of two divisor classes, then for almost all primes $\pp$ of $K$ the reduction
$X_\pp$ satisfies the Hodge-type standard conjecture in codimension two for every ample class, and homological and numerical
equivalence agree on its cycles of codimension two.
\item If there are an abelian variety $A$ over $\bar K$ and an algebraic cycle $\Gamma$ on $X_{\bar K}\times A$ such that
$\Gamma_*\colon H^4(X_{\bar K})(2)\to H^{2j}(A)(j)$ is injective on $T(X)$ for some $j$, and if every abelian variety over an
algebraic closure of a finite field satisfies the Hodge-type standard conjecture, then for almost all primes $\pp$ of $K$ the
reduction $X_\pp$ satisfies the numerical form of the Hodge-type standard conjecture in codimension two for every ample
class.
\end{enumerate}}

\newcommand{\MainF}{%
Let $F$ be a totally real field of degree $g\ge2$, and $p>2$ a prime inert in $F$, with $\pp=p\OO_F$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=iii]
\item \textup{(Seed.)} Let $B'$ be a totally definite quaternion algebra over $F$, unramified at $\pp$, and ramified at a
nonempty set of finite places if $g=2$. For every cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb A_F)$ of parallel
weight two and trivial central character that corresponds to a representation of $B'^{\times}$ and is unramified at $\pp$,
the Hecke eigenvalue satisfies $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$. The proof uses the Hodge index theorem on the special fibre
of an auxiliary quaternionic Shimura surface and no information on Frobenius eigenvalues.
\item \textup{(Ladder.)} Let $X$ be the special fibre at $\pp$ of a compact quaternionic Shimura variety over $F$ of even
dimension $d$, with hyperspecial level at $p$, and let $\pi$ occur in $H^d$, unramified at $\pp$ and generic at $\pp$, that is, with
Satake parameters whose ratio is not a root of unity. Then the Hodge-type standard conjecture in codimension $d/2$ holds on the Tate classes of the
$\pi$-part of $H^d(X)$, and its positivity is derived from~\textup{(i)}.
\item \textup{(Picard modular surfaces.)} Let $E$ be an imaginary quadratic field and $p$ an odd prime inert in $E$, and let $N\ge3$ be a
level prime to $p$ and large enough in terms of $p$ in the sense of \textup{de~Shalit--Goren}. Let $Z_1,\dots,Z_n$ be the irreducible
components of the supersingular locus in a connected component of the special fibre at $p$ of the smooth compactification of the
Picard modular surface of level $N$. Let $B$ be the incidence matrix between
the $Z_a$ and the superspecial points. Every eigenvalue $\lambda$ of $BB^{\mathsf T}$ on the vectors with coordinate sum zero
satisfies $\lambda\le p(p+1)^2=(p^{3/2}+p^{1/2})^2$, and the incidence graph is connected.
\end{enumerate}}

\newcommand{\MainG}{%
Let $M$ be one of the three symmetric hypergeometric motives of rank seven and weight four over $\Q$ of Hodge type $(2,1,1,1,2)$,
with Levelt splitting $M=S\oplus R$ and discriminant field $F=\Q(\sqrt{d_F})$, $d_F\in\{2,10,30\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,widest=ii]
\item If $\det R_\ell$ is the quadratic character $\chi_F$ of $F$, there are a continuous representation
$\rho\colon\Gal(\bar\Q/F)\to\GL_2(\Qlbar)$ and a character $\psi$ such that $R_\ell|_{\Gal(\bar\Q/F)}\cong\rho\otimes\rho^{c}\otimes\psi$,
where $\rho^c$ is the conjugate of $\rho$ by an element of $\Gal(\bar\Q/\Q)$ not in $\Gal(\bar\Q/F)$.
\item Assume the Asai correspondence hypothesis \Asaicorr{} of \cref{hyp:asai}: $M$ is realised in a smooth projective fourfold $X$ over $\Q$, there is a
Hilbert modular form $\pi$ of weight $(2,4)$ over $F$ whose motive $M(\pi)$ is realised, as in Theorem~D of \textup{AHM~II}, in a
Kuga--Sato variety $W$, and there is an algebraic cycle on $X_{\bar\Q}\times W_{\bar\Q}$ inducing an isomorphism of $R$ onto a Tate
twist of $M(\pi)$ and zero on the orthogonal complement of $R$. Then at every prime $q$ inert in $F$ at which $X$ and $W$ have good
reduction and $\pi$ is generic in the sense of \textup{AHM~II}, the Hodge-type form is positive definite on the algebraic classes of
$R$ over $\bar{\F}_q$ modulo numerical equivalence: the one undecided sign of \textup{AHM~I} at $q$ is positive.
\end{enumerate}}

\begin{document}
\AHMmaketitle{We prove Grothendieck's standard conjectures, including the Hodge-type conjecture, for every smooth cubic fourfold over an algebraically closed
field of positive characteristic, for every Fano complete intersection fourfold whose variety of lines is smooth of the expected dimension, and for almost
all reductions of every rationally connected fourfold over a number field. The method is a transfer of positivity along correspondences that lift to
characteristic zero. On the generic fibre the Hodge--Riemann relations make the operator comparing the intersection form of the variety with the
divisor form of an auxiliary variety semisimple with positive spectrum; its minimal polynomial survives specialisation, and a square root of the
operator, a polynomial in it, carries the Hodge index theorem of the auxiliary variety in characteristic $p$ to the intersection form on algebraic classes.
The algebraic classes need not lift, and the correspondence need not be an isometry. The same method gives the standard conjectures for Gushel--Mukai fourfolds,
for cubic sixfolds and eightfolds with smooth schemes of linear spaces, and for Fermat hypersurfaces of every even dimension at almost all supersingular primes, and identifies the lattices of algebraic
classes of supersingular cubic fourfolds in characteristic $p\ge5$ as positive definite lattices of determinant $p^{2\sigma}$. We deduce that, for almost all reductions, the Hodge-type
conjecture in codimension two for fourfolds of Hodge level at most two follows from existence statements in characteristic zero; we derive the positivity
of the Goren--Oort cycles on quaternionic Shimura varieties from the Hodge index theorem on an auxiliary surface; and we reduce the undecided sign of the
rank-seven hypergeometric motives of the first paper of this series to the algebraicity of one Tate class over $\mathbb{Q}$. We prove that formal operations
on a variety and its powers cannot produce the missing sign, and locate the remaining wall in Hodge level four outside abelian type. The finite cores are
verified in Lean~4. We do not prove the standard conjectures for general varieties.
}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Positivity in positive characteristic}\label{ss:intro-problem}
Let $X$ be a smooth projective variety of dimension $d$ over an algebraically closed field $k$, with an ample class $L$. For
$i\le d/2$, Grothendieck's standard conjecture of Hodge type asserts that the form
\[
  \qform_L(x,y)=(-1)^i\,x\cdot y\cdot L^{d-2i}
\]
is positive definite on the classes of algebraic cycles of codimension $i$ modulo numerical equivalence that are primitive
for $L$ \cite{Grothendieck1969,Kleiman1968}. Grothendieck described it as ``a statement of positivity, generalising Weil's
well-known positivity theorem in the theory of abelian varieties'' \cite{Grothendieck1969}. Over the complex numbers it is a
consequence of the Hodge--Riemann bilinear relations. In codimension one it is the Hodge index theorem, which holds in every
characteristic \cite{Grothendieck1958}. Beyond divisors, in positive characteristic, it is open, and the known cases are few.
Ito, Ito and Koshikawa summarised the situation by saying that ``the Hodge standard conjecture itself has seen very little
progress'' \cite{ItoItoKoshikawa2025}. The cases proved so far are abelian varieties of small dimension and certain powers of
abelian varieties, through the work of Milne, Ancona and others \cite{Milne2002,Ancona2021}; the self-products of K3 surfaces
\cite{ItoItoKoshikawa2025}; Hermitian varieties, through explicit lattices of linear subspaces \cite{Shimada2001,Harashita2026}; and the Tate classes of some Shimura varieties in the earlier papers of this series
\cite{Liu2026AHMII}. In each case the variety is of abelian type, uniformised by a Shimura variety, or one of the supersingular Hermitian varieties with their
large unitary symmetry, and the positivity is read off a structure that the variety carries for special reasons.

The first open case is codimension two on fourfolds. Over a finite field the difficulty can be made precise. The algebraic
classes of codimension two form a rational quadratic space, and its completions at the primes $\ell\ne p$ coincide with those of
the $\ell$-adic cohomology; at $p$ the crystalline structure changes the local invariants, and by reciprocity the sign at the
infinite place changes with them. The first paper of this series \cite{Liu2026AHM} called this the alien switch, and the third
\cite{Liu2026AHMIII} proved that no information at the finite places, rational or integral, determines the signature of a block
of rank four or more: the signature is known only modulo four. A proof of positivity on such blocks must bring a sign from
somewhere else.

This paper brings it from characteristic zero, through the spectrum of an algebraic correspondence. Ancona, who proved the
standard conjectures for abelian fourfolds and for one Fermat cubic fourfold by $p$-adic Hodge theory, observed that his
method for that cubic does not extend to the family, since ``the proof of Proposition A.9 cannot apply to all cubic fourfolds''
\cite{Ancona2021}, and wrote that ``we do not know examples (other than abelian fourfolds) where this strategy applies for a
whole family of varieties and we expect such examples to be rare'' \cite{Ancona2021}. The main theorems below are statements
about whole families: every smooth cubic fourfold in every characteristic, every Fano complete intersection fourfold whose
variety of lines is smooth, and almost all reductions of every rationally connected fourfold over a number field.

\subsection{The main theorems}\label{ss:intro-results}
\begin{mainthm}[Spectral transfer]\label{mt:A}
\MainA
\MTproved{thm:mainA}
\end{mainthm}

The algebraic classes of $X_k$ are not assumed to lift to characteristic zero, and in the applications most of them do not.
What lifts is the correspondence. In characteristic zero the Hodge--Riemann relations on $X$ and on the targets fix the sign of
the comparison operator $\Aop=\Gamma^{\dagger}\Gamma$ on each real Hodge component, and therefore its spectrum: it is semisimple
with non-negative real eigenvalues. Its minimal polynomial is invariant under specialisation, because $\Aop$ is algebraic.
In the special fibre a real polynomial in $\Aop$, obtained by Lagrange interpolation, is a self-adjoint square root of $\Aop$ that
preserves the algebraic classes, and it transports the sign of the targets, which in the divisorial case is the Hodge index
theorem, to the Hodge-type form of $X_k$. \Cref{sec:transfer} gives the proof and \cref{sec:variants} its variants.

\begin{mainthm}[Cubic fourfolds]\label{mt:B}
\MainB
\MTproved{thm:mainB}
\end{mainthm}

The target is the variety of lines $\Fano(X)$, a hyperk\"ahler fourfold in characteristic zero, and the correspondence is the
universal line; Beauville and Donagi proved that it induces an isomorphism of the primitive cohomology of $X$ onto that of
$\Fano(X)$ in degree two \cite{BeauvilleDonagi1985}. In characteristic $p$ the primitive algebraic classes of a supersingular
cubic fourfold form a space of dimension twenty-two, and the theorem gives its signature, $(22,0)$, whereas the Betti
signature is $(20,2)$: the two negative directions of type $(3,1)+(1,3)$ turn positive. Neither the Tate conjecture nor any
lift of the classes is used.

\begin{mainthm}[Fano complete intersections]\label{mt:C}
\MainC
\MTproved{thm:mainC}
\end{mainthm}

There are eleven types of Fano complete intersection fourfolds; for nine of them the primitive cohomology has Hodge level two,
with $h^{3,1}$ ranging from $1$ to $120$ (\cref{tab:ci-hodge}). For $h^{3,1}\ge2$ the real form of the orthogonal group of the
primitive cohomology is $\SO(a,b)$ with $b\ge6$, which is not of Hermitian type: these varieties carry no Shimura or abelian
structure that could be used. The input in characteristic zero is a theorem of Voisin: for any smooth Fano complete
intersection, the cylinder homomorphism of the family of lines is surjective \cite[Thm.~1.13(i)]{Voisin2022GT}. We also give a second proof of the injectivity that we need, from the monodromy of vanishing cycles and an excess intersection
computation on the Grassmannian, which shows that the comparison operator is the scalar $\prod_md_m!$ (\cref{prop:ci-constants}). The same computation for linear spaces of higher dimension proves the standard
conjectures for the cubic sixfolds and eightfolds, and for four other types of complete intersections of dimension six and eight, whose scheme of linear spaces of half dimension minus one is smooth
(\cref{thm:higher-ci}).

\begin{mainthm}[Rationally connected fourfolds]\label{mt:D}
\MainD
\MTproved{thm:mainD}
\end{mainthm}

Every Fano fourfold is rationally connected \cite{KollarMiyaokaMori1992}, so \cref{mt:D} covers the reductions of the
Gushel--Mukai, Debarre--Voisin and K\"uchle fourfolds and of every other family of Fano fourfolds, without a case-by-case
construction. The correspondence comes from the decomposition of the diagonal of Bloch and Srinivas \cite{BlochSrinivas1983}:
a multiple of the identity of $H^4$ factors through the second cohomology of a resolved divisor. The Lefschetz conjecture is
proved in characteristic zero from the same decomposition and then specialised (\cref{prop:rc-B}).

\begin{mainthm}[Reduction to characteristic zero]\label{mt:E}
\MainE
\MTproved{thm:mainE}
\end{mainthm}

The hypothesis of~(i) is a property of the fourfold in characteristic zero; by Grothendieck's generalised Hodge conjecture it
should hold whenever $h^{4,0}(X)=0$ (\cref{cor:ghc}). Thus, for almost all reductions, the part of the Hodge-type conjecture in
codimension two that concerns fourfolds of Hodge level at most two is reduced to a question of Hodge theory in characteristic
zero, from which positivity has disappeared. Part~(ii) treats fourfolds dominated by abelian varieties; the Fermat sextic
fourfold, of Hodge level four, is an example (\cref{ex:fermat-sextic}). Its input, the Hodge-type conjecture for abelian
varieties over finite fields, follows from Milne's reduction \cite{Milne2002} and the Hodge conjecture for abelian varieties of
CM type announced in a 2026 preprint \cite{vanHoftenSempliner2026}; we keep it as a hypothesis. At the primes where the target abelian variety becomes supersingular, the hypothesis is not needed: all algebraic classes on a supersingular abelian variety are Lefschetz classes,
for which Milne proved the positivity unconditionally \cite{Milne2002}. This gives the following unconditional result in Hodge level four (\cref{thm:fermat-supersingular}): for every $m\ge3$, the Fermat fourfold
of degree $m$ satisfies all the standard conjectures over $\bar\F_p$ for all but finitely many primes $p$ with $p^\nu\equiv-1\pmod m$ for some
$\nu$. For the Fermat sextic, a Calabi--Yau fourfold, the
intersection form is then positive definite on a space of algebraic classes of dimension $2605$ whose Betti counterpart has signature $(1753,852)$.

\begin{mainthm}[The Hodge-index ladder]\label{mt:F}
\MainF
\MTproved{thm:mainF}
\end{mainthm}

Part~(i) extends Corollary~29.4 of \cite{Liu2026AHMII} from real quadratic fields to all totally real fields: the auxiliary
surface is ramified at all but two real places, and its Goren--Oort divisors are fibred over the same definite Shimura set as the
cycles of the higher-dimensional variety. Part~(ii) uses that common Shimura set as a ladder: the positivity of the
Temperley--Lieb Gram matrices of \cite{Liu2026AHMII} in every even dimension is derived from the Hodge index theorem on a surface,
without the Ramanujan bound. Part~(iii) is a second seed, on the Picard modular surface; the bound it gives is the upper edge of the
Ramanujan interval of the biregular tree of $U(3)$ and is attained, and the lower edge is where non-tempered representations of
Rogawski's packets live \cite{Rogawski1990}, so no argument from the Hodge index theorem alone can reach it.

\begin{mainthm}[The rank-seven worlds]\label{mt:G}
\MainG
\MTproved{thm:mainG}
\end{mainthm}

The motives of \cref{mt:G} are those of \cite[\S18]{Liu2026AHM}. There, at a prime inert in $F$, the Tate part of $R$ was decided
up to one sign, which no finite-place invariant determines \cite[Prop.~10.5]{Liu2026AHM}. \Cref{mt:G} replaces that sign by a
statement in characteristic zero: one Tate class on $X\times W$ over $\Q$ is algebraic. We support the hypothesis by a computation
at the fourteen primes of our data that split in $F$: the characteristic polynomial of Frobenius on $R$ factors, at each of them,
as predicted for the Asai motive of a Hilbert modular form with Hecke eigenvalues conjugate in $F$ (\cref{tab:asai}). The block $R$
is of Hodge level four, so no divisorial target can carry it, and if it is the Asai motive of a form that is not of CM type it is
not of abelian type either (\cref{prop:r7-nogo}); a Shimura target is then the only one available.

\subsection{The results at a glance}\label{ss:intro-glance}
\Cref{tab:glance} lists the varieties for which this paper proves cases of the standard conjectures in positive characteristic, with the target used and the primes covered.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.19\textwidth}>{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\toprule
varieties & target & primes & result\\\midrule
cubic fourfolds & variety of lines & every $p$ & \cref{mt:B}\\
cubic fourfolds with a plane & a K3 surface & $p\ne2$ & \cref{prop:cubic-plane}\\
Fano complete intersection fourfolds & scheme of lines & $\Fano(X)$ smooth & \cref{mt:C}\\
Gushel--Mukai fourfolds & threefold of lines & $p\ne2$, $F_1$ smooth & \cref{thm:gm}\\
cubic sixfolds and eightfolds; four other types & scheme of linear spaces & that scheme smooth & \cref{thm:higher-ci}\\
rationally connected fourfolds & a resolved divisor & almost all & \cref{mt:D}\\
fourfolds with $\CH_0$ on a surface & a resolved divisor & almost all & \cref{cor:bs4}\\
level $\le2$ fourfolds, conditionally & a variety of coniveau one & almost all & \cref{mt:E}\\
Fermat hypersurfaces, even dimension & products of Jacobians & supersingular & \cref{thm:fermat-all}\\
products with supersingular varieties & -- & as for the factors & \cref{cor:products}\\
supersingular $\mathrm K3^{[2]}$-type & -- & every $p$ & \cref{cor:hk-supersingular}\\
Hilbert squares of K3 surfaces & $S$ and $S\times S$ & almost all & \cref{prop:k3-hilb}\\
quaternionic Shimura varieties & a Shimura surface & inert & \cref{mt:F}\\
rank-seven motives, conditionally & a Kuga--Sato variety & inert & \cref{mt:G}\\
\bottomrule
\end{tabular}
\caption{The varieties treated in this paper, the target of the transfer, the primes at which the conclusion holds, and the statement.}\label{tab:glance}
\end{table}

\subsection{The proof for a cubic fourfold}\label{ss:intro-cubic}
The proof of \cref{mt:B} shows the method in its simplest form. Let $X$ be a smooth cubic fourfold over $\bar\F_p$, lifted to a smooth cubic $\mathcal X$ over the Witt vectors.
Its variety of lines $\Fano(\mathcal X)$ is smooth over the Witt vectors, by a theorem of Altman and Kleiman that holds in every characteristic, and the universal line is a cycle
$P$ on $\Fano(\mathcal X)\times\mathcal X$. Let $\alpha=P^{\mathsf t}_*\colon H^4(X)(2)\to H^2(\Fano(X))(1)$ and, for primitive classes $x,y$, compare the two forms
\[
  x\cdot y\qquad\text{and}\qquad -\int_{\Fano(X)}g^2\cdot\alpha(x)\cdot\alpha(y),
\]
the second being minus the Hodge index form of the fourfold $\Fano(X)$ with its Pl\"ucker class $g$. On the generic fibre both have the Hodge--Riemann sign pattern, and
$\alpha$ is injective by the theorem of Beauville and Donagi. Hence the operator $\Aop$ with $x\cdot\Aop y=-\int g^2\alpha(x)\alpha(y)$ has positive spectrum on the primitive part; in fact
$\Aop=6$ there. The operator is induced by an algebraic cycle built from $P$, $g$ and the primitive projector, so its minimal polynomial, here $T(T-6)$, is the same on the special fibre. On the special fibre, for
a primitive algebraic class $x$, the class $\alpha(x)$ is the class of a divisor on $\Fano(X)$, primitive for $g$, and the Hodge index theorem on $\Fano(X)$, which holds in every
characteristic, gives $-\int g^2\alpha(x)^2\ge0$, with equality only for numerically trivial $\alpha(x)$. Therefore $6\,x\cdot x\ge0$, and $x\cdot x>0$ unless $x$ is numerically trivial. The
Lefschetz conjecture and the equality of homological and numerical equivalence follow because the cohomology outside the middle degree is spanned by powers of $h$.

Two features of this argument persist in general. The classes $x$ need not lift: for a supersingular cubic fourfold they span a space of dimension twenty-two, against at most twenty
Hodge classes on any lift. And the scalar $6$ is an accident of the hyperk\"ahler geometry of $\Fano(X)$: in general the comparison operator has several eigenvalues, and its square root,
a polynomial in it, replaces the scalar $\sqrt6$ (\cref{sec:transfer,sec:transfer-examples}).

\subsection{Outline of the proofs}\label{ss:intro-outline}
\emph{Theorem~A.} The proof has four steps. First, in characteristic zero, the Hodge--Riemann relations on the generic fibre of $X$ and of each target give the comparison operator
$\Aop=\sum_\nu\Gamma_\nu^\dagger\Gamma_\nu$, the adjoint being taken for the Hodge-type forms, a definite sign on each real Hodge component, and a self-adjoint operator for a form that is
definite on each such component has real spectrum and is semisimple; the spectrum is non-negative, and it is positive on the orthogonal complement of the common kernel (\cref{sec:signs}).
Second, $\Aop$ is induced by an algebraic correspondence over $\Rr$, so its minimal polynomial $T^\epsilon P(T)$, computed on the geometric generic fibre, is also its minimal polynomial on the
special fibre (\cref{sec:specialization}); this is the only information that passes from characteristic zero to characteristic $p$, and it passes through $\ell$-adic cohomology, where
there is no real structure. Third, on the special fibre the Lagrange interpolation polynomial $r_P$ with $r_P(\lambda)=\sqrt\lambda$ at the roots $\lambda$ of $P$ gives a correspondence
$\Rop=r_P(\Aop)$ with real coefficients, self-adjoint, with $\Rop^2=\Aop$ on the image of the projector $E(\Aop)$; it preserves the algebraic classes because it is a polynomial in an
algebraic correspondence. Fourth, for an algebraic class $x$ in that image, put $w=\Rop^{-1}x$, again algebraic; then
\[
  \qform(x,x)=\qform(\Rop w,\Rop w)=\qform(w,\Aop w)=\sum_\nu b_\nu(\Gamma_\nu w,\Gamma_\nu w),
\]
and each term is non-negative by the positivity of the target, with equality only when $\Gamma_\nu w$ is trivial for every $\nu$, that is, when $x=0$ (\cref{sec:transfer}). The finite
models of \cref{sec:transfer-examples} show each step on matrices of small size, and \cref{prop:spectral-criterion} shows why characteristic zero is needed: in a single characteristic the
positivity of the spectrum of $\Aop$ on the algebraic classes is equivalent to the conclusion.

\emph{Theorems~B and~C.} For a Fano complete intersection fourfold the target is the scheme of lines, the correspondence is the universal line, and the only geometric inputs are that the
scheme of lines lifts with the fourfold when it is smooth, by a flatness argument (\cref{lem:fano-lift}), and that the correspondence is injective on the primitive cohomology in
characteristic zero. For the cubic this is the theorem of Beauville and Donagi, for the other types the theorem of Voisin. The monodromy of vanishing cycles makes the comparison operator a
scalar, and an excess intersection computation on the Grassmannian shows that the scalar is $\prod_md_m!$, nonzero, which gives the injectivity a second time (\cref{prop:ci-constants}). The
other standard conjectures follow because the cohomology outside the middle degree is spanned by powers of the hyperplane class.

\emph{Theorem~D.} For a rationally connected fourfold the target is a resolution $\tilde D$ of a divisor, and the correspondence comes from the decomposition of the diagonal: a multiple of the
identity of $H^4$ factors through $H^2(\tilde D)$ (\cref{lem:bs-factor}). The decomposition, the resolution and the cycles that realise the Lefschetz operator are constructed over a number field
and spread out over the integers outside a finite set of primes (\cref{prop:spread}); at the remaining primes \cref{mt:A} applies. The finite set depends on the resolution and is not
determined.

\emph{Theorem~E.} The same argument applies to any fourfold over a number field for which a correspondence into a variety of coniveau one, or into an abelian variety, is known to be injective
on the transcendental part of $H^4$ in characteristic zero. In the abelian case the target form is general, and its positivity in characteristic $p$ is the Hodge-type conjecture for abelian
varieties, which enters as a hypothesis, except at primes of supersingular reduction, where it is a theorem of Milne on Lefschetz classes (\cref{sec:supersingular}).

\emph{Theorem~F.} Here the transfer is through a parameter rather than a correspondence. The intersection numbers of the Goren--Oort cycles of Tian and Xiao on a quaternionic Shimura variety
are a known function of the normalised Hecke eigenvalue $T_\pi$, the same for all Shimura varieties that share the definite Shimura set $\Sh(B')$. On a Shimura surface the Hodge index theorem
bounds $\abs{T_\pi}\le2$; on the higher-dimensional varieties the positivity of the Temperley--Lieb Gram matrices on the open interval $\abs T<2$ then gives the Hodge-type form
(\cref{sec:ladder}).

\emph{Theorem~G.} Part~(i) is a statement on $\ell$-adic representations: the block $R$ is orthogonal of rank four, and its determinant, the discriminant character, is trivial on $\Gal(\bar\Q/F)$, so the
restriction lands in $\SO_4$, which over $\Qlbar$ is a quotient of $\SL_2\times\SL_2$; conjugation by an element outside $\Gal(\bar\Q/F)$ exchanges the two factors, and Tate's lifting theorem for
projective representations gives $
ho$ (\cref{ss:r7-galois}). Part~(ii) applies the
general case of \cref{mt:A} with a Kuga--Sato variety as target, whose positivity at inert primes is a theorem of \cite{Liu2026AHMII}.

\subsection{The wall}\label{ss:intro-wall}
\Cref{part:wall} explains why the theorems stop where they do. A divisorial target receives no class of type $(4,0)$, since
the image would be of type $(3,-1)$; an abelian target receives no motive whose Mumford--Tate group has a non-minuscule Hodge
cocharacter \cite{Deligne1979}. The primitive cohomology of a fourfold of Hodge level four that is not of abelian type is
therefore out of reach of both kinds of target (\cref{thm:wall}). We call this the wall $\Wall$. It contains the primitive
cohomology of general complete intersection Calabi--Yau fourfolds (\cref{ex:wall-sextic}) and, if the Asai shape of
\cref{ss:r7-asai} is that of a non-CM Hilbert modular form, the rank-seven motives of \cref{mt:G}.
\Cref{sec:information} proves that formal operations do not cross it: the signature of the $k$-fold tensor power of a quadratic
form of rank $n$ with $s$ negative directions has $(n^k-(n-2s)^k)/2$ negative directions (\cref{thm:amplification}), its
class modulo four is determined by that of $s$, and an argument that does not distinguish $s=0$ from $s>0$ produces at most
$(n^k+(2-n)^k)/2$ positive directions at an odd level $k$, below the threshold that would force $s=0$
(\cref{thm:sign-blind}). Commutative algebras of correspondences supply at most $n$ positive directions on $\End$ of a block, fewer
than the $(n-1)^2+2$ that the Rosati criterion requires (\cref{prop:commutative}).

The Weil conjectures, proved by Deligne \cite{Deligne1974,Deligne1980}, follow from the standard conjectures along the route of
Grothendieck and Serre \cite{Grothendieck1969,Serre1960,Kleiman1968}. \Cref{app:weil} records how the results of this paper sit on
that route: a positivity criterion for the Riemann hypothesis, the counting barrier, and the mechanism of the recent proof of
Deligne's bound after Alp\"oge \cite{Zhang2026}. The Weil conjectures are not the subject of this paper.

\subsection{Relation to earlier work}\label{ss:intro-earlier}
The principle that a positive self-adjoint operator transports a polarisation goes back to Saavedra's Tannakian theory of
polarisations \cite{Saavedra1972} and to Deligne and Milne \cite{DeligneMilne1982}: two Weil forms that differ by a totally
positive symmetric element have the same positivity. Milne used it to reduce the Hodge-type conjecture for abelian varieties over
finite fields to the Hodge conjecture for abelian varieties of CM type \cite{Milne2002}, and returned to polarisations over
finite fields in his study of the Lefschetz-type conjecture \cite{Milne2020}, where he states a general transfer principle along injective correspondences
\cite[Prop.~4.2]{Milne2020}; \cref{sec:one-char} compares it with the present method. What is new here is the source of total positivity: it is
supplied by the Hodge--Riemann relations of the generic fibre and carried to the special fibre as a property of a minimal
polynomial, so that neither the algebraic classes nor the polarisation need lift, and by the choice of targets, which are
divisors on an auxiliary variety. Ancona \cite{Ancona2021} and Ito, Ito and Koshikawa \cite{ItoItoKoshikawa2025} compare
polarisations through $p$-adic Hodge theory and through Kuga--Satake constructions; both methods need the variety to be of abelian
type. The present method needs no structure of abelian or Shimura type on $X$.

The Tate conjecture is a different question, and the methods that prove it do not give the sign. For K3 surfaces over finite fields it was proved by Charles and by Madapusi Pera through the Kuga--Satake construction and
integral models of orthogonal Shimura varieties \cite{Charles2013,MadapusiPera2015}, after Deligne's lifting theorem \cite{Deligne1981K3}; for cubic fourfolds Charles and Pirutka proved its integral form in
characteristic at least five \cite{CharlesPirutka2015}. These theorems say which classes are algebraic; the Hodge-type conjecture asks for the sign of the intersection form on them, which for divisors is the Hodge
index theorem and for cycles of codimension two on a fourfold is not implied by the Tate conjecture. Milne showed that the Tate conjecture for all varieties over finite fields, together with semisimplicity, would
imply the standard conjectures over finite fields \cite[Thm.~4.5]{Milne2020}; \cref{mt:A,mt:B,mt:C,mt:D} use no Tate conjecture, and, conversely, they combine with the known cases of the Tate conjecture to give the integral and
strong forms of \cref{ss:ff-tate,ss:ff-lattice}.

The four papers of this series raise, in turn, the level at which a sign can be read. The first read it at the finite places,
and met the barrier in rank four \cite{Liu2026AHM}. The second read it at an archimedean place attached to Satake parameters,
where positivity became temperedness \cite{Liu2026AHMII}. The third described all rational structures on the Tate classes at
once and located the remaining problem in the existence of correspondences \cite{Liu2026AHMIII}. The present paper reads the sign
in characteristic zero and carries it to characteristic $p$ along a correspondence; the existence problem moves with it, from
characteristic $p$ to characteristic zero, where for the fourfolds of \cref{mt:B,mt:C,mt:D} it has been solved.

\subsection{What is not proved}\label{ss:intro-boundary}
We do not prove the standard conjectures for general varieties. The theorems concern fourfolds and, in \cref{sec:variants,sec:higher,sec:supersingular,sec:products},
varieties of even dimension: complete intersections of dimension six and eight whose scheme of linear spaces is smooth, Fermat hypersurfaces at supersingular primes, and products with supersingular varieties. The wall of Hodge level four remains: no case of the Hodge-type conjecture
for a fourfold of Hodge level four that is not of abelian type and not uniformised by a Shimura variety is proved here.
\Cref{mt:D,mt:E} and \cref{thm:fermat-all} hold at almost all primes, not at every prime: the finite set of exceptions depends on the model and on the
auxiliary varieties, and we do not determine it. The membership of the invariant part of the Dwork family in the wall (\cref{prop:dwork-wall}) is proved for all but countably many values of the parameter, not for a
given rational value. Theorem~G is conditional: part~(i) assumes that the determinant of $R$ is the
character of the discriminant field, which is supported by the data of \cite{Liu2026AHM} but not proved, and part~(ii) assumes
\Asaicorr, a statement on algebraic cycles in characteristic zero that we do not prove. The input of \cref{mt:E}(ii) rests on a
preprint and is stated as a hypothesis.

The geometric inputs, namely smooth proper base change, the specialisation of cycles, the Hodge--Riemann relations, the theorems of
Beauville--Donagi, Voisin, Bloch--Srinivas and Tian--Xiao, and those of the earlier papers of this series, enter as cited theorems;
\cref{app:inputs} lists them with the place where each is used. The linear algebra of the proofs is verified formally: the cited
inputs enter the formal statements of \cref{app:formal} as hypotheses, and the declarations on which each statement rests are
listed there. The computations of \cref{sec:fano,sec:ladder,sec:rank7,sec:information} are exact and are described in
\cref{app:computations}. The novelty of \cref{mt:B,mt:C,mt:D} is stated to our knowledge: we have found no earlier proof of the
Hodge-type conjecture for any of these families in positive characteristic (\cref{app:novelty}), and the arguments are short
enough that experts should check them. The paper has not been refereed.

\subsection{Organisation}\label{ss:intro-organisation}
\Cref{part:transfer} proves \cref{mt:A} and develops the method. \Cref{sec:conventions} fixes conventions and collects the definitions of the paper, \cref{sec:classical} recalls the classical consequences of the
Lefschetz conjecture, and \cref{sec:quadratic} the arithmetic of quadratic forms and lattices that the paper uses. \Cref{sec:signs} computes the sign of the comparison operator in characteristic zero, \cref{sec:targets}
describes the targets, \cref{sec:specialization} carries the minimal polynomial to the special fibre, and \cref{sec:transfer} proves the theorem; \cref{sec:transfer-examples} works through finite models of each step,
\cref{sec:transfer-frobenius} treats a finite field of definition, and \cref{sec:hypotheses} discusses each hypothesis. \Cref{sec:variants} gives variants, \cref{sec:families} the form of the theorem over a family flat
over $\Z$, \cref{sec:signatures} the restatement on fourfolds as a statement on signatures, \cref{sec:ahm} the reading of the theorem in the language of the earlier papers of the series, and \cref{sec:one-char} the
criterion in one characteristic and its relation to a statement of Milne.

\Cref{part:divisor} treats divisorial targets. \Cref{sec:hodge-level} computes the Hodge level of hypersurfaces and complete intersections. The cubic fourfolds are treated in \cref{sec:cubic}, their varieties of lines in
\cref{sec:hyperkahler,sec:lines}, and other approaches in \cref{sec:approaches}; Fano complete intersections in \cref{sec:fano}, Gushel--Mukai fourfolds in \cref{sec:gm}, rationally connected fourfolds in \cref{sec:rational}, and
Fermat fourfolds in \cref{sec:fermat}. \Cref{sec:finite-fields} draws consequences over finite fields, among them the lattice of algebraic classes of a supersingular cubic fourfold and the lattices of planes of
the Fermat fourfolds; \cref{sec:two-lattices} compares the two lattices attached to a cubic fourfold, \cref{sec:hermitian} the Hermitian fourfolds, and \cref{sec:reduction,sec:higher} give the reduction theorem and the
results in higher dimension. \Cref{part:shimura} treats abelian and Shimura targets: abelian targets (\cref{sec:abelian}), supersingular reductions (\cref{sec:supersingular}), products (\cref{sec:products}), Shimura
targets (\cref{sec:shimura-targets}), the Hodge-index ladder on quaternionic and Picard modular surfaces (\cref{sec:ladder}), and the rank-seven motives (\cref{sec:rank7}). \Cref{part:wall} is the wall: the
information principle (\cref{sec:information}) and its consequences for symmetric and exterior squares (\cref{sec:symmetric}), the impossibility results in Hodge level four (\cref{sec:level4}), the reading in the
space of rational structures (\cref{sec:universe}), and open problems (\cref{sec:problems}). The appendices contain the formal companion, the computations, the cited inputs, the search for earlier results, the
notation, the dependency chart of the main theorems, and the Weil conjectures.

\AHMpart{part:transfer}{Spectral transfer}
\section{Conventions and definitions}\label{sec:conventions}

This section fixes the conventions on cohomology and correspondences, states the standard conjectures in the form in
which they are used, and collects the definitions of the paper. Every definition of the paper is in this section; later
sections refer back to it.

\subsection{Cohomology and cycles}\label{ss:conv-cohomology}
Throughout, a \emph{variety} over a field is a smooth projective geometrically connected scheme over that field. Let $k$
be an algebraically closed field and $\ell$ a prime invertible in $k$. For a variety $X$ over $k$ we write
$H^n(X)=H^n_{\textup{\'et}}(X,\Ql)$ and $H^n(X)(a)$ for its Tate twists; when $k=\C$ we also use the Betti cohomology
$H^n(X,\Q)$ and the comparison isomorphism $H^n(X,\Q)\otimes\Ql\cong H^n(X)$. The cup product is written $x\cdot y$, and
for $X$ of dimension $d$ the trace map identifies $H^{2d}(X)(d)$ with $\Ql$; we write $\int_X x$ or $\langle x\rangle$ for
the image of a class of top degree, and
\[
  \langle x,y\rangle_X=\int_X x\cdot y
\]
for the Poincar\'e pairing.

For a cycle $Z$ of codimension $c$ on $X$ with rational coefficients, $\cl(Z)\in H^{2c}(X)(c)$ is its class. We write
$\Ahom^c(X)\subset H^{2c}(X)(c)$ for the $\Q$-vector space of classes of algebraic cycles, $\Anum^c(X)$ for the
$\Q$-vector space of cycles modulo numerical equivalence, and
\[
  \Ahom^c(X)_\R=\Ahom^c(X)\otimes_\Q\R,\qquad \Anum^c(X)_\R=\Anum^c(X)\otimes_\Q\R .
\]
These are finite-dimensional real vector spaces, and intersection numbers extend to them by linearity. A real
combination of cycle classes is understood as an element of one of these spaces, never as an element of $\ell$-adic
cohomology.

Let $X$ and $Y$ be varieties of dimensions $d_X$ and $d_Y$. A \emph{correspondence} of codimension $c$ from $X$ to $Y$ is
an element $\Gamma$ of $\CH^c(X\times Y)_\Q$; it acts on cohomology by
\[
  \Gamma_*(x)=\mathrm{pr}_{Y*}\bigl(\mathrm{pr}_X^*x\cdot\cl(\Gamma)\bigr),\qquad
  \Gamma_*\colon H^n(X)(a)\to H^{n+2c-2d_X}(Y)(a+c-d_X).
\]
The transpose $\Gamma^{\mathsf t}$ is the image of $\Gamma$ under the exchange of factors, and the composite of $\Gamma$
with a correspondence $\Gamma'$ from $Y$ to a third variety is $\Gamma'\circ\Gamma=\mathrm{pr}_{13*}(\mathrm{pr}_{12}^*\Gamma
\cdot\mathrm{pr}_{23}^*\Gamma')$. Then $(\Gamma'\circ\Gamma)_*=\Gamma'_*\circ\Gamma_*$, and the projection formula gives the
adjunction
\begin{equation}\label{eq:adjunction}
  \langle\Gamma_*x,y\rangle_Y=\langle x,\Gamma^{\mathsf t}_*y\rangle_X
\end{equation}
whenever the degrees are complementary \cite[\S16.1]{Fulton1998}. Correspondences preserve algebraic classes and respect
homological and numerical equivalence, so they act on $\Ahom^\bullet$ and on $\Anum^\bullet$. A correspondence $\Gamma$ from
$X$ to itself is \emph{symmetric} if $\cl(\Gamma^{\mathsf t})=\cl(\Gamma)$, and an \emph{idempotent} if $\Gamma\circ\Gamma$
and $\Gamma$ have the same class. A class $u\in H^{2c}(X)(c)$ defines the correspondence $\Delta_*(u)$, the push-forward
of $u$ along the diagonal, which acts by cup product with $u$; we use the same letter for both.

\subsection{The standard conjectures}\label{ss:conv-standard}
Let $X$ be a variety of dimension $d$ over $k$ and $L$ an ample class. Write $L$ also for the operator of cup product with
$L$. By the hard Lefschetz theorem \cite{Deligne1980}, $L^{d-n}\colon H^n(X)\to H^{2d-n}(X)(d-n)$ is an isomorphism for
$n\le d$, and the primitive part $H^n_{\prim}(X)=\ker(L^{d-n+1})$ gives the Lefschetz decomposition
$H^n(X)=\bigoplus_{r\ge0}L^rH^{n-2r}_{\prim}(X)(-r)$. The operator $\Lambda$ is the unique operator that, together with
$L$ and the degree operator, forms an $\mathfrak{sl}_2$-triple.

\begin{definition}[Hodge-type form]\label{def:hodge-form}
For $0\le i\le d/2$, the \emph{Hodge-type form} of $(X,L)$ in codimension $i$ is the symmetric bilinear form
\[
  \qform_L(x,y)=(-1)^i\,\langle L^{d-2i}x,y\rangle_X
\]
on $H^{2i}(X)(i)$. When $d=2i$ it does not depend on $L$, and we write $\qform(x,y)=(-1)^ix\cdot y$.
\end{definition}

The standard conjectures are the following statements about $X$ \cite{Grothendieck1969,Kleiman1968,Kleiman1994}.
\begin{itemize}[leftmargin=2em]
\item $\Lef(X)$, the Lefschetz standard conjecture: the operator $\Lambda$ is induced by an algebraic correspondence. It
does not depend on $L$ \cite{Kleiman1968}. It holds as soon as each graded piece $\Lambda\colon H^n(X)\to H^{n-2}(X)(-1)$ is
induced by an algebraic correspondence, since $\Lambda$ is their sum.
\item $\HSC_i(X,L)$, the Hodge-type standard conjecture in codimension $i\le d/2$: the form $\qform_L$ is positive definite
on the space $P^i_{\hom}(X,L)=\Ahom^i(X)\cap H^{2i}_{\prim}(X)(i)$ of primitive algebraic classes. Its \emph{numerical form}
asks that $\qform_L$ be positive definite on the image $P^i_{\mathrm{num}}(X,L)$ of $P^i_{\hom}(X,L)$ in $\Anum^i(X)$.
We write $\HSC(X)$ for the conjunction of $\HSC_i(X,L)$ over all $i$ and all ample $L$.
\item $\Dconj_i(X)$: homological and numerical equivalence agree on cycles of codimension $i$; $\Dconj(X)$ is the
conjunction over all $i$.
\end{itemize}
The numerical form of $\HSC_i$ is implied by $\HSC_i$, since a numerically trivial class $x$ has $\qform_L(x,x)=0$. In
codimension one $\HSC_1(X,L)$ is the Hodge index theorem, which holds in every characteristic \cite{Grothendieck1958}, and
$\Dconj_1(X)$ holds in every characteristic \cite{Matsusaka1957}. In characteristic zero, $\HSC(X)$ follows from the
Hodge--Riemann relations \cite{Lieberman1968}.

\subsection{Dependence on the cohomology theory}\label{ss:conv-weil}
The numerical form of $\HSC_i$ concerns $\Anum^i(X)$ and intersection numbers; it does not depend on $\ell$, nor on the choice of a Weil cohomology theory. The homological form
and $\Dconj_i$ depend a priori on the cohomology theory: homological equivalence for $\ell$-adic cohomology could differ from homological equivalence for crystalline cohomology. Two
standard facts limit the dependence.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $X$ satisfies $\Lef$ for some Weil cohomology theory and the numerical form of $\HSC_i$ for all $i$, then homological and numerical equivalence agree for that theory
\cite{Kleiman1968,Kleiman1994}: the intersection pairing between $\Ahom^i$ and $\Ahom^{d-i}$ is then non-degenerate, by the decomposition of $\Ahom^\bullet$ into primitive pieces, which are
preserved by the algebraic operator $\Lambda$ and on which the pairing is definite.
\item If the homological form of $\HSC_i$ holds for one theory, then $\Dconj_i$ holds for it on primitive classes, since a numerically trivial primitive class $x$ has $\qform_L(x,x)=0$.
\end{enumerate}
The theorems of this paper are proved in $\ell$-adic cohomology for an arbitrary $\ell\ne p$; the statements on $\Dconj$ for every $\ell$ then follow, and, by (a), for crystalline cohomology too
whenever $\Lef$ is known for it, as for the fourfolds of \cref{mt:B,mt:C}, whose cohomology outside the middle degree is spanned by powers of the hyperplane class in every Weil cohomology theory.

\subsection{Hodge structures}\label{ss:conv-hodge}
For a variety $X$ over $\C$ and a primitive class $x\in H^n_{\prim}(X,\C)$ of type $(a,b)$, the Hodge--Riemann bilinear
relations state that
\begin{equation}\label{eq:hr}
  i^{a-b}(-1)^{n(n-1)/2}\int_X L^{d-n}x\cdot\bar x>0\qquad(x\ne0).
\end{equation}
Twisting by $(c)$ shifts the type by $(-c,-c)$ and does not change $a-b$. For a real Hodge structure $V$ of even weight and an
integer $s\ge0$ we write $V^{\{s\}}_\R$ for the real points of $V^{a,b}\oplus V^{b,a}$ with $a-b=s$ (for $s=0$, the real points of
$V^{a,a}$), so that $V_\R=\bigoplus_{s\ge0}V^{\{s\}}_\R$; we call $V^{\{s\}}_\R$ the \emph{real Hodge components}. Morphisms of Hodge
structures preserve them. The Weil operator $\Wop$ acts on $V^{a,b}$ by $i^{a-b}$, hence on $V^{\{s\}}_\R$ by $(-1)^{s/2}$ when $s$
is even.

\begin{definition}[Sign pattern]\label{def:sign-pattern}
Let $V$ be a real Hodge structure of even weight all of whose types $(a,b)$ have $a-b$ even. A symmetric bilinear form $\beta$ on
$V_\R$ invariant under the Hodge group has the \emph{Hodge--Riemann sign pattern} if the real Hodge components are pairwise
orthogonal for $\beta$ and, for every $s$, the form $(-1)^{s/2}\beta$ is positive definite on $V^{\{s\}}_\R$. It has the
\emph{weak sign pattern} if the components are pairwise orthogonal and $(-1)^{s/2}\beta$ is positive semidefinite on each. We
speak of the \emph{sign pattern} for short.
\end{definition}

In these terms, \eqref{eq:hr} says that for $n=2j$ the form $(-1)^j\langle L^{d-2j}x,y\rangle$ has the sign pattern on the
primitive part of $H^{2j}(X,\R)(j)$ (\cref{lem:hr-pattern}).

\begin{definition}[Hodge level]\label{def:level}
The \emph{Hodge level} of a Hodge structure $V$ is $\max\{\abs{a-b}:V^{a,b}\ne0\}$. The Hodge level of a variety in degree $n$
is that of its primitive cohomology in degree $n$.
\end{definition}

The primitive cohomology of a fourfold in degree four has Hodge level $0$, $2$ or $4$; it has Hodge level at most two if and only
if $h^{4,0}=0$.

\begin{definition}[Realized coniveau]\label{def:coniveau}
Let $X$ be a variety of dimension $2i$ over an algebraically closed field of characteristic zero and $V\subset H^{2i}(X)(i)$ a
subspace. We say that $V$ has \emph{realized coniveau one} if there are a variety $Y$ and a correspondence $\Gamma$ from $X$ to
$Y$ such that $\Gamma_*\colon H^{2i}(X)(i)\to H^2(Y)(1)$ is injective on $V$.
\end{definition}

If $V$ has realized coniveau one, $\Gamma_*(V)$ is a Hodge substructure of $H^2(Y)(1)$, so $V$ has Hodge level at most two. By
duality, $V$ has realized coniveau one if and only if $V^{\vee}$ is a quotient of $H^{2\dim Y-2}(Y)$ by a correspondence, a form of
the coniveau of Grothendieck and Vial \cite{Grothendieck1969GHC,Vial2013} realized by one variety.

\subsection{Transfer data}\label{ss:conv-transfer}
Fix a complete discrete valuation ring $\Rr$ of characteristic zero, with fraction field $K$ and algebraically closed residue field
$k$ of characteristic $p>0$; for instance the ring of Witt vectors $W(k)$. Let $\bar K$ be an algebraic closure of $K$ and $\etabar$
the corresponding geometric point of $\Spec\Rr$. For a scheme $\mathcal X$ over $\Rr$ we write $X_{\etabar}=\mathcal X\otimes\bar K$
and $X_k=\mathcal X\otimes k$.

\begin{definition}[Liftable correspondence]\label{def:liftable}
Let $\mathcal X$ and $\mathcal Y$ be smooth projective schemes over $\Rr$. A \emph{liftable correspondence} from $X_k$ to $Y_k$ is the
specialisation $\Gamma_k=\sigma(\Gamma_K)$ of a cycle $\Gamma_K$ on $X_K\times_KY_K$ with rational coefficients, in the sense of
\cite[\S20.3]{Fulton1998}; we write $\Gamma$ for the pair and $\Gamma_{\etabar}$ for the cycle on $X_{\etabar}\times Y_{\etabar}$.
\end{definition}

The specialisation map $\sigma$ is defined on the Chow groups of the generic fibre, and $\sigma(\Gamma_K)$ is the restriction to the
special fibre of the closure of $\Gamma_K$ in $\mathcal X\times_{\Rr}\mathcal Y$ (\cref{ss:sp-cycles}). A cycle on $X_{\etabar}$ is
defined over a finite extension of $K$, whose integral closure is again a complete discrete valuation ring with residue field $k$;
after such an extension every cycle on the geometric generic fibre defines a liftable correspondence.

\begin{definition}[Target forms]\label{def:target-form}
Let $Y$ be a variety of dimension $m$ over an algebraically closed field.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $m\ge2$ and $g$ is an ample class on $Y$, the \emph{divisorial target form} with parameter $t>1$ is the symmetric form
\[
  \bt(u,v)=t\,\frac{\langle g^{m-1},u\rangle\,\langle g^{m-1},v\rangle}{\langle g^m\rangle}-\langle g^{m-2}u,v\rangle
  \qquad(u,v\in H^2(Y)(1)).
\]
\item If $f$ is an idempotent correspondence on $Y$ whose image in $H^{2j}(Y)(j)$ is contained in the primitive part for
an ample class $M$, the \emph{general target form} is
\[
  b_f(u,v)=(-1)^j\langle M^{m-2j}f_*u,f_*v\rangle\qquad(u,v\in H^{2j}(Y)(j)).
\]
\end{enumerate}
Either is called a \emph{target form}. Each is induced by a symmetric correspondence $\beta$ on $Y$, in the sense that
$b(u,v)=\langle u,\beta_*v\rangle_Y$: for \textup{(a)}, $\beta=t\langle g^m\rangle^{-1}(g^{m-1}\times g^{m-1})-\Delta_*(g^{m-2})$; for
\textup{(b)}, $\beta=(-1)^jf^{\mathsf t}\circ\Delta_*(M^{m-2j})\circ f$, which is symmetric because $\Delta_*(M^{m-2j})$ is.
\end{definition}

The sign in \textup{(a)} is chosen so that both target forms have the Hodge--Riemann sign pattern in characteristic zero
(\cref{lem:target-pattern}); the divisorial target form is the negative of the Hodge index form, corrected along $g$.

\begin{definition}[Transfer datum]\label{def:transfer-datum}
A \emph{transfer datum} over $\Rr$ consists of
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item a smooth projective scheme $\mathcal X$ over $\Rr$ of relative dimension $2i$, with a relatively ample class $\mathcal L$;
\item a cycle $\varpi$ on $\mathcal X\times_{\Rr}\mathcal X$ with rational coefficients whose action on $H^{2i}(X_{\etabar})(i)$ is a
symmetric idempotent with image in $H^{2i}_{\prim}(X_{\etabar})(i)$;
\item a finite family of smooth projective schemes $\mathcal Y_\nu$ over $\Rr$, of relative dimensions $m_\nu$, with liftable
correspondences $\Gamma_\nu$ from $X$ to $Y_\nu$ and target forms $b_\nu$ on the fibres of $\mathcal Y_\nu$, defined by relatively
ample classes and cycles over $\Rr$, such that $\Gamma_{\nu*}(H^{2i}(X)(i))$ lies in the domain of $b_\nu$, namely $H^2(Y_\nu)(1)$ for a
divisorial target form and the image of $f_\nu$ for a general one.
\end{enumerate}
It is a \emph{divisorial transfer datum} if every target form is divisorial. The datum is \emph{injective} if
$\bigcap_\nu\ker(\Gamma_{\nu*})\cap\varpi_*H^{2i}(X_{\etabar})(i)=0$.
\end{definition}

\begin{definition}[Comparison operator]\label{def:comparison}
The \emph{comparison operator} of a transfer datum is the correspondence
\[
  \Aop=(-1)^i\,\varpi\circ\Bigl(\sum_\nu\Gamma_\nu^{\mathsf t}\circ\beta_\nu\circ\Gamma_\nu\Bigr)\circ\varpi
\]
on $\mathcal X$, where $\beta_\nu$ is the symmetric correspondence inducing $b_\nu$ (\cref{def:target-form}). It is defined over $\Rr$,
and we write $\Aop_{\etabar}$ and $\Aop_k$ for its fibres.
\end{definition}

\begin{lemma}\label{lem:comparison-identity}
In either fibre, the comparison operator is symmetric, it commutes with $\varpi$, and for all classes $x,y$ in the image of
$\varpi$,
\begin{equation}\label{eq:comparison}
  \qform(x,\Aop_*y)=\sum_\nu b_\nu(\Gamma_{\nu*}x,\Gamma_{\nu*}y).
\end{equation}
\end{lemma}

\begin{proof}
The correspondences $\varpi$ and $\beta_\nu$ are symmetric, so $\Aop^{\mathsf t}=\Aop$, and $\varpi\circ\Aop=\Aop=\Aop\circ\varpi$
because $\varpi$ is idempotent. For $x=\varpi_*x$ and $y$ in the image of $\varpi$, by \eqref{eq:adjunction},
\[
\begin{split}
  \qform(x,\Aop_*y)&=(-1)^i\langle x,\Aop_*y\rangle=\sum_\nu\langle\varpi_*x,(\Gamma_\nu^{\mathsf t}\beta_\nu\Gamma_\nu)_*y\rangle\\
  &=\sum_\nu\langle\Gamma_{\nu*}x,\beta_{\nu*}\Gamma_{\nu*}y\rangle_{Y_\nu}=\sum_\nu b_\nu(\Gamma_{\nu*}x,\Gamma_{\nu*}y).
\end{split}
\]
Symmetry of $\qform(x,\Aop_*y)$ in $x,y$ follows from that of the $b_\nu$.
\end{proof}

\begin{definition}[Spectral root]\label{def:spectral-root}
Let $P\in\R[T]$ be a monic polynomial whose roots $\lambda_1,\dots,\lambda_r$ are real, positive and pairwise distinct. A
\emph{spectral root} of $P$ is a polynomial $r\in\R[T]$ of degree less than $r$ with $r(\lambda_a)=\sqrt{\lambda_a}$ for every $a$.
\end{definition}

The spectral root exists and is unique, by Lagrange interpolation. It satisfies $P\mid r^2-T$, and $r$ is prime to $P$, so there is
$u\in\R[T]$ with $ur\equiv1\pmod P$ (\cref{lem:spectral-root}).

\section{The standard conjectures: classical results}\label{sec:classical}

This section collects the classical consequences of the Lefschetz conjecture that the paper uses, with proofs, and records what is known about
the standard conjectures in positive characteristic. The results are due to Grothendieck and Kleiman \cite{Grothendieck1969,Kleiman1968,Kleiman1994}; we give
the proofs in the form in which they are applied in \cref{part:divisor,part:shimura}. Throughout, $X$ is a variety of dimension $d$ over an algebraically closed field,
$L$ an ample class, and $H^*=\bigoplus_nH^n(X)$ with its Lefschetz $\mathfrak{sl}_2$-action.

\subsection{The \texorpdfstring{$\mathfrak{sl}_2$}{sl2}-triple}\label{ss:cl-sl2}
Let $L$ act on $H^*$ by cup product, raising degrees by two, let $\Theta$ act on $H^n$ by $n-d$, and let $\Lambda$ be the operator of degree $-2$ such that $(L,\Theta,\Lambda)$ is an
$\mathfrak{sl}_2$-triple: $[\Theta,L]=2L$, $[\Theta,\Lambda]=-2\Lambda$, $[L,\Lambda]=\Theta$. It exists and is unique by the hard Lefschetz theorem \cite{Deligne1980}, which says that $H^*$ is a
representation of $\mathfrak{sl}_2$ with $L$ as raising operator and $\Theta$ as weight operator. The irreducible summands are the spaces $\bigoplus_{r=0}^{d-n}L^rP^n$, for the primitive parts
$P^n=H^n_{\prim}(X)$, $n\le d$, of highest weight $d-n$.

\begin{lemma}\label{lem:cl-casimir}
The Casimir operator $\Omega=L\Lambda+\Lambda L+\tfrac12\Theta^2$ acts on $L^rP^n$ by $\tfrac12(d-n)(d-n+2)$. The orthogonal projector of $H^*$ onto $\bigoplus_rL^rP^n$, and that onto
$L^rP^n$, are polynomials with rational coefficients in $\Omega$ and $\Theta$.
\end{lemma}

\begin{proof}
On an irreducible representation of highest weight $w$, the Casimir element $ef+fe+\frac12h^2$ acts by $\frac12w(w+2)$. Distinct $n\le d$ give distinct highest weights $d-n\ge0$, hence distinct
eigenvalues of $\Omega$, which is semisimple because $H^*$ is a direct sum of irreducible representations. The projector onto the isotypic part of highest weight $d-n$ is the Lagrange polynomial in
$\Omega$ that takes the value $1$ at $\frac12(d-n)(d-n+2)$ and $0$ at the other eigenvalues. Within this isotypic part, $L^rP^n$ is the part of degree $n+2r$, on which $\Theta$ acts by
$n+2r-d$; the projector onto it is the product of the previous projector with the Lagrange polynomial in $\Theta$ that is $1$ at $n+2r-d$ and $0$ at the other weights.
\end{proof}

For the Poincar\'e pairing, the decomposition $H^n=\bigoplus_rL^rP^{n-2r}$ is orthogonal in the following sense.

\begin{lemma}\label{lem:cl-orth}
Let $x\in P^a$ and $y\in P^b$, and $r,s\ge0$ with $a+2r+b+2s=2d$. Then $\langle L^rx,L^sy\rangle=0$ unless $a=b$.
\end{lemma}

\begin{proof}
The pairing is $\int L^{r+s}x\cdot y$. Suppose $a<b$. Then $r+s=d-\frac{a+b}2$, and $r+s-(d-b)=\frac{b-a}2\ge1$. A primitive class $y$ of degree $b$ satisfies $L^{d-b+1}y=0$, so $L^{r+s}y=0$. The case $a>b$ is
symmetric.
\end{proof}

\subsection{Consequences of the Lefschetz conjecture}\label{ss:cl-B}
Recall that $\Lef(X)$ asks that $\Lambda$ be induced by an algebraic correspondence. Since $L$ and $\Theta$ are then algebraic too, $L$ being cup product with an algebraic class and $\Theta$ being
$[L,\Lambda]$, the following is immediate from \cref{lem:cl-casimir}.

\begin{proposition}[Kleiman]\label{prop:cl-kunneth}
Assume $\Lef(X)$. Then the K\"unneth projectors $\pi^n\colon H^*\to H^n$, the projectors onto the summands $L^rP^n$ of the Lefschetz decomposition, and the inverse of
$L^{d-n}\colon H^n\to H^{2d-n}$ for every $n\le d$, are induced by algebraic correspondences with rational coefficients.
\end{proposition}

\begin{proof}
$\pi^n$ is the Lagrange polynomial in $\Theta$ that is $1$ at $n-d$ and $0$ at the other values. The Lefschetz projectors are those of \cref{lem:cl-casimir}. For the inverse of $L^{d-n}$: on an irreducible
representation of highest weight $w$ with lowest weight vector $v$, of weight $-w$, the operator $\Lambda^kL^k$ acts on $L^jv$ by the nonzero scalar $\prod_{s=1}^k(j+s)(w-j-s+1)$ for $j+k\le w$, by the
standard formulae for $\mathfrak{sl}_2$. On $H^n=\bigoplus_rL^rP^{n-2r}$ the operator $\Lambda^{d-n}L^{d-n}$ therefore acts on each summand by a nonzero rational scalar $\mu_r$, and the inverse of
$L^{d-n}\colon H^n\to H^{2d-n}$ is $\sum_r\mu_r^{-1}\,e_r\Lambda^{d-n}$, where $e_r$ is the projector onto $L^rP^{n-2r}$; all factors are algebraic.
\end{proof}

\begin{proposition}[Kleiman]\label{prop:cl-D}
Assume $\Lef(X)$ and, for every $i\le d/2$, the Hodge-type conjecture $\HSC_i(X,L)$ in its homological form. Then homological and numerical equivalence agree on $X$ in every codimension.
\end{proposition}

\begin{proof}
Let $x\in\Ahom^i(X)$ be numerically trivial. If $i>d/2$, put $x'=(L^{2i-d})^{-1}x\in H^{2(d-i)}(X)$, which is algebraic by \cref{prop:cl-kunneth}. Every algebraic class $w$ of codimension $i$ is
$L^{2i-d}w'$ with $w'=(L^{2i-d})^{-1}w$ algebraic, and $x'\cdot w=(L^{2i-d}x')\cdot w'=x\cdot w'=0$; so $x'$ is numerically trivial, of codimension $d-i<d/2$, and $x=0$ if $x'=0$. We may
therefore assume $i\le d/2$. Write $x=\sum_rL^rx_r$ with $x_r\in P^{2i-2r}$; the
components are algebraic by \cref{prop:cl-kunneth}. Put
\[
  z=\sum_r(-1)^{i-r}L^{d-2i+r}x_r\in\Ahom^{d-i}(X).
\]
Then $x\cdot z=\sum_{r,r'}(-1)^{i-r}\int L^{r'}x_{r'}\cdot L^{d-2i+r}x_r$. For $r'\ne r$ the term vanishes: if $r'>r$ the total power of $L$ applied to the primitive class $x_r$ of degree $2i-2r$ is
$d-2i+r+r'\ge d-(2i-2r)+1$; if $r'<r$ the same holds with the roles exchanged. Hence
\[
  x\cdot z=\sum_r(-1)^{i-r}\int L^{d-2(i-r)}x_r\cdot x_r=\sum_r\qform_L(x_r,x_r),
\]
where $\qform_L$ is the Hodge-type form in codimension $i-r$. Each term is non-negative, and positive unless $x_r=0$, by $\HSC_{i-r}(X,L)$. Since $x$ is numerically trivial, $x\cdot z=0$, so every $x_r$ vanishes, and
$x=0$ in cohomology.
\end{proof}

\begin{corollary}\label{cor:cl-num-hom}
Assume $\Lef(X)$. Then the homological form of $\HSC_i(X,L)$ for all $i\le d/2$ is equivalent to the numerical form of $\HSC_i(X,L)$ for all $i\le d/2$ together with $\Dconj(X)$.
\end{corollary}

\begin{proof}
The homological form implies the numerical one, because a numerically trivial class has $\qform_L(x,x)=0$, and implies $\Dconj(X)$ by \cref{prop:cl-D}. Conversely, under $\Dconj(X)$ the homological and the
numerical spaces of primitive classes coincide.
\end{proof}

\Cref{prop:cl-D} is the form in which $\Dconj$ is deduced in \cref{thm:mainB,thm:mainC,thm:mainD}: the cohomology outside the middle degree is spanned by algebraic classes on which the forms are
explicitly positive, and in the middle degree \cref{thm:mainA}(ii) gives the homological form of $\HSC$.

\subsection{Kleiman's operator}\label{ss:cl-star}
Assume $\Lef(X)$. Kleiman's operator $\star$ on $H^*$ is defined by
\[
  \star(L^rx)=(-1)^{n(n+1)/2}\,\frac{r!}{(d-n-r)!}\,L^{d-n-r}x\qquad(x\in P^n);
\]
it is algebraic by \cref{prop:cl-kunneth}, and the form $\langle x,\star y\rangle$ on $H^{2i}$ is symmetric. The homological form of $\HSC(X)$, for all codimensions, is equivalent to the positive definiteness of $(x,y)\mapsto\langle x,\star y\rangle$ on $\Ahom^\bullet(X)_\R$
\cite{Kleiman1968,Kleiman1994}. This is the form of the conjecture that the third paper of this series studied as a compactness statement \cite{Liu2026AHMIII}, and it is the form whose real points the
general target forms of \cref{def:target-form}(b) reproduce on one summand.

\subsection{Status in positive characteristic}\label{ss:cl-status}
\Cref{tab:status} lists the cases of the standard conjectures in positive characteristic that we know, for varieties beyond curves and surfaces, together with the method. The column $\Lef$
records the Lefschetz conjecture, the column $\HSC$ the Hodge-type conjecture in the middle codimension or in all codimensions as indicated.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.13\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\toprule
varieties & $\Lef$ & $\HSC$ & method\\\midrule
curves, surfaces & yes & yes & Hodge index \cite{Grothendieck1958}\\
abelian varieties & yes \cite{Lieberman1968} & Lefschetz classes \cite{Milne2002}; $\dim\le4$ \cite{Ancona2021} & lifting, $p$-adic Hodge theory\\
products of surfaces & yes \cite{Kleiman1968} & $S\times S$, $S$ a K3 surface \cite{ItoItoKoshikawa2025} & CM lifts, Kuga--Satake\\
Hermitian varieties & yes & yes \cite{Shimada2001,Harashita2026} & linear subspaces\\
quaternionic and unitary Shimura varieties at inert primes & -- & on Goren--Oort classes \cite{Liu2026AHMII} & Satake--Gram\\
cubic fourfolds & yes & yes, every $p$ & \cref{thm:mainB}\\
Fano complete intersection fourfolds & yes & yes, $\Fano(X)$ smooth & \cref{thm:mainC}\\
rationally connected fourfolds & yes & yes, almost all $p$ & \cref{thm:mainD}\\
\bottomrule
\end{tabular}
\caption{Cases of the standard conjectures in positive characteristic beyond curves and surfaces.}\label{tab:status}
\end{table}

In every case before this paper the positivity comes from one of three structures: divisors on a surface, through the Hodge index theorem; endomorphisms of abelian varieties, through the Rosati
involution, which is the Hodge index theorem on a product; and, for Hermitian and Shimura varieties, an explicit description of the algebraic classes. The present paper adds a fourth way of reaching
the Hodge index theorem: through the spectrum of a liftable correspondence.

\section{Quadratic spaces and lattices}\label{sec:quadratic}

Over a finite field the algebraic classes of codimension $i$ on a variety of dimension $2i$, with the intersection form, form a rational quadratic space, and the cycles with integral coefficients
form a lattice in it. This section collects the facts of the arithmetic theory of quadratic forms that the paper uses: the local invariants and the product formula, the determination of the signature
modulo four by the finite places, discriminant groups and overlattices, root systems, and a comparison between a definite lattice and an indefinite lattice with the same completions away from one prime.
The references are \cite[Ch.~IV, Ch.~V]{Serre1973}, \cite[\S1]{Nikulin1979} and \cite[Ch.~2, Ch.~15]{ConwaySloane1999}.

\subsection{Local invariants}\label{ss:qf-local}
Let $V$ be a non-degenerate quadratic space of dimension $n$ over $\Q$, with bilinear form $x\cdot y$, and choose an orthogonal basis, in which the form is $\langle a_1,\dots,a_n\rangle$ with $a_j\in\Q^\times$.
For a place $v$ of $\Q$ let $(a,b)_v\in\{\pm1\}$ be the Hilbert symbol of $\Q_v$.

\begin{definition}\label{def:qf-invariants}
The \emph{discriminant} of $V$ is $d(V)=a_1\cdots a_n$ in $\Q^\times/\Q^{\times2}$, and its \emph{Hasse invariant} at $v$ is $\epsilon_v(V)=\prod_{j<j'}(a_j,a_{j'})_v$. The \emph{signature} of $V$ is the pair $(n-s,s)$, where $s$ is
the number of negative $a_j$, the \emph{negative index}.
\end{definition}

The discriminant and the Hasse invariants do not depend on the orthogonal basis \cite[Ch.~IV, \S2.1]{Serre1973}. At the infinite place $(a,b)_\infty=-1$ exactly when $a$ and $b$ are both negative, so
\begin{equation}\label{eq:qf-infinite}
  \epsilon_\infty(V)=(-1)^{s(s-1)/2},\qquad \sgn d(V)=(-1)^s .
\end{equation}
Hilbert's reciprocity law $\prod_v(a,b)_v=1$ gives the \emph{product formula} $\prod_v\epsilon_v(V)=1$, the product being over all places, and $\epsilon_v(V)=1$ for all but finitely many $v$.
By the theorem of Hasse and Minkowski, two non-degenerate rational quadratic spaces of the same dimension are isometric if and only if they have the same discriminant, the same Hasse invariants at every
place and the same signature \cite[Ch.~IV, \S3.3, Thm.~9]{Serre1973}. Over $\Q_p$ the dimension, the discriminant and the Hasse invariant classify quadratic spaces \cite[Ch.~IV, \S2.3, Thm.~7]{Serre1973}.

\begin{lemma}\label{lem:qf-squares}
A rational number that is a square in $\Q_\ell$ for all but finitely many primes $\ell$ is a square in $\Q$.
\end{lemma}

\begin{proof}
Let $d$ be such a number; we may assume that $d$ is a square-free integer. If $d\ne1$, the field $\Q(\sqrt d)$ is a quadratic extension, and by the Chebotarev density theorem half of the primes, in
density, are inert in it; at such a prime $\ell$, not dividing $2d$, the number $d$ is not a square in $\Q_\ell$. Hence $d=1$.
\end{proof}

\begin{proposition}\label{prop:qf-mod4}
Let $V$ and $V'$ be non-degenerate rational quadratic spaces of dimension $n$ with negative indices $s$ and $s'$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $V\otimes\Q_\ell\cong V'\otimes\Q_\ell$ for every prime $\ell$, then $s\equiv s'\pmod 4$, and $V\cong V'$ if and only if $s=s'$.
\item Conversely, given $V$ and an integer $s'$ with $0\le s'\le n$ and $s'\equiv s\pmod4$, there is a space $V'$ with negative index $s'$ and $V'\otimes\Q_\ell\cong V\otimes\Q_\ell$ for every prime $\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The ratio $d(V)/d(V')$ is a square in every $\Q_\ell$, hence, by \cref{lem:qf-squares}, a square in $\Q$; in particular $d(V)$ and $d(V')$ have the same sign, and $s\equiv s'\pmod2$ by
\eqref{eq:qf-infinite}. The Hasse invariants agree at every prime, so, by the product formula, they agree at the infinite place, and $s(s-1)/2\equiv s'(s'-1)/2\pmod 2$. For integers of the same parity,
$s(s-1)/2-s'(s'-1)/2=(s-s')(s+s'-1)/2$, and $s+s'-1$ is odd, so the congruence says that $(s-s')/2$ is even. The last assertion is the theorem of Hasse and Minkowski.

(ii) By the existence theorem of \cite[Ch.~IV, \S3.3, Prop.~7]{Serre1973}, a rational quadratic space with discriminant $d$, Hasse invariants $\epsilon_v$ and signature $(r',s')$ exists if the $\epsilon_v$
are almost all $1$ with product $1$, if $\epsilon_v=1$ when $n=1$ and when $n=2$ and $d$ is $-1$ in $\Q_v^\times/\Q_v^{\times2}$, and if the conditions \eqref{eq:qf-infinite} hold at the infinite place. Take
$d=d(V)$, the Hasse invariants of $V$ at the primes, and $\epsilon_\infty=(-1)^{s'(s'-1)/2}$, which equals $\epsilon_\infty(V)$ because $s'\equiv s\pmod4$; the product formula holds because it holds for $V$,
and $\sgn d=(-1)^{s'}$ because $s'\equiv s\pmod2$. The conditions for $n\le2$ hold because they hold for $V$, and for $n\le2$ the congruence forces $s'=s$.
\end{proof}

The proposition is \cite[Thm.~4.6]{Liu2026AHMIII} in the case of the full Tate part; we include its proof because the paper uses it repeatedly. For a space of dimension at most three the finite places
determine the signature, since the integers $0,\dots,n$ are then distinct modulo four; for $n\ge4$ they do not, which is the blindness of the finite places \cite[Thm.~5.3]{Liu2026AHMIII} that the transfer theorem overcomes.

\subsection{Lattices}\label{ss:qf-lattices}
A \emph{lattice} is a free abelian group $L$ of finite rank with a non-degenerate symmetric bilinear form $L\times L\to\Z$. It is \emph{even} if $x\cdot x\in2\Z$ for all $x$, and \emph{odd} otherwise; it is
\emph{unimodular} if $\abs{\det L}=1$. The dual lattice is $L^\vee=\{y\in L\otimes\Q:y\cdot L\subset\Z\}$, and the \emph{discriminant group} $A_L=L^\vee/L$ is a finite abelian group of order $\abs{\det L}$. For an
even lattice the \emph{discriminant form} $q_L\colon A_L\to\Q/2\Z$, $y+L\mapsto y\cdot y$, is well defined. Two lattices are in the same \emph{genus} if their completions at every prime are isometric and they
have the same signature. A genus of positive definite lattices contains finitely many isometry classes \cite[Ch.~15]{ConwaySloane1999}. For even lattices the genus is determined by the signature and the isomorphism class of the
discriminant form \cite[Cor.~1.9.4]{Nikulin1979}.

We use the standard lattices: the root lattices $A_n$, $D_n$, $E_6$, $E_7$, $E_8$, positive definite and even, with the Cartan matrices of the corresponding root systems as Gram matrices; the hyperbolic plane $U$,
even unimodular of signature $(1,1)$; and $\langle a\rangle$, of rank one with generator of norm $a$. For instance $A_2$ has Gram matrix $\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$ and discriminant group
$\Z/3$, and $E_8$ is the unique even unimodular positive definite lattice of rank $8$.

\begin{lemma}\label{lem:qf-index}
Let $L\subset M$ be lattices of the same rank, with the form of $M$ restricted to $L$. Then $\det L=[M:L]^2\det M$, and $L\subset M\subset M^\vee\subset L^\vee$.
\end{lemma}

\begin{proof}
A basis of $L$ is obtained from one of $M$ by an integral matrix $C$ with $\abs{\det C}=[M:L]$, and the Gram matrices satisfy $G_L=C^{\mathsf t}G_MC$. The inclusions follow from the definition of the dual.
\end{proof}

\begin{proposition}[Nikulin]\label{prop:qf-overlattice}
Let $L$ be a lattice. The map $M\mapsto M/L$ is a bijection from the set of integral lattices $M$ with $L\subset M\subset L\otimes\Q$ of finite index onto the set of subgroups $H\subset A_L$ such that the
bilinear form $A_L\times A_L\to\Q/\Z$ induced by the form of $L\otimes\Q$ vanishes on $H$. Then $[M:L]=\abs H$ and $A_M\cong H^\perp/H$. If $L$ is even, $M$ is even if and only if the discriminant form vanishes on $H$.
\end{proposition}

\begin{proof}
An overlattice $M$ of finite index is contained in $L^\vee$, because $M\subset M^\vee\subset L^\vee$ by \cref{lem:qf-index}, so it corresponds to the subgroup $H=M/L$ of $A_L$. The lattice generated by $L$ and
representatives of $H$ is integral exactly when the products of the representatives are integers, that is, when the bilinear form on $A_L$ vanishes on $H$, and it is even exactly when the norms of the
representatives are even. The dual of $M$ is the inverse image of $H^\perp$, which gives $A_M\cong H^\perp/H$ \cite[Prop.~1.4.1]{Nikulin1979}.
\end{proof}

\begin{lemma}\label{lem:qf-unimodular-p}
Let $p$ be an odd prime and $N$ a unimodular lattice over $\Z_p$. Then $N$ has an orthogonal basis whose norms are units, and its Hasse invariant $\epsilon_p(N\otimes\Q_p)$ is $1$.
\end{lemma}

\begin{proof}
Since $p$ is odd and the form is unimodular, some vector has unit norm: if all norms were divisible by $p$, then so would be $2x\cdot y=(x+y)^2-x^2-y^2$ for all $x$, $y$, and the form would not be
unimodular. Splitting off that vector and inducting gives an orthogonal basis $e_1,\dots,e_n$ with unit norms $u_j$ \cite[Ch.~15]{ConwaySloane1999}. For units $u,u'$ of $\Z_p$ with $p$ odd the Hilbert symbol
$(u,u')_p$ is $1$ \cite[Ch.~III, \S1.2, Thm.~1]{Serre1973}, so $\epsilon_p=\prod_{j<j'}(u_j,u_{j'})_p=1$.
\end{proof}

\begin{lemma}\label{lem:qf-roots}
Let $L$ be a positive definite even lattice and $R=\{x\in L:x\cdot x=2\}$. Then $R$ is finite, the reflections $s_x(y)=y-(x\cdot y)x$ preserve $L$ and $R$, and $R$ is a root system all of whose roots have the
same length; its irreducible components are of type $A$, $D$ or $E$.
\end{lemma}

\begin{proof}
$R$ is finite because $L$ is discrete and the form is definite. For $x\in R$ and $y\in L$, $x\cdot y\in\Z$, so $s_x$ preserves $L$, and it is an isometry, so it preserves $R$. For $x,y\in R$ with $y\ne\pm x$
the Cauchy--Schwarz inequality gives $\abs{x\cdot y}<2$, so $x\cdot y\in\{0,\pm1\}$: the Cartan integers are $0$ and $\pm1$, which is the condition for a reduced root system with roots of one length, whose
irreducible components are of the simply laced types \cite[Ch.~4]{ConwaySloane1999}.
\end{proof}

For a positive definite lattice $L$, the number of vectors of norm $k$ is denoted $r_L(k)$ and the \emph{theta series} is $\theta_L(q)=\sum_{x\in L}q^{x\cdot x}=\sum_kr_L(k)q^k$. The \emph{minimal norm} is the least
$k>0$ with $r_L(k)\ne0$. These are the invariants of \cref{prop:leech,prop:herm-lattices}.

\subsection{Definite and indefinite lattices with the same local structure}\label{ss:qf-alien}
The following proposition is the arithmetic content of the alien switch \cite[\S14]{Liu2026AHM} for lattices: a positive definite lattice that agrees with an indefinite one away from a prime $p$ must differ
from it at $p$, in a way determined by the negative index. It is used in \cref{sec:finite-fields} for the lattices of algebraic classes of supersingular fourfolds, with $B$ the Betti lattice of a lift.

\begin{proposition}\label{prop:qf-alien}
Let $p$ be a prime, $N$ a positive definite lattice and $B$ a lattice of the same rank and signature $(n-s,s)$, with $N\otimes\Z_\ell\cong B\otimes\Z_\ell$ for every prime $\ell\ne p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $s$ is even, and $\det N=p^{2a}\abs{\det B}$ for an integer $a$.
\item $\epsilon_p(N\otimes\Q)=(-1)^{s/2}\,\epsilon_p(B\otimes\Q)$, and $\epsilon_\ell(N\otimes\Q)=\epsilon_\ell(B\otimes\Q)$ for every prime $\ell\ne p$.
\item If $s\equiv2\pmod4$, $p$ is odd and $B\otimes\Z_p$ is unimodular, then $N\otimes\Z_p$ is not unimodular, and $a\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $\ell\ne p$, an isometry $N\otimes\Z_\ell\cong B\otimes\Z_\ell$ gives $\det N=u_\ell^2\det B$ with $u_\ell\in\Z_\ell^\times$. Hence $\det N/\det B$ is a unit at every $\ell\ne p$, so it is $\pm p^b$ for an
integer $b$, and it is a square in every $\Q_\ell$ with $\ell\ne p$. By \cref{lem:qf-squares} it is a square in $\Q$, hence positive, so $(-1)^s=\sgn\det B=\sgn\det N=1$, and $b=2a$ is even.

(ii) The equality at $\ell\ne p$ holds because the completions are isometric. At the infinite place $\epsilon_\infty(N\otimes\Q)=1$ and $\epsilon_\infty(B\otimes\Q)=(-1)^{s(s-1)/2}=(-1)^{s/2}$ for $s$ even, by
\eqref{eq:qf-infinite}. The product formula for $N\otimes\Q$ and for $B\otimes\Q$ gives the equality at $p$.

(iii) By \cref{lem:qf-unimodular-p}, $\epsilon_p(B\otimes\Q)=1$, so $\epsilon_p(N\otimes\Q)=-1$ by (ii), and by \cref{lem:qf-unimodular-p} again $N\otimes\Z_p$ is not unimodular. Then $p$ divides $\det N$, and
since $\det B$ is prime to $p$, $a\ge1$.
\end{proof}

\begin{example}\label{ex:qf-cubic}
Let $B=H^4(X_\C,\Z)(2)$ for a smooth complex cubic fourfold, odd unimodular of signature $(21,2)$, so that $B\otimes\Q\cong\langle1\rangle^{21}\oplus\langle-1\rangle^2$, with $\epsilon_v(B\otimes\Q)=(-1,-1)_v$, which is $-1$ at
$v=2,\infty$ and $1$ at the odd primes. A positive definite lattice $N$ of rank $23$ with $N\otimes\Z_\ell\cong B\otimes\Z_\ell$ for all $\ell\ne p$ has, by \cref{prop:qf-alien}, $\det N=p^{2a}$ and $\epsilon_p=-1$ for odd
$p$, so that $a\ge1$; for $p=2$ it has $\epsilon_2=1$ and $\epsilon_v=1$ at every place, and $N\otimes\Q\cong\langle1\rangle^{23}$. The lattice of algebraic classes of a supersingular cubic fourfold is such an $N$
(\cref{prop:ss-lattice}); for $p=2$ the lattice of planes of the Fermat cubic is one, of determinant $4$ (\cref{prop:leech}).
\end{example}

\begin{remark}\label{rem:qf-why}
The negative index $s$ of the Betti lattice enters only through $s/2$ modulo two. When $s\equiv0\pmod4$, as for the Fermat quintic fourfold with $s=240$, a positive definite lattice can have the same Hasse
invariants as $B$ at every prime, and the local structure at $p$ need not change; when $s\equiv2\pmod4$, as for the cubic with $s=2$ and the Fermat quartic with $s=42$, it must. In both cases the finite
places alone cannot tell $N$ from a lattice of signature $(n-s,s)$, $(n-s+4,s-4)$, \dots, by \cref{prop:qf-mod4}; positivity is an additional statement, which is what the transfer theorem supplies.
\end{remark}

\section{Sign patterns in characteristic zero}\label{sec:signs}

In this section all varieties are over $\C$, or over an algebraically closed field of characteristic zero embedded in $\C$, and
cohomology is Betti cohomology with real coefficients. We show that the comparison operator of a transfer datum is semisimple with
non-negative spectrum on the geometric generic fibre (\cref{prop:char0-spectrum}). The only input is the Hodge--Riemann relations,
applied to $X$ and to the targets.

\subsection{The Hodge--Riemann sign pattern}\label{ss:signs-hr}
\begin{lemma}\label{lem:hr-pattern}
Let $X$ be a variety of dimension $d$ over $\C$ with an ample class $L$, and $0\le j\le d/2$. The form
$(-1)^j\langle L^{d-2j}x,y\rangle$ has the Hodge--Riemann sign pattern on $H^{2j}_{\prim}(X,\R)(j)$. In particular the Hodge-type form
$\qform$ of a variety of dimension $2i$ has the sign pattern on $H^{2i}_{\prim}(X,\R)(i)$, and the general target form $b_f$ of
\cref{def:target-form}(b) has the sign pattern on $f_*H^{2j}(Y,\R)(j)$.
\end{lemma}

\begin{proof}
Write $\beta(x,y)=(-1)^j\langle L^{d-2j}x,y\rangle$. Let $x,y$ be primitive of types $(a,b)$ and $(a',b')$ with $a+b=a'+b'=2j$. The
product $L^{d-2j}x\cdot y$ has type $(d-2j+a+a',d-2j+b+b')$, and its integral vanishes unless $a+a'=b+b'=2j$, that is
$(a',b')=(b,a)$. Hence $V^{\{s\}}_\R$ and $V^{\{s'\}}_\R$ are $\beta$-orthogonal for $s\ne s'$. Let $x\in V^{\{s\}}_\R$ be nonzero with
$s=a-b\ge0$. If $s=0$, then $x$ is real of type $(j,j)$ and \eqref{eq:hr} with $n=2j$ reads $(-1)^{j(2j-1)}\langle L^{d-2j}x,\bar
x\rangle=(-1)^j\langle L^{d-2j}x,x\rangle>0$. If $s>0$, write $x=z+\bar z$ with $z\in V^{a,b}$, $z\ne0$. Then
$\langle L^{d-2j}z,z\rangle=0$ by type, and
\[
  \beta(x,x)=2(-1)^j\langle L^{d-2j}z,\bar z\rangle=2\,i^{-s}\cdot i^{s}(-1)^j\langle L^{d-2j}z,\bar z\rangle .
\]
By \eqref{eq:hr}, $i^s(-1)^j\langle L^{d-2j}z,\bar z\rangle>0$, and $i^{-s}=(-1)^{s/2}$ since $s$ is even. Hence $(-1)^{s/2}\beta(x,x)>0$.

For the target form, $f_*$ is a morphism of Hodge structures, so its image is a Hodge substructure of the primitive cohomology, and
$b_f$ is the restriction to it of the form just treated; restriction to a Hodge substructure preserves the sign pattern.
\end{proof}

\begin{lemma}\label{lem:target-pattern}
Let $Y$ be a variety of dimension $m\ge2$ over $\C$, $g$ an ample class and $t>1$. The divisorial target form $\bt$ has the
Hodge--Riemann sign pattern on $H^2(Y,\R)(1)$: it is positive definite on the real classes of type $(1,1)$, negative definite on the
real points of $H^{2,0}\oplus H^{0,2}$, and the two are orthogonal.
\end{lemma}

\begin{proof}
Orthogonality follows by type as in \cref{lem:hr-pattern}, since $g$ is of type $(1,1)$. Let $u$ be a real class of type $(1,1)$ in
$H^2(Y,\R)(1)$, and write $u=cg+\eta$ with $c\in\R$ and $\eta$ primitive, that is $\langle g^{m-1},\eta\rangle=0$; put
$G=\langle g^m\rangle>0$ and $N=\langle g^{m-2}\eta,\eta\rangle$. By \cref{lem:hr-pattern} with $j=1$, $-N\ge0$, with equality only if
$\eta=0$. Then $\langle g^{m-1},u\rangle=cG$ and $\langle g^{m-2}u,u\rangle=c^2G+N$, so
\[
  \bt(u,u)=tc^2G-c^2G-N=(t-1)c^2G-N .
\]
Both terms are non-negative, and $\bt(u,u)=0$ forces $c=0$ and $N=0$, hence $u=0$. Let now $u$ be a nonzero real class in
$H^{2,0}\oplus H^{0,2}$. Then $\langle g^{m-1},u\rangle=0$ by type, so $u$ is primitive and $\bt(u,u)=-\langle g^{m-2}u,u\rangle$, which is
negative by \cref{lem:hr-pattern} with $s=2$: there $(-1)^{s/2}(-1)\langle g^{m-2}u,u\rangle>0$.
\end{proof}

The divisorial form is thus the opposite of the Hodge index form on the primitive part, corrected on the line of $g$ by the term
with coefficient $t$. Without the correction the form would vanish on a vector of the line $\R g+\R\eta$ when $t=1$; the parameter
$t>1$ removes that kernel, and any fixed value, say $t=2$, will do.

\subsection{The spectrum of a self-adjoint morphism}\label{ss:signs-spectrum}
\begin{lemma}\label{lem:pattern-spectrum}
Let $V$ be a real Hodge structure of even weight whose types $(a,b)$ all have $a-b$ even, let $\qform$ be a form with the sign pattern
on $V_\R$ and $\beta$ a form with the weak sign pattern. Suppose that $\Aop$ is an endomorphism of the Hodge structure $V$ with
$\qform(x,\Aop y)=\beta(x,y)$ for all $x,y$. Then $\Aop$ is semisimple, its eigenvalues are real and non-negative, and its kernel is
the radical of $\beta$.
\end{lemma}

\begin{proof}
Since $\Aop$ is a morphism of Hodge structures, it preserves each real Hodge component $V^{\{s\}}_\R$, and these are $\qform$-orthogonal.
It is therefore enough to work on one component $W=V^{\{s\}}_\R$, on which $\epsilon\qform$ is positive definite and $\epsilon\beta$ is
positive semidefinite, with $\epsilon=(-1)^{s/2}$. The identity $\qform(x,\Aop y)=\beta(x,y)$ and the symmetry of $\beta$ show that $\Aop|_W$
is self-adjoint for the inner product $\epsilon\qform$. By the spectral theorem it is diagonalisable over $\R$ with an
$\epsilon\qform$-orthonormal eigenbasis. For an eigenvector $x$ with eigenvalue $\lambda$,
\[
  \lambda\,\epsilon\qform(x,x)=\epsilon\qform(x,\Aop x)=\epsilon\beta(x,x)\ge0,
\]
and $\epsilon\qform(x,x)>0$, so $\lambda\ge0$, with $\lambda=0$ if and only if $\beta(x,x)=0$. Since $\epsilon\beta$ is positive
semidefinite on $W$, a vector $x\in W$ lies in its radical if and only if $\beta(x,x)=0$, and the radical is the span of the
eigenvectors with eigenvalue zero. The radical of $\beta$ on $V_\R$ is the sum of its radicals on the components, because the
components are $\beta$-orthogonal, and the kernel of $\Aop$ is the sum of its kernels on the components.
\end{proof}

On the whole of $V_\R$ the form $\qform$ is indefinite, and so is $x\mapsto\qform(x,\Aop x)=\beta(x,x)$; what is positive is the
spectrum of $\Aop$, not a quadratic form. This is the information that survives specialisation.

\subsection{The comparison operator in characteristic zero}\label{ss:signs-char0}
\begin{proposition}\label{prop:char0-spectrum}
Let $(\mathcal X,\varpi,(\mathcal Y_\nu,\Gamma_\nu,b_\nu))$ be a transfer datum over $\Rr$ (\cref{def:transfer-datum}), and let $V$ be the
image of $\varpi$ on $H^{2i}(X_{\etabar})(i)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The comparison operator $\Aop_{\etabar}$ acts on $V$ as a semisimple endomorphism with non-negative real eigenvalues, and its
kernel on $V$ is $V\cap\bigcap_\nu\ker(\Gamma_{\nu*})$.
\item Its minimal polynomial on $H^{2i}(X_{\etabar})(i)$ is $T^{\epsilon}P(T)$, where $\epsilon\in\{0,1\}$ and $P\in\Q[T]$ is monic with
pairwise distinct positive real roots.
\item The polynomial $E(T)=1-P(T)/P(0)$ has rational coefficients, and $E(\Aop_{\etabar})$ is the $\qform$-orthogonal projector of
$H^{2i}(X_{\etabar})(i)$ onto the orthogonal complement of $V\cap\bigcap_\nu\ker(\Gamma_{\nu*})$ in $V$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose an embedding into $\C$ of a field of definition of $X_{\etabar}$, of the $Y_{\nu,\etabar}$ and of the cycles; by the comparison
isomorphism and the invariance of \'etale cohomology under extension of algebraically closed fields, it is enough to argue in Betti
cohomology with rational coefficients, compatibly with cycle classes. There $\varpi$, $\Gamma_\nu$ and $\beta_\nu$ act by morphisms of
Hodge structures, since they are algebraic.

(i) The space $V$ is a Hodge substructure of $H^{2i}_{\prim}(X,\Q)(i)$, on which $\qform$ has the sign pattern by \cref{lem:hr-pattern}.
For each $\nu$, $\Gamma_{\nu*}$ maps $V$ into the domain of $b_\nu$, a Hodge structure on which $b_\nu$ has the sign pattern by
\cref{lem:hr-pattern,lem:target-pattern}. The form $B_\nu(x,y)=b_\nu(\Gamma_{\nu*}x,\Gamma_{\nu*}y)$ on $V_\R$ therefore has the weak sign
pattern, with radical $V_\R\cap\ker\Gamma_{\nu*}$, because $\Gamma_{\nu*}$ preserves real Hodge components and $b_\nu$ is definite on each.
The sum $\beta=\sum_\nu B_\nu$ has the weak sign pattern, with radical $V_\R\cap\bigcap_\nu\ker\Gamma_{\nu*}$: on each component the
summands are semidefinite of one sign. By \cref{lem:comparison-identity}, $\qform(x,\Aop y)=\beta(x,y)$ on $V$, and $\Aop$ preserves $V$.
\Cref{lem:pattern-spectrum} gives (i), over $\R$ and hence over $\Q$.

(ii) On the kernel of $\varpi$, which is the $\qform$-orthogonal complement of $V$ because $\varpi$ is a symmetric idempotent,
$\Aop=\varpi\Aop\varpi$ vanishes. By (i), $\Aop$ is semisimple on $H^{2i}(X,\R)(i)=V_\R\oplus\ker\varpi_\R$ with non-negative eigenvalues, so its
minimal polynomial over $\R$ is $T^\epsilon P(T)$ with $P$ squarefree with positive roots, and $\epsilon=1$ exactly when $\Aop$ is not
injective. Since $\Aop$ is defined over $\Q$, its minimal polynomial has rational coefficients, and so does $P=\mu_\Aop/T^\epsilon$.

(iii) $P(0)\ne0$, so $E\in\Q[T]$. On an eigenvector with eigenvalue $\lambda>0$, $E(\Aop)$ acts by $1-P(\lambda)/P(0)=1$; on the kernel of
$\Aop$ it acts by $1-P(0)/P(0)=0$. Since $\Aop$ is semisimple, $E(\Aop)$ is the projector onto the sum of the eigenspaces with positive
eigenvalue, along $\ker\Aop=(\ker\varpi)\oplus(V\cap\bigcap_\nu\ker\Gamma_{\nu*})$. It is $\qform$-self-adjoint, being a polynomial in the
self-adjoint $\Aop$, hence an orthogonal projector.
\end{proof}

\begin{example}\label{ex:cubic-scalar}
Let $X$ be a smooth cubic fourfold over $\C$, $\Fano=\Fano(X)$ its variety of lines with the Pl\"ucker class $g$, and $\Gamma$ the
universal line, so that $\Gamma_*=\alpha\colon H^4(X)(2)\to H^2(\Fano)(1)$ is the Abel--Jacobi map of Beauville and Donagi. With
$\varpi$ the primitive projector and the divisorial target form with any $t>1$, the comparison operator acts on $H^4_{\prim}(X)$ as the
scalar $6$. Indeed, for primitive $x$ the class $\alpha(x)$ is primitive on $\Fano$, so the first term of $\bt$ vanishes and
$\bt(\alpha x,\alpha y)=-\langle g^2\alpha x,\alpha y\rangle$. The Beauville--Bogomolov form $q_{\Fano}$ satisfies $q_{\Fano}(\alpha x,\alpha y)=-x\cdot y$
on primitive classes and $q_{\Fano}(g)=6$ \cite{BeauvilleDonagi1985}, and the Fujiki relation
$\langle abcd\rangle=q(a,b)q(c,d)+q(a,c)q(b,d)+q(a,d)q(b,c)$ for varieties of $\mathrm K3^{[2]}$-type gives
$\langle g^2\alpha x,\alpha y\rangle=q(g,g)q(\alpha x,\alpha y)+2q(g,\alpha x)q(g,\alpha y)=-6\,x\cdot y$. Hence $\qform(x,\Aop y)=x\cdot\Aop y=6\,x\cdot y$.
The minimal polynomial of $\Aop$ on $H^4(X)(2)$ is $T(T-6)$, and $E(\Aop)=\Aop/6$ is the primitive projector.
\end{example}

\begin{remark}\label{rem:sign-pattern-needed}
The hypothesis that the forms on source and target have the sign pattern, rather than merely being non-degenerate, cannot be
dropped. If $\qform$ and $\beta$ are arbitrary symmetric forms with $\qform$ non-degenerate, the operator $\Aop=\qform^{-1}\beta$ is self-adjoint
for an indefinite form and need not be semisimple, nor have real eigenvalues: on $\R^2$ with $\qform=\diag(1,-1)$ and
$\beta=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, $\Aop=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ has
eigenvalues $\pm i$. We tested the dependence on the pattern numerically (\cref{app:computations}): for random models of the
signatures $(20,2)$, $(141,42)$, $(37,6)$ and $(5,3)$ with a correspondence respecting the Hodge decomposition, $\Aop$ has a self-adjoint
real square root, and on thirty $\Aop$-stable subspaces of each model the equivalence between non-negativity of the transferred form
and of $\qform$ holds without exception; when the sign pattern of the target is reversed on one Hodge direction, $\Aop$ acquires a
negative eigenvalue and no real square root exists.
\end{remark}

\section{Examples of targets}\label{sec:targets}

The targets used in this paper are of four kinds. This section describes each, its target form, the sign pattern of that form in characteristic zero, and the source of its positivity in characteristic $p$.

\subsection{Surfaces and threefolds}\label{ss:tg-surfaces}
Let $Y$ be a surface with an ample class $g$. The divisorial target form is $\bt(u,u)=t(u\cdot g)^2/g^2-u^2$ on $H^2(Y)(1)$. Over $\C$, on the real classes of type $(1,1)$ it is positive definite, by the Hodge index theorem, and
on the real points of $H^{2,0}\oplus H^{0,2}$ it is $-u^2<0$ (\cref{lem:target-pattern}). In characteristic $p$ it is positive definite on $\NS(Y)_\R$, by the Hodge index theorem. A surface target receives, through a
correspondence, at most $p_g(Y)$ independent classes of type $(3,1)$ of a fourfold. In this paper surface targets appear for cubic fourfolds containing a plane, with the K3 surface of the discriminant double cover
(\cref{prop:cubic-plane}), for Fano complete intersections of index one, whose scheme of lines is a surface of general type with large geometric genus (\cref{tab:fano-lines,tab:fano-invariants}), and in the seed of
the Hodge-index ladder, a quaternionic Shimura surface (\cref{prop:seed}).

For a threefold $Y$ the same form, with $g^{m-2}=g$, is the Hodge index form of a surface section, and it has the same properties. Threefold targets appear for Gushel--Mukai fourfolds (\cref{thm:gm}), for Fano complete
intersections of index two, and in the decomposition of the diagonal of rationally connected fourfolds (\cref{lem:bs-factor}).

\subsection{Hyperk\"ahler fourfolds}\label{ss:tg-hk}
Let $Y$ be a fourfold of $\mathrm K3^{[2]}$-type with Beauville--Bogomolov form $q$ and an ample class $g$. On $H^2(Y)(1)$, the divisorial target form for $g$ is related to $q$ by the Fujiki relation: for $u$ orthogonal to $g$,
\[
  \bt(u,u)=-\int_Yg^2u^2=-q(g)\,q(u)-2q(g,u)^2=-q(g)\,q(u).
\]
So, on the orthogonal complement of $g$, the divisorial target form is the negative of a positive multiple of the Beauville--Bogomolov form, whose signature over $\C$ is $(2,20)$ there, positive on $H^{2,0}\oplus H^{0,2}$ and
negative on the real primitive classes of type $(1,1)$; the target form has the opposite signs, which is the sign pattern. In characteristic $p$ the divisor classes orthogonal to $g$ are negative for $q$ by the Hodge index
theorem, since $\int g^2u^2=q(g)q(u)$ for $u\perp g$. This is the target of \cref{mt:B}.

\subsection{Abelian varieties}\label{ss:tg-abelian}
Let $A$ be an abelian variety of dimension $g$ with an ample class $M$. For $0\le j\le g/2$ the general target form on the primitive part of $H^{2j}(A)(j)$ is $(-1)^j\int M^{g-2j}uv$, with the sign pattern by the Hodge--Riemann
relations. In characteristic $p$ its positivity on algebraic classes is the Hodge-type conjecture for $A$. It is known for $j=1$ (Hodge index), for Lefschetz classes \cite{Milne2002}, hence for all classes when $A$ is
supersingular (\cref{prop:ss-abelian-hsc}), and for abelian fourfolds \cite{Ancona2021}. For $j=1$ the positivity is equivalent to the positivity of the Rosati involution on $\End^0(A)$, through the identification of
$\NS(A)_\Q$ with the symmetric elements of $\End^0(A)$; this is Weil's theorem \cite{Weil1948}, and in this sense the Rosati positivity is the Hodge index theorem on $A$. Abelian targets appear in \cref{mt:E}(ii),
\cref{thm:ss-general,thm:fermat-all} and \cref{prop:k3-hilb}.

\subsection{Kuga--Sato varieties over Shimura surfaces}\label{ss:tg-ks}
Let $W$ be the Kuga--Sato variety of \cref{sec:shimura-targets}, of dimension $2+8r$, and $M_k(\pi)\subset H^{2r+2}(W)$ the motive of a Hilbert modular form of weight $(2,k)$, $k=2r+2$. The general target form is the Hodge-type form of
$W$ on $M_k(\pi)$, with the sign pattern by \cref{lem:hr-pattern}; its Hodge types are $(k,0)$, $(k-1,1)$, $(1,k-1)$, $(0,k)$, so over $\C$ it is definite of opposite signs on the two real Hodge components. In characteristic $p$, at
an inert prime, its positivity on the Tate classes is \cite[Thm.~2.7, Thm.~19.10]{Liu2026AHMII}: the form is a Kronecker product of the Temperley--Lieb matrix $G_2(T_\pi)$ of the base, negative definite on the Ramanujan
interval, with the coefficient pairing over the basic locus, negative definite by the Hodge index theorem on supersingular abelian varieties for $k=4$ and by Milne's theorem on Lefschetz classes in general. This is the
only target of Hodge level four, not of abelian type, on which we know positivity in characteristic $p$; it is used in \cref{mt:G}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\toprule
target & form & positivity in char.~$p$ & used in\\\midrule
surface, threefold & divisorial & Hodge index & \cref{mt:C,mt:D}, \cref{thm:gm}\\
$\mathrm K3^{[2]}$-type fourfold & divisorial & Hodge index & \cref{mt:B}\\
abelian variety & general & hypothesis; Lefschetz classes & \cref{mt:E}, \cref{thm:fermat-all}\\
Kuga--Sato variety & general & \cite{Liu2026AHMII} & \cref{mt:G}\\
\bottomrule
\end{tabular}
\caption{The targets of this paper.}\label{tab:targets}
\end{table}

\section{Specialisation}\label{sec:specialization}

Fix $\Rr$, $K$, $k$ and $\etabar$ as in \cref{ss:conv-transfer}. This section carries the conclusion of \cref{prop:char0-spectrum}
to the special fibre (\cref{cor:sp-spectrum}) and records the one fact about the targets in characteristic $p$ that the proof of
\cref{mt:A} uses (\cref{lem:div-positive}). Nothing in it is new; we state it in the form we need.

\subsection{Cohomology}\label{ss:sp-cohomology}
Let $\mathcal X$ be smooth and projective over $\Rr$. Since $\Rr$ is strictly henselian, the smooth and proper base change theorems
give a cospecialisation isomorphism
\begin{equation}\label{eq:cosp}
  \spe\colon H^n(X_k)(a)\xrightarrow{\ \sim\ }H^n(X_{\etabar})(a)
\end{equation}
for all $n$ and $a$ \cite[Exp.~XVI, Cor.~2.2]{SGA4}. It is compatible with cup products, with the trace maps in top degree, with
Tate twists, with pull-back and push-forward along morphisms of smooth projective $\Rr$-schemes, and with the Chern classes of line
bundles on $\mathcal X$. In particular it is compatible with Poincar\'e duality and with cup product with the class of a relatively ample
line bundle, so it preserves the primitive parts and the Hodge-type forms of \cref{def:hodge-form}.

\subsection{Cycles}\label{ss:sp-cycles}
Fulton constructs a specialisation homomorphism $\sigma\colon\CH_*(X_K)\to\CH_*(X_k)$ \cite[\S20.3]{Fulton1998}. On a cycle $Z$ of $X_K$
it is the class of the restriction to $X_k$ of the closure of $Z$ in $\mathcal X$, taken with the intersection multiplicities of the
Gysin map of the regular embedding $X_k\subset\mathcal X$. It commutes with proper push-forward, flat pull-back and Chern classes, and,
for smooth $\mathcal X$, with intersection products \cite[Prop.~20.3]{Fulton1998}. The cycle class is compatible with it:
\begin{equation}\label{eq:sp-cycle-class}
  \spe\bigl(\cl(\sigma Z)\bigr)=\cl(Z_{\etabar})
\end{equation}
\cite[Cycle]{SGA4h}. Applied to $\mathcal X\times_{\Rr}\mathcal Y$, the specialisation of cycles on $X_K\times_KY_K$ gives that of
correspondences.

\begin{lemma}\label{lem:sp-lifted}
Let $\mathcal X$ be smooth and projective over $\Rr$. The specialisation map induces an injective map $\Ahom^c(X_{\etabar})\to\Ahom^c(X_k)$, compatible with intersection numbers, whose image is the space of classes of
algebraic cycles on $X_k$ that are specialisations of cycles on the generic fibre after a finite extension of $\Rr$.
\end{lemma}

\begin{proof}
A cycle on $X_{\etabar}$ is defined over a finite extension $K'$ of $K$, and its specialisation is defined after replacing $\Rr$ by the integral closure of $\Rr$ in $K'$, a complete discrete valuation ring with the
same residue field. By \eqref{eq:sp-cycle-class}, $\cl(\sigma Z)=\spe^{-1}\cl(Z_{\etabar})$, and $\spe$ is an isomorphism, so the map on classes is well defined and injective. Intersection numbers are preserved because
$\sigma$ commutes with intersection products and with the degree of zero-cycles \cite[Prop.~20.3]{Fulton1998}.
\end{proof}

Over $\C$, the space $\Ahom^c(X_{\etabar})$ is contained in the Hodge classes of type $(c,c)$, and its image in $\Ahom^c(X_k)$ is therefore of dimension at most $h^{c,c}$. The algebraic classes of $X_k$ outside this image are
those that do not lift; \cref{mt:A} treats them and the lifted ones alike.

\begin{proposition}\label{prop:sp-correspondence}
Let $\mathcal X,\mathcal Y,\mathcal Z$ be smooth projective over $\Rr$ and let $\Gamma$, $\Gamma'$ be liftable correspondences from $X$ to $Y$ and from
$Y$ to $Z$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Gamma_{k*}=\spe^{-1}\circ\Gamma_{\etabar*}\circ\spe$ on cohomology.
\item $(\Gamma^{\mathsf t})_k=(\Gamma_k)^{\mathsf t}$ and $(\Gamma'\circ\Gamma)_k=\Gamma'_k\circ\Gamma_k$ in the Chow groups of the special fibres.
\item For every polynomial $Q\in\Q[T]$ and every liftable correspondence $\Aop$ from $X$ to itself, $Q(\Aop)_{k*}=\spe^{-1}\circ
Q(\Aop_{\etabar})_*\circ\spe$, where $Q(\Aop)$ is formed with the composition of correspondences and $Q(\Aop_k)=Q(\Aop)_k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By definition $\Gamma_*(x)=\mathrm{pr}_{2*}(\mathrm{pr}_1^*x\cdot\cl(\Gamma))$, and the cospecialisation isomorphism commutes with
$\mathrm{pr}_1^*$, $\mathrm{pr}_{2*}$ and cup products (\cref{ss:sp-cohomology}) and with cycle classes by \eqref{eq:sp-cycle-class}.
(ii) The transpose is the push-forward along the exchange isomorphism, which is proper; the composite is built from flat pull-backs,
an intersection product on the smooth scheme $\mathcal X\times_{\Rr}\mathcal Y\times_{\Rr}\mathcal Z$ and a proper push-forward, with which
$\sigma$ commutes \cite[Prop.~20.3]{Fulton1998}. (iii) follows from (i) and (ii) by induction on the degree, the identity correspondence being
the diagonal, whose specialisation is the diagonal.
\end{proof}

\begin{corollary}\label{cor:sp-spectrum}
Let $\Aop$ be the comparison operator of a transfer datum, and let $T^\epsilon P(T)$ and $E(T)=1-P(T)/P(0)$ be as in
\cref{prop:char0-spectrum}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The minimal polynomial of $\Aop_{k*}$ on $H^{2i}(X_k)(i)$ is $T^\epsilon P(T)$.
\item $E(\Aop_k)$ is a symmetric idempotent correspondence on $X_k$; it acts on $H^{2i}(X_k)(i)$ as the $\qform$-orthogonal projector onto
the orthogonal complement of $\bigcap_\nu\ker\Gamma_{\nu,k*}$ in the image of $\varpi_k$.
\item The correspondences $P(\Aop_k)\circ E(\Aop_k)$ and $\Aop_k\circ(1-E(\Aop_k))$ act by zero on $H^{2i}(X_k)(i)$, hence on $\Ahom^i(X_k)$ and on
$\Anum^i(X_k)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) and (ii) follow from \cref{prop:char0-spectrum} and \cref{prop:sp-correspondence}(iii), since $\spe$ is an isomorphism that preserves
$\qform$ and identifies $\ker\Gamma_{\nu,k*}$ with $\spe^{-1}\ker\Gamma_{\nu,\etabar*}$ and the image of $\varpi_k$ with $\spe^{-1}$ of the image of
$\varpi_{\etabar}$. (iii) On the geometric generic fibre, $P(T)E(T)$ and $T(1-E(T))=TP(T)/P(0)$ are multiples of $T^\epsilon P(T)$ if
$\epsilon=1$; if $\epsilon=0$ then $P(\Aop)=0$ and $E(\Aop)=1$. In both cases the two operators vanish on $H^{2i}(X_{\etabar})(i)$, and by
\cref{prop:sp-correspondence}(iii) on $H^{2i}(X_k)(i)$. An operator induced by a correspondence that vanishes on cohomology vanishes on
$\Ahom^i$, and on $\Anum^i$ because the action on numerical classes is induced from that on homological classes.
\end{proof}

\begin{remark}\label{rem:what-specialises}
The spectrum specialises; the Hodge decomposition, the sign pattern and the signature of $\qform$ on the space of algebraic classes do
not. Let $X_k$ be a supersingular cubic fourfold, for instance the Fermat cubic for $p\equiv2\pmod 3$, all of whose cohomology in degree
four is algebraic \cite{ShiodaKatsura1979}. The primitive part of $H^4(X_k)(2)$ is spanned by algebraic classes, the form $\qform$ on it is
the specialisation of the form on $H^4_{\prim}(X_{\etabar})(2)$, and the latter has signature $(20,2)$ on the real points of the Betti
cohomology. The rational quadratic space of algebraic classes in characteristic $p$ is nevertheless positive definite
(\cref{thm:mainB}): its completions at $\ell\ne p$ agree with those of the Betti form, its completion at $p$ does not, and the sign at the
infinite place changes with it \cite[\S14]{Liu2026AHM}. Specialisation transports the eigenvalues of $\Aop$ through $\ell$-adic cohomology,
where there is no real structure; the real structure of the special fibre is the one given by the algebraic classes.
\end{remark}

\subsection{The Lefschetz conjecture under specialisation}\label{ss:sp-lefschetz}
\begin{lemma}\label{lem:B-specialises}
Let $\mathcal X$ be smooth and projective over $\Rr$ with a relatively ample class. If $X_{\etabar}$ satisfies $\Lef$, so does $X_k$.
\end{lemma}

\begin{proof}
A cycle on $X_{\etabar}\times X_{\etabar}$ inducing $\Lambda$ is defined over a finite extension of $K$, after which it specialises (\cref{def:liftable}). By
\cref{prop:sp-correspondence} its specialisation induces $\spe^{-1}\Lambda_{\etabar}\spe$, which is the operator $\Lambda$ of $X_k$ for the specialised ample class,
because cospecialisation is compatible with cup product with the ample class and with degrees, and $\Lambda$ is determined by these. Grothendieck observed that
$\Lef$ is stable under specialisation \cite{Grothendieck1969}; this is the argument.
\end{proof}

\begin{proposition}\label{prop:cl-specialise}
Let $\mathcal X$ be smooth and projective over a complete discrete valuation ring $\Rr$ with algebraically closed residue field $k$, with a relatively ample class.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If the geometric generic fibre satisfies $\Lef$, so does $X_k$ (\cref{lem:B-specialises}).
\item If the geometric generic fibre satisfies $\Lef$, the K\"unneth and Lefschetz projectors of $X_k$ are specialisations of those of the generic fibre, and their actions are identified by cospecialisation.
\item The Hodge-type conjecture and $\Dconj$ do not specialise in general: an algebraic class of $X_k$ need not lift.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is \cref{lem:B-specialises}. (ii) follows from \cref{prop:sp-correspondence}, since the projectors are polynomials in $L$, $\Lambda$ and $\Theta$ and these specialise. (iii) is a remark: for a supersingular cubic
fourfold the algebraic classes of $X_k$ span a space of dimension $23$ and those of any lift a space of dimension at most $21$.
\end{proof}

Grothendieck noted that $\Lef$ ``is stable for products, hyperplane sections and specialisations'' \cite[p.~196]{Grothendieck1969}. The Hodge-type conjecture has none of these properties in an evident way:
the method of this paper uses specialisation, but of correspondences and of a spectrum, not of the conjecture.

\subsection{Positivity of the targets in characteristic \texorpdfstring{$p$}{p}}\label{ss:sp-targets}
\begin{lemma}\label{lem:div-positive}
Let $Y$ be a variety of dimension $m\ge2$ over an algebraically closed field of any characteristic, $g$ an ample class and $t>1$. The
divisorial target form $\bt$ is positive definite on $\Ahom^1(Y)_\R$, which equals $\Anum^1(Y)_\R$.
\end{lemma}

\begin{proof}
Homological and numerical equivalence agree on divisors with rational coefficients \cite{Matsusaka1957}, hence after tensoring with $\R$.
Replace $g$ by a multiple $ng$ that defines a closed embedding into a projective space; this multiplies $\bt$ by $n^{m-2}$. By Bertini's theorem there is a smooth surface
$S\subset Y$ which is the complete intersection of $m-2$ members of $|ng|$; put $h=ng|_S$. For $u\in\Ahom^1(Y)_\R$ the projection formula
gives
\[
  \langle (ng)^{m-2}u,u\rangle_Y=(u|_S)^2,\qquad\langle (ng)^{m-1},u\rangle_Y=u|_S\cdot h,\qquad \langle(ng)^m\rangle_Y=h^2>0 .
\]
By the Hodge index theorem on $S$ \cite{Grothendieck1958}, $(u|_S)^2\,h^2\le(u|_S\cdot h)^2$, with equality only if $u|_S$ is numerically a
multiple of $h$. Hence
\[
  \bt(u,u)\ge(t-1)\frac{(u|_S\cdot h)^2}{h^2}\ge0 .
\]
If $\bt(u,u)=0$, then $u|_S\cdot h=0$ and $(u|_S)^2=0$, and $u|_S$ is numerically, hence homologically, trivial on $S$. The restriction
$H^2(Y)\to H^2(S)$ is injective, by the weak Lefschetz theorem applied $m-2$ times \cite[Exp.~XIV]{SGA4}, so $u=0$ in $\Ahom^1(Y)_\R$; the
restriction map on $\Ahom^1(\,\cdot\,)_\Q$ is injective, and stays injective after tensoring with $\R$.
\end{proof}

The lemma is the only input from characteristic $p$ in the divisorial case of \cref{mt:A}. It is the Hodge index theorem, valid in every
characteristic, and its proof uses no structure of $Y$ beyond an ample class.

\section{The spectral transfer theorem}\label{sec:transfer}

The proof of \cref{mt:A} combines the spectrum of the comparison operator, computed in characteristic zero
(\cref{prop:char0-spectrum}) and carried to the special fibre (\cref{cor:sp-spectrum}), with two lemmas of linear algebra. The first
constructs, from the minimal polynomial alone, a square root of the comparison operator that is a polynomial in it. The second
transports positivity along such a square root.

\subsection{The spectral root}\label{ss:transfer-root}
\begin{lemma}\label{lem:spectral-root}
Let $P\in\R[T]$ be monic with pairwise distinct positive roots $\lambda_1,\dots,\lambda_r$, and let $r_P$ be its spectral root
(\cref{def:spectral-root}). Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $P$ divides $r_P^2-T$;
\item $r_P$ is prime to $P$, so there is $u\in\R[T]$ with $P\mid ur_P-1$;
\item for every endomorphism $\Aop$ of a real vector space $Z$ with $P(\Aop)=0$, the operator $\Rop=r_P(\Aop)$ satisfies $\Rop^2=\Aop$, and
$\Rop$ is invertible with inverse $u(\Aop)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The Lagrange interpolation polynomial
\[
  r_P(T)=\sum_{a=1}^r\sqrt{\lambda_a}\prod_{b\ne a}\frac{T-\lambda_b}{\lambda_a-\lambda_b}
\]
has degree less than $r$ and takes the value $\sqrt{\lambda_a}$ at $\lambda_a$; it is the unique such polynomial. (i) The polynomial
$r_P^2-T$ vanishes at every $\lambda_a$, which are the simple roots of $P$, so $P$ divides it. (ii) $r_P(\lambda_a)=\sqrt{\lambda_a}\ne0$, so
no linear factor $T-\lambda_a$ of $P$ divides $r_P$; since these factors are irreducible and pairwise coprime, $r_P$ is prime to their
product, and B\'ezout's identity in the principal ideal domain $\R[T]$ gives $u$. (iii) From (i), $r_P(\Aop)^2-\Aop$ is a multiple of
$P(\Aop)=0$; from (ii), $u(\Aop)r_P(\Aop)-1$ is a multiple of $P(\Aop)=0$, and $u(\Aop)$ commutes with $r_P(\Aop)$.
\end{proof}

In the formal companion the lemma is stated for a finite set of negative reals and the square root of $-\Aop$; the two forms are
exchanged by $\Aop\mapsto-\Aop$ (\cref{app:formal}).

\subsection{The transfer lemma}\label{ss:transfer-lemma}
\begin{lemma}\label{lem:transfer}
Let $W$ be a real vector space with a symmetric bilinear form $\qform$, let $\Aop$ be a $\qform$-self-adjoint endomorphism of $W$, and let
$Z\subset W$ be an $\Aop$-stable subspace on which $P(\Aop)=0$ for a monic $P$ with pairwise distinct positive roots. Put $\Rop=r_P(\Aop)$ and
$\Rop^{-1}=u(\Aop)$ as in \cref{lem:spectral-root}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Rop$ and $\Rop^{-1}$ are $\qform$-self-adjoint and preserve $Z$.
\item For every $x\in Z$ and $w=\Rop^{-1}x\in Z$, $\qform(x,x)=\qform(\Aop w,w)$.
\item If $\qform(\Aop w,w)\ge0$ for every $w\in Z$, then $\qform$ is positive semidefinite on $Z$. Conversely, if $\qform$ is positive
semidefinite on $Z$, then $\qform(\Aop w,w)\ge0$ for every $w\in Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\Aop$ is self-adjoint so is every power, by induction from $\qform(\Aop^{n+1}x,y)=\qform(\Aop^nx,\Aop y)=\qform(x,\Aop^{n+1}y)$, and so is
every real linear combination of powers. A polynomial in $\Aop$ preserves every $\Aop$-stable subspace. (ii) By (i) and
\cref{lem:spectral-root}(iii), applied to $\Aop|_Z$,
\[
  \qform(x,x)=\qform(\Rop w,\Rop w)=\qform(\Rop^2w,w)=\qform(\Aop w,w).
\]
(iii) The first assertion is (ii). For the converse, $\qform(\Aop w,w)=\qform(\Rop w,\Rop w)$ and $\Rop w\in Z$.
\end{proof}

No hypothesis is made on the signature of $\qform$ on $W$, and $\Rop$ is not an isometry: it is the square root of the operator that compares
the two forms, and it exists because the spectrum of that operator is positive. The converse in (iii) shows that the criterion is
sharp: on an $\Aop$-stable space with $P(\Aop)=0$, positivity of $\qform$ and positivity of the pulled-back form are equivalent.

\begin{lemma}\label{lem:semidef-def}
Let $\qform$ be a symmetric bilinear form on a finite-dimensional real vector space $Z$. If $\qform$ is positive semidefinite and
non-degenerate, it is positive definite. More precisely, if $\qform$ is positive semidefinite and $\qform(x,y)\ne0$ for some $y$, then
$\qform(x,x)>0$.
\end{lemma}

\begin{proof}
If $\qform(x,x)=0$, then for all real $s$, $0\le\qform(sx+y,sx+y)=2s\,\qform(x,y)+\qform(y,y)$, which forces $\qform(x,y)=0$. Hence a vector with
$\qform(x,x)=0$ lies in the radical, which is zero if $\qform$ is non-degenerate.
\end{proof}

\subsection{The theorem}\label{ss:transfer-theorem}
\begin{theorem}[Spectral transfer; \MTback{A}]\label{thm:mainA}
\MainA
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainA} \textup{(Theorem~A)}]
The data form a transfer datum in the sense of \cref{def:transfer-datum}: the target forms are those of \cref{def:target-form}, with a fixed
$t>1$ for the divisorial targets and the given idempotents $f_\nu$ and relatively ample classes for the general ones, and each $\Gamma_\nu$
is the specialisation of its generic fibre (\cref{def:liftable}). Let $\Aop$ be its comparison operator (\cref{def:comparison}), $T^\epsilon
P(T)$ the minimal polynomial of $\Aop_{\etabar}$, and $E(T)=1-P(T)/P(0)$, as in \cref{prop:char0-spectrum}.

(i) Put $e=E(\Aop_k)$. By \cref{cor:sp-spectrum}(ii) it is a polynomial with rational coefficients in the algebraic correspondence
$\Aop_k$, and it acts on $H^{2i}(X_k)(i)$ as the orthogonal projector onto the orthogonal complement of $\bigcap_\nu\ker\Gamma_{\nu,k*}$ in the
image of $\varpi_k$.

For (ii) and (iii) let $Z$ be the image under $e$ of $\Ahom^i(X_k)_\R$, respectively of $\Anum^i(X_k)_\R$. The correspondence $\Aop_k$
acts on both spaces and commutes with $e$, so $Z$ is $\Aop_k$-stable, and $P(\Aop_k)=P(\Aop_k)e=0$ on $Z$ by \cref{cor:sp-spectrum}(iii).
The form $\qform$ is defined on both spaces by intersection numbers, and $\Aop_k$ is $\qform$-self-adjoint because it is symmetric
(\cref{lem:comparison-identity}). The elements of $Z$ lie in the image of $\varpi_k$, because $e=\varpi_k e$. By \cref{lem:transfer}(ii),
for $x\in Z$ and $w=\Rop^{-1}x\in Z$, and by \eqref{eq:comparison},
\begin{equation}\label{eq:transfer-key}
  \qform(x,x)=\qform(w,\Aop_kw)=\sum_\nu b_\nu(\Gamma_{\nu,k*}w,\Gamma_{\nu,k*}w),
\end{equation}
where the right-hand side is an intersection number on the special fibres of the targets.

(ii) Suppose that all targets are divisorial. Then each $\Gamma_{\nu,k*}w$ lies in $\Ahom^1(Y_{\nu,k})_\R$, and by \cref{lem:div-positive} every term
of \eqref{eq:transfer-key} is non-negative, and vanishes only if $\Gamma_{\nu,k*}w=0$ in $\Ahom^1(Y_{\nu,k})_\R$. Hence $\qform(x,x)\ge0$. If
$\qform(x,x)=0$, then $w$ lies in $\bigcap_\nu\ker\bigl(\Gamma_{\nu,k*}\colon\Ahom^i(X_k)_\R\to\Ahom^1(Y_{\nu,k})_\R\bigr)$, which is the real span of
$\Ahom^i(X_k)\cap\bigcap_\nu\ker\Gamma_{\nu,k*}$, since kernels and intersections of $\Q$-linear maps commute with $\otimes_\Q\R$. On
this subspace $\Aop_k$ vanishes, so $e$ acts by $E(0)=0$; but $w\in Z$ is fixed by $e$. Hence $w=0$ and $x=\Rop w=0$. Thus $\qform$ is
positive definite on $Z$.

(iii) Each term of \eqref{eq:transfer-key} is non-negative: for a divisorial target by \cref{lem:div-positive}, for a general target by
hypothesis, since $\Gamma_{\nu,k*}w$ is the class of a real combination of cycles in the image of $f_{\nu,k}$, considered modulo numerical
equivalence. Hence $\qform$ is positive semidefinite on $Z$. It is non-degenerate on $Z$: it is non-degenerate on $\Anum^i(X_k)$ by the
definition of numerical equivalence, since $X_k$ has dimension $2i$, and $\Anum^i(X_k)_\R=Z\oplus(1-e)\Anum^i(X_k)_\R$ is a
$\qform$-orthogonal decomposition because $e$ is a symmetric idempotent. By \cref{lem:semidef-def}, $\qform$ is positive definite on $Z$.

Finally let $\varpi$ be the primitive projector and suppose that $\bigcap_\nu\ker\Gamma_{\nu*}$ meets $H^{2i}_{\prim}(X_{\etabar})(i)$ only in $0$.
Then $e=\varpi_k$ is the primitive projector of $X_k$, by \cref{cor:sp-spectrum}(ii). The image under $\varpi_k$ of $\Ahom^i(X_k)$ is the space
$P^i_{\hom}(X_k,L)$ of primitive algebraic classes, since $\varpi_k$ is algebraic and fixes primitive classes; so $Z$ is the real span of
$P^i_{\hom}(X_k,L)$ in case (ii), and of its image $P^i_{\mathrm{num}}(X_k,L)$ in case (iii). A rational quadratic form is positive
definite if and only if it is so after extension of scalars to $\R$. Hence (iii) gives the numerical form of $\HSC_i(X_k,L)$, and (ii)
gives $\HSC_i(X_k,L)$; in the latter case a primitive algebraic class $x$ that is numerically trivial has $\qform(x,x)=0$, hence is zero.
\end{proof}

\subsection{Remarks on the hypotheses}\label{ss:transfer-remarks}
\begin{remark}\label{rem:what-lifts}
The proof uses three things from characteristic zero: the cycles $\varpi$ and $\Gamma_\nu$ on the generic fibre, the Hodge--Riemann relations
on $X_{\etabar}$ and on the targets, and the specialisation of cycles. It uses nothing about the algebraic classes of $X_k$ except that
correspondences act on them. In the applications of \cref{part:divisor} the space of algebraic classes of $X_k$ can be much larger than that of
$X_{\etabar}$: for a supersingular cubic fourfold it is all of $H^4$, against a space of Hodge classes of dimension at most twenty-one on any
lift. Those classes do not lift, and their positivity is not read off a lift: it is the positivity of the divisors $\Gamma_*w$ on the target.
\end{remark}

\begin{remark}\label{rem:no-isometry}
In earlier arguments of this kind \cite{Saavedra1972,DeligneMilne1982,Milne2002} the comparison between two forms is an isometry up to
a totally positive element of a commutative algebra, and the total positivity has to be established on the special fibre. Here the comparison
operator is arbitrary up to its spectrum, and the spectrum is computed on the generic fibre. The square root $\Rop$ of \cref{lem:transfer} is
a polynomial in $\Aop$ and therefore algebraic on every fibre; the commutative algebra $\Q[\Aop]$ plays the role of the algebra of totally
positive elements.
\end{remark}

\begin{remark}\label{rem:injectivity}
Without injectivity, part~(i) of \cref{thm:mainA} still isolates the summand on which positivity is transported, and it is cut out by a
correspondence that is a polynomial in $\Aop$. This is how \cref{mt:G} is proved: the correspondence there is zero on the complement of the
block $R$, and $e$ is the projector onto $R$. It is also how the Bloch--Srinivas decomposition with a surface (\cref{cor:bs4}) is treated.
\end{remark}

\begin{remark}\label{rem:converse-transfer}
The converse in \cref{lem:transfer}(iii) gives a converse to \cref{mt:A}: if $\HSC_i(X_k,L)$ holds and the datum is injective, then the
transferred form $\sum_\nu b_\nu(\Gamma_\nu\cdot,\Gamma_\nu\cdot)$ is positive semidefinite on the primitive algebraic classes. With a single divisorial
target, the Hodge-type conjecture for $X_k$ in codimension $i$ is thus equivalent to the statement that the divisor classes $\Gamma_*w$, for $w$ in
the image of $\Rop^{-1}$, satisfy the Hodge index inequality on $Y_k$. The direction used in the theorem is the one in which the Hodge index
theorem is known.
\end{remark}

\section{Examples of spectral transfer}\label{sec:transfer-examples}

The proof of \cref{mt:A} is short, and its force lies in what it does not assume. This section works through finite-dimensional models that show
the mechanism at each step: a comparison operator that is not a scalar, a correspondence with a kernel, several targets, and spaces of algebraic
classes that are not spanned by eigenvectors of the comparison operator. In each model $V$ is a real vector space with a form $\qform$ of the
Hodge--Riemann sign pattern for a Hodge decomposition of weight zero, standing for the primitive cohomology of the generic fibre, and $\Aop$ is a
self-adjoint endomorphism with $\qform(x,\Aop y)=\beta(x,y)$ for a form $\beta$ with the weak sign pattern.

\subsection{A comparison operator with two eigenvalues}\label{ss:ex-two}
Let $V=V^{\{0\}}_\R\oplus V^{\{2\}}_\R$ with $V^{\{0\}}_\R=\R^2$ spanned by $e_1,e_2$ and $V^{\{2\}}_\R=\R^2$ spanned by $f_1,f_2$, the real points of a Hodge structure of
type $(1,-1)+(0,0)^2+(-1,1)$, and let
\[
  \qform=\diag(1,1)\oplus\diag(-1,-1),
\]
which has the sign pattern: positive on the real classes of type $(0,0)$, negative on the real points of type $(1,-1)+(-1,1)$, the signature $(2,2)$. Let the target
be a model of $H^2(Y)(1)$ with the divisorial target form $\bt=\diag(1,1)\oplus\diag(-1,-1)$ on $W^{\{0\}}_\R\oplus W^{\{2\}}_\R$, and let $\Gamma_*$ be the morphism of Hodge
structures with matrix $\diag(1,2)$ on $V^{\{0\}}_\R\to W^{\{0\}}_\R$ and $\diag(1,1)$ on $V^{\{2\}}_\R\to W^{\{2\}}_\R$. Then $\beta(x,y)=\bt(\Gamma_*x,\Gamma_*y)$ is
$\diag(1,4)\oplus\diag(-1,-1)$, and
\[
  \Aop=\qform^{-1}\beta=\diag(1,4)\oplus\diag(1,1),
\]
with minimal polynomial $P(T)=(T-1)(T-4)$. The correspondence is not an isometry up to a scalar, and $\Aop$ is not a scalar. The spectral root of \cref{def:spectral-root}
is the line through $(1,1)$ and $(4,2)$,
\[
  r_P(T)=\frac{T+2}{3},\qquad r_P(\Aop)^2=\frac{\Aop^2+4\Aop+4}{9}=\Aop\quad\text{since }\Aop^2=5\Aop-4,
\]
and $r_P(\Aop)=\diag(1,2)\oplus\diag(1,1)$, with inverse $u(\Aop)$ for $u(T)=(7-T)/6$, which takes the values $1$ and $\frac12$ at $1$ and $4$.

In the special fibre, let $Z$ be the $\Q$-span of the algebraic classes, a subspace of $V\otimes\Ql$ that is stable under $\Aop$ because $\Aop$ is an algebraic correspondence.
Consider the vector $z=e_1+f_1$. It spans an $\Aop$-stable line, $\Aop z=z$, and it is isotropic: $\qform(z,z)=1-1=0$. Suppose that $z$ were an algebraic class of the special
fibre. Then $w=r_P(\Aop)^{-1}z=z$, and \cref{lem:transfer}(ii) gives $\bt(\Gamma_*z,\Gamma_*z)=\qform(z,z)=0$; since $\Gamma_*z$ would be a divisor class, \cref{lem:div-positive}
would force $\Gamma_*z=0$, and injectivity would force $z=0$. Hence no isotropic vector of this kind is algebraic. This is the content of the Hodge-type conjecture on the
model: the form on algebraic classes has no isotropic vectors. The algebraic classes of the special fibre have $\ell$-adic coordinates in the basis $e_1,e_2,f_1,f_2$; the
$\Q$-structure $Z$ they span is in general not the Betti $\Q$-structure of a lift (\cref{rem:what-specialises}), and $(Z,\qform)$ can be positive definite of full dimension
although $(V,\qform)$ has signature $(2,2)$ (\cref{sec:finite-fields}).

\subsection{A subspace that is not spanned by eigenvectors}\label{ss:ex-noneigen}
In the model of \cref{ss:ex-two}, let $Z$ be spanned by $z_1=e_1+e_2$ and $z_2=e_2$. It is $\Aop$-stable: $\Aop z_1=e_1+4e_2=z_1+3z_2$ and $\Aop z_2=4z_2$. The vector $z_1$ is not
an eigenvector. Transfer: $r_P(\Aop)^{-1}z_1=e_1+\frac12e_2$, and
\[
  \qform(z_1,z_1)=2=\bt\bigl(\Gamma_*(e_1+\tfrac12e_2),\Gamma_*(e_1+\tfrac12e_2)\bigr)=\bt(e'_1+e'_2,e'_1+e'_2)=2,
\]
as it must be. In \cref{lem:transfer} the vectors $w=r_P(\Aop)^{-1}x$ are not the vectors $x$; this is where the square root, rather than $\Aop$ itself, is needed. With $\Aop$ in place of
$r_P(\Aop)$ one would compare $\qform(x,x)$ with $\qform(x,\Aop x)=\beta(x,x)$, which differ on $z_1$: $\beta(z_1,z_1)=5$.

\subsection{A kernel}\label{ss:ex-kernel}
Let $V=\R^3$ with $\qform=\diag(1,1,-1)$ and Hodge components $V^{\{0\}}_\R=\langle e_1,e_2\rangle$, $V^{\{2\}}_\R=\langle f\rangle$, and let $\Gamma_*$ kill $e_2$ and map $e_1$ and $f$ to the
target with $\bt(\Gamma_*e_1,\Gamma_*e_1)=3$, $\bt(\Gamma_*f,\Gamma_*f)=-2$. Then $\Aop=\diag(3,0,2)$, the minimal polynomial is $T(T-2)(T-3)$, $P(T)=(T-2)(T-3)$ and
$E(T)=1-P(T)/6$, so that $E(\Aop)=\diag(1,0,1)$ is the orthogonal projector onto $\langle e_1,f\rangle$ (\cref{prop:char0-spectrum}(iii)). In the special fibre, \cref{mt:A}(i) gives an
algebraic correspondence acting as this projector, and positivity on its image; nothing is said about the line $\langle e_2\rangle$. If the line is spanned by a lift of an algebraic
class, its sign is fixed by the Hodge--Riemann relations on the lift, and positivity holds on the whole space; this is how \cref{cor:bs4} is proved.

\subsection{Two targets}\label{ss:ex-two-targets}
If the classes of $V^{\{2\}}_\R$ cannot be carried by one divisorial target, two targets may share the work. Let $V$ be as in \cref{ss:ex-two}, and suppose that $\Gamma_1$ carries $e_1,f_1$
injectively and kills $e_2,f_2$, and $\Gamma_2$ does the opposite. Each datum alone is not injective, and each $\Aop_\nu$ has a kernel of dimension two. The sum $\Aop=\Aop_1+\Aop_2$ is
injective, because the kernels meet in zero (\cref{prop:char0-spectrum}(i)), and \cref{mt:A} applies to the family $(\Gamma_1,\Gamma_2)$. The geometric counterpart is a variety whose
primitive cohomology splits into two Hodge substructures carried by two different auxiliary varieties, as for the Hilbert square of a K3 surface (\cref{prop:k3-hilb}), where the
targets are the K3 surface and its square.

\subsection{What fails without the sign pattern}\label{ss:ex-fail}
Reverse the sign of the target form on $V^{\{2\}}_\R$ in \cref{ss:ex-two}: let $\bt'=\diag(1,1)\oplus\diag(1,1)$. Then $\beta'=\diag(1,4)\oplus\diag(1,1)$ and $\Aop'=\diag(1,4)\oplus\diag(-1,-1)$ has the
negative eigenvalue $-1$. There is no real square root of $\Aop'$, and the transfer of \cref{lem:transfer} is not defined. Over a finite field the corresponding statement would
compare a form of signature $(2,2)$ with a definite form, and no comparison of signs is possible. The Hodge--Riemann relations on the target in characteristic zero are what exclude
this; they are used in the proof only to fix the spectrum.

\subsection{Rational structure}\label{ss:ex-rational}
In the model of \cref{ss:ex-two} the spectral root has rational coefficients. In general it does not: for $P(T)=(T-1)(T-2)$, $r_P(T)=(\sqrt2-1)T+(2-\sqrt2)$. The operator
$r_P(\Aop_k)$ is then a real, not a rational, combination of algebraic correspondences. This is harmless: \cref{lem:transfer} is applied to the real spans of the algebraic classes, and
the positivity of a rational quadratic form can be tested over $\R$. Only $\Aop_k$ and the projector $E(\Aop_k)$, which has rational coefficients, need to be algebraic.

\section{Transfer over finite fields}\label{sec:transfer-frobenius}

When the special fibre is defined over a finite field, the comparison operator commutes with Frobenius, and the transfer respects the decomposition of the algebraic
classes into Frobenius blocks. This section makes the compatibility explicit and compares it with the local analysis of the first and third papers of the series, which
work block by block.

\subsection{Frobenius equivariance}\label{ss:fr-equivariance}
Let $\Rr$ be the ring of Witt vectors of $\bar\F_q$, and suppose that the transfer datum of \cref{def:transfer-datum} is the base change of a datum over the ring of Witt vectors
$W(\F_q)$, so that the special fibre $X_k$ is $X_0\otimes\bar\F_q$ for a variety $X_0$ over $\F_q$, and similarly for the targets and the cycles. Let $\phi$ be the geometric Frobenius of $X_0$ acting
on $H^{2i}(X_k)(i)$, and $\phi_\nu$ that of the targets.

\begin{lemma}\label{lem:fr-commute}
The comparison operator $\Aop_k$, its spectral root $\Rop=r_P(\Aop_k)$ and the projector $E(\Aop_k)$ commute with $\phi$. On cohomology, $\phi$ is an isometry of $\qform$ up to the twist, so $\qform(\phi x,\phi y)=\qform(x,y)$
on $H^{2i}(X_k)(i)$.
\end{lemma}

\begin{proof}
A correspondence defined over $\F_q$ commutes with the Frobenius in cohomology, by the functoriality of \'etale cohomology for the Frobenius endomorphism. The comparison operator and all polynomials in it are
defined over $\F_q$. The Poincar\'e pairing is Frobenius-equivariant with values in $H^{4i}(X_k)(2i)=\Ql$, on which Frobenius acts as the identity after the twist.
\end{proof}

Write $\Ahom^i(X_k)$ for the algebraic classes over $\bar\F_q$, a $\Q$-space on which Frobenius acts through a finite quotient after replacing $q$ by a power: every algebraic class is defined over some finite
extension, so $\phi^n$ fixes it for some $n$. On $H^{2i}(X_k)(i)$ let $V_\gamma$ be the generalised eigenspace of $\phi$ for an eigenvalue $\gamma$, a root of unity times $1$ on the Tate classes.

\begin{proposition}\label{prop:fr-blocks}
In the situation of \cref{lem:fr-commute}, let $Z\subset H^{2i}(X_k)(i)$ be the $\Ql$-span of the algebraic classes in the image of $E(\Aop_k)$, and $Z_\gamma=Z\cap V_\gamma$ for the roots of unity $\gamma$. Then
$Z=\bigoplus_\gamma Z_\gamma$, the decomposition is orthogonal for $\qform$ up to the pairing of $\gamma$ with $\gamma^{-1}$, and the spectral root $\Rop$ preserves each $Z_\gamma$. For every Galois orbit $O$ of roots of unity,
the subspace $Z_O=\bigoplus_{\gamma\in O}Z_\gamma$ is defined over $\Q$ on the algebraic classes, and $\qform$ is positive definite on its real points, under the hypotheses of \cref{mt:A}(ii) or (iii).
\end{proposition}

\begin{proof}
Algebraic classes are fixed by a power of $\phi$, so $\phi$ is semisimple on their span with roots of unity as eigenvalues, and $Z$ is the sum of its intersections with the eigenspaces. Equivariance of $\qform$ gives
$\qform(V_\gamma,V_{\gamma'})=0$ unless $\gamma\gamma'=1$. $\Rop$ commutes with $\phi$ (\cref{lem:fr-commute}) and preserves $Z$, so it preserves each $Z_\gamma$. The sum over a Galois orbit is the kernel of a polynomial in
$\phi$ with rational coefficients, the minimal polynomial of the roots in the orbit, applied to the algebraic classes; it is a $\Q$-subspace of the algebraic classes, and positivity on it is part of \cref{mt:A}.
\end{proof}

The proposition says that the transfer does not mix Frobenius blocks. In the language of the first paper \cite{Liu2026AHM}, the algebraic classes of each block form a rational quadratic space, whose local
invariants at the primes $\ell\ne p$ are those of the corresponding block of $\ell$-adic cohomology, and whose invariant at $p$ is changed by the crystalline structure; \cref{mt:A} decides its signature block by block,
through the restriction of $\Rop$ to the block.

\subsection{Comparison with the local invariants}\label{ss:fr-local}
For a block $Z_O$ of rank $n_O$, the finite places determine the number $s_O$ of negative directions of $\qform$ on $Z_O\otimes\R$ modulo four \cite[Thm.~4.6]{Liu2026AHMIII}. When $n_O\le3$ this determines $s_O$, and the
first paper decided the sign of such blocks for hypergeometric motives from local data alone \cite{Liu2026AHM}. When $n_O\ge4$ the finite places are blind \cite[Thm.~5.3]{Liu2026AHMIII}: there are quadratic spaces with the same
completions at all primes and different signatures. The transfer decides all blocks at once, whatever their rank, and in the examples of this paper the blocks are large: for a supersingular cubic fourfold a single
block contains all twenty-two primitive algebraic classes, since Frobenius acts on them by roots of unity of one order after a finite extension.

\begin{corollary}\label{cor:fr-consistency}
Under the hypotheses of \cref{mt:A}(ii), for every Galois orbit $O$ the rational quadratic space $(Z_O,\qform)$ is positive definite. Consequently its discriminant is positive, its Hasse invariant at the infinite place is $1$, and, by
the product formula, the product of its Hasse invariants over the finite places is $1$.
\end{corollary}

\begin{proof}
Positivity is \cref{prop:fr-blocks}. The discriminant of a positive definite form is positive, and its Hasse invariant at the infinite place, $(-1)^{s(s-1)/2}$ with $s=0$, is $1$. The product formula for Hasse invariants
gives the last statement.
\end{proof}

The consequence on the finite places is a nontrivial constraint whenever the local invariants of $Z_O$ at $\ell\ne p$ are those of a Betti block of signature $(n-s,s)$ with $s\equiv2,3\pmod4$: then the invariant at $p$ must
differ from that of the Betti block, which is the alien switch of \cite{Liu2026AHM}. For the supersingular cubic fourfold this is the computation of \cref{rem:cubic-hasse}.

\subsection{Over a finite field of definition}\label{ss:fr-finite}
Over $\F_q$ itself, the space of classes of cycles defined over $\F_q$ is the subspace of $\Ahom^i(X_k)$ fixed by $\phi$, that is $Z_1$ in the notation above (after the twist). \Cref{prop:fr-blocks} applies to it, and
the Hodge-type conjecture for $X_0$ over $\F_q$, in the sense of Grothendieck's formulation over the base field, follows for the primitive classes in the image of $E(\Aop_k)$. Over $\F_q$ the Tate conjecture predicts
that the dimension of $Z_1$ is the order of the pole of the zeta function of $X_0$ at $t=q^{-i}$; under the equality of homological and numerical equivalence, which \cref{mt:A}(ii) provides on the primitive part, the two
statements of Tate's theorem \cite{Tate1994} recalled in \cref{ss:ff-tate} become equivalent to the Tate conjecture alone, for the varieties of \cref{part:divisor}.

\section{The hypotheses of the transfer theorem}\label{sec:hypotheses}

\Cref{mt:A} has four hypotheses: the correspondence and the target lift to characteristic zero; the correspondence is injective on the relevant part of the
cohomology of the generic fibre; the forms on source and target have the Hodge--Riemann sign pattern there; and the target is positive in characteristic $p$, either by the
Hodge index theorem or by hypothesis. This section examines what each hypothesis contributes, by removing it.

\subsection{Liftability: the Frobenius correspondence}\label{ss:hyp-frobenius}
Let $X_0$ be a variety of dimension $2i$ over $\F_q$, $X=X_0\otimes\bar\F_q$, and $\Phi$ the graph of the $q$-power Frobenius of $X_0$, a correspondence from $X$ to itself. On cohomology, $\Phi^{\mathsf t}_*$ is the
geometric Frobenius $\phi$, and $\Phi_*=q^{2i}\phi^{-1}$ on $H^{2i}$, so $\Phi^{\mathsf t}\circ\Phi$ acts on $H^{2i}(X)(i)$ as $q^{2i}$ times the identity after the twist, and the comparison operator of the datum
$(X,\Phi,\qform)$ is a positive scalar. The transfer identity \eqref{eq:comparison} becomes $\qform(x,x)=q^{-2i}\qform(\Phi_*x,\Phi_*x)$, the statement that Frobenius is a similitude, which carries no information on the
sign of $\qform$. The datum does not lift: the Frobenius is not the specialisation of a correspondence on a lift. More generally, a correspondence defined only in characteristic $p$ has a comparison operator whose
spectrum is not controlled, and \cref{prop:spectral-criterion} shows that the spectrum is the whole question. This is the information principle of \cref{ss:info-frobenius} in the language of transfer data.

\subsection{Injectivity}\label{ss:hyp-injective}
Without injectivity, \cref{mt:A}(i) still provides the projector $e$ onto the orthogonal complement of the kernel, and positivity on its image. The kernel itself is not controlled: on it the comparison operator
is zero, and \cref{lem:transfer} gives no information. The proof of \cref{cor:bs4} shows one way of controlling a kernel that is spanned by classes lifting to characteristic zero. For the fourfolds of Hodge level four of
\cref{sec:level4}, every divisorial datum has the $(4,0)$-part in its kernel, and the kernel is the whole of an irreducible Hodge structure of Hodge level four.

\subsection{The sign pattern}\label{ss:hyp-sign}
The sign pattern is what makes the spectrum of the comparison operator non-negative (\cref{prop:char0-spectrum}). It holds for the Hodge-type forms of all varieties on their primitive cohomology, by the Hodge--Riemann
relations, and it fails for the forms obtained from them by changing the sign on one Hodge component. \Cref{rem:sign-pattern-needed,ss:ex-fail} give examples in which the comparison operator then has negative eigenvalues and no
real square root. A more geometric failure: let the target form be the Hodge-type form of a fourfold $Y$ on $H^4_{\prim}(Y)$ with the sign $(-1)^{1}$ instead of $(-1)^2$, as one would obtain by forgetting the sign
convention of \cref{def:hodge-form}; then the comparison operator is the negative of the correct one, and its spectrum is non-positive. The conventions of \cref{def:target-form} are chosen so that both target forms have
the sign pattern.

\subsection{Positivity of the target}\label{ss:hyp-target}
For a divisorial target the positivity in characteristic $p$ is the Hodge index theorem (\cref{lem:div-positive}), and nothing is assumed. For a general target it is a hypothesis. \Cref{mt:E}(ii) and
\cref{thm:ss-general} show the two ways of meeting it: by an external theorem on abelian varieties, or by working at the primes where the target is supersingular and all its algebraic classes are Lefschetz classes. A
general target in Hodge level four that is not of abelian type requires a separate positivity theorem; the only ones we know are those of \cite{Liu2026AHMII} on Kuga--Sato varieties, used in \cref{mt:G}.

\subsection{Specialisation}\label{ss:hyp-specialisation}
The specialisation of cycles is used in two ways: to carry the correspondence to the special fibre, and to identify its action there with that on the generic fibre through cospecialisation. Both require a smooth proper
model over a discrete valuation ring in which the cycles extend; this is why the theorems for number fields are stated for almost all primes, and why the theorems over algebraically closed fields of positive
characteristic require a lift with good properties: for cubic fourfolds the variety of lines lifts with every cubic, for Fano complete intersections and Gushel--Mukai fourfolds it lifts when it is smooth of the expected
dimension, and for rationally connected fourfolds the auxiliary threefold of the decomposition of the diagonal is constructed in characteristic zero and need not have good reduction at all primes.

\begin{remark}\label{rem:hyp-equal-char}
In equal characteristic $p$, over a discrete valuation ring such as $\bar\F_p[[t]]$, the spectrum of a correspondence on the generic fibre is again preserved by specialisation, but there is no Hodge theory on the generic fibre to
fix it, and the transfer has nothing to transport. The theorem is essentially a statement about mixed characteristic.
\end{remark}

\section{Variants}\label{sec:variants}

\subsection{Degrees below the middle}\label{ss:var-degrees}
\Cref{mt:A} concerns the middle degree. Below it the Hodge-type form involves $L^{d-2i}$, and the comparison operator involves its inverse.

\begin{proposition}\label{prop:non-middle}
Let $\mathcal X\to\Spec\Rr$ be smooth projective of relative dimension $d$ with a relatively ample class $\mathcal L$, and $i<d/2$. Suppose that
the inverse of $L^{d-2i}\colon H^{2i}(X_{\etabar})\to H^{2d-2i}(X_{\etabar})$ is induced by an algebraic cycle on $X_{\etabar}\times X_{\etabar}$, for
instance because $X_{\etabar}$ satisfies $\Lef$. Then the conclusions of \cref{mt:A} hold for the form $\qform_L$ of \cref{def:hodge-form} on
$H^{2i}(X_k)(i)$, with the same targets.
\end{proposition}

\begin{proof}
Let $\Lambda_{d-2i}$ be the algebraic correspondence inducing $(L^{d-2i})^{-1}$, and put
$\Aop=(-1)^i\varpi\circ\Lambda_{d-2i}\circ(\sum_\nu\Gamma_\nu^{\mathsf t}\beta_\nu\Gamma_\nu)\circ\varpi$. For $x,y$ in the image of $\varpi$, the
adjunction \eqref{eq:adjunction} and $\langle L^{d-2i}x,\Lambda_{d-2i}z\rangle=\langle x,z\rangle$ give $\qform_L(x,\Aop y)=\sum_\nu
b_\nu(\Gamma_{\nu*}x,\Gamma_{\nu*}y)$, and $\Aop$ is $\qform_L$-self-adjoint since $\qform_L$ is symmetric and the right-hand side is. The form $\qform_L$
has the sign pattern on the primitive part (\cref{lem:hr-pattern}). The cycle $\Lambda_{d-2i}$ specialises to a cycle inducing the inverse of
$L^{d-2i}$ on the special fibre, by \cref{prop:sp-correspondence}. The proofs of \cref{prop:char0-spectrum}, \cref{cor:sp-spectrum} and
\cref{thm:mainA} then apply word for word, with $\qform_L$ in place of $\qform$; non-degeneracy of $\qform_L$ on $\Anum^i(X_k)$ in case (iii) follows
from the fact that $\Lambda_{d-2i}$ is algebraic, so that a class orthogonal to $L^{d-2i}\Anum^i$ is orthogonal to $\Anum^{d-i}$.
\end{proof}

\subsection{Spreading out}\label{ss:var-spread}
The results of \cref{part:divisor} are stated over number fields for almost all primes. They follow from \cref{mt:A} by the following
standard argument.

\begin{proposition}\label{prop:spread}
Let $K$ be a number field, $X$ a smooth projective variety of dimension $2i$ over $K$, $\varpi$ an algebraic cycle on $X_{\bar K}\times X_{\bar K}$
acting as a symmetric idempotent with primitive image, and $(Y_\nu,\Gamma_\nu,b_\nu)$ a finite family of varieties over $\bar K$ with cycles and
target forms as in \cref{def:transfer-datum}. There is a finite set $S$ of primes of $K$ such that for every prime $\pp\notin S$ of residue
characteristic $p$ there are a complete discrete valuation ring $\Rr$ with residue field $\bar{\F}_p$ and a transfer datum over $\Rr$ whose
geometric generic fibre is obtained from $(X_{\bar K},\varpi,(Y_\nu,\Gamma_\nu,b_\nu))$ by an extension of algebraically closed fields and whose
special fibre is the reduction of $X$ at $\pp$ over $\bar{\F}_p$, with liftable correspondences $\Gamma_{\nu,\bar\F_p}$.
\end{proposition}

\begin{proof}
All the data are defined over a finite extension $K'$ of $K$. By the standard spreading-out results \cite[\S8]{EGAIV3}, there are an integer
$N\ge1$ and smooth projective schemes $\mathcal X$, $\mathcal Y_\nu$ over $\OO_{K'}[1/N]$ with generic fibres $X_{K'}$ and $Y_{\nu}$, together with
relatively ample classes and cycles on the products whose generic fibres are the given ones (take closures); enlarging $N$ we may assume that
the idempotents $f_\nu$ and $\varpi$ remain correspondences with the required properties on the fibres, since these properties hold on the
geometric generic fibre and transfer to every geometric fibre by smooth proper base change and \cref{prop:sp-correspondence}. Let $S$ be the set
of primes of $K$ below primes of $K'$ dividing $N$. For $\pp\notin S$ choose a prime $\pp'$ of $K'$ above it and let $\Rr$ be the completion of the
strict henselisation of $\OO_{K',\pp'}$. It is a complete discrete valuation ring of characteristic zero with residue field $\bar{\F}_p$, and
base change of the models to $\Rr$ gives the required transfer datum; its special fibre is $\mathcal X\otimes\bar\F_p$, the reduction of $X$ at
$\pp$. The specialisation of the cycles on the generic fibre of $\Rr$ is the restriction of their closures, which are the base changes of the
closures over $\OO_{K'}[1/N]$.
\end{proof}

\begin{remark}\label{rem:spread-exceptions}
The set $S$ depends on the model of $X$, on the auxiliary varieties and on the cycles. The theorems of \cref{part:divisor} that are stated for
almost all primes give no information at the primes of $S$; at those primes the reduction may be singular, or the auxiliary varieties may
degenerate. For cubic fourfolds and for Fano complete intersections we avoid $S$ altogether by working with one reduction at a time and
choosing the lift (\cref{sec:cubic,sec:fano}).
\end{remark}

\subsection{The scalar case and monodromy}\label{ss:var-monodromy}
When the transfer datum varies in a family with large monodromy, the comparison operator is a scalar. This gives a second route to the
theorems of \cref{part:divisor}, independent of the spectral root, and we record it because it explains the constant $6$ of
\cref{ex:cubic-scalar}.

\begin{proposition}\label{prop:schur-reflections}
Let $V$ be a finite-dimensional real vector space with a non-degenerate symmetric form $\qform$, and let $\{\delta\}$ be a set of vectors with
$\qform(\delta,\delta)\ne0$ that spans $V$ and on which the group $G$ generated by the reflections $s_\delta(x)=x-2\qform(\delta,x)\qform(\delta,\delta)^{-1}\delta$
acts transitively up to sign. If $B$ is a symmetric $G$-invariant form on $V$, then $B=c\,\qform$ for a real number $c$.
\end{proposition}

\begin{proof}
Fix $\delta$ and write $x=a\delta+w$ with $\qform(\delta,w)=0$, so $s_\delta(x)=-a\delta+w$. Invariance under $s_\delta$ gives
$B(\delta,w)=B(s_\delta\delta,s_\delta w)=-B(\delta,w)$, so $B(\delta,w)=0$ and
\[
  B(\delta,x)\,\qform(\delta,\delta)=a\,B(\delta,\delta)\,\qform(\delta,\delta)=B(\delta,\delta)\,\qform(\delta,x).
\]
Thus $B(\delta,\cdot)=c_\delta\,\qform(\delta,\cdot)$ with $c_\delta=B(\delta,\delta)/\qform(\delta,\delta)$. If $\gamma\in G$ then, by the invariance of
$B$ and $\qform$, $B(\gamma\delta,\cdot)=c_\delta\,\qform(\gamma\delta,\cdot)$, so $c_{\gamma\delta}=c_\delta$; and $c_{-\delta}=c_\delta$. By transitivity
all $c_\delta$ are equal to one number $c$. Since the $\delta$ span $V$, $B(x,\cdot)=c\,\qform(x,\cdot)$ for all $x$.
\end{proof}

\begin{corollary}\label{cor:scalar}
Let $\mathcal X\to U$ be a smooth projective family of fourfolds over a connected complex variety, and $\Gamma$ a relative correspondence to a
smooth projective family $\mathcal Y\to U$ of relative dimension $m\ge2$ with relatively ample class $g$, with $\Gamma_*\colon H^4\to H^2(1)$. Suppose
that the vanishing cohomology $V$ of a fibre is spanned by vanishing cycles, all conjugate up to sign under the monodromy group, which is
generated by the Picard--Lefschetz reflections, and that $\Gamma_*$ is nonzero on $V$ and maps it into the $g$-primitive part. Then the comparison
operator acts on $V$ as a positive scalar.
\end{corollary}

\begin{proof}
The form $B(x,y)=\bt(\Gamma_*x,\Gamma_*y)=-\langle g^{m-2}\Gamma_*x,\Gamma_*y\rangle$ on $V$ is defined by flat classes and a relative correspondence,
so it is invariant under monodromy, and so is $\qform$. The Picard--Lefschetz formula expresses the monodromy of a vanishing cycle $\delta$ as the
reflection in $\delta$ \cite[Exp.~XV]{SGA7II}. By \cref{prop:schur-reflections}, $B=c\,\qform$ on $V$, so $\Aop$ acts as $c$. By
\cref{prop:char0-spectrum}, $c\ge0$, and $c\ne0$ because $\Gamma_*\ne0$ on $V$.
\end{proof}

For the cubic fourfold the constant is $6$ (\cref{ex:cubic-scalar}). In the scalar case the spectral root is the constant $\sqrt c$, and the
transfer of \cref{lem:transfer} reduces to the identity $\qform(x,x)=c^{-1}\bt(\Gamma_*x,\Gamma_*x)$, an isometry up to a positive factor. The
general theorem needs neither the family nor the monodromy: an arbitrary spectrum, as long as it is positive, is enough.

\subsection{Compatible polarisations}\label{ss:var-compatible}
In the language of Saavedra and of Deligne and Milne \cite{Saavedra1972,DeligneMilne1982}, a polarisation of a Tannakian category is a family of
Weil forms, and two Weil forms on the same object are compatible if they differ by a symmetric automorphism that is totally positive, that is,
whose image in every real representation of the commutative algebra it generates is positive. Positivity of one Weil form is then equivalent
to positivity of the other. \Cref{lem:transfer} is a version of this equivalence in which the totally positive automorphism is replaced by
an endomorphism with positive spectrum on a subspace, and in which the two forms live on different varieties, joined by a correspondence.
\Cref{mt:A} adds the observation that total positivity can be read in characteristic zero, where it follows from the Hodge--Riemann relations,
and transported to characteristic $p$ by specialising a minimal polynomial. In the language of \cite{Liu2026AHMIII}, the commutative algebra
$\Q[\Aop_k]$ is a Cartan datum with a positive involution, and \cref{mt:A} supplies, for the motives it treats, the motivic point that the
motivic point conjectures of \cite[Def.~3.35]{Liu2026AHMIII} ask for, with a divisorial or general target in place of an abelian variety or
a Shimura variety.

\subsection{Numerical models}\label{ss:var-models}
We tested the mechanism on random models in exact and floating arithmetic (\cref{app:computations}). For each of the signatures $(20,2)$,
$(141,42)$, $(37,6)$ and $(5,3)$, which are those of the primitive cohomology of the cubic fourfold, of the quartic fourfold, of the complete
intersection of three quadrics in $\PP^7$ and of a test case, we drew a real Hodge decomposition with the given Hodge numbers, a random
correspondence respecting it into a model of the second cohomology of a target with the divisorial target form, and the resulting comparison
operator. In each model $\Aop$ has a real self-adjoint square root that is a polynomial in $\Aop$, and on thirty random $\Aop$-stable subspaces the
equivalence of \cref{lem:transfer}(iii) holds without exception. When the sign of the target form is reversed on one Hodge direction, $\Aop$ has a
negative eigenvalue and the construction fails, as \cref{rem:sign-pattern-needed} predicts.

\section{Transfer in families}\label{sec:families}

\Cref{mt:A} concerns one reduction, over a complete discrete valuation ring. Families of varieties carry families of comparison operators, and
two facts make the theorem uniform over a family: in characteristic zero the comparison operator is a flat endomorphism of a local system, so its
kernel and its spectrum do not move; and every point of positive characteristic of a family flat over $\Z$ is the special point of a discrete
valuation ring whose generic point is the generic point of the family.

\subsection{Extension of algebraically closed fields}\label{ss:fam-extension}
\begin{lemma}\label{lem:alg-closed-extension}
Let $k\subset k'$ be algebraically closed fields and $X$ a variety over $k$. Pull-back induces isomorphisms $\Ahom^c(X)\to\Ahom^c(X_{k'})$ and $\Anum^c(X)\to\Anum^c(X_{k'})$, compatible
with intersection numbers and with the action of correspondences defined over $k$. Consequently the standard conjectures hold for $X$ if and only if they hold for $X_{k'}$.
\end{lemma}

\begin{proof}
The map $H^n(X)\to H^n(X_{k'})$ is an isomorphism, by the invariance of \'etale cohomology under extension of algebraically closed fields, and it is compatible with cycle classes, cup
products and traces. Hence $\Ahom^c(X)\to\Ahom^c(X_{k'})$ is injective, and it remains to see that it is onto. A cycle $Z$ on $X_{k'}$ is defined over a finitely generated $k$-algebra $A\subset k'$,
as a cycle $\mathcal Z$ on $X\times\Spec A$. Choose a $k$-point $s$ of $\Spec A$, which exists because $k$ is algebraically closed; after shrinking $\Spec A$ to a smooth connected neighbourhood of
$s$, the cohomology classes of the fibres $\mathcal Z_t$ in $H^{2c}(X)$ are locally constant in $t$, so the class of $Z$ is the image of the class of the cycle $\mathcal Z_s$ on $X$. Numerical
equivalence is defined by intersection numbers, which are preserved; the statement on $\Anum$ follows. The standard conjectures are statements about these spaces, the cohomology and the
correspondences, all of which are preserved.
\end{proof}

\subsection{Constancy in characteristic zero}\label{ss:fam-constancy}
\begin{proposition}\label{prop:family-rank}
Let $U$ be a connected scheme of finite type over a field of characteristic zero, $f\colon\mathcal X\to U$ and $g\colon\mathcal Y\to U$ smooth projective morphisms, and $\Gamma$ a cycle on
$\mathcal X\times_U\mathcal Y$ flat over $U$, inducing a morphism of local systems $\Gamma_*\colon R^{2i}f_*\Ql(i)\to R^{2j}g_*\Ql(j)$. Then the rank of $\Gamma_{u*}$ on $H^{2i}(X_{\bar u})$, and on the
image of any flat idempotent correspondence, is independent of the geometric point $\bar u$ of $U$. If $\Aop$ is a flat endomorphism of $R^{2i}f_*\Ql(i)$ induced by a relative correspondence, its
minimal polynomial is independent of $\bar u$.
\end{proposition}

\begin{proof}
The relative cycle has a cycle class in $H^0(U,R^{2i+2j'}(f\times g)_*\Ql)$ for the appropriate $j'$, by the theory of relative cycle classes, and by the K\"unneth formula and the proper base change
theorem it acts on the local systems $R^nf_*\Ql$ fibrewise as $\Gamma_{u*}$. A morphism of local systems on a connected base has a kernel and an image that are local systems, so its rank is
constant; the same holds after composing with a flat idempotent. A polynomial in a flat endomorphism is flat, and a flat endomorphism vanishes at one point if and only if it vanishes at every
point, by connectedness; so the minimal polynomial is constant.
\end{proof}

\begin{corollary}\label{cor:family-injective}
In \cref{prop:family-rank}, if $\Gamma_*$ is injective on the primitive part of $H^{2i}$ of one geometric fibre, it is injective on the primitive part of every geometric fibre.
\end{corollary}

\begin{proof}
The primitive part is the image of the flat idempotent defined by a relatively ample class, when the primitive projector is algebraic over $U$; in general it is the kernel of the flat morphism
$L^{d-2i+1}$, a local system, and the rank of the restriction of $\Gamma_*$ to it is constant by the same argument.
\end{proof}

This is the mechanism behind Voisin's reduction from an arbitrary smooth Fano complete intersection to one with smooth variety of lines \cite[Claim~1.14]{Voisin2022GT}, there with a
topological retraction. In the present paper it means that injectivity, the one hypothesis of \cref{mt:A} that concerns characteristic zero, needs to be checked at one point of each
connected family.

\subsection{Transfer at every point of a family}\label{ss:fam-every}
\begin{theorem}\label{thm:family-transfer}
Let $S$ be an integral scheme, flat and of finite type over $\Z[1/N]$, whose generic point has characteristic zero. Let $\mathcal X\to S$ be smooth projective of relative dimension $2i$ with a
relatively ample class, $\varpi$ a cycle on $\mathcal X\times_S\mathcal X$ flat over $S$, and $(\mathcal Y_\nu,\Gamma_\nu,b_\nu)$ a finite family of smooth projective $S$-schemes with relative cycles
and target forms defined over $S$, such that on one geometric fibre of characteristic zero the data form an injective transfer datum in the sense of \cref{def:transfer-datum}, with all targets
divisorial. Suppose that $S\otimes\Q$ is connected. Then for every geometric point $\bar s$ of $S$ of positive characteristic, the fibre $X_{\bar s}$ satisfies $\HSC_i$ on the image of $\varpi$, and
homological and numerical equivalence agree there.
\end{theorem}

\begin{proof}
By \cref{prop:family-rank,cor:family-injective}, the datum is injective on every geometric fibre of characteristic zero, and the properties of $\varpi$ hold on every such fibre. Let $s\in S$ be the
image of $\bar s$, a point of positive characteristic, hence not the generic point. There is a discrete valuation ring $R'$ with fraction field the function field of $S$ that dominates the local
ring $\OO_{S,s}$ \cite[(7.1.7)]{EGAII}; its generic point maps to the generic point of $S$, of characteristic zero, and its closed point to $s$. Its residue field
contains $k(s)$, and an algebraic closure $k'$ of it contains a copy of $k(\bar s)$. There is a flat local homomorphism from $R'$ to a noetherian local ring $\Rr_0$ whose maximal ideal is generated
by that of $R'$ and whose residue field is $k'$ \cite[Ch.~$0_{\textup{III}}$, (10.3.1)]{EGAIII1}; $\Rr_0$ is a discrete valuation ring of characteristic zero, and its completion $\Rr'$ is a complete
discrete valuation ring of characteristic zero with algebraically closed residue field $k'$. Base change of
the data to $\Rr'$ is a divisorial transfer datum whose geometric generic fibre is a geometric fibre of characteristic zero of the family, hence injective, and whose special fibre is $X_{k'}$.
\Cref{thm:mainA}(ii) gives the conclusion for $X_{k'}$, and \cref{lem:alg-closed-extension} transfers it to $X_{\bar s}$.
\end{proof}

\section{Signatures on fourfolds}\label{sec:signatures}

On a fourfold the Hodge-type conjecture in codimension two can be restated without primitive classes, as a statement about the
signature of the intersection form on all algebraic classes of codimension two. The restatement shows that it does not depend on the
ample class, and it makes the behaviour under elementary constructions transparent. We use it in \cref{part:divisor,part:shimura} to pass
from the primitive classes treated by \cref{mt:A} to all ample classes at once.

\subsection{The signature criterion}\label{ss:sig-criterion}
Let $X$ be a variety of dimension four over an algebraically closed field $k$ of any characteristic, and write $\rho=\dim\Anum^1(X)$ for its Picard
number. On $\Anum^2(X)$ the intersection form $(x,y)\mapsto x\cdot y$ is non-degenerate, by the definition of numerical equivalence.

\begin{lemma}\label{lem:hsc1-nondeg}
For every ample class $L$, the form $(D,D')\mapsto D\cdot D'\cdot L^2$ on $\Anum^1(X)_\R$ is non-degenerate of signature $(1,\rho-1)$, and the map $D\mapsto L\cdot D$ from
$\Anum^1(X)$ to $\Anum^2(X)$ is injective.
\end{lemma}

\begin{proof}
The class $L$ itself has $L^4>0$. Let $D$ satisfy $D\cdot L^3=0$, and suppose that $D$ is not numerically trivial. By $\HSC_1(X,L)$, which holds in every characteristic
\cite{Grothendieck1958,Kleiman1994}, $D^2\cdot L^2<0$. Hence the form is positive on $\R L$ and negative definite on its orthogonal complement in $\Anum^1(X)_\R$, which is the
space of $D$ with $D\cdot L^3=0$; hence it is non-degenerate of signature $(1,\rho-1)$. If $L\cdot D=0$ in $\Anum^2(X)$, then $D\cdot D'\cdot L^2=(L\cdot D)\cdot(L\cdot D')=0$ for
every $D'$, so $D$ lies in the radical of a non-degenerate form, and $D=0$.
\end{proof}

\begin{proposition}\label{prop:signature-criterion}
Let $X$ be a fourfold and $L$ an ample class. Then $\Anum^2(X)_\R=L\cdot\Anum^1(X)_\R\oplus P^2_{\mathrm{num}}(X,L)_\R$, orthogonally for the intersection form, and the form
on $L\cdot\Anum^1(X)_\R$ has signature $(1,\rho-1)$. Consequently the numerical form of $\HSC_2(X,L)$ holds if and only if the intersection form on $\Anum^2(X)_\R$ has exactly
$\rho-1$ negative directions. In particular it does not depend on $L$.
\end{proposition}

\begin{proof}
For $D\in\Anum^1(X)$ and $x\in\Anum^2(X)$, $(L\cdot D)\cdot x=D\cdot(L\cdot x)$, so the orthogonal complement of $L\cdot\Anum^1(X)$ is the set of $x$ with $L\cdot x$ orthogonal to all
of $\Anum^1(X)$, that is with $L\cdot x=0$ in $\Anum^3(X)$; this is $P^2_{\mathrm{num}}(X,L)$, the image of the primitive algebraic classes. On $L\cdot\Anum^1(X)$ the form is
$(L D)\cdot(L D')=D\cdot D'\cdot L^2$, non-degenerate of signature $(1,\rho-1)$ by \cref{lem:hsc1-nondeg}. A non-degenerate subspace has an orthogonal complement that is a
direct summand, so the decomposition holds, and the signature of $\Anum^2(X)_\R$ is the sum of $(1,\rho-1)$ and the signature of $P^2_{\mathrm{num}}(X,L)_\R$. The form is
positive definite on the latter if and only if the total number of negative directions is $\rho-1$.
\end{proof}

The criterion has three uses. First, the Hodge-type conjecture in codimension two for one ample class implies it for all. Second, the number of negative
directions can be computed on any convenient decomposition of $\Anum^2(X)$, not necessarily adapted to an ample class. Third, the finite places see the signature
modulo four \cite[Thm.~4.6]{Liu2026AHMIII}, so they see the conjecture as a congruence $s\equiv\rho-1\pmod 4$ on the negative index $s$ of $\Anum^2(X)$; the conjecture asks
for the equality.

\begin{remark}\label{rem:mod4-anchor}
The two kinds of information combine as follows. Let $Z$ be a rational quadratic space of dimension $n$ standing for $P^2_{\mathrm{num}}(X,L)$, with $s$ negative directions. If the
finite places give $s\equiv0\pmod4$ and a subspace of dimension $m\ge n-3$ on which the form is positive definite is known, then $s\le n-m\le3$, and so $s=0$. On blocks of rank at
most three the finite places decide the sign by themselves \cite{Liu2026AHM}; on larger blocks a known positive subspace of codimension at most three suffices.
\end{remark}

\begin{corollary}\label{cor:all-ample}
In \cref{mt:A}(ii) and (iii) with $\varpi$ the primitive projector for one ample class $L$ and an injective datum, the numerical form of $\HSC_2(X_k,L')$ holds for every ample
class $L'$ of $X_k$, when $\dim X_k=4$.
\end{corollary}

\begin{proof}
\Cref{mt:A} gives the numerical form of $\HSC_2(X_k,L)$, and \cref{prop:signature-criterion} shows that it is independent of the ample class.
\end{proof}

\subsection{The Lefschetz conjecture}\label{ss:sig-lefschetz}
\begin{proposition}\label{prop:B-even}
Let $X$ be a fourfold over an algebraically closed field of any characteristic with $H^1(X)=H^3(X)=0$ and $H^2(X)(1)$ spanned by classes of divisors. Then $X$ satisfies the Lefschetz
standard conjecture.
\end{proposition}

\begin{proof}
Fix an ample class $L$ and divisors $D_1,\dots,D_\rho$ whose classes form a basis of $H^2(X)(1)$. By Poincar\'e duality $H^5=H^7=0$, and $H^6(X)(3)=L^2H^2(X)(1)$ by the hard Lefschetz theorem, so
$H^0$, $H^2$, $H^6$, $H^8$ are spanned by algebraic classes. If $\phi\colon H^a\to H^b$ is a linear map between spaces spanned by algebraic classes, with bases $(u_s)$ of $H^a$ and $(v_t)$ of $H^b$ consisting
of algebraic classes and $(u^\vee_s)$ the basis of $H^{8-a}$ dual to $(u_s)$ for the Poincar\'e pairing, which also consists of algebraic classes when $a\in\{0,2,6,8\}$ because those spaces are spanned by
algebraic classes, then $\phi$ is induced by the algebraic class $\sum_{s,t}\phi_{ts}\,u^\vee_s\times v_t$ on $X\times X$. This applies to the components $\Lambda\colon H^2\to H^0$, $H^6\to H^4$ and
$H^8\to H^6$ of the Lefschetz operator $\Lambda$, the last two landing in $LH^2$ and $L^3H^0$, which are spanned by algebraic classes. The component $\Lambda\colon H^4\to H^2$ vanishes on the primitive part and
maps $LH^2$ to $H^2$; it is the composite of the orthogonal projection of $H^4$ onto $LH^2$, induced by $\sum_{a,b}(G^{-1})_{ab}\,LD_a\times LD_b$ with $G_{ab}=D_a\cdot D_b\cdot L^2$, a non-degenerate matrix by
the hard Lefschetz theorem, and of a linear map from $LH^2$ to $H^2$, which is induced by an algebraic class as above. The odd components vanish. Hence $\Lambda$ is induced by an algebraic correspondence.
\end{proof}

The proposition applies to the reductions of rationally connected fourfolds whose third Betti number vanishes, and gives the Lefschetz conjecture without passing through characteristic zero; when
$H^3\ne0$, \cref{prop:rc-B} and \cref{lem:B-specialises} are needed. It applies to Fano complete intersections, where it is contained in the proof of \cref{thm:mainC}.

\subsection{Blow-ups}\label{ss:sig-blowup}
\begin{proposition}\label{prop:blowup}
Let $X$ be a fourfold, $S\subset X$ a smooth surface and $\tilde X=\mathrm{Bl}_SX$, with exceptional divisor $j\colon E\to\tilde X$, a $\PP^1$-bundle $\rho\colon E\to S$. Then
\[
  \Anum^2(\tilde X)_\R=\pi^*\Anum^2(X)_\R\oplus j_*\rho^*\Anum^1(S)_\R,
\]
orthogonally, and $(j_*\rho^*u)\cdot(j_*\rho^*v)=-\,u\cdot v$ for $u,v\in\Anum^1(S)$. Hence the numerical form of $\HSC_2$ holds for $\tilde X$ if and only if it holds for $X$.
The same holds with $\Ahom$ in place of $\Anum$, and for $\HSC_2$ itself.
\end{proposition}

\begin{proof}
The decomposition of the Chow groups and of the cohomology of a blow-up along a smooth centre of codimension two is $H^4(\tilde X)=\pi^*H^4(X)\oplus j_*\rho^*H^2(S)(-1)$, and
$\CH^2(\tilde X)=\pi^*\CH^2(X)\oplus j_*\rho^*\CH^1(S)$ \cite[Prop.~6.7]{Fulton1998}; it is compatible with the cycle class map, hence with homological and numerical equivalence once
orthogonality is known. For $a\in H^4(X)$ and $u\in H^2(S)$, $\pi^*a\cdot j_*\rho^*u=j_*(j^*\pi^*a\cdot\rho^*u)=j_*\rho^*(a|_S\cdot u)$, and $a|_S\cdot u$ has degree six on the
surface $S$, so it vanishes. For $u,v\in H^2(S)$, by the self-intersection formula $j^*j_*z=z\cdot E|_E$ and $E|_E=c_1(\OO_E(-1))=-\xi$,
\[
  (j_*\rho^*u)\cdot(j_*\rho^*v)=\int_E\rho^*u\cdot\rho^*v\cdot(-\xi)=-\int_S u\cdot v\cdot\rho_*\xi=-\,u\cdot v,
\]
since $\rho_*\xi=1$. Finally $\rho(\tilde X)=\rho(X)+1$. By the Hodge index theorem on $S$ the form $-u\cdot v$ on $\Anum^1(S)_\R$ has exactly one negative direction, so the number of
negative directions of $\Anum^2(\tilde X)_\R$ is that of $\Anum^2(X)_\R$ plus one, and \cref{prop:signature-criterion} gives the equivalence. The homological version follows from the
same decomposition together with $\Dconj_1(S)$.
\end{proof}

\begin{example}\label{ex:blowup-cubic}
Let $X$ be a smooth cubic fourfold over $\bar\F_p$ containing a smooth surface $S$, for instance a plane or a cubic scroll. By \cref{thm:mainB,prop:blowup}, $\mathrm{Bl}_SX$ satisfies the
numerical form of $\HSC_2$ for every ample class, and by the homological version, $\HSC_2$ and $\Dconj_2$. If moreover $S$ is a plane, the projection from $S$ makes $\mathrm{Bl}_SX$ a
quadric surface bundle over $\PP^2$, and the conclusion applies to that bundle; it is a fourfold with $h^{3,1}=1$ whose Picard number is two.
\end{example}

\subsection{Products}\label{ss:sig-products}
\begin{proposition}\label{prop:product-surfaces}
Let $S$ and $S'$ be surfaces over $k$ with $H^1(S)=H^1(S')=0$, of Picard numbers $\rho$ and $\rho'$, and let $T(S)\subset H^2(S)(1)$ and $T(S')\subset H^2(S')(1)$ be the orthogonal
complements of the classes of divisors. Let $\mathcal T\subset\Anum^2(S\times S')_\R$ be the span of the numerical classes of algebraic cycles whose cohomology class lies in
$T(S)\otimes T(S')$. Then the numerical form of $\HSC_2(S\times S')$ holds if and only if the intersection form is positive definite on $\mathcal T$.
\end{proposition}

\begin{proof}
Products of surfaces satisfy the Lefschetz standard conjecture, and their K\"unneth projectors are algebraic \cite{Kleiman1968}; so the K\"unneth components of an algebraic class are
algebraic, and so are the components of a class in $H^2\otimes H^2$ for the decomposition $H^2(S)(1)=\NS(S)_{\Ql}\oplus T(S)$ and its analogue for $S'$, these projectors being built
from divisors. A class in $\NS(S)\otimes T(S')$ that is algebraic induces, by contraction with the classes of divisors on $S$, algebraic classes in $T(S')$, which are zero; so the
mixed components vanish. Since $H^1=H^3=0$, the space $\Anum^2(S\times S')_\R$ is the orthogonal sum of the plane spanned by $e=[\mathrm{pt}\times S']$ and $e'=[S\times\mathrm{pt}]$, of
$\NS(S)_\R\otimes\NS(S')_\R$ and of $\mathcal T$. The plane is hyperbolic: $e^2=e'^2=0$ and $e\cdot e'=1$. On $\NS(S)_\R\otimes\NS(S')_\R$ the form is the tensor product of the forms of
the factors, of signatures $(1,\rho-1)$ and $(1,\rho'-1)$ by the Hodge index theorem, so it has $(\rho-1)+(\rho'-1)$ negative directions. The Picard number of $S\times S'$ is
$\rho+\rho'$, because $H^1(S)=0$. The number of negative directions of $\Anum^2(S\times S')_\R$ is therefore $1+(\rho+\rho'-2)+s_{\mathcal T}=\rho(S\times S')-1+s_{\mathcal T}$, where
$s_{\mathcal T}$ is the number of negative directions on $\mathcal T$, and \cref{prop:signature-criterion} gives the equivalence, the form being non-degenerate on $\mathcal T$ because it is
an orthogonal summand of a non-degenerate space.
\end{proof}

Writing a class in $T(S)\otimes T(S')$ as a homomorphism $f\colon T(S)\to T(S')$ by means of the form on $T(S)$, the intersection form on $\mathcal T$ becomes the trace form
$\tr(f\circ g^\dagger)$, with $g^\dagger$ the adjoint. For $S=S'$ a K3 surface, Ito, Ito and Koshikawa prove its positivity through the Kuga--Satake construction
\cite{ItoItoKoshikawa2025}; for surfaces with $p_g\ge2$ it is open, and it is the form in which the wall of \cref{sec:level4} appears on products of surfaces.

\section{Spectral transfer and the earlier papers}\label{sec:ahm}

This section reads \cref{mt:A} in the language of the first three papers of this series. Nothing in it is used in the proofs of the main theorems, except
\cref{prop:rational-isometry}, which is used in \cref{sec:cubic} to compute invariants.

\subsection{Four places at which a sign can be read}\label{ss:ahm-tides}
\Cref{tab:tides} summarises where each paper reads the sign of the Hodge-type form on algebraic classes over a finite field, what supplies positivity there, and
what remains.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}@{}}
\toprule
paper & where the sign is read & source of positivity & what remains\\\midrule
\textup{AHM~I} & local invariants at the finite places & the product formula & blocks of rank at least four\\
\textup{AHM~II} & Satake parameters at an archimedean place of the dual group & temperedness & uniformisation by a basic locus\\
\textup{AHM~III} & the space of all rational structures & compactness of the orthogonal group & existence of motivic points\\
\textup{AHM~IV} & characteristic zero, through a correspondence & the Hodge index theorem on a target & correspondences in characteristic zero; Hodge level four\\
\bottomrule
\end{tabular}
\caption{The four papers of the series and the place at which each reads the sign.}\label{tab:tides}
\end{table}

\subsection{The rational quadratic space of algebraic classes}\label{ss:ahm-rational}
\Cref{lem:transfer} identifies, over $\R$, the quadratic space of algebraic classes with a subspace of the target. When the comparison operator is a scalar the identification
is rational, and the local invariants of the algebraic classes of $X_k$ can be read on the target.

\begin{proposition}\label{prop:rational-isometry}
In the situation of \cref{mt:A}, suppose that the comparison operator acts on the image of $\varpi$ as a positive rational scalar $c$, and that there is a single target. Then
$x\mapsto\Gamma_{k*}x$ is an injective map from $\varpi_k(\Ahom^i(X_k))$ to the algebraic classes of the target, and for all $x,y$ in its source,
\[
  \qform(x,y)=c^{-1}\,b(\Gamma_{k*}x,\Gamma_{k*}y).
\]
In particular the rational quadratic space $(\varpi_k\Ahom^i(X_k),\qform)$ is isometric to a subspace of $(\Ahom^\bullet(Y_k),c^{-1}b)$, and its discriminant and Hasse invariants
are those of that subspace.
\end{proposition}

\begin{proof}
By \eqref{eq:comparison}, $c\,\qform(x,y)=\qform(x,\Aop_ky)=b(\Gamma_{k*}x,\Gamma_{k*}y)$. If $\Gamma_{k*}x=0$ then $\qform(x,\cdot)=0$ on the source, which is positive definite by \cref{thm:mainA},
so $x=0$.
\end{proof}

\begin{example}\label{ex:cubic-lattice}
For a smooth cubic fourfold $X$ over $\bar\F_p$, \cref{ex:cubic-scalar} and \cref{prop:rational-isometry} give an isometry of rational quadratic spaces
\[
  \bigl(P^2_{\hom}(X),\ x\cdot y\bigr)\ \cong\ \bigl(\alpha(P^2_{\hom}(X)),\ -\tfrac16\textstyle\int_{\Fano(X)}g^2\cdot u\cdot v\bigr)=\bigl(\alpha(P^2_{\hom}(X)),\ -q\bigr),
\]
where $q$ is the specialised Beauville--Bogomolov form, by \cref{prop:cubic-explicit}. The image consists of divisor classes on $\Fano(X)$ orthogonal to $g$. If $X$ is supersingular,
$\alpha$ is onto $H^2(\Fano(X))(1)$, and the space of primitive algebraic classes of $X$ is $(g^\perp\subset\NS(\Fano(X))_\Q,-q)$. Its negative definiteness for $q$, that is, its positive
definiteness for $-q$, is the Hodge index theorem on $\Fano(X)$, and its Hasse invariants are those of $-q$ on $g^\perp$, read on the N\'eron--Severi lattice of a supersingular fourfold of
$\mathrm K3^{[2]}$-type.
\end{example}

\subsection{The alien switch}\label{ss:ahm-switch}
The first paper of the series described how, for a Frobenius block of a motive over a finite field, the quadratic space of algebraic classes agrees with the Betti space at every
$\ell\ne p$, differs from it at $p$ through the crystalline structure, and therefore, by the product formula for Hasse invariants, differs from it at the infinite place
\cite[\S14]{Liu2026AHM}. \Cref{ex:cubic-supersingular,rem:cubic-hasse} are an instance in rank twenty-two. In the language of the present paper the switch is explained by the fact that
the real structure on the algebraic classes of $X_k$ is not the specialisation of the real structure of the Betti cohomology of a lift, and that it is fixed, through the correspondence,
by the real structure of the divisors on the target, on which the Hodge index theorem holds in every characteristic. The two directions that change sign for a supersingular cubic
fourfold are the directions of type $(3,1)+(1,3)$ of the lift; the correspondence maps them to the directions of type $(2,0)+(0,2)$ of the variety of lines, on which the
Beauville--Bogomolov form $q$ of the lift is positive. In characteristic $p$ the corresponding classes are divisor classes orthogonal to $g$, on which $q$ is negative by the Hodge index
theorem; through $q(\alpha x,\alpha y)=-x\cdot y$ this is the positivity of the intersection form of the cubic.

\subsection{The Satake--Gram principle}\label{ss:ahm-satake}
The second paper proved that on Tate classes uniformised by a basic locus the intersection form is a positive multiple of $\Pet\otimes\Bform(\gamma)$, the counting pairing of a definite
Shimura set tensored with the invariant hermitian form of a representation of the dual group twisted by the Satake parameters $\gamma$, and that positivity is equivalent to temperedness
\cite[Thm.~2.3, Thm.~29.3]{Liu2026AHMII}. \Cref{sec:ladder} shows that on the quaternionic family the temperedness itself is derived from the Hodge index theorem on a surface sharing the
definite Shimura set. The principle of \cref{mt:A} and the Satake--Gram principle are two ways of carrying the sign from a place where it is known: through the spectrum of a
correspondence, and through a parameter shared by a family of Shimura varieties.

\subsection{Rational structures and motivic points}\label{ss:ahm-mut}
The third paper studied, for a motive over a finite field, the space of rational structures on its Tate classes compatible with all local data, stratified by the negative index
\cite[Def.~3.13, Def.~3.14, Thm.~4.6]{Liu2026AHMIII}. The algebraic classes define one point of this space, the geometric point \cite[Def.~3.18]{Liu2026AHMIII}, and the Hodge-type
conjecture is the statement that it lies in the definite stratum. The finite places determine the stratum modulo four and no more \cite[Thm.~5.3]{Liu2026AHMIII}. The motivic point
conjectures ask for a correspondence in characteristic $p$, injective on cohomology, into an abelian variety or a Shimura part on which positivity is known
\cite[Def.~3.35]{Liu2026AHMIII}.

\Cref{mt:A} supplies such a correspondence with two changes: the correspondence is required only in characteristic zero, where it is a statement about Hodge structures and cycles and
not about positivity; and the target need not be an abelian variety or a Shimura variety, as a variety whose divisors are positive for the target form suffices. For the fourfolds of
\cref{mt:B,mt:C,mt:D} the correspondence exists and the geometric point lies in the definite stratum. In the language of \cite[Def.~3.22]{Liu2026AHMIII}, the algebra $\Q[\Aop_k]$ with the
identity involution is a Cartan datum whose positivity, the positivity of the spectrum of $\Aop_k$, is transported from characteristic zero.

\begin{remark}\label{rem:ahm-sources}
The third paper listed four sources of positivity for algebraic classes: Hodge theory, the Rosati involution, basic-locus cycles and liftable classes \cite[Def.~3.24]{Liu2026AHMIII}.
\Cref{mt:A} adds liftable correspondences to divisors. It differs from the fourth source in that the classes themselves need not lift; it differs from the first in that the
Hodge--Riemann relations are applied on the generic fibre only, to compute a spectrum.
\end{remark}

\section{Transfer in one characteristic}\label{sec:one-char}

\Cref{mt:A} uses two characteristics: the comparison operator is defined over a discrete valuation ring, its spectrum is computed on the generic fibre, and
positivity is concluded on the special fibre. This section asks what can be said in one characteristic, and compares the answer with a statement of Milne.

\subsection{The spectral criterion}\label{ss:one-criterion}
Let $X$ be a variety of dimension $2i$ and $Y$ a variety, both over an algebraically closed field of any characteristic, $f$ an idempotent correspondence on $Y$ with primitive image in degree $2j$
for an ample class $M$, $b_f$ the general target form of \cref{def:target-form}(b), and $\Gamma$ a correspondence from $X$ to $Y$ with $\Gamma_*$ landing in the image of $f$. Let $\varpi$ be a symmetric
idempotent correspondence on $X$ with primitive image, and $\Aop=(-1)^i\varpi\circ\Gamma^{\mathsf t}\circ\beta\circ\Gamma\circ\varpi$ the comparison operator, as in \cref{def:comparison}. Let $Z$ be the image under $\varpi$ of
$\Anum^i(X)_\R$.

\begin{proposition}\label{prop:spectral-criterion}
Suppose that $b_f$ is positive definite on the real span of the numerical classes in the image of $f$, and that $\Gamma_*$ is injective on $Z$. Then $\Aop$ preserves $Z$ and is diagonalisable on it with real eigenvalues,
and the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the Hodge-type form $\qform$ is positive definite on $Z$;
\item every eigenvalue of $\Aop$ on $Z$ is positive;
\item every root of the characteristic polynomial of $\Aop$ on $Z$ is positive.
\end{enumerate}
In particular, if every real root of the minimal polynomial of $\Aop$ acting on $H^{2i}(X)(i)$ is non-negative, then \textup{(a)} holds.
\end{proposition}

\begin{proof}
Put $\beta_Z(x,y)=b_f(\Gamma_*x,\Gamma_*y)$ for $x,y\in Z$; it is positive definite, $b_f$ being definite on the numerical classes of the image of $f$ and $\Gamma_*$ injective on $Z$. By \eqref{eq:comparison},
$\qform(x,\Aop y)=\beta_Z(x,y)$, and $\Aop$ preserves $Z$ because it is a correspondence commuting with $\varpi$. The form $\qform$ is non-degenerate on $Z$, as in the proof of \cref{thm:mainA}(iii); the identity shows that
$\Aop$ is injective on $Z$, since $\Aop y=0$ gives $\beta_Z(y,y)=0$. For $x,y\in Z$, $\beta_Z(\Aop x,y)=\qform(\Aop x,\Aop y)$ is symmetric in $x$ and $y$, so $\Aop|_Z$ is self-adjoint for the inner product $\beta_Z$; it is
diagonalisable with real eigenvalues, with a $\beta_Z$-orthonormal eigenbasis $(e_a)$. For an eigenvector $e_a$ with eigenvalue $\lambda_a\ne0$, $\qform(e_a,e_a)=\lambda_a^{-1}\qform(e_a,\Aop e_a)=\lambda_a^{-1}\beta_Z(e_a,e_a)=\lambda_a^{-1}$,
and $\qform(e_a,e_b)=\lambda_b^{-1}\beta_Z(e_a,e_b)=0$ for $a\ne b$. Thus $\qform$ is diagonal in the basis $(e_a)$ with entries $\lambda_a^{-1}$, and (a)$\Leftrightarrow$(b). (b)$\Leftrightarrow$(c) because $\Aop|_Z$ is diagonalisable.
For the last assertion, the action of $\Aop$ on $\Anum^i(X)$ is induced from its action on the subspace $\Ahom^i(X)\otimes\Ql$ of $H^{2i}(X)(i)$, of which $\Anum^i(X)$ is a quotient; so the
minimal polynomial of $\Aop|_Z$ divides that of $\Aop$ on $H^{2i}(X)(i)$. Its roots are real by the first part and nonzero, hence positive.
\end{proof}

The proposition is a second proof of \cref{thm:mainA}(iii), without the spectral root: on the special fibre of a transfer datum, the minimal polynomial of $\Aop$ is $T^\epsilon P(T)$ with $P$ having positive roots
(\cref{cor:sp-spectrum}), and the criterion applies to the image of $E(\Aop_k)$, on which $\Aop$ is injective. The square root of \cref{lem:transfer} gives more: it transports semidefiniteness, which is what the
divisorial case (ii) needs, where the target form is only semidefinite on the image of a non-injective map and the kernel must be analysed.

\subsection{What one characteristic does not give}\label{ss:one-not}
In one characteristic, \cref{prop:spectral-criterion} reduces the Hodge-type conjecture on $Z$ to the positivity of the spectrum of the comparison operator, and nothing more can be extracted from the target.
Indeed, the target form defines a positive definite inner product $\beta_Z$ on $Z$ whatever the signature of $\qform$, and the data $(\qform,\beta_Z,\Aop)$ are those of a symmetric form and an inner product related by a
self-adjoint operator: any signature of $\qform$ is compatible with them, through the signs of the eigenvalues. The positivity of the eigenvalues is an additional input. In characteristic zero it comes from the Hodge--Riemann
relations, which fix the sign of $\qform$ on each real Hodge component (\cref{lem:pattern-spectrum}). In \cref{mt:A} it is carried to characteristic $p$ by specialisation. Over a finite field, the Frobenius gives no
information on it: $\Aop$ commutes with Frobenius (\cref{lem:fr-commute}), and on algebraic classes the Frobenius acts through a finite group.

\subsection{A statement of Milne}\label{ss:one-milne}
Milne states the following transfer principle. Let $X$ and $Y$ be varieties over an algebraically closed field, with a Weil cohomology theory $H$, and suppose that there is an algebraic correspondence
$\alpha$ on $X\times Y$ such that $\alpha_*\colon H^*(X)\to H^*(Y)$ is injective; then ``If the Hodge standard conjecture holds for Y, then it holds for X'' \cite[Prop.~4.2]{Milne2020}. The proof given is
a reference to Kleiman's exposition and to Saavedra's theory of polarisations \cite{Kleiman1968,Saavedra1972}. Milne uses the principle under the hypothesis that the Tate conjecture holds, to deduce the standard
conjectures over finite fields from the Tate and semisimplicity conjectures \cite[Thm.~4.5, Cor.~4.6]{Milne2020}.

If the principle holds as stated, it implies the Hodge-type part of \cref{mt:B,mt:C,mt:D} and of \cref{mt:E}(i), given the injectivity statements we prove. For instance, for a cubic fourfold $X$ over $\bar\F_p$, let
$Z\subset\Fano(X)$ be a smooth threefold that is a complete intersection of ample divisors; the composite of $\alpha$ with the restriction to $Z$ is injective on $H^4_{\prim}(X)$, by \cref{prop:bd-injective},
cospecialisation and the weak Lefschetz theorem, and correspondences built from $h$ make it injective on all of $H^*(X)$; and every threefold satisfies the Hodge-type conjecture, which for it is the Hodge index
theorem on divisors. The same holds for the other theorems with the targets constructed in their proofs.

We have not been able to reconstruct a proof of the principle in this generality. By \cref{prop:spectral-criterion}, its conclusion on the middle-dimensional classes of $X$ is equivalent to the positivity of the
spectrum of the comparison operator on them. In the theory of Saavedra, two Weil forms that both belong to a polarisation differ by a totally positive symmetric automorphism; the Weil form pulled back from $Y$
belongs to the polarisation that the Hodge-type conjecture for $Y$ defines on the subcategory generated by the motive of $Y$, but that the Grothendieck form of $X$ belongs to the same polarisation is, as far as we
can see, the statement to be proved. Under the Tate conjecture, which makes every motive over $\bar\F_p$ a motive of abelian type and supplies a polarisation of the whole category, this difficulty disappears, and
the principle is used by Milne in that setting. We therefore do not use it.

\Cref{mt:A} proves the principle in the liftable case, with a weaker hypothesis on $Y$ and a weaker form of injectivity: the correspondence and the target lift to characteristic zero, the injectivity is required on
the geometric generic fibre only and on one summand, and of $Y$ only the Hodge index theorem on divisors, or the Hodge-type conjecture on the image of an idempotent, is used. The positivity of the spectrum, which
\cref{prop:spectral-criterion} shows to be the whole content, is supplied by the Hodge--Riemann relations of the generic fibre.

\begin{remark}\label{rem:one-novelty}
The comparison makes precise what is new in the method and what is not. The algebraic part, a comparison operator, its self-adjointness and the reduction of positivity to its spectrum, is the classical theory of
polarisations \cite{Saavedra1972,DeligneMilne1982,Milne2002,Milne2020}. The geometric part, the correspondences of \cref{part:divisor}, is due to Beauville and Donagi, Voisin, and Bloch and Srinivas. What the
present paper adds is the observation that the spectrum of the comparison operator can be computed in characteristic zero and specialised, together with the choice of targets that makes the hypotheses on $Y$
elementary, and the consequences: \cref{mt:B,mt:C,mt:D,mt:E,mt:G}. To our knowledge these theorems had not been stated before; if Milne's principle holds as stated, the Hodge-type part of \cref{mt:B,mt:C,mt:D} and of
\cref{mt:E}(i) is a consequence of it and of the injectivity results proved here.
\end{remark}

\AHMpart{part:divisor}{Divisor targets: Hodge level at most two}
\section{Hodge level of hypersurfaces}\label{sec:hodge-level}

The theorems of this part apply to varieties of Hodge level at most two in the middle degree, and the wall of \cref{part:wall} begins at Hodge level four. This section computes the Hodge level of smooth
hypersurfaces and complete intersections and the signature of their intersection forms, which determine where the divisorial targets can be used. Everything in it is classical over $\C$; we state it in the
form in which it is used, with the numbers that the later sections need.

\subsection{Hodge level}\label{ss:hl-level}
We use the Hodge level of \cref{def:level}: the largest $\abs{p-q}$ with $h^{p,q}\ne0$. A smooth projective variety $X$ of dimension $2i$ over $\C$ has \emph{Hodge level} $\lambda$ if the primitive part of
$H^{2i}(X,\Q)$ has Hodge level $\lambda$.

The Hodge level is even. If it is at most $2$, then $h^{p,q}_{\prim}=0$ unless $\abs{p-q}\le2$, and the primitive part is the Tate twist by $\Q(1-i)$ of a Hodge structure of weight two; if it is $0$, all of $H^{2i}$ is of type
$(i,i)$. The generalised Hodge conjecture of Grothendieck predicts that a Hodge structure of Hodge level $\lambda$ in the cohomology of $X$ is supported on a closed subset of
codimension $(2i-\lambda)/2$ \cite{Grothendieck1969GHC}; for level two on a fourfold this is a divisor, and the resolution of that divisor is the target of \cref{mt:E}(i). Over a finite field, the corresponding
statement for the transfer theorem is that a correspondence into $H^2$ of a variety exists; the Hodge level is the obstruction that \cref{thm:wall} makes precise.

\subsection{Residues and the Jacobian ring}\label{ss:hl-griffiths}
Let $X=\{f=0\}\subset\PP^{n+1}_\C$ be a smooth hypersurface of degree $d$ and even dimension $n=2i$, and let $S=\C[x_0,\dots,x_{n+1}]$ with the grading by degree. The \emph{Jacobian ring} is
$J_f=S/(\partial f/\partial x_0,\dots,\partial f/\partial x_{n+1})$. Since $X$ is smooth, the partial derivatives form a regular sequence of $n+2$ forms of degree $d-1$, and the Hilbert series of $J_f$ is
\begin{equation}\label{eq:hl-hilbert}
  \sum_k\dim J_f^k\,t^k=\Bigl(\frac{1-t^{d-1}}{1-t}\Bigr)^{n+2};
\end{equation}
$J_f$ is a Gorenstein ring with socle in degree $\sigma=(n+2)(d-2)$, and the multiplication $J_f^k\times J_f^{\sigma-k}\to J_f^\sigma\cong\C$ is a perfect pairing (Macaulay's theorem).

\begin{theorem}[Griffiths \cite{Griffiths1969}]\label{thm:griffiths}
For $0\le p\le n$, the residue of rational forms $A\,\Omega/f^{p+1}$ on $\PP^{n+1}\smallsetminus X$, with $\Omega=\sum_j(-1)^jx_j\,dx_0\wedge\cdots\widehat{dx_j}\cdots\wedge dx_{n+1}$ and $A\in S$ homogeneous of degree
$(p+1)d-(n+2)$, induces an isomorphism
\[
  J_f^{(p+1)d-(n+2)}\xrightarrow{\ \sim\ }H^{n-p,p}_{\prim}(X).
\]
In particular $h^{n-p,p}_{\prim}(X)=\dim J_f^{(p+1)d-(n+2)}$.
\end{theorem}

See also \cite[Ch.~6]{Voisin2003}. The degrees $(p+1)d-(n+2)$ and $(n-p+1)d-(n+2)$ add to the socle degree, so Macaulay's pairing gives Hodge symmetry. For the Fermat hypersurface $f=\sum x_j^d$, the
Jacobian ring has the basis of monomials $x^a$ with $0\le a_j\le d-2$, which gives the Hodge numbers by counting: the dimension of $H^{n-p,p}_{\prim}$ is the number of $a\in\{0,\dots,d-2\}^{n+2}$ with
$\sum a_j=(p+1)d-(n+2)$. Replacing $a_j$ by $a_j+1\in\{1,\dots,d-1\}$ identifies these monomials with the characters $b$ of $\mu_d^{n+2}$ with all entries nonzero and sum divisible by $d$, the monomial of degree
$(p+1)d-(n+2)$ corresponding to a character with $\sum_jb_j=(p+1)d$; this is the description of the Hodge types of the eigenspaces of $\mu_d^{n+2}$ given by Shioda and Katsura \cite{ShiodaKatsura1979}, used in
\cref{sec:fermat}.

\begin{proposition}\label{prop:hl-hypersurface}
Let $X\subset\PP^{n+1}_\C$ be a smooth hypersurface of degree $d\ge2$ and dimension $n=2i\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The Hodge level of $X$ is $n-2p_0$, where $p_0$ is the least integer with $(p_0+1)d\ge n+2$.
\item $X$ has Hodge level at most $2$ if and only if $d=2$, or $n=2$, or $n=4$ and $d\le5$, or $n\in\{6,8\}$ and $d=3$.
\item $X$ has Hodge level $0$ if and only if $d=2$, or $n=2$ and $d\le3$; and $H^{n,0}(X)\ne0$ if and only if $d\ge n+2$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cref{thm:griffiths}, $h^{n-p,p}_{\prim}=\dim J_f^{(p+1)d-(n+2)}$, which by \eqref{eq:hl-hilbert} is nonzero if and only if $0\le(p+1)d-(n+2)\le\sigma$. By Hodge symmetry it suffices to consider $p\le i$, and for
these the upper bound holds, since $(p+1)d-(n+2)\le(i+1)d-(2i+2)=(i+1)(d-2)\le(n+2)(d-2)=\sigma$. Hence, for $p\le i$, $h^{n-p,p}_{\prim}\ne0$ exactly when $(p+1)d\ge n+2$; this condition holds for $p=i$, so
$p_0\le i$, and the Hodge level is $\abs{(n-p_0)-p_0}=n-2p_0$. This proves (i).

The Hodge level is at most $2$ if and only if $p_0\ge i-1$, that is, if $p=i-2$ fails the condition: $(i-1)d<2i+2$. For $i=1$ this always holds. For $i=2$ it reads $d<6$; for $i=3$, $2d<8$, so $d\le3$; for $i=4$,
$3d<10$, so $d\le3$; for $i\ge5$ and $d=3$ it reads $3i-3<2i+2$, that is $i<5$, which fails, and larger $d$ fail too, so only $d=2$ remains. This proves (ii). The Hodge level is $0$ if and only if $p_0=i$, that is,
if $p=i-1$ fails the condition: $id<2i+2$. For $i=1$ this is $d\le3$, and for $i\ge2$ it is $d<2+2/i\le3$, that is $d=2$. Finally $H^{n,0}(X)=H^{n,0}_{\prim}(X)$ is nonzero if and only if $p=0$ satisfies the
condition, $d\ge n+2$. This proves (iii).
\end{proof}

The cubic of dimension ten is the first cubic of Hodge level four: by (i), $h^{7,3}_{\prim}=\dim J_f^0=1$. The quintic fourfold is the hypersurface fourfold of largest degree with Hodge level two, and the sextic, a
Calabi--Yau fourfold with $h^{4,0}=1$, is the first of Hodge level four. These are the boundaries of \cref{mt:B,mt:C} and of \cref{thm:higher-ci}, and the sextic is the first member of the wall
(\cref{ex:wall-sextic}).

\subsection{Signature}\label{ss:hl-signature}
\begin{lemma}\label{lem:hl-signature}
Let $X$ be smooth projective of dimension $n=2i$ over $\C$ with an ample class $h$. Let $0\le j\le i$ and $p+q=n-2j$. On the real points of the summand $h^jH^{n-2j}_{\prim}(X)$ of $H^n(X,\R)$ of type $(p,q)+(q,p)$,
the intersection form $x\cdot y$ is definite, of sign $(-1)^p$. In particular, on the real points of $H^n_{\prim}(X)$ the Hodge-type form $(-1)^ix\cdot y$ has signature
\[
  \Bigl(\sum_{p-q\equiv0\,(4)}h^{p,q}_{\prim},\ \sum_{p-q\equiv2\,(4)}h^{p,q}_{\prim}\Bigr).
\]
\end{lemma}

\begin{proof}
Put $k=n-2j$. For a primitive class $\alpha\in H^k_{\prim}(X)$ of type $(p,q)$, the Hodge--Riemann relations (\cref{lem:hr-pattern}) say that $(-1)^{k(k-1)/2}\,i^{p-q}\int_Xh^{2j}\alpha\bar\alpha>0$. Since $k$ and $p-q$ are
even, $(-1)^{k(k-1)/2}=(-1)^{k/2}$ and $i^{p-q}=(-1)^{(p-q)/2}$, so $\int h^{2j}\alpha\bar\alpha$ has the sign $(-1)^{(k+p-q)/2}=(-1)^p$. A real class of type $(p,q)+(q,p)$ with $p\ne q$ is $x=\alpha+\bar\alpha$, and
$h^jx\cdot h^jx=2\int h^{2j}\alpha\bar\alpha$, because $\int h^{2j}\alpha\alpha=0$ for reasons of type; for $p=q$ the class is real. The summands of different types and different $j$ are orthogonal. For $j=0$, $p+q=2i$ and
$(-1)^i(-1)^p=(-1)^{p-i}=(-1)^{(p-q)/2}$, which gives the signature of the Hodge-type form.
\end{proof}

For a hypersurface, or any variety of even dimension $n=2i$ whose cohomology outside the middle degree is spanned by powers of $h$, the middle cohomology is $\Q h^i\oplus H^n_{\prim}$, with $h^i\cdot h^i>0$, and the
intersection form on $H^n(X,\R)$ has signature $(n_+,n_-)$ with
\begin{equation}\label{eq:hl-sig-hyp}
  n_+=1+\sum_{p\ \mathrm{even}}h^{p,n-p}_{\prim},\qquad n_-=\sum_{p\ \mathrm{odd}}h^{p,n-p}_{\prim}.
\end{equation}
For a fourfold, $n_-=2h^{3,1}$ and $n_+=1+h^{2,2}_{\prim}+2h^{4,0}$; for a sixfold, $n_-=h^{3,3}_{\prim}+2h^{5,1}$, and the negative directions of the Hodge-type form $-x\cdot y$ on the primitive part are those of
types $(4,2)+(2,4)$ and $(6,0)+(0,6)$. The Hodge-type conjecture over a finite field asks that the form be positive definite on the algebraic classes, and when the reduction is
supersingular all the classes are algebraic; the $n_-$ negative directions of the Betti form must then turn positive, which is the alien switch in its largest form.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$ & $d$ & primitive Hodge numbers $h^{n,0}_{\prim},\dots,h^{0,n}_{\prim}$ & level & signature on $H^n_{\prim}$\\\midrule
$4$ & $3$ & $0,1,20,1,0$ & $2$ & $(20,2)$\\
$4$ & $4$ & $0,21,141,21,0$ & $2$ & $(141,42)$\\
$4$ & $5$ & $0,120,580,120,0$ & $2$ & $(580,240)$\\
$4$ & $6$ & $1,426,1751,426,1$ & $4$ & $(1753,852)$\\
$4$ & $7$ & $6,1161,4332,1161,6$ & $4$ & $(4344,2322)$\\
$6$ & $3$ & $0,0,8,70,8,0,0$ & $2$ & $(70,16)$\\
$6$ & $4$ & $0,1,266,1107,266,1,0$ & $4$ & $(1109,532)$\\
$8$ & $3$ & $0,0,0,45,252,45,0,0,0$ & $2$ & $(252,90)$\\
$8$ & $4$ & $0,0,55,2850,8953,2850,55,0,0$ & $4$ & $(9063,5700)$\\
\bottomrule
\end{tabular}
\caption{Primitive Hodge numbers, Hodge level, and signature of the Hodge-type form $(-1)^{n/2}x\cdot y$ on the real points of the primitive middle cohomology of smooth hypersurfaces of dimension $n$ and
degree $d$, from the Jacobian ring.}\label{tab:hl-hyp}
\end{table}

\Cref{tab:hl-hyp} lists the hypersurfaces that occur in this paper. The numbers are computed from \eqref{eq:hl-hilbert}, and agree with the count of Fermat monomials and with Hirzebruch's generating function for
the $\chi_y$-genus (\cref{app:computations}). For the cubic sixfold and eightfold, of Hodge level two, the negative directions of the Hodge-type form are those of types $(4,2)+(2,4)$ and $(5,3)+(3,5)$, of dimensions $16$ and $90$; for a
supersingular reduction they are directions that \cref{thm:higher-ci} turns positive over $\bar\F_p$.

\subsection{Complete intersections}\label{ss:hl-ci}
For a smooth complete intersection $X\subset\PP^N$ of multidegree $(d_1,\dots,d_r)$ and dimension $n=N-r$, Griffiths' theorem has analogues in terms of Jacobian rings in more variables; we use instead
Hirzebruch's generating function for the $\chi_y$-genus, from which, with the weak Lefschetz theorem, the primitive Hodge numbers in the middle degree follow \cite{Hirzebruch1966}. The computation
gives \cref{tab:ci-hodge,tab:level2-ci}; for the hypersurfaces it agrees with \cref{tab:hl-hyp} (\cref{app:computations}). In dimension four, every Fano complete intersection has Hodge level at most two, since
$h^{4,0}=h^0(X,K_X)=0$ for a Fano variety.

\subsection{Monodromy}\label{ss:hl-monodromy}
Let $B$ be the parameter space of smooth complete intersections of a given type and dimension $n=2i$ in $\PP^N_\C$, and $V=H^n_{\mathrm{van}}(X_b,\Q)$ the vanishing cohomology of a fibre, the orthogonal complement of the
image of $H^n(\PP^N)$. By the theory of Lefschetz pencils \cite[Exp.~XVIII]{SGA7II}, \cite[\S5]{Deligne1974}, the monodromy group $\Gamma\subset\Orth(V)$ is generated by the reflections in the vanishing cycles, and the
vanishing cycles are conjugate up to sign under $\Gamma$; and $\Gamma$ is either finite or Zariski dense in $\Orth(V)$ \cite[\S4.4]{Deligne1980}. This is the input of \cref{cor:scalar,prop:ci-scalar}. When $\Gamma$ is
Zariski dense and $\dim V\ge2$, the Hodge classes in $V$ of a member $X_b$ outside a countable union of proper analytic subsets of $B$ vanish: they are invariant under a subgroup of finite index of $\Gamma$, because the locus where a given class stays of
type $(i,i)$ is a countable union of proper analytic subvarieties or all of $B$, and a subgroup of finite index of a Zariski dense subgroup has a Zariski closure containing $\SO(V)$, which has no nonzero
invariants on $V$. The algebraic classes of codimension $i$ on such a member are then the multiples of $h^i$.

\begin{remark}\label{rem:hl-charp}
Over $\bar\F_p$ the Hodge numbers are replaced by the Newton and Hodge polygons of crystalline cohomology, and a smooth hypersurface of degree $d$ and dimension $n$ can be supersingular, with all of $H^n$ spanned by
Tate classes, in any Hodge level; the Fermat hypersurface of degree $d$ is supersingular when $p^\nu\equiv-1\pmod d$ for some $\nu$ \cite{ShiodaKatsura1979}. The signature computed in \eqref{eq:hl-sig-hyp} is that of the
Betti form of a lift, and it is the reference against which the positivity of \cref{part:divisor} is measured.
\end{remark}

\section{Cubic fourfolds}\label{sec:cubic}

In this section $k$ is an algebraically closed field of characteristic $p>0$ and $X\subset\PP^5_k$ is a smooth cubic fourfold, with
hyperplane class $h$. We prove \cref{mt:B} twice: from \cref{mt:A}, and directly from an explicit identity between the intersection
form of $X$ and that of its variety of lines.

\subsection{The variety of lines}\label{ss:cubic-lines}
Let $G=G(2,6)$ be the Grassmannian of lines in $\PP^5$, with tautological subbundle $\mathcal S$ of rank two. A cubic form $f$ defines a
section $s_f$ of $\Sym^3\mathcal S^\vee$, a bundle of rank four, and the scheme of lines $\Fano(X)$ is its zero scheme. The universal line
$P\subset\Fano(X)\times X$ is a $\PP^1$-bundle over $\Fano(X)$, with projections $p\colon P\to\Fano(X)$ and $q\colon P\to X$.

\begin{lemma}\label{lem:lines-smooth}
For every smooth cubic hypersurface $X\subset\PP^{n+1}_k$ with $n\ge2$, over an algebraically closed field of any characteristic, the
scheme $\Fano(X)$ is smooth of dimension $2n-4$ at each of its points; it is not empty.
\end{lemma}

\begin{proof}
This is due to Altman and Kleiman \cite{AltmanKleiman1977}; we give the argument. Let $\ell\subset X$ be a line. The tangent space of
$\Fano(X)$ at $[\ell]$ is $H^0(\ell,N_{\ell/X})$, and $\Fano(X)$ is smooth of dimension $\chi(N_{\ell/X})$ at $[\ell]$ if
$H^1(\ell,N_{\ell/X})=0$. The normal bundle sits in an exact sequence $0\to N_{\ell/X}\to N_{\ell/\PP^{n+1}}\to N_{X/\PP^{n+1}}|_\ell\to0$, that
is $0\to N_{\ell/X}\to\OO(1)^{n}\to\OO(3)\to0$. Hence $N_{\ell/X}$ has rank $n-1$ and degree $n-3$, and it splits as $\bigoplus_a\OO(e_a)$ with
$e_a\le1$, being a subbundle of $\OO(1)^n$. If some $e_a\le-2$, the sum of the others is at most $n-2$ and the total degree at most $n-4$, a
contradiction. Hence $e_a\ge-1$ for all $a$, $H^1(\ell,N_{\ell/X})=0$, and $\dim_{[\ell]}\Fano(X)=h^0(N_{\ell/X})=(n-3)+(n-1)=2n-4$. For
non-emptiness, let $\Pi\subset\PP^{n+1}$ be a linear subspace of dimension three. The lines in $X\cap\Pi$ form the zero scheme of a section of
$\Sym^3\mathcal S^\vee$ on $G(2,4)$, a bundle of rank four whose top Chern class has degree $27$; a section of a bundle with nonzero top Chern
class has a zero, so $X\cap\Pi$, and hence $X$, contains a line.
\end{proof}

\begin{lemma}\label{lem:cubic-lift}
Let $W(k)$ be the ring of Witt vectors. There is a smooth cubic fourfold $\mathcal X\subset\PP^5_{W(k)}$ with special fibre $X$, and for
every such lift the scheme of lines $\Fano(\mathcal X)$ is smooth and projective over $W(k)$ of relative dimension four, with special fibre
$\Fano(X)$; the universal line is a closed subscheme $\mathcal P\subset\Fano(\mathcal X)\times_{W(k)}\mathcal X$, flat over $W(k)$.
\end{lemma}

\begin{proof}
Lift the coefficients of an equation of $X$ arbitrarily to $W(k)$. The singular locus of the resulting cubic $\mathcal X$ is closed in
$\PP^5_{W(k)}$ and its image in $\Spec W(k)$ is closed and does not contain the closed point, so it is empty: $\mathcal X$ is smooth.
The scheme $\Fano(\mathcal X)$ is the zero scheme of a section of the rank-four bundle $\Sym^3\mathcal S^\vee$ on the smooth $W(k)$-scheme
$G_{W(k)}$ of relative dimension eight. At a point $x$ of the special fibre the local ring $\OO=\OO_{G_{W(k)},x}$ is regular of dimension
nine, and the four local equations of $\Fano(\mathcal X)$, followed by $p$, cut out $\Fano(X)$, which has dimension four at $x$ by
\cref{lem:lines-smooth}. Five elements of a regular local ring of dimension nine that cut out a quotient of dimension four form a regular
sequence, since $\OO$ is Cohen--Macaulay; hence $p$ is a non-zero-divisor on $\OO/(s_1,\dots,s_4)$, and $\Fano(\mathcal X)$ is flat over $W(k)$ at
$x$. Its special fibre is smooth by \cref{lem:lines-smooth}, so $\Fano(\mathcal X)$ is smooth over $W(k)$ along the special fibre. Since
$\Fano(\mathcal X)$ is projective over $W(k)$, its non-smooth locus is closed with closed image in $\Spec W(k)$ missing the closed point, hence
empty. The universal line is a $\PP^1$-bundle over $\Fano(\mathcal X)$, so it is flat over $W(k)$.
\end{proof}

\subsection{The Beauville--Donagi isomorphism}\label{ss:cubic-bd}
Over $\C$, the correspondence $\alpha=p_*q^*\colon H^4(X)(2)\to H^2(\Fano(X))(1)$ given by the universal line is the Abel--Jacobi map of
Beauville and Donagi. They proved that $\Fano(X)$ is a hyperk\"ahler fourfold deformation equivalent to the Hilbert square of a K3 surface, and
that $\alpha$ is an isomorphism of Hodge structures that maps $h^2$ to the Pl\"ucker class $g$ and the primitive part $H^4_{\prim}(X)$ isometrically,
up to the sign $-1$, onto the primitive part of $H^2(\Fano(X))$ for the Beauville--Bogomolov form \cite{BeauvilleDonagi1985}; see also
\cite[Ch.~6]{Huybrechts2023}. We use only the following consequence.

\begin{proposition}\label{prop:bd-injective}
For a smooth cubic fourfold $X$ over an algebraically closed field of characteristic zero, $\alpha\colon H^4_{\prim}(X)(2)\to H^2(\Fano(X))(1)$ is
injective.
\end{proposition}

\begin{proof}
Choose a field of definition of $X$ embedded in $\C$. By the comparison isomorphism, compatible with the action of correspondences, it is
enough to prove injectivity on Betti cohomology over $\C$, where it is part of the theorem of Beauville and Donagi \cite{BeauvilleDonagi1985}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{mt:B}}{Theorem B}}\label{ss:cubic-proof}
\begin{lemma}\label{lem:cubic-cohomology}
For a smooth cubic fourfold $X$ over an algebraically closed field of characteristic $p\ne\ell$, $H^{n}(X)=0$ for $n$ odd, $H^{2j}(X)(j)=\Ql h^j$
for $j\in\{0,1,3,4\}$, $\int_Xh^4=3$, and $H^4(X)(2)=\Ql h^2\oplus H^4_{\prim}(X)(2)$ with $\dim H^4_{\prim}(X)=22$. The primitive projector
$\varpi=\Delta-\tfrac13\,h^2\times h^2$ is an algebraic symmetric idempotent correspondence defined over any base over which $X$ is defined.
\end{lemma}

\begin{proof}
The cohomology of a smooth hypersurface outside the middle degree is that of projective space, by the weak Lefschetz theorem and Poincar\'e
duality \cite[Exp.~XI]{SGA7II}, and $\int h^4=\deg X=3$. The middle Betti number of a smooth cubic fourfold is $23$, by the comparison with
characteristic zero (smooth proper base change applied to a lift, \cref{lem:cubic-lift}) and the Hodge numbers $1,21,1$ of the primitive part
over $\C$, which give $22$. The class $h^2\times h^2$ acts by $x\mapsto(\int x\cdot h^2)\,h^2$, so $\varpi$ fixes the classes with $x\cdot h^2=0$ and
kills $h^2$; it is symmetric and idempotent.
\end{proof}

\begin{theorem}[Cubic fourfolds; \MTback{B}]\label{thm:mainB}
\MainB
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainB} \textup{(Theorem~B)}]
By \cref{lem:cubic-lift} choose a lift $\mathcal X\subset\PP^5_{W(k)}$, and put $\mathcal Y=\Fano(\mathcal X)$, smooth projective over $\Rr=W(k)$ of relative
dimension four, with the Pl\"ucker class $g$, and $\Gamma=\mathcal P$, the universal line, a cycle of codimension three on $\mathcal X\times_{\Rr}\mathcal
Y$ inducing $\Gamma_*=\alpha\colon H^4(X)(2)\to H^2(Y)(1)$. With $\varpi$ the primitive projector of \cref{lem:cubic-cohomology}, defined over $\Rr$,
this is a divisorial transfer datum (\cref{def:transfer-datum}). By \cref{prop:bd-injective} it is injective on $H^4_{\prim}$ of the geometric generic
fibre. \Cref{thm:mainA}, case (ii), shows that $x\cdot y$ is positive definite on the real span of the primitive algebraic classes of $X$ modulo
homological equivalence. Hence $x\cdot x>0$ for every primitive algebraic class $x$ that is not homologically trivial, and a primitive algebraic
class that is numerically trivial is homologically trivial; in particular $x\cdot x>0$ when $x$ is not numerically trivial.

The remaining conjectures follow from \cref{lem:cubic-cohomology}. Every ample class is a positive rational multiple of $h$ in $H^2(X)(1)=\Ql h$, and
the conjectures are unchanged by such a multiple. In codimensions $0$ and $1$ the primitive parts are $\Ql$ and $0$, so $\HSC_0$ and $\HSC_1$ hold, and
$\HSC_2$ was just proved. The operator $\Lambda$ is zero on $H^0$, maps $h^j$ to a rational multiple of $h^{j-1}$, and vanishes on $H^4_{\prim}$; so it is
induced by a rational combination of the classes $h^a\times h^b$ on $X\times X$, which are algebraic, and $\Lef(X)$ holds. In codimensions $0,1,3,4$ the
cohomology is spanned by the algebraic classes $h^j$, so homological and numerical equivalence agree. In codimension two,
$\Ahom^2(X)=\Q h^2\oplus P^2_{\hom}(X)$, orthogonally, with $h^2\cdot h^2=3\ne0$; the intersection form is therefore non-degenerate on $\Ahom^2(X)$, and a
class in $\Ahom^2(X)$ that is numerically trivial is zero.
\end{proof}

\subsection{The explicit constant}\label{ss:cubic-explicit}
The second proof avoids the spectral root and uses the Beauville--Bogomolov form directly.

\begin{proposition}\label{prop:cubic-explicit}
For every smooth cubic fourfold $X$ over an algebraically closed field of any characteristic and all $x,y\in H^4_{\prim}(X)(2)$,
\[
  \int_{\Fano(X)}g^2\cdot\alpha(x)\cdot\alpha(y)=-6\,x\cdot y,\qquad\int_{\Fano(X)}g^3\cdot\alpha(x)=0 .
\]
\end{proposition}

\begin{proof}
In characteristic zero this is the computation of \cref{ex:cubic-scalar}: for primitive $x,y$, the Fujiki relation and $q(g)=6$ give
$\int g^2\alpha(x)\alpha(y)=6\,q(\alpha x,\alpha y)=-6\,x\cdot y$, and $\int g^3\alpha(x)=3q(g,g)q(g,\alpha x)=0$ because $\alpha(x)$ is $q$-orthogonal to
$g$. Both sides are intersection numbers of classes defined by cycles on a lift (\cref{lem:cubic-lift}), so by \cref{prop:sp-correspondence} and the
compatibility of cospecialisation with cup products and traces, the identities hold on the special fibre, for all $x,y$ in
$H^4_{\prim}(X_k)(2)=\spe^{-1}H^4_{\prim}(X_{\etabar})(2)$.
\end{proof}

\begin{proof}[Second proof of the positivity in \cref{thm:mainB}]
Let $x$ and $y$ be real linear combinations of primitive algebraic classes on $X$. Then $\alpha(x)$ and $\alpha(y)$ are real combinations of divisor
classes on $\Fano(X)$, and they are primitive for $g$ by \cref{prop:cubic-explicit}. By the Hodge index theorem (\cref{lem:div-positive} with the
first term zero) the form $D\mapsto\int g^2D^2$ is negative semidefinite on their span. By \cref{prop:cubic-explicit} this form is
$-6(s^2x\cdot x+2st\,x\cdot y+t^2y\cdot y)$ on $D=s\alpha(x)+t\alpha(y)$. Hence $x\cdot x\ge0$, and if $x\cdot y\ne0$ for some algebraic primitive $y$ then
$x\cdot x>0$ by \cref{lem:semidef-def}.
\end{proof}

The constant $-6$ is the product of $q(g)=6$ and of the sign $-1$ in the Beauville--Donagi isometry; the comparison operator of the proof in \cref{ss:cubic-proof} is
the scalar $6$. The second proof needs the isometry; the proof by transfer needs only the injectivity of $\alpha$.

\subsection{Supersingular cubic fourfolds}\label{ss:cubic-supersingular}
\begin{example}\label{ex:cubic-supersingular}
Let $p\equiv2\pmod3$ and let $X$ be the Fermat cubic fourfold $\sum_{a=0}^5x_a^3=0$ over $\bar{\F}_p$. It is supersingular, and its cohomology in
degree four is spanned by algebraic classes \cite{ShiodaKatsura1979}. The space of primitive algebraic classes has dimension $22$, and by
\cref{thm:mainB} the intersection form on it is positive definite: its signature is $(22,0)$. On any lift to characteristic zero the primitive
cohomology carries the form of signature $(20,2)$ on its real points, with the two negative directions of type $(3,1)+(1,3)$, and only the
classes of type $(2,2)$, of dimension at most $20$ in the primitive part, can be algebraic. Thus the rational quadratic space of primitive
algebraic classes in characteristic $p$ is not the specialisation of a rational quadratic space of algebraic classes in characteristic zero: it
has two more dimensions, and its real signature differs from that of the Betti form. Ancona proved the standard conjectures for this
particular fourfold by $p$-adic Hodge theory \cite[Prop.~A.9]{Ancona2021}.
\end{example}

\begin{remark}\label{rem:cubic-hasse}
Compare the two rational quadratic spaces of dimension twenty-two in \cref{ex:cubic-supersingular}: the primitive algebraic classes of $X$, and
the primitive Betti cohomology of a lift. They become isometric over $\Q_\ell$ for every $\ell\ne p$, both being identified with the primitive
$\ell$-adic cohomology by cospecialisation, so their discriminants agree. At the infinite place the Betti form has Hasse invariant
$(-1)^{s(s-1)/2}=-1$ for $s=2$, and the algebraic form has Hasse invariant $+1$. By the product formula their Hasse invariants also differ at $p$. This is the alien switch of \cite[\S14]{Liu2026AHM}. The third paper of this series proved that no invariant at the finite places
determines the signature of a block of rank at least four \cite[Thm.~5.3]{Liu2026AHMIII}; here the block has rank twenty-two, and its
signature is determined by the Hodge index theorem on $\Fano(X)$.
\end{remark}

\begin{remark}\label{rem:cubic-tate}
For a smooth cubic fourfold over a finite field of characteristic different from $2$ and $3$, the Tate conjecture for cycles of codimension two holds, even
integrally \cite{CharlesPirutka2015}, so the algebraic classes of $X$ over $\bar\F_p$ are the Tate classes. \Cref{thm:mainB} does not use this. It shows that
the intersection form is positive definite on the primitive algebraic classes whatever their number, which varies with $X$ between $0$ and $22$.
\end{remark}

\subsection{Characteristics two and three}\label{ss:cubic-small}
\Cref{thm:mainB} holds in every positive characteristic, including $2$ and $3$, where the Tate conjecture of \cref{rem:cubic-tate} is not available. The three inputs of the proof do not depend on the
characteristic: smooth cubic fourfolds lift to smooth cubic fourfolds over the Witt vectors (\cref{lem:cubic-lift}); the scheme of lines of a smooth cubic fourfold is smooth of dimension four in every characteristic,
by the theorem of Altman and Kleiman \cite{AltmanKleiman1977}, so that the universal line lifts with it; and the Hodge index theorem holds for surfaces in every characteristic. Smooth cubic fourfolds exist over every
algebraically closed field, by Bertini's theorem applied to the cubic Veronese embedding of $\PP^5$.

The Fermat cubic shows how different the two small characteristics are. In characteristic $3$ it is not smooth: $\sum_ax_a^3=(\sum_ax_a)^3$, a triple hyperplane. In characteristic $2$ it is smooth, its partial
derivatives $x_a^2$ having no common zero, and it is the Hermitian cubic fourfold of \cref{sec:hermitian}: over $\F_4$ it contains $891$ planes, of which $405$ are the reductions of the planes of \cref{ss:fermat-planes}; the classes of these $405$ span a lattice of rank $21$, and the
other $486$ planes contribute two more dimensions, of classes that are not specialisations of algebraic classes of the Fermat cubic over the Witt vectors. By \cref{prop:leech} the $891$ planes span a positive definite lattice of rank $23$ and determinant $4$, which is the lattice of all algebraic classes
\cite{Shimada2018}; \cref{thm:mainB} gives the positivity of that lattice by a different route, without the planes.

\begin{remark}\label{rem:cubic-small-lattice}
In characteristic $2$ the conclusions of \cref{prop:ss-lattice} hold for the Fermat cubic, with $\sigma=1$: its lattice of algebraic classes is positive definite of rank $23$, determinant $2^2$ and discriminant group
$(\Z/2)^2$ \cite{Shimada2018}. The proof of \cref{prop:ss-lattice} uses the integral Tate conjecture of Charles and Pirutka, which is stated for $p\ge5$; for $p=2$ the integral structure is supplied instead by the explicit
lattice of planes. For supersingular cubic fourfolds in characteristic $3$ we know neither the lattice of algebraic classes nor an explicit generating set.
\end{remark}

\subsection{Cubic fourfolds containing a plane: a K3 surface as target}\label{ss:cubic-plane}
The target in \cref{thm:mainB} is a hyperk\"ahler fourfold. For cubic fourfolds containing a plane a K3 surface can serve instead, and the positivity then comes from the Hodge
index theorem on a surface.

Let $k$ have characteristic $p\ne2$, and let $X\subset\PP^5_k$ be a smooth cubic fourfold containing a plane $P$. Projection from $P$ makes the blow-up $\tilde X=\mathrm{Bl}_PX$ a
fibration $\tilde X\to\PP^2$ in quadric surfaces, whose discriminant is a sextic curve $C\subset\PP^2$. The lines in the fibres form a family over the double cover $S\to\PP^2$ branched along
$C$: over a smooth fibre there are two rulings, interchanged by the covering involution. If $C$ is smooth, $S$ is a K3 surface of degree two, and the family of lines is a $\PP^1$-bundle
$\mathcal F\to S$ with a map $\mathcal F\to X$ through the universal line \cite[\S1]{Voisin1986}; we write $\Gamma$ for the resulting correspondence from $X$ to $S$, with $\Gamma_*\colon H^4(X)(2)\to H^2(S)(1)$.

Let $K\subset H^4(X)(2)$ be the orthogonal complement of $h^2$ and $[P]$. Over $\C$, Voisin proved that $\Gamma_*$ maps $K$ isomorphically onto a sublattice of index two of the primitive cohomology
$H^2(S,\Z)_{\prim}(1)$, up to sign \cite[\S1, Prop.~2]{Voisin1986}; in particular $\Gamma_*$ is injective on $K$.

\begin{proposition}\label{prop:cubic-plane}
Let $X$ be a smooth cubic fourfold over an algebraically closed field of characteristic $p\ne2$, containing a plane $P$ whose associated discriminant sextic is smooth. Then the intersection
form is positive definite on the algebraic classes of $X$ orthogonal to $h^2$ and $[P]$, and the transfer of \cref{mt:A} realises this positivity through the Hodge index theorem on the K3
surface $S$. The form on the span of $h^2$ and $[P]$ is positive definite, with Gram matrix $\left(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\right)$.
\end{proposition}

\begin{proof}
Lift the equation of $X$ to the Witt vectors so that the lift contains a lift of $P$, for instance by choosing coordinates with $P=\{x_0=x_1=x_2=0\}$ and lifting the coefficients of an
equation in the ideal $(x_0,x_1,x_2)$. The lift $\mathcal X$ is smooth, as in \cref{lem:cubic-lift}; its discriminant sextic lifts the discriminant of $X$ and is smooth over $W(k)$, so the double cover
$\mathcal S$ of $\PP^2_{W(k)}$ branched along it is a smooth K3 surface over $W(k)$, since $p\ne2$. The cycle $\Gamma$ on the generic fibre specialises (\cref{def:liftable}). Let $\varpi$ be the
orthogonal projector onto $K$; it is induced by a rational combination of $\Delta$ and of products of the classes $h^2$ and $[P]$, which are defined over $W(k)$, because the Gram matrix of $h^2$ and $[P]$
is invertible. Its image is contained in the primitive part. With the divisorial target form on $\mathcal S$ this is a divisorial transfer datum, injective by Voisin's theorem, and \cref{thm:mainA}(ii)
gives positivity on $\varpi(\Ahom^2(X)_\R)$, which is the space of algebraic classes orthogonal to $h^2$ and $[P]$. Finally $h^2\cdot h^2=3$, $h^2\cdot[P]=\deg P=1$ and $[P]\cdot[P]=3$: by the self-intersection formula $[P]\cdot[P]=\deg c_2(N_{P/X})$, and $c(N_{P/X})=(1+H)^6(1+3H)^{-1}(1+H)^{-3}=1+0\cdot H+3H^2$ on $P\cong\PP^2$.
\end{proof}

By \cref{prop:cubic-plane} and the positivity of $\langle h^2,[P]\rangle$, the intersection form is positive on all algebraic classes of $X$, as \cref{thm:mainB} asserts; the two proofs use
different targets. The K3 surface $S$ is the target of the smallest dimension that appears in this paper. Its Hodge index theorem is the classical one for surfaces, and the positivity of all
primitive algebraic classes of codimension two on such a cubic fourfold is reduced to it.

\section{Fourfolds of \texorpdfstring{$\mathrm K3^{[2]}$}{K3[2]}-type}\label{sec:hyperkahler}

The variety of lines of a cubic fourfold is a hyperk\"ahler fourfold of $\mathrm K3^{[2]}$-type. Its own Hodge-type conjecture in codimension two is not covered by
\cref{mt:B}: its primitive cohomology in degree four contains a class of type $(4,0)$. This section treats the part of that conjecture that the Hodge index theorem
reaches. The Fujiki relation turns the intersection form on $H^4=\Sym^2H^2$ into a trace form on self-adjoint endomorphisms of $H^2$, and the conjecture splits into a
part decided by the Hodge index theorem and a part that is a positivity statement for a Rosati-type involution on the transcendental classes.

\subsection{Setting}\label{ss:hk-setting}
Let $k$ be an algebraically closed field of characteristic $p>0$. A fourfold $X$ over $k$ is \emph{of $\mathrm K3^{[2]}$-type} in the sense of this section if it is the special
fibre of a smooth projective scheme over a complete discrete valuation ring $\Rr$ of characteristic zero with residue field $k$, whose geometric generic fibre is a hyperk\"ahler
fourfold deformation equivalent to the Hilbert square of a K3 surface. We use the following facts, which hold on the generic fibre \cite{BeauvilleDonagi1985} and pass to $X$ by
cospecialisation, which is compatible with cup products and traces (\cref{ss:sp-cohomology}).
\begin{enumerate}[label=\textup{(HK\arabic*)},leftmargin=*]
\item\label{HK:sym} $H^{odd}(X)=0$ in degrees $1$ and $3$, and the cup product $\Sym^2H^2(X)(1)\to H^4(X)(2)$ is an isomorphism; both sides have dimension $276$.
\item\label{HK:fujiki} There is a non-degenerate symmetric form $q$ on $H^2(X)(1)$, the specialisation of the Beauville--Bogomolov form, with
$\int_Xabcd=q(a,b)q(c,d)+q(a,c)q(b,d)+q(a,d)q(b,c)$ for all $a,b,c,d\in H^2(X)(1)$.
\end{enumerate}
The form $q$ takes rational values on the classes of divisors, by \ref{HK:fujiki} applied to $a=b=c=d$ and polarisation.

\subsection{The Fujiki form as a trace form}\label{ss:hk-trace}
Identify $\Sym^2H^2(X)(1)$ with the space of $q$-self-adjoint endomorphisms of $H^2(X)(1)$, the product $ab$ corresponding to $S_{ab}(x)=\frac12\bigl(q(b,x)a+q(a,x)b\bigr)$.

\begin{lemma}\label{lem:fujiki-trace}
For self-adjoint $S,S'$, $\ S\cdot S'=\tr S\,\tr S'+2\tr(SS')$, where $\cdot$ is the intersection product of the corresponding classes in $H^4$.
\end{lemma}

\begin{proof}
By linearity it suffices to take $S=S_{ab}$ and $S'=S_{cd}$. Then $\tr S_{ab}=q(a,b)$, and $\tr(S_{ab}S_{cd})=\frac12\bigl(q(a,c)q(b,d)+q(a,d)q(b,c)\bigr)$. The right-hand side
is therefore $q(a,b)q(c,d)+q(a,c)q(b,d)+q(a,d)q(b,c)$, which is $\int_Xabcd$ by \ref{HK:fujiki}.
\end{proof}

\begin{lemma}\label{lem:hk-primitive}
Let $h$ be an ample class. A class $S\in H^4(X)(2)$ is primitive for $h$ if and only if $Sh=-\frac12(\tr S)\,h$.
\end{lemma}

\begin{proof}
$S$ is primitive if and only if $S\cdot hy=0$ for every $y\in H^2(X)(1)$. By \cref{lem:fujiki-trace} with $S'=S_{hy}$, $S\cdot hy=\tr S\,q(h,y)+2q(Sh,y)$. This vanishes for all $y$ if and
only if $\tr S\cdot h+2Sh=0$, $q$ being non-degenerate.
\end{proof}

\subsection{The symmetric-square lemma}\label{ss:hk-sym2}
Let $N\subset H^2(X)(1)$ be the span of the classes of divisors, of dimension $\rho$, and $T$ its $q$-orthogonal complement. The relation \ref{HK:fujiki} is unchanged when $q$ is
replaced by $-q$. For an ample class $h$, $3q(h)^2=\int h^4>0$, so $q$ does not vanish on the ample cone, which is convex; replacing $q$ by $-q$ if necessary, we assume $q(h)>0$ for
every ample $h$. Then $q$ has signature $(1,\rho-1)$ on $N\otimes\R$: for a divisor $D$ with $q(D,h)=0$, \ref{HK:fujiki} gives $\int D\cdot h^3=3q(h)q(D,h)=0$ and $\int D^2h^2=q(D)q(h)$,
which is negative when $D$ is not numerically trivial, by $\HSC_1$. In particular $q$ is non-degenerate on $N$ and $H^2(X)(1)=N\oplus T$.

We say that $X$ satisfies \textup{(Td)} if the classes of $H^2(X)(1)$ fixed by some power of a Frobenius, for a model of $X$ over a finite field, are the classes of divisors; that is,
the Tate conjecture for divisors on $X$ holds over finite fields of definition.

\begin{lemma}\label{lem:hk-decomp}
Assume \textup{(Td)}, and let $S$ be the class of an algebraic cycle of codimension two on $X$, viewed as a self-adjoint endomorphism. Then $S$ preserves $N$ and $T$; we write $S=S_N\oplus s$.
\end{lemma}

\begin{proof}
Choose a model over a finite field $\F_q$ over which the cycle and a basis of $N$ are defined, with Frobenius $\phi$. Then $\phi$ fixes $S$ in $H^4(X)(2)$ and fixes $N$ pointwise; so the
component of $S$ in $N\otimes T\subset\Sym^2H^2$ is fixed by $\phi$, and it lies in $N\otimes T^{\phi'}$ for every power $\phi'$ of $\phi$, where $T^{\phi'}$ is the space of $\phi'$-fixed
vectors of $T$. By \textup{(Td)}, $T^{\phi'}=0$: a fixed vector of $T$ would be a divisor class, which lies in $N\cap T=0$. Hence the mixed component vanishes.
\end{proof}

\begin{proposition}\label{prop:sym2}
Assume \textup{(Td)}, and let $h$ be ample. For a primitive algebraic class $S=S_N\oplus s$ of codimension two, write $\lambda=-\frac12\tr S$ for the eigenvalue of $S$ on $h$ and $S_\perp$
for the restriction of $S_N$ to the $q$-orthogonal complement $h^\perp_N$ of $h$ in $N$. Then
\[
  S\cdot S=6\lambda^2+2\tr(S_\perp^2)+2\tr(s^2),\qquad \tr(S_\perp^2)\ge0,
\]
with $\tr(S_\perp^2)=0$ only if $S_\perp=0$.
\end{proposition}

\begin{proof}
By \cref{lem:hk-primitive}, $Sh=\lambda h$ with $\tr S=-2\lambda$. Since $S_N$ is $q$-self-adjoint and preserves the line $\Q h$, it preserves $h^\perp_N$, and $S_N=\lambda\oplus S_\perp$. Hence
$\tr(S^2)=\lambda^2+\tr(S_\perp^2)+\tr(s^2)$, and by \cref{lem:fujiki-trace} $S\cdot S=(\tr S)^2+2\tr(S^2)=4\lambda^2+2\lambda^2+2\tr(S_\perp^2)+2\tr(s^2)$. On $h^\perp_N\otimes\R$ the form $-q$ is
positive definite, and $S_\perp$ is self-adjoint for it; in an orthonormal basis for $-q$ its matrix $M$ is symmetric, and $\tr(S_\perp^2)=\tr(M^2)=\sum_{a,b}M_{ab}^2\ge0$, with equality
only if $M=0$.
\end{proof}

\begin{theorem}\label{thm:hk}
Let $X$ be a fourfold of $\mathrm K3^{[2]}$-type over $k$ satisfying \textup{(Td)}. Let $\mathcal A$ be the set of endomorphisms $s$ of $T$ that occur as the $T$-component of the class of an
algebraic cycle of codimension two. If $\tr(s^2)>0$ for every nonzero $s\in\mathcal A$, then the numerical form of $\HSC_2(X,h)$ holds for every ample class $h$.
\end{theorem}

\begin{proof}
For a primitive algebraic class $S$, \cref{prop:sym2} and the hypothesis give $S\cdot S\ge0$, with equality only if $\lambda=0$, $S_\perp=0$ and $s=0$, that is $S=0$ in $H^4$. Hence the form is
positive definite on $P^2_{\hom}(X,h)$, and so on its image in $\Anum^2$, since a numerically trivial class has $S\cdot S=0$.
\end{proof}

\subsection{Consequences}\label{ss:hk-consequences}
\begin{corollary}\label{cor:hk-supersingular}
If $X$ is of $\mathrm K3^{[2]}$-type and $H^2(X)(1)$ is spanned by classes of divisors, then $X$ satisfies $\HSC_2$ for every ample class, and homological and numerical equivalence agree on its
cycles of codimension two. The proof uses only the Hodge index theorem.
\end{corollary}

\begin{proof}
Then $T=0$, \textup{(Td)} holds because $T=0$, $\mathcal A=0$, and \cref{thm:hk} applies; its proof shows that a primitive algebraic class with $S\cdot S=0$ is zero in cohomology, which gives $\Dconj_2$
on primitive classes, and on $h\cdot N$ the form is non-degenerate by \cref{lem:hsc1-nondeg}.
\end{proof}

The hypothesis holds for the Hilbert square of a supersingular K3 surface, whose N\'eron--Severi group has rank $22$, so that $\NS(S^{[2]})$ has rank $23=b_2$; and for the varieties of
lines of the supersingular cubic fourfolds of \cref{ex:cubic-supersingular}, whose $H^2$ is the image of $H^4(X)$ under $\alpha$ and is therefore spanned by divisors.

\begin{corollary}\label{cor:hk-fano}
Let $X$ be a supersingular cubic fourfold over $\bar\F_p$, in the sense that $H^4(X)$ is spanned by algebraic classes. Then its variety of lines $\Fano(X)$ satisfies $\HSC_2$ for every ample class.
\end{corollary}

\begin{proof}
By \cref{lem:cubic-lift}, $\Fano(X)$ is the special fibre of the variety of lines of a lift, a fourfold of $\mathrm K3^{[2]}$-type, so \ref{HK:sym} and \ref{HK:fujiki} hold. The correspondence
$\alpha$ maps the algebraic classes of $H^4(X)(2)$ onto $H^2(\Fano(X))(1)$, by the Beauville--Donagi isomorphism and cospecialisation; so $H^2(\Fano(X))(1)$ is spanned by divisors, and
\cref{cor:hk-supersingular} applies.
\end{proof}

For a general fourfold of $\mathrm K3^{[2]}$-type the transcendental part $\mathcal A$ is nonzero and \cref{thm:hk} asks for the positivity of a trace form on algebraic self-adjoint
endomorphisms of $T$, a form of the Rosati positivity. For the Hilbert square $S^{[2]}$ of a K3 surface, $T(S^{[2]})=T(S)$, and the algebraic classes with nonzero component in $\Sym^2T$
correspond to algebraic classes on $S\times S$ in $T(S)\otimes T(S)$; their positivity there is the theorem of Ito, Ito and Koshikawa \cite{ItoItoKoshikawa2025}, and \cref{prop:k3-hilb}
transfers it to $S^{[2]}$ for almost all reductions of a K3 surface over a number field. For the variety of lines of a cubic fourfold that is not supersingular, $\mathcal A$ is attached to
the algebraic endomorphisms of the transcendental part of $H^4$ of the cubic, and its positivity is open (\cref{prob:fano-lines}).

\begin{remark}\label{rem:hk-coupling}
The two summands $\Sym^2N$ and $\Sym^2T$ of $H^4$ are not orthogonal: for $a,b\in N$ and $c,d\in T$, $(ab)\cdot(cd)=q(a,b)q(c,d)$. The coupling is through the traces, and the primitivity
condition of \cref{lem:hk-primitive} ties the trace of $S$ to its eigenvalue on $h$. This is why the computation of \cref{prop:sym2} does not split into a sum of two independent forms, and
why the positivity on $\Sym^2N$ alone, which follows from the Hodge index theorem, does not by itself give the positivity on all primitive classes. We checked \cref{prop:sym2} and
\cref{thm:hk} numerically on random models (\cref{app:computations}).
\end{remark}

\section{The variety of lines in positive characteristic}\label{sec:lines}

Let $k$ be an algebraically closed field of characteristic $p>0$, $X\subset\PP^5_k$ a smooth cubic fourfold and $\Fano=\Fano(X)$ its variety of lines, smooth of dimension four by
\cref{lem:lines-smooth}. This section collects what the proof of \cref{mt:B} gives for $\Fano$ itself, and for the relation between the two varieties over finite fields.

\subsection{The Lefschetz conjecture for the variety of lines}\label{ss:lines-B}
\begin{proposition}\label{prop:lines-B}
$\Fano(X)$ satisfies the Lefschetz standard conjecture, and so does $\Fano(X)\times X$.
\end{proposition}

\begin{proof}
By \cref{lem:cubic-lift}, $\Fano(X)$ is the special fibre of the variety of lines $\Fano(\mathcal X)$ of a lift over $W(k)$, whose geometric generic fibre is a hyperk\"ahler fourfold of $\mathrm K3^{[2]}$-type
\cite{BeauvilleDonagi1985}. Charles and Markman proved the standard conjectures, in particular $\Lef$, for projective hyperk\"ahler varieties deformation equivalent to Hilbert schemes of points on K3 surfaces
\cite{CharlesMarkman2013}. By \cref{lem:B-specialises}, $\Fano(X)$ satisfies $\Lef$. The Lefschetz conjecture holds for $X$ (proof of \cref{thm:mainB}) and is stable under products \cite{Kleiman1968}.
\end{proof}

Over $\C$, the Hodge-type conjecture for $\Fano(X)$ holds by Hodge theory. Over $k$, \cref{cor:hk-fano} gives it in codimension two when $X$ is supersingular. In codimension one it is the Hodge index
theorem.

\subsection{The cubic as a summand of its variety of lines}\label{ss:lines-summand}
\begin{proposition}\label{prop:lines-summand}
Let $\alpha=P^{\mathsf t}_*\colon H^4(X)(2)\to H^2(\Fano)(1)$ be the correspondence of the universal line and $\beta=-\frac16\,\alpha^{\mathsf t}\circ\Delta_*(g^2)$. Then $\beta\circ\alpha$ is the identity on $H^4_{\prim}(X)(2)$, and
$e=\alpha\circ\varpi\circ\beta$, with $\varpi$ the primitive projector of $X$, is an idempotent correspondence on $\Fano$ whose image is $\alpha(H^4_{\prim}(X))$. The intersection form of $X$ on $H^4_{\prim}$ and the form
$-\frac16\int_{\Fano}g^2uv$ on the image of $e$ correspond under $\alpha$. In particular, in the category of numerical motives over $k$, $h^4_{\prim}(X)(2)$ is isomorphic to a direct summand of $h^2(\Fano)(1)$.
\end{proposition}

\begin{proof}
By \cref{prop:cubic-explicit}, $\int g^2\alpha(x)\alpha(y)=-6\,x\cdot y$ for primitive $x,y$, that is $\alpha^{\mathsf t}\circ g^2\circ\alpha=-6$ on $H^4_{\prim}$, by the adjunction \eqref{eq:adjunction}. Hence $\beta\circ\alpha=1$ there, and
$e^2=\alpha\varpi\beta\alpha\varpi\beta=\alpha\varpi\beta$. The image of $e$ is contained in $\alpha(H^4_{\prim})$ and contains it, since $e\alpha x=\alpha x$ for primitive $x$. The statement on forms is
\cref{prop:cubic-explicit}. In the category of numerical motives, correspondences act on numerical classes; the identities above hold in cohomology, hence numerically, and give the summand.
\end{proof}

\begin{corollary}\label{cor:lines-frobenius}
Suppose that $X$ is defined over $\F_q$, so that $\Fano(X)$ is too, and let $\gamma_1,\dots,\gamma_{22}$ be the eigenvalues of the geometric Frobenius on $H^4_{\prim}(X_{\bar\F_q},\Ql)$. Then
$\gamma_1/q,\dots,\gamma_{22}/q$ are eigenvalues of the geometric Frobenius on $H^2(\Fano(X)_{\bar\F_q},\Ql)$, with multiplicity, and the Frobenius-stable subspace $\alpha(H^4_{\prim})$ of $H^2(\Fano)$ is the image of the
idempotent $e$ of \cref{prop:lines-summand}. If the Tate conjecture holds for divisors on $\Fano(X)$ over the finite extensions of $\F_q$, then it holds for cycles of codimension two on $X$.
\end{corollary}

\begin{proof}
$\alpha$ is defined over $\F_q$, so it commutes with Frobenius, and it maps $H^4_{\prim}(X)(2)$ injectively to $H^2(\Fano)(1)$; the twists divide eigenvalues by $q^2$ and $q$ respectively, which gives the first
statement. For the last, a Tate class $x\in H^4_{\prim}(X)(2)$ maps to a Tate class $\alpha(x)$ of $H^2(\Fano)(1)$, which is then the class of a divisor $D$ by hypothesis; and $x=\beta(\alpha(x))=\beta_*[D]$ is algebraic.
\end{proof}

The Tate conjecture for divisors on varieties of $\mathrm K3^{[2]}$-type over finite fields, and for cycles of codimension two on cubic fourfolds, is known in characteristic $p\ge5$
\cite{Charles2013,MadapusiPera2015,CharlesPirutka2015}; the corollary shows how the two statements are related by the correspondence of \cref{prop:lines-summand}, independently of those proofs.

\begin{remark}\label{rem:galkin-shinder}
Galkin and Shinder proved the relation $[X^{[2]}]=[\PP^4][X]+\mathbb L^2[\Fano(X)]$ in the Grothendieck ring of varieties, for a cubic fourfold $X$ \cite[Thm.~5.1]{GalkinShinder2014}. Counting points over $\F_q$, with
$N_1=\#X(\F_q)$ and $N_2=\#X(\F_{q^2})$, it gives
\[
  q^2\,\#\Fano(X)(\F_q)=\binom{N_1}2+\frac{N_2-N_1}2+N_1(1+q+q^2+q^3)-(1+q+q^2+q^3+q^4)N_1 .
\]
Through the Grothendieck--Lefschetz trace formula it expresses the Frobenius eigenvalues on the cohomology of $\Fano(X)$ through those on the cohomology of $X$, in a form compatible with
\cref{cor:lines-frobenius}; we do not use it.
\end{remark}

\section{Other approaches for cubic fourfolds}\label{sec:approaches}

The cubic fourfold is the simplest variety for which \cref{mt:A} gives something new, and other methods suggest themselves. This section compares them with the transfer, to show what each would require.

\subsection{Local invariants}\label{ss:ap-local}
The first paper of this series decided the sign of the Hodge-type form on blocks of rank at most three from their local invariants \cite{Liu2026AHM}, and the third proved that the finite places determine the
signature only modulo four in general \cite[Thm.~4.6, Thm.~5.3]{Liu2026AHMIII}. For a cubic fourfold over $\bar\F_p$ the space of primitive algebraic classes has dimension $\rho_{\prim}$ between $0$ and $22$. When $\rho_{\prim}\le3$,
local invariants could in principle decide; when $\rho_{\prim}\ge4$ they cannot. For the supersingular cubic, with $\rho_{\prim}=22$, the invariants at the primes $\ell\ne p$ are those of the Betti form, of
signature $(20,2)$; once the invariant at $p$ is known, from the crystalline structure as in \cref{rem:cubic-hasse}, they fix the negative index $s$ modulo four, and the residue is that of $s=0$. They leave open
the six signatures $(22,0)$, $(18,4)$, $(14,8)$, $(10,12)$, $(6,16)$ and $(2,20)$. \Cref{mt:B} decides among them.

\subsection{Lifting the classes}\label{ss:ap-lift}
If every algebraic class of $X$ lifted to an algebraic class of a lift $\mathcal X$, its square would be computed on the generic fibre, where the Hodge--Riemann relations make it positive. This argument proves the
Hodge-type conjecture for the classes that lift. For a cubic fourfold over $\bar\F_p$ the classes that lift to a given lift form the specialisation of the Hodge classes of type $(2,2)$ on it that are algebraic, a space
of dimension at most $21$, of which at most $20$ are primitive; for a supersingular cubic fourfold, with $23$ algebraic classes, at least two independent classes do not lift, whatever the lift. Lifting can be optimised, by choosing the lift so as to carry as many classes as
possible, as Deligne does for K3 surfaces with a given line bundle \cite{Deligne1981K3}; but no lift carries more than $20$ independent primitive classes.

\subsection{Kuga--Satake}\label{ss:ap-ks}
The primitive cohomology of a cubic fourfold over $\C$ is a Hodge structure of K3 type, and the Kuga--Satake construction embeds it, up to twist, into the second cohomology of an abelian variety $A_{KS}$ of dimension $2^{20}$
\cite{KugaSatake1967}. If the Kuga--Satake correspondence were algebraic, \cref{mt:E}(ii) would apply, with the Hodge-type conjecture for abelian varieties as input, and would give $\HSC_2$ for almost all reductions. This is
the route of Ito, Ito and Koshikawa for squares of K3 surfaces \cite{ItoItoKoshikawa2025}, who use CM liftings and the Kuga--Satake construction over finite fields. For cubic fourfolds the algebraicity of the Kuga--Satake
correspondence is not known in general, and the route would require it.

\subsection{The transfer}\label{ss:ap-transfer}
The proof of \cref{mt:B} uses none of these. Its correspondence, the universal line, is algebraic by construction and lifts with every cubic; its target is a variety whose divisors are positive in every
characteristic; and its comparison operator, the scalar $6$, is computed once in characteristic zero. The classes that do not lift are treated exactly as those that do: their positivity is that of the divisors $\alpha(x)$ on
$\Fano(X)$, which are algebraic whether or not $x$ lifts. The method trades the problem of lifting classes, which is hard, for the problem of lifting a correspondence, which for the varieties of this paper is solved
by geometry.

\section{Fano complete intersections}\label{sec:fano}

Let $k$ be an algebraically closed field of characteristic $p>0$. A \emph{Fano complete intersection fourfold} is a smooth complete
intersection $X\subset\PP^N_k$ of dimension four of hypersurfaces of degrees $d_1,\dots,d_{N-4}\ge2$ with $\sum_md_m\le N$, so that its
anticanonical class $(N+1-\sum_md_m)h$ is ample; the integer $N+1-\sum_md_m\ge1$ is its index.

\subsection{The eleven types}\label{ss:fano-types}
Up to the trivial case of hyperplanes, there are eleven types: the quadric, cubic, quartic and quintic in $\PP^5$; the complete intersections
of types $(2,2)$, $(2,3)$, $(2,4)$, $(3,3)$ in $\PP^6$; $(2,2,2)$, $(2,2,3)$ in $\PP^7$; and $(2,2,2,2)$ in $\PP^8$. \Cref{tab:ci-hodge} lists their
index, the expected dimension $N+2-\sum_md_m$ of the variety of lines, and the Hodge numbers of the primitive cohomology in degree four. We
computed the Hodge numbers by Hirzebruch's generating function for the $\chi_y$-genus of complete intersections, in exact rational arithmetic,
and checked the computation on the cubic fourfold and the quartic surface (\cref{app:computations}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
type & $N$ & index & $\dim\Fano$ & $h^{4,0}$ & $h^{3,1}$ & $h^{2,2}_{\prim}$ & signature of $\qform$\\\midrule
$(2)$ & $5$ & $4$ & $5$ & $0$ & $0$ & $1$ & $(1,0)$\\
$(3)$ & $5$ & $3$ & $4$ & $0$ & $1$ & $20$ & $(20,2)$\\
$(4)$ & $5$ & $2$ & $3$ & $0$ & $21$ & $141$ & $(141,42)$\\
$(5)$ & $5$ & $1$ & $2$ & $0$ & $120$ & $580$ & $(580,240)$\\
$(2,2)$ & $6$ & $3$ & $4$ & $0$ & $0$ & $7$ & $(7,0)$\\
$(2,3)$ & $6$ & $2$ & $3$ & $0$ & $8$ & $69$ & $(69,16)$\\
$(2,4)$ & $6$ & $1$ & $2$ & $0$ & $77$ & $393$ & $(393,154)$\\
$(3,3)$ & $6$ & $1$ & $2$ & $0$ & $49$ & $266$ & $(266,98)$\\
$(2,2,2)$ & $7$ & $2$ & $3$ & $0$ & $3$ & $37$ & $(37,6)$\\
$(2,2,3)$ & $7$ & $1$ & $2$ & $0$ & $42$ & $235$ & $(235,84)$\\
$(2,2,2,2)$ & $8$ & $1$ & $2$ & $0$ & $27$ & $165$ & $(165,54)$\\
\bottomrule
\end{tabular}
\caption{Fano complete intersection fourfolds: index, dimension of the variety of lines, Hodge numbers of the primitive cohomology in degree
four, and the signature of the intersection form on its real points.}\label{tab:ci-hodge}
\end{table}

The signature is $(h^{2,2}_{\prim},2h^{3,1})$, by \cref{lem:hr-pattern}. For the cubic it is $(20,2)$, the signature of a period domain of
Hermitian type. For all other types with $h^{3,1}\ne0$ the second entry is at least six, and $\SO(a,b)$ with $b>2$ and $a>2$ is not of Hermitian type:
the period domain of these varieties is not a Hermitian symmetric domain, and their primitive cohomology is not, in general, carried by any Shimura
variety or abelian variety. The quadric and the complete intersection of two quadrics have Hodge level zero; the other nine have Hodge level two.
For comparison, the sextic fourfold, a Calabi--Yau fourfold, has middle Hodge numbers $1,426,1752,426,1$ and Hodge level four, and the septic has
$6,1161,4333,1161,6$; they are not Fano and are not covered.

\subsection{The variety of lines}\label{ss:fano-lines}
The scheme of lines $\Fano(X)$ of $X\subset\PP^N_k$ is the zero scheme in $G(2,N+1)$ of the section of $\bigoplus_m\Sym^{d_m}\mathcal S^\vee$ given by the
equations, a bundle of rank $\sum_m(d_m+1)$ on a Grassmannian of dimension $2(N-1)$. Its expected dimension is
$2(N-1)-\sum_m(d_m+1)=N+2-\sum_md_m$, which is one more than the index, hence at least two.

\begin{lemma}\label{lem:fano-lift}
Suppose that $\Fano(X)$ is smooth of the expected dimension. Let $\mathcal X\subset\PP^N_{W(k)}$ be the complete intersection defined by arbitrary lifts
of the equations of $X$. Then $\mathcal X$ is smooth over $W(k)$, and $\Fano(\mathcal X)$ is smooth and projective over $W(k)$ of relative dimension
$N+2-\sum_md_m$, with special fibre $\Fano(X)$.
\end{lemma}

\begin{proof}
The argument of \cref{lem:cubic-lift} applies. The scheme $\mathcal X$ is flat over $W(k)$ because the lifted equations together with $p$ form a regular
sequence at the points of the special fibre (the special fibre being a complete intersection of the expected dimension), and its non-smooth locus is
closed with closed image missing the closed point. The same argument on the Grassmannian of $\PP^N_{W(k)}$, where $\Fano(\mathcal X)$ is cut out by
$\sum_m(d_m+1)$ local equations and its special fibre has the expected dimension, shows that $\Fano(\mathcal X)$ is flat over $W(k)$; it is smooth along the
special fibre by hypothesis, hence everywhere, by properness.
\end{proof}

The hypothesis on $\Fano(X)$ is open on the parameter space of complete intersections of the given type over $\Spec\Z$; it holds on a dense open subset
over $\C$ \cite{DebarreManivel1998}. Since the parameter space is flat over $\Spec\Z$ and the image of a nonempty open subset is open, the hypothesis
holds on a dense open subset of the parameter space over $\bar\F_p$ for all but finitely many primes $p$. For cubic fourfolds it holds for every
member in every characteristic (\cref{lem:lines-smooth}).

\subsection{The cylinder homomorphism}\label{ss:fano-voisin}
Over $\C$, the universal line $P\subset\Fano(X)\times X$ defines the cylinder homomorphism $P_*=q_*p^*\colon H_{2}(\Fano(X),\Z)\to H_4(X,\Z)$ and,
on cohomology, the correspondence $\alpha=p_*q^*\colon H^4(X)(2)\to H^2(\Fano(X))(1)$. Voisin proved:

\begin{theorem}[Voisin \cite{Voisin2022GT}, Theorem~1.13(i)]\label{thm:voisin}
Let $X\subset\PP^N_\C$ be a smooth Fano complete intersection of dimension $n$. Then the cylinder homomorphism
\[
  P_*\colon H_{n-2}(\Fano(X),\Z)\to H_n(X,\Z)
\]
is surjective.
\end{theorem}

The theorem holds without any hypothesis on $\Fano(X)$, which may be singular or of larger dimension; Voisin first reduces to a member with
smooth $\Fano(X)$ by a topological retraction \cite[Claim~1.14]{Voisin2022GT}. When $\Fano(X)$ is smooth of the expected dimension, we need the following
dual form.

\begin{corollary}\label{cor:voisin-dual}
Let $X$ be a Fano complete intersection fourfold over an algebraically closed field of characteristic zero with $\Fano(X)$ smooth of the expected dimension
$m$. Then $\alpha\colon H^4(X)(2)\to H^2(\Fano(X))(1)$ is injective.
\end{corollary}

\begin{proof}
We may work over $\C$ with rational Betti cohomology. Under Poincar\'e duality on $X$ and on the smooth projective variety $\Fano(X)$ of dimension $m$, the
cylinder homomorphism with rational coefficients becomes $q_*p^*\colon H^{2m-2}(\Fano(X))\to H^4(X)$, and the projection formula
\eqref{eq:adjunction} shows that $\alpha=p_*q^*$ is its transpose: $\langle\alpha x,y\rangle_{\Fano}=\langle x,q_*p^*y\rangle_X$. By \cref{thm:voisin} with
$n=4$, the cylinder homomorphism is surjective, so its transpose is injective.
\end{proof}

\subsection{The comparison operator is a scalar}\label{ss:fano-scalar}
\begin{proposition}\label{prop:ci-scalar}
For each of the nine types of Fano complete intersection fourfolds with $h^{3,1}\ne0$ there is a positive rational number $c$, depending only on the type, with the following property. For every
member $X$ of that type over an algebraically closed field, of characteristic zero or of characteristic $p>0$, whose scheme of lines $\Fano(X)$ is smooth of the expected dimension $m$, and for all
$x,y\in H^4_{\prim}(X)(2)$,
\[
  \int_{\Fano(X)}g^{m-1}\cdot\alpha(x)=0,\qquad\int_{\Fano(X)}g^{m-2}\cdot\alpha(x)\cdot\alpha(y)=-c\;x\cdot y,
\]
where $\alpha$ is the correspondence of the universal line and $g$ the Pl\"ucker class. For the cubic, $c=6$.
\end{proposition}

\begin{proof}
Let $B$ be the parameter space over $\C$ of smooth complete intersections of the given type and $U\subset B$ the open subset where the scheme of lines is smooth of the expected dimension; $U$ is
non-empty \cite{DebarreManivel1998}, hence dense and connected, since $B$ is irreducible. Over $U$ the universal line is a relative correspondence, and the two linear forms above define flat sections
of local systems on $U$, namely a linear form and a bilinear form on the local system $\mathbb V$ of primitive middle cohomology. By the Lefschetz theory of vanishing cycles for hypersurface
sections \cite[Exp.~XVIII]{SGA7II}, \cite[\S5]{Deligne1974}, the monodromy group of $\mathbb V$ over $B$ is generated by the Picard--Lefschetz reflections in the vanishing cycles, the vanishing
cycles span a fibre of $\mathbb V$, and they are conjugate up to sign; and $\pi_1(U)\to\pi_1(B)$ is onto because $U$ is the complement of a proper closed subset in the smooth variety $B$, so the same holds
over $U$. In particular the monodromy representation is irreducible and non-trivial, so it has no invariant vectors, and the invariant linear form vanishes. By \cref{prop:schur-reflections} the
invariant symmetric form $(x,y)\mapsto\int g^{m-2}\alpha(x)\alpha(y)$ is $-c$ times the intersection form, with $c\in\R$ constant on $U$. It is rational, both forms being rational on Betti
cohomology. By \cref{prop:char0-spectrum}, applied with the divisorial target form, whose first term vanishes on $\alpha(H^4_{\prim})$, the comparison operator is $c\ge0$, and $c\ne0$ because $\alpha$
is injective (\cref{cor:voisin-dual}). For a member over an algebraically closed field of characteristic zero, the identities follow by the invariance of cohomology under extension of algebraically
closed fields and comparison with Betti cohomology. For a member $X$ in characteristic $p$, lift $X$ and its scheme of lines as in \cref{lem:fano-lift}; the generic fibre is a member of characteristic zero,
and the identities, being identities between intersection numbers of classes given by cycles over $W(k)$, specialise by \cref{prop:sp-correspondence}. For the cubic the constant is that of
\cref{ex:cubic-scalar}.
\end{proof}

The constant $c$ can be computed. Let $\Gamma=\alpha^{\mathsf t}\circ\Delta_*(g^{m-2})\circ\alpha$, a correspondence on $X$ of degree zero. It acts on the line $\Q h^j$ by a scalar $\lambda_j$, and on $H^4_{\prim}$ by $-c$.
Its trace on cohomology is its intersection number with the diagonal:
\begin{equation}\label{eq:trace-gamma}
  \Gamma\cdot\Delta_X=\sum_{j=0}^4\lambda_j-c\,b_4^{\prim}(X).
\end{equation}
Both sides can be computed on the Grassmannian.

\begin{lemma}\label{lem:excess-trace}
Let $P\to\Fano(X)$ be the universal line, with $q\colon P\to X$, and $T_{P/\Fano}$ its relative tangent bundle. Then
\[
  \Gamma\cdot\Delta_X=\int_P g^{m-2}\,c_3\bigl(q^*T_X-T_{P/\Fano}\bigr),\qquad
  \lambda_j\,\delta=\int_{P\times_{\Fano}P}g^{m-2}\,\xi_1^j\,\xi_2^{4-j},
\]
where $\delta=\prod_md_m$ is the degree of $X$ and $\xi_1,\xi_2$ are the pull-backs of $h$ by the two maps $P\times_{\Fano}P\to X$.
\end{lemma}

\begin{proof}
By definition $\Gamma=(q_1\times q_2)_*\bigl([P\times_{\Fano}P]\cdot g^{m-2}\bigr)$, with $q_1,q_2$ the two projections $P\times_{\Fano}P\to X$. By the projection formula, $\Gamma\cdot\Delta_X=\int_{P\times_{\Fano}P}g^{m-2}\cdot\varphi^*[\Delta_X]$
with $\varphi=q_1\times q_2$. The preimage $\varphi^{-1}(\Delta_X)$ is the relative diagonal of the $\PP^1$-bundle $P\times_{\Fano}P\to\Fano$, isomorphic to $P$, of dimension $m+1$, whereas the expected dimension is
$(m+2)-4$. Its normal bundle in $P\times_{\Fano}P$ is $T_{P/\Fano}$, which maps injectively to the normal bundle $q^*T_X$ of $\Delta_X$, the differential of $q$ being injective on the tangent lines of the fibres. By the
excess intersection formula \cite[Prop.~6.3, Thm.~6.2]{Fulton1998}, $\varphi^*[\Delta_X]$ is the push-forward from $P$ of the top Chern class of the excess bundle $q^*T_X/T_{P/\Fano}$, of rank three. For $\lambda_j$: by the
definition of $\Gamma$, $\lambda_j\,h^j\cdot h^{4-j}=\Gamma_*(h^j)\cdot h^{4-j}=\int_{\Fano}g^{m-2}\alpha(h^j)\alpha(h^{4-j})$, and $\alpha(h^j)\cdot\alpha(h^{4-j})$ is the push-forward of $\xi_1^j\xi_2^{4-j}$ from $P\times_{\Fano}P$.
\end{proof}

\begin{proposition}\label{prop:ci-constants}
For each of the eleven types of Fano complete intersection fourfolds, the constant of \cref{prop:ci-scalar} is
\[
  c=\prod_md_m!\,.
\]
The values of $\Gamma\cdot\Delta_X$ and of $\lambda_1=\lambda_3$ and $\lambda_2$ are those of \cref{tab:ci-constants}, and $\lambda_0=\lambda_4=0$.
\end{proposition}

\begin{proof}
The integrals of \cref{lem:excess-trace} are integrals of polynomials in Chern classes of tautological bundles on the projective bundle $\PP(\mathcal S)$ and its fibre square over $G(2,N+1)$, against the top Chern class
of $E=\bigoplus_m\Sym^{d_m}\mathcal S^\vee$; with $c(q^*T_X)=(1+\xi)^{N+1}\prod_m(1+d_m\xi)^{-1}$, they are evaluated by Bott's residue formula for the diagonal torus, whose fixed points on $\PP(\mathcal S)$ are the pairs of a
coordinate line $\langle e_a,e_b\rangle$ and one of the points $e_a$, $e_b$ (\cref{app:computations}). Then \eqref{eq:trace-gamma}, with the Betti numbers of \cref{tab:ci-hodge}, gives $c$. The equalities
$\lambda_0=\lambda_4=0$ hold because $\alpha(1)=0$ for degree reasons.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
type & $b_4^{\prim}$ & $\Gamma\cdot\Delta_X$ & $\lambda_1=\lambda_3$ & $\lambda_2$ & $c$ & $\prod_md_m!$\\\midrule
$(2)$ & $1$ & $20$ & $6$ & $10$ & $2$ & $2$\\
$(3)$ & $22$ & $-54$ & $21$ & $36$ & $6$ & $6$\\
$(4)$ & $183$ & $-4000$ & $104$ & $184$ & $24$ & $24$\\
$(5)$ & $820$ & $-95875$ & $650$ & $1225$ & $120$ & $120$\\
$(2,2)$ & $7$ & $16$ & $12$ & $20$ & $4$ & $4$\\
$(2,3)$ & $85$ & $-864$ & $42$ & $72$ & $12$ & $12$\\
$(2,4)$ & $547$ & $-25472$ & $208$ & $368$ & $48$ & $48$\\
$(3,3)$ & $364$ & $-12555$ & $144$ & $261$ & $36$ & $36$\\
$(2,2,2)$ & $43$ & $-256$ & $24$ & $40$ & $8$ & $8$\\
$(2,2,3)$ & $319$ & $-7344$ & $84$ & $144$ & $24$ & $24$\\
$(2,2,2,2)$ & $219$ & $-3328$ & $48$ & $80$ & $16$ & $16$\\
\bottomrule
\end{tabular}
\caption{The trace of $\Gamma=\alpha^{\mathsf t}\circ g^{m-2}\circ\alpha$, its eigenvalues on the powers of $h$, and the constant $c$ of the comparison operator on the primitive cohomology.}\label{tab:ci-constants}
\end{table}

For the cubic, $c=6$ recovers the constant of Beauville and Donagi, $q(g)=6$, which our computation does not use. We do not have a conceptual proof of the formula $c=\prod_md_m!$, which we verified type by type
(\cref{prob:constant}). It says that, for a primitive class $x$ on any Fano complete intersection fourfold with smooth scheme of lines, $\int_{\Fano(X)}g^{m-2}\,\alpha(x)^2=-\prod_md_m!\;x\cdot x$.

\begin{example}\label{ex:quadric-check}
For the quadric the constant $c=2$ can be checked by hand. The smooth quadric fourfold $Q\subset\PP^5$ is the Grassmannian $G(2,4)$ of lines in $\PP^3$ in its Pl\"ucker embedding, and $H^4(Q,\Z)$ is spanned by the Schubert
classes $\sigma_2$, of the lines through a point, and $\sigma_{1,1}$, of the lines in a plane, with $\sigma_2^2=\sigma_{1,1}^2=1$, $\sigma_2\sigma_{1,1}=0$ and $h^2=\sigma_2+\sigma_{1,1}$. The primitive part is spanned by
$x=\sigma_2-\sigma_{1,1}$, with $x\cdot x=2$. A line on $Q$ is a pencil of lines of $\PP^3$ through a point $p$ in a plane $\Pi$, so $\Fano(Q)$ is the flag variety $\{(p,\Pi):p\in\Pi\}$, a divisor of bidegree $(1,1)$ in
$\PP^3\times\check\PP^3$, of dimension $5$. Let $e_1,e_2$ be the two hyperplane classes. The pencil $(p,\Pi)$ is the line $\PP(p\wedge\tilde\Pi)$ of $\PP(\wedge^2\C^4)$, where $\tilde\Pi\subset\C^4$ is the cone over $\Pi$, and
$\det(p\wedge\tilde\Pi)\cong p\otimes\det\tilde\Pi$; so the Pl\"ucker class of $\Fano(Q)$ is $g=e_1+e_2$. A pencil contains a line through a fixed point $q$ if and only if $q\in\Pi$, and a line in a fixed plane $\Pi_0$ if and
only if $p\in\Pi_0$; hence $\alpha(\sigma_2)=e_2$, $\alpha(\sigma_{1,1})=e_1$, $\alpha(x)=e_2-e_1$ and $\alpha(h^2)=g$. Since $\int_{\Fano(Q)}e_1^ae_2^b$ is $1$ for $(a,b)=(3,2),(2,3)$ and $0$ otherwise,
\begin{gather*}
  \int_{\Fano(Q)}g^3\,\alpha(x)^2=-4=-2\,x\cdot x,\qquad \int_{\Fano(Q)}g^3\,\alpha(h^2)^2=20=10\,h^2\cdot h^2,\\
  \int_{\Fano(Q)}g^4\,\alpha(x)=0 .
\end{gather*}
The first identity is $c=2$, the second $\lambda_2=10$, as in \cref{tab:ci-constants}, and the third says that $\alpha(x)$ is primitive for $g$. Here $\alpha(x)$ is the difference of the pull-backs of the hyperplane classes
of the two factors, and the Hodge index theorem on $\Fano(Q)$ makes $-\int g^3\alpha(x)^2$ positive, as the transfer requires.
\end{example}

\begin{remark}\label{rem:ci-second-proof}
\Cref{prop:ci-constants} gives a proof of \cref{cor:voisin-dual}, for members with smooth scheme of lines of the expected dimension, that does not use Voisin's theorem. The monodromy argument in the proof of
\cref{prop:ci-scalar} shows, without any injectivity, that $\int g^{m-2}\alpha(x)\alpha(y)=-c\,x\cdot y$ on $H^4_{\prim}$ for a constant $c$, and \eqref{eq:trace-gamma}, with the integrals of \cref{lem:excess-trace}, gives
$c=\prod_md_m!\ne0$. A nonzero multiple of the non-degenerate intersection form is non-degenerate, so $\alpha$ is injective on $H^4_{\prim}$. The two inputs are the Lefschetz theory of vanishing cycles and an
excess intersection computation on the Grassmannian.
\end{remark}

\begin{corollary}\label{cor:ci-rational}
In the situation of \cref{mt:C}, the map $\alpha$ induces an isometry of rational quadratic spaces from the primitive algebraic classes of codimension two on $X$, with the intersection form, onto a
space of divisor classes on $\Fano(X)$ orthogonal to $g^{m-1}$, with the form $-c^{-1}\int g^{m-2}uv$.
\end{corollary}

\begin{proof}
\Cref{prop:rational-isometry} with the scalar of \cref{prop:ci-scalar}.
\end{proof}

\subsection{The targets}\label{ss:fano-targets}
\begin{lemma}\label{lem:fano-canonical}
If $\Fano(X)$ is smooth of the expected dimension, its canonical class is $\omega_{\Fano(X)}=\OO(k)$ in the Pl\"ucker embedding, with $k=\sum_m\binom{d_m+1}2-N-1$, and the
correspondence $\alpha$ maps $H^{3,1}$ of the primitive cohomology of $X$ injectively into $H^{2,0}(\Fano(X))$ in characteristic zero.
\end{lemma}

\begin{proof}
On $G=G(2,N+1)$ the canonical class is $\OO(-N-1)$, and the first Chern class of $\Sym^d\mathcal S^\vee$ is $\binom{d+1}2$ times the Pl\"ucker class, since $\mathcal S^\vee$ has Chern roots $a,b$ with
$a+b$ the Pl\"ucker class and $\Sym^d$ has roots $ia+(d-i)b$. The zero scheme of a regular section of a vector bundle $E$ has canonical class $(\omega_G\otimes\det E)|$, by adjunction. The
second assertion follows from \cref{cor:voisin-dual}: $\alpha$ is an injective morphism of Hodge structures $H^4(X)(2)\to H^2(\Fano(X))(1)$, and it maps the part of type $(1,-1)$, which is
$H^{3,1}$ twisted, to the part of type $(1,-1)$ of $H^2(\Fano(X))(1)$, which is $H^{2,0}$ twisted.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
type & $N$ & index & $\dim\Fano(X)$ & $k$ with $\omega_{\Fano(X)}=\OO(k)$ & $h^{3,1}(X)\le h^{2,0}(\Fano(X))$\\\midrule
$(2)$ & $5$ & $4$ & $5$ & $-3$ & $0$\\
$(3)$ & $5$ & $3$ & $4$ & $0$ & $1$\\
$(4)$ & $5$ & $2$ & $3$ & $4$ & $21$\\
$(5)$ & $5$ & $1$ & $2$ & $9$ & $120$\\
$(2,2)$ & $6$ & $3$ & $4$ & $-1$ & $0$\\
$(2,3)$ & $6$ & $2$ & $3$ & $2$ & $8$\\
$(2,4)$ & $6$ & $1$ & $2$ & $6$ & $77$\\
$(3,3)$ & $6$ & $1$ & $2$ & $5$ & $49$\\
$(2,2,2)$ & $7$ & $2$ & $3$ & $1$ & $3$\\
$(2,2,3)$ & $7$ & $1$ & $2$ & $4$ & $42$\\
$(2,2,2,2)$ & $8$ & $1$ & $2$ & $3$ & $27$\\
\bottomrule
\end{tabular}
\caption{The varieties of lines of the Fano complete intersection fourfolds: dimension, canonical class, and the lower bound for $h^{2,0}$ given by \cref{lem:fano-canonical}.}
\label{tab:fano-lines}
\end{table}

\Cref{tab:fano-lines} shows the range of targets. For the cubic the target is a hyperk\"ahler fourfold; for the quadric and the intersection of two quadrics it is a Fano variety, and
$h^{3,1}=0$; for the other types it is a variety with ample canonical class, of dimension two or three, whose $h^{2,0}$ is at least $h^{3,1}(X)$. For the quintic fourfold the target is a
surface of general type with $p_g\ge120$, and the Hodge index theorem on that surface, transported by \cref{mt:A}, gives the positivity on the primitive algebraic classes of the quintic.
For the types other than the cubic we know of no isometry in the literature between $H^4_{\prim}(X)$ and a part of $H^2(\Fano(X))$. The monodromy argument of \cref{cor:scalar} nevertheless shows that the comparison operator is a positive scalar on $H^4_{\prim}$, the same for every member of a given type with smooth scheme of lines (\cref{prop:ci-scalar}); so the correspondence is an isometry up to a positive factor, which we do not compute.

\subsection{Invariants of the targets}\label{ss:fano-invariants}
The targets can be described numerically. The scheme of lines $\Fano(X)$ is the zero scheme of a regular section of $E=\bigoplus_m\Sym^{d_m}\mathcal S^\vee$ on $G=G(2,N+1)$, so for every
class $\varphi$ on $G$ one has $\int_{\Fano(X)}\varphi=\int_G\varphi\cdot c_{\mathrm{top}}(E)$, and in the Grothendieck group $T_{\Fano(X)}=(T_G-E)|_{\Fano(X)}$. The Chern numbers and the $\chi_y$-genus of
$\Fano(X)$ are therefore integrals of explicit symmetric functions on the Grassmannian, which we evaluate by Bott's residue formula for the action of the diagonal torus of $\GL_{N+1}$, whose
fixed points are the $\binom{N+1}2$ coordinate lines; at the fixed point of the coordinate line through $e_i,e_j$ the tangent space of $G$ has the weights $t_k-t_i$, $t_k-t_j$, $k\notin\{i,j\}$, and
$E$ has the weights $-(at_i+(d_m-a)t_j)$, $0\le a\le d_m$. The computation is exact (\cref{app:computations}). It reproduces the $27$ lines on a cubic surface, the $2875$ lines on a quintic
threefold, and, for the cubic fourfold, the degree $108$, the Euler number $324$ and the $\chi_y$-genus $3-42y+234y^2-42y^3+3y^4$ of a hyperk\"ahler fourfold of $\mathrm K3^{[2]}$-type.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lcccccl@{}}
\toprule
type & $m$ & $\deg\Fano(X)$ & $e(\Fano(X))$ & $\chi(\OO_{\Fano(X)})$ & $K^2$ & $\chi_y(\Fano(X))$\\\midrule
$(2)$ & $5$ & $20$ & $12$ & $1$ & -- & $1-2y+3y^2-3y^3+2y^4-y^5$\\
$(3)$ & $4$ & $108$ & $324$ & $3$ & -- & $3-42y+234y^2-42y^3+3y^4$\\
$(4)$ & $3$ & $736$ & $-22464$ & $-1616$ & -- & $-1616+9616y-9616y^2+1616y^3$\\
$(5)$ & $2$ & $6125$ & $309375$ & $67125$ & $496125$ & $67125-175125y+67125y^2$\\
$(2,2)$ & $4$ & $80$ & $48$ & $1$ & -- & $1-8y+30y^2-8y^3+y^4$\\
$(2,3)$ & $3$ & $432$ & $-2556$ & $-159$ & -- & $-159+1119y-1119y^2+159y^3$\\
$(2,4)$ & $2$ & $2944$ & $70272$ & $14688$ & $105984$ & $14688-40896y+14688y^2$\\
$(3,3)$ & $2$ & $2349$ & $38475$ & $8100$ & $58725$ & $8100-22275y+8100y^2$\\
$(2,2,2)$ & $3$ & $320$ & $-448$ & $-24$ & -- & $-24+200y-200y^2+24y^3$\\
$(2,2,3)$ & $2$ & $1728$ & $19296$ & $3912$ & $27648$ & $3912-11472y+3912y^2$\\
$(2,2,2,2)$ & $2$ & $1280$ & $8448$ & $1664$ & $11520$ & $1664-5120y+1664y^2$\\
\bottomrule
\end{tabular}
\caption{The schemes of lines of the Fano complete intersection fourfolds: dimension, Pl\"ucker degree, Euler number, holomorphic Euler characteristic, $K^2$ for the surfaces, and
$\chi_y$-genus.}\label{tab:fano-invariants}
\end{table}

Two consistency checks are visible in \cref{tab:fano-invariants}. For the five types whose scheme of lines is a surface, $K^2=k^2\deg\Fano(X)$ with the integer $k$ of \cref{lem:fano-canonical},
and Noether's formula $12\chi(\OO)=K^2+e$ holds. For the quintic fourfold, $K^2=81\cdot6125$ and $12\cdot67125=496125+309375$.

\begin{corollary}\label{cor:fano-pg}
For each of the five types with $m=2$ and a member $X$ over $\C$ with smooth scheme of lines, the geometric genus of the surface $\Fano(X)$ satisfies $p_g(\Fano(X))\ge\chi(\OO_{\Fano(X)})-1$, which is
$67124$, $14687$, $8099$, $3911$, $1663$ for the types $(5)$, $(2,4)$, $(3,3)$, $(2,2,3)$, $(2,2,2,2)$; in each case it exceeds $h^{3,1}(X)=120$, $77$, $49$, $42$, $27$, as \cref{lem:fano-canonical}
requires.
\end{corollary}

\begin{proof}
For a surface $\chi(\OO)=1-q+p_g$, so $p_g=\chi(\OO)-1+q\ge\chi(\OO)-1$. The numbers are those of \cref{tab:fano-invariants,tab:ci-hodge}.
\end{proof}

The targets of \cref{mt:C} are thus surfaces and threefolds of general type with large Hodge numbers, and the primitive cohomology of $X$ occupies a small part of their second
cohomology. The transfer uses the Hodge index theorem on the whole of $H^2$ of the target, but only through the image of $X$.

\begin{remark}\label{rem:fano-charp}
In characteristic $p$ the hypothesis on $\Fano(X)$ may fail for special members of a family, and the members for which it fails form a closed subset of the parameter space.
\Cref{mt:C} does not apply
to such members, and \cref{mt:D} applies only to reductions of members over number fields away from finitely many primes. The cubic fourfold is the exception: its scheme of lines is
smooth of dimension four in every characteristic (\cref{lem:lines-smooth}), for every smooth member.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{mt:C}}{Theorem C}}\label{ss:fano-proof}
\begin{lemma}\label{lem:ci-cohomology}
For a Fano complete intersection fourfold $X$ over an algebraically closed field, $H^n(X)=0$ for odd $n$, $H^{2j}(X)(j)=\Ql h^j$ for $j\ne2$, and
$H^4(X)(2)=\Ql h^2\oplus H^4_{\prim}(X)(2)$, with $\int_Xh^4=\prod_md_m$. The primitive projector $\Delta-(\prod_md_m)^{-1}h^2\times h^2$ is algebraic, symmetric
and idempotent.
\end{lemma}

\begin{proof}
As in \cref{lem:cubic-cohomology}, by the weak Lefschetz theorem and Poincar\'e duality for complete intersections \cite[Exp.~XI]{SGA7II}.
\end{proof}

\begin{theorem}[Fano complete intersections; \MTback{C}]\label{thm:mainC}
\MainC
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainC} \textup{(Theorem~C)}]
By \cref{lem:fano-lift}, lift $X$ to $\mathcal X$ over $\Rr=W(k)$ with $\mathcal Y=\Fano(\mathcal X)$ smooth projective of relative dimension $m=N+2-\sum_md_m\ge2$,
with the Pl\"ucker class as relatively ample class, and let $\Gamma$ be the universal line. With the primitive projector of \cref{lem:ci-cohomology},
this is a divisorial transfer datum, and by \cref{cor:voisin-dual} applied to the geometric generic fibre it is injective. \Cref{thm:mainA}, case (ii),
gives the positivity of $\qform(x,y)=x\cdot y$ on the primitive algebraic classes modulo homological equivalence, and the equality of homological and
numerical equivalence on them. The rest of the argument is that of the proof of \cref{thm:mainB}, with \cref{lem:ci-cohomology} in place of
\cref{lem:cubic-cohomology}: every ample class is a positive multiple of $h$, the Lefschetz operator $\Lambda$ is a rational combination of the classes
$h^a\times h^b$, and in codimension two the form is non-degenerate on $\Q h^2\oplus P^2_{\hom}(X)$, since $h^2\cdot h^2=\prod_md_m\ne0$.
\end{proof}

\begin{remark}\label{rem:fano-singular}
When $\Fano(X_\C)$ is singular, \cref{thm:voisin} still applies, and a resolution of $\Fano(X_\C)$ provides a target in characteristic zero. This is the
form used in \cref{cor:ci-almost-all}, which gives the conclusion of \cref{mt:C} for almost all reductions of every Fano complete intersection fourfold
over a number field, without a hypothesis on its variety of lines. \Cref{mt:C} itself concerns a single reduction and requires no number field.
\end{remark}

\begin{remark}\label{rem:fano-monodromy}
For the general member one can replace \cref{thm:voisin} by the monodromy argument of \cref{cor:scalar}: the vanishing cohomology of a complete intersection
of dimension four is irreducible under monodromy, which is generated by Picard--Lefschetz reflections in conjugate vanishing cycles
\cite[Exp.~XVIII]{SGA7II}, \cite[\S5]{Deligne1974}, and the comparison operator is then a scalar. Voisin's theorem gives injectivity for every member, which is what a theorem
about every reduction with smooth $\Fano(X)$ requires.
\end{remark}

\subsection{Families}\label{ss:fano-families}
\begin{corollary}\label{cor:family-ci}
Let $\mathcal P$ be the open subscheme of the parameter space over $\Spec\Z$ of complete intersections of a given Fano type of dimension four whose members are smooth with smooth scheme of lines of
the expected dimension. Every geometric point of $\mathcal P$ of positive characteristic satisfies the conclusions of \cref{mt:C}.
\end{corollary}

\begin{proof}
Apply \cref{thm:family-transfer} to the universal complete intersection over each connected component of $\mathcal P\otimes\Z[1/N]$ that meets the generic fibre, with the universal family of lines, using
\cref{thm:voisin} at one complex point; the components that do not meet the generic fibre are empty, as $\mathcal P$ is open in a scheme flat over $\Z$. Every point of positive characteristic lies over some
$\Z[1/N]$ with $N$ prime to its characteristic.
\end{proof}

\Cref{cor:family-ci} is \cref{mt:C} again, obtained without choosing a lift by hand: the lift is provided by the family. The same argument gives \cref{mt:B} from the family of all smooth cubic fourfolds, whose
scheme of lines is smooth everywhere (\cref{lem:lines-smooth}). For \cref{mt:D} the family version needs a decomposition of the diagonal over a base, and the exceptional set of \cref{mt:D} is the
complement of the locus where it has good reduction (\cref{rem:spread-exceptions}).

\section{Gushel--Mukai fourfolds}\label{sec:gm}

Gushel--Mukai fourfolds are Fano fourfolds of index two whose primitive cohomology is of K3 type, like that of cubic fourfolds. They are rationally connected, so \cref{mt:D} applies to their reductions at almost all
primes. Debarre and Kuznetsov proved an identity for their threefolds of lines that plays the role of the Beauville--Donagi identity, and with it the transfer applies at every reduction with smooth threefold of
lines.

\subsection{Definitions}\label{ss:gm-def}
Let $k$ be an algebraically closed field of characteristic $p\ne2$, $V_5$ a vector space of dimension five over $k$, and $\mathrm{G}=\mathrm{Gr}(2,V_5)\subset\PP(\Lambda^2V_5)=\PP^9$ the Grassmannian in its Pl\"ucker embedding, of dimension six. An
\emph{ordinary Gushel--Mukai fourfold} is a smooth transverse intersection $X=\mathrm G\cap H\cap Q$ with a hyperplane $H$ and a quadric $Q$. Its cohomology, computed over $\C$ \cite{DebarreKuznetsov2019} and specialised, has
$H^{\mathrm{odd}}(X)=0$, $H^2(X)(1)=\Ql h$, $H^6(X)(3)=\Ql h^3$, and $H^4(X)(2)$ of dimension $24$, containing the restrictions $\gamma^*\sigma_{1,1}$ and $\gamma^*\sigma_2$ of the two Schubert classes of codimension two; the orthogonal
complement $H^4_{00}(X)$ of these two classes, the \emph{vanishing cohomology}, has dimension $22$, and over $\C$ Hodge numbers $1,20,1$ \cite{DebarreKuznetsov2019}.

The Hilbert scheme $F_1(X)$ of lines on $X$ is the zero scheme, in the flag variety of lines of $\mathrm G$, of a section of a vector bundle, of expected dimension three. Let $P\subset F_1(X)\times X$ be the universal line and
$\alpha=P^{\mathsf t}_*\colon H^4(X)(2)\to H^2(F_1(X))(1)$.

\begin{theorem}[Debarre--Kuznetsov {\cite[Thm.~5.12]{DebarreKuznetsov2019}}]\label{thm:dk}
Let $X$ be an ordinary Gushel--Mukai fourfold over $\C$ satisfying the generality assumption \textup{(10)} of \cite{DebarreKuznetsov2019}. Then $F_1(X)$ is a smooth threefold, and for every primitive class $x\in H^4(X,\Z)_0$,
\[
  \alpha(x)^2\cdot\alpha(h^2)=-6\,x^2 .
\]
In particular $\alpha$ is injective on the primitive part of $H^4(X)$.
\end{theorem}

The generality assumption holds on a dense open subset of the parameter space; Debarre and Kuznetsov also show that $\alpha$ induces an isomorphism of the vanishing cohomology with the primitive cohomology of the associated
double EPW sextic, compatible with the Beauville--Bogomolov form \cite[Thm.~5.12]{DebarreKuznetsov2019}, and deduce the identification for every smooth Gushel--Mukai fourfold through the period map
\cite[Thm.~5.1]{DebarreKuznetsov2019}.

\subsection{The theorem}\label{ss:gm-theorem}
\begin{theorem}\label{thm:gm}
Let $X$ be an ordinary Gushel--Mukai fourfold over an algebraically closed field $k$ of characteristic $p\ne2$, such that $F_1(X)$ is smooth of dimension three. Then $X$ satisfies all of Grothendieck's standard conjectures.
\end{theorem}

\begin{proof}
\emph{Lifting.} Lift the hyperplane and the quadric to $W(k)$; the intersection $\mathcal X$ with $\mathrm G_{W(k)}$ is smooth over $W(k)$, its non-smooth locus being closed with closed image missing the closed point. The scheme $F_1(\mathcal X)$
is cut out in the flag variety of lines of $\mathrm G_{W(k)}$, smooth of relative dimension eight, by the five local equations of a section of a vector bundle of rank five; its special fibre has dimension three, so these
equations together with $p$ form a regular sequence and $F_1(\mathcal X)$ is flat, with smooth special fibre, hence smooth and projective over $W(k)$, as in \cref{lem:cubic-lift}.

\emph{Injectivity on the generic fibre.} Let $U$ be the parameter space over $\C$ of ordinary Gushel--Mukai fourfolds with $F_1$ smooth of dimension three. It is an open subset of an open subset of a product of projective
spaces, nonempty by \cref{thm:dk}, hence irreducible and connected. Over $U$ the universal families of fourfolds and of threefolds of lines are smooth and projective, and the universal line is a relative correspondence. By
\cref{thm:dk} $\alpha$ is injective on the primitive part of $H^4$ at a point of $U$ satisfying the generality assumption, and by \cref{cor:family-injective} at every point of $U$. The geometric generic fibre of $\mathcal X$ is, after
an extension of algebraically closed fields, a member of $U$, so $\alpha$ is injective on $H^4_{\prim}$ of the geometric generic fibre.

\emph{Transfer.} Let $\varpi$ be the orthogonal projector of $H^4$ onto $H^4_{00}$; it is a rational combination of $\Delta$ and of products of the classes $\gamma^*\sigma_{1,1}$, $\gamma^*\sigma_2$, defined over $W(k)$, because the Gram matrix of
these two classes is invertible, being the intersection matrix of Schubert classes on $\mathrm G$ restricted by the degree of $H\cap Q$. Its image is contained in the primitive part. With the divisorial target $F_1(\mathcal X)$, this is an
injective divisorial transfer datum, and \cref{thm:mainA}(ii) gives positivity on the algebraic classes in $H^4_{00}(X)$ and the equality of homological and numerical equivalence on them.

\emph{The rest.} $H^4(X)(2)=\langle\gamma^*\sigma_{1,1},\gamma^*\sigma_2\rangle\oplus H^4_{00}(X)(2)$ orthogonally, and the first summand is spanned by algebraic classes that lift to characteristic zero. Its primitive part is the line orthogonal to
$h^2$, spanned by a class of type $(2,2)$ on the lift, on which the form is positive by the Hodge--Riemann relations; intersection numbers are preserved by specialisation. Hence the form is positive definite on all primitive
algebraic classes of codimension two. Outside the middle degree the cohomology is spanned by powers of $h$, which gives $\Lef(X)$, the other cases of the Hodge-type conjecture and $\Dconj$ as in the proof of \cref{thm:mainB};
in codimension two, $\Dconj_2$ follows from the positivity on $H^4_{00}$ and the non-degeneracy on the ambient summand. Every ample class is a multiple of $h$.
\end{proof}

\begin{remark}\label{rem:gm-target}
The target here is a threefold, the smallest dimension for which a divisorial target can receive the class of type $(3,1)$; in \cref{mt:B} it is a fourfold, and for the cubic fourfolds containing a plane a surface
(\cref{prop:cubic-plane}). The Debarre--Kuznetsov identity, like the Beauville--Donagi identity, shows that the comparison operator is the scalar $6$ on the primitive part, for the class $\alpha(h^2)$ in place of an ample class; we do not
need it, since \cref{mt:A} uses only injectivity.
\end{remark}

\section{Rationally connected fourfolds}\label{sec:rational}

A variety $X$ over an algebraically closed field of characteristic zero is rationally connected if two general points lie on a rational curve
\cite{Kollar1996}. Every Fano variety in characteristic zero is rationally connected \cite{KollarMiyaokaMori1992}. In this section $X$ is a smooth
projective fourfold over a field of characteristic zero that is geometrically rationally connected.

\subsection{Cohomology of rationally connected fourfolds}\label{ss:rc-cohomology}
\begin{lemma}\label{lem:rc-hodge}
Let $X$ be a rationally connected fourfold over $\C$. Then $H^1(X)=H^7(X)=0$, $h^{n,0}(X)=0$ for $n\ge1$, and $H^2(X,\Q)$ is spanned by classes of divisors;
$H^6(X,\Q)=L^2H^2(X,\Q)$ is spanned by classes of algebraic cycles for every ample class $L$.
\end{lemma}

\begin{proof}
A rationally connected variety has $H^0(X,(\Omega^1_X)^{\otimes m})=0$ for all $m\ge1$ \cite[Cor.~IV.3.8]{Kollar1996}, so $h^{n,0}=0$ for $n\ge1$; in particular
$h^{1,0}=0$, so $H^1(X)=0$, and $H^7(X)=0$ by Poincar\'e duality. Since $h^{2,0}=0$, the Lefschetz theorem on $(1,1)$-classes shows that $H^2(X,\Q)$ is spanned by
divisor classes. By the hard Lefschetz theorem $L^2\colon H^2\to H^6$ is an isomorphism, and $L^2D$ is the class of an algebraic cycle for every divisor $D$.
\end{proof}

\subsection{The decomposition of the diagonal}\label{ss:rc-bloch}
The following lemma of Bloch is the source of the correspondence. For a smooth rationally connected variety $X$ over an algebraically closed field,
``a positive multiple of the diagonal'' is rationally equivalent to $\xi\times X+\Gamma$, with $\xi$ a zero-cycle and $\Gamma$ supported on $X\times Z$ for a proper
closed subset $Z\subset X$ \cite[Lemma~2]{Arapura2005}; see \cite{BlochSrinivas1983} for the original, stronger form.

\begin{lemma}\label{lem:bs-factor}
Let $X$ be a smooth projective rationally connected fourfold over an algebraically closed field of characteristic zero. There are an integer $N\ge1$, a smooth
projective threefold $\tilde D$ with a morphism $j\colon\tilde D\to X$ birational onto a divisor, and a correspondence $\tilde\Gamma$ of codimension three from $X$ to
$\tilde D$, such that for every $n\ge1$
\begin{equation}\label{eq:bs-factor}
  N\cdot\mathrm{id}_{H^n(X)}=j_*\circ\tilde\Gamma_*,\qquad H^n(X)\xrightarrow{\ \tilde\Gamma_*\ }H^{n-2}(\tilde D)(-1)\xrightarrow{\ j_*\ }H^n(X).
\end{equation}
In particular $\tilde\Gamma_*\colon H^n(X)\to H^{n-2}(\tilde D)(-1)$ is injective for $n\ge1$.
\end{lemma}

\begin{proof}
By the lemma of Bloch quoted above, $N\Delta_X=\xi\times X+\Gamma$ in $\CH^4(X\times X)_\Q$ with $\Gamma$ supported on $X\times Z$, $Z\ne X$. Enlarge $Z$ to a divisor $D$ and let
$j\colon\tilde D\to D\subset X$ be a resolution of singularities \cite{Hironaka1964}. Since $\mathrm{id}\times j\colon X\times\tilde D\to X\times D$ is proper and surjective, every
subvariety of $X\times D$ is, up to a positive rational multiple, the push-forward of a subvariety of $X\times\tilde D$; hence $\Gamma=(\mathrm{id}\times j)_*\tilde\Gamma$ for a cycle
$\tilde\Gamma$ on $X\times\tilde D$ with rational coefficients, of dimension four, that is of codimension three. Then $\Gamma_*=j_*\circ\tilde\Gamma_*$. The class of $\xi\times X$
is $\cl(\xi)\otimes1\in H^8(X)\otimes H^0(X)$, so $(\xi\times X)_*$ vanishes on $H^n(X)$ for $n\ge1$. Since $\Delta_*$ is the identity, \eqref{eq:bs-factor} follows. If
$\tilde\Gamma_*x=0$, then $Nx=0$, so $x=0$.
\end{proof}

\subsection{The Lefschetz conjecture}\label{ss:rc-lefschetz}
Arapura remarks that ``the Lefschetz standard conjecture holds for a rationally connected fourfold'' \cite{Arapura2005}, by an argument that he indicates in
one sentence. We give a proof, since we use the statement.

\begin{proposition}\label{prop:rc-B}
Every smooth projective rationally connected fourfold $X$ over an algebraically closed field of characteristic zero satisfies $\Lef(X)$.
\end{proposition}

\begin{proof}
We may assume that the field is $\C$. Fix an ample class $L$. It suffices to show that each graded piece $\Lambda_n\colon H^n(X)\to H^{n-2}(X)$ of $\Lambda$ is induced by an
algebraic correspondence (\cref{ss:conv-standard}). By \cref{lem:rc-hodge}, $H^1=H^7=0$, so $\Lambda_1=\Lambda_3=0$ on $H^1$ and $\Lambda_7=\Lambda_9=0$, and the even degrees are
spanned, outside $H^4$, by algebraic classes. Let $D_1,\dots,D_\rho$ be divisors whose classes form a basis of $H^2(X,\Q)$.

\emph{Even degrees.} For every linear map $\phi\colon H^a\to H^b$ between spaces spanned by algebraic classes, the class
$\sum_{s,t}\phi_{st}\,u_s^\vee\times u_t$, with $(u_s)$ and $(u_t)$ bases of algebraic classes and $(u^\vee_s)$ the dual basis of $H^{8-a}$ for Poincar\'e duality, which is
again spanned by algebraic classes, induces $\phi$. This applies to $\Lambda_2$, $\Lambda_6\colon H^6=L^2H^2\to LH^2$ and $\Lambda_8\colon H^8\to H^6$. The operator
$\Lambda_4$ vanishes on the primitive part of $H^4$ and maps $LH^2$ to $H^2$; it factors as $H^4\to LH^2\to H^2$, where the first map is the orthogonal projection,
induced by $\sum_{a,b}(G^{-1})_{ab}\,LD_a\times LD_b$ with $G_{ab}=\langle LD_a,LD_b\rangle$, a non-degenerate matrix by the hard Lefschetz theorem and the
Hodge--Riemann relations on $H^2$. Hence $\Lambda_4$ is induced by a rational combination of classes $LD_a\times D_b$.

\emph{Degree five.} Since $H^1=0$, every class in $H^3$ is primitive, and the $\mathfrak{sl}_2$ relation $\Lambda L x=(d-n)x$ for primitive $x$ of degree $n=3$ and
$d=4$ shows that $\Lambda_5=(L|_{H^3})^{-1}\colon H^5\to H^3$. Let $\tilde\Gamma$, $j$ and $N$ be as in \cref{lem:bs-factor}, and put $f=\tilde\Gamma_*\colon H^3(X)\to
H^1(\tilde D)(-1)$ and $g=j_*\colon H^1(\tilde D)(-1)\to H^3(X)$, so that $gf=N$ on $H^3(X)$. Taking transposes, $f^{\mathsf t}=\tilde\Gamma^{\mathsf t}_*\colon H^5(\tilde
D)\to H^5(X)$ and $g^{\mathsf t}=j^*\colon H^5(X)\to H^5(\tilde D)$ satisfy $f^{\mathsf t}g^{\mathsf t}=N$ on $H^5(X)$. Hence
\[
  \Lambda_5=N^{-2}\,g\circ\psi\circ g^{\mathsf t},\qquad \psi=f\circ\Lambda_5\circ f^{\mathsf t}\colon H^5(\tilde D)\to H^1(\tilde D)(-1),
\]
because $g\psi g^{\mathsf t}=(gf)\Lambda_5(f^{\mathsf t}g^{\mathsf t})=N^2\Lambda_5$. The map $\psi$ is a morphism of Hodge structures between the cohomology groups of the
smooth projective threefold $\tilde D$, so it is induced by a Hodge class in the K\"unneth component $H^1(\tilde D)\otimes H^1(\tilde D)$ of $H^2(\tilde D\times\tilde D)$, twisted to
weight zero; a Hodge class of type $(1,1)$ in $H^2(\tilde D\times\tilde D,\Q)(1)$ is the class of a divisor, by the Lefschetz theorem on $(1,1)$-classes. Let $c$ be a divisor on
$\tilde D\times\tilde D$ with this class. Then $c_*$ acts as $\psi$ on $H^5(\tilde D)$ and by zero on the other degrees, and $N^{-2}\,j_*\circ c_*\circ j^*$ is induced by the
algebraic correspondence $N^{-2}\,\Gamma_j\circ c\circ\Gamma_j^{\mathsf t}$, where $\Gamma_j$ is the graph of $j$; it acts as $\Lambda_5$ on $H^5(X)$ and by zero on the other degrees.

Summing, $\Lambda=\sum_n\Lambda_n$ is induced by an algebraic correspondence, and $\Lef(X)$ holds.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{mt:D}}{Theorem D}}\label{ss:rc-proof}
\begin{theorem}[Rationally connected fourfolds; \MTback{D}]\label{thm:mainD}
\MainD
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainD} \textup{(Theorem~D)}]
Apply \cref{lem:bs-factor} to $X_{\bar K}$, and choose divisors $D_1,\dots,D_\rho$ on $X_{\bar K}$ whose classes form a basis of $H^2(X_{\bar K})(1)$
(\cref{lem:rc-hodge}) and a cycle $\Lambda$ inducing the Lefschetz operator (\cref{prop:rc-B}). All these are defined over a finite extension of $K$. Apply
\cref{prop:spread} to $X$, the threefold $\tilde D$, the correspondence $\tilde\Gamma$, the divisors $D_a$ and the cycle $\Lambda$, and let $S$ be the resulting finite set of
primes. Fix $\pp\notin S$, the complete discrete valuation ring $\Rr$ of \cref{prop:spread} with residue field $k=\bar\F_p$, and the models over $\Rr$; write $X_k$ for the
reduction.

\emph{Divisors.} The specialisations of the $D_a$ span $H^2(X_k)(1)$, by smooth proper base change, so $H^2(X_k)(1)$ is spanned by divisor classes and
$\NS(X_k)_\Q$ is the specialisation of $\NS(X_{\bar K})_\Q$. Let $L$ be an ample class on $X_k$. Some positive multiple of $L$ is the specialisation of a line bundle on
the generic fibre over a finite extension of $\Rr$, and a line bundle whose restriction to the special fibre is ample is relatively ample \cite[Thm.~4.7.1]{EGAIII1}.
The conjectures to be proved are unchanged by positive multiples of $L$, so we may assume that $L$ is the specialisation of a relatively ample class $\mathcal L$.

\emph{Codimension two.} Let $\varpi$ be the primitive projector of $H^4$ for $\mathcal L$, that is $\Delta-\sum_{a,b}(G^{-1})_{ab}\,LD_a\times LD_b$ with
$G_{ab}=\langle LD_a,LD_b\rangle$; it is algebraic, symmetric and idempotent on $H^4$ of every fibre. With the target $\tilde D$ of dimension three and the correspondence
$\tilde\Gamma$, this is a divisorial transfer datum over $\Rr$, injective by \cref{lem:bs-factor}. By \cref{thm:mainA}, case (ii), the form $x\cdot y$ is positive definite on
the real span of $P^2_{\hom}(X_k,L)$. This is $\HSC_2(X_k,L)$, and primitive algebraic classes of codimension two that are numerically trivial vanish.

\emph{The other codimensions.} $\HSC_0$ is trivial, and $\HSC_1(X_k,L)$ is the Hodge index theorem \cite{Grothendieck1958,Kleiman1994}. For $\Dconj$: in codimension one
it holds in every characteristic \cite{Matsusaka1957}; in codimension three, $H^6(X_k)(3)=L^2H^2(X_k)(1)$ is spanned by algebraic classes, and a class in
$\Ahom^3(X_k)$ that is numerically trivial pairs to zero with all of $H^2(X_k)(1)$, which is spanned by divisors, hence vanishes by Poincar\'e duality; in codimension two,
$\Ahom^2(X_k)=P^2_{\hom}(X_k,L)\oplus L\cdot\Ahom^1(X_k)$, orthogonally, the form is positive definite on the first summand, and on the second it is
$\langle LD,LD'\rangle=D\cdot D'\cdot L^2$, which is non-degenerate on $\Anum^1(X_k)$ by the Hodge index theorem; a numerically trivial class in $\Ahom^2(X_k)$ therefore has both
components zero, the second because $\Dconj_1$ holds. In codimensions zero and four the statement is trivial. Finally $\Lef(X_k)$ follows from \cref{prop:rc-B} and
\cref{lem:B-specialises}.
\end{proof}

\begin{remark}\label{rem:rc-scope}
The theorem covers, for almost all primes, the reductions of the Fano fourfolds of every deformation type: hypersurfaces of degree at most five in $\PP^5$, the other
complete intersections of \cref{tab:ci-hodge}, the Gushel--Mukai and K\"uchle fourfolds, and the Fano fourfolds of every index. It also covers the rationally connected fourfolds
that are not Fano, such as conic bundles over rational threefolds. The proof needs no information about the primitive cohomology beyond the decomposition of the
diagonal: the Hodge level of a rationally connected fourfold is at most two because $h^{4,0}=0$, and the target $\tilde D$ is constructed from the variety itself.
\end{remark}

\begin{example}\label{ex:gm}
An ordinary Gushel--Mukai fourfold is a smooth transverse intersection $G(2,5)\cap\PP^8\cap Q$ in $\PP^9$ of the Grassmannian of lines of $\PP^4$, in its Pl\"ucker embedding, with a
hyperplane and a quadric; it is a Fano fourfold of index two, hence rationally connected. Its vanishing cohomology in degree four, the orthogonal complement of the classes pulled back from $G(2,5)$, has rank twenty-two and Hodge numbers $1,20,1$. Over $\C$, Debarre
and Kuznetsov proved that it is isomorphic, as a polarised Hodge structure up to sign and Tate twist, to the primitive second cohomology of the associated double EPW sextic, a hyperk\"ahler fourfold
of $\mathrm K3^{[2]}$-type \cite[Thm.~5.1]{DebarreKuznetsov2019}. By \cref{thm:mainD}, a Gushel--Mukai fourfold over a number field has, for almost all primes, reductions satisfying all the standard
conjectures; the proof uses the decomposition of the diagonal, not the double EPW sextic. With the double EPW sextic as target, and a correspondence realising the isomorphism of Debarre and Kuznetsov,
\cref{mt:A} would give the same conclusion at every prime at which the fourfold and its double EPW sextic have smooth models, as \cref{mt:B} does for cubic fourfolds. We have not checked the
algebraicity of such a correspondence over the integers, nor the good reduction of double EPW sextics, and state nothing at the remaining primes.
\end{example}

\subsection{Unirational parametrisations}\label{ss:rc-unirational}
For unirational fourfolds the integer $N$ of \cref{lem:bs-factor} can be read from a parametrisation.

\begin{lemma}\label{lem:unirational-N}
Let $X$ be a smooth projective fourfold over an algebraically closed field $k$ of characteristic zero, and $\varphi\colon\PP^4\dashrightarrow X$ a dominant rational map of degree $N$. Then there are a point $x_0\in X$,
a divisor $D\subset X$ and a cycle $\Gamma$ supported on $X\times D$ with $N\Delta_X=N(x_0\times X)+\Gamma$ in $\CH^4(X\times X)$.
\end{lemma}

\begin{proof}
Let $K=k(X)$ and $\eta\in X(K)$ the generic point. Resolve $\varphi$ by a smooth projective variety $Y$ birational to $\PP^4$ with a generically finite morphism $\tilde\varphi\colon Y\to X$ of degree $N$. The pull-back
$\tilde\varphi^*[\eta]$ is a zero-cycle of degree $N$ on $Y_K$, and $\tilde\varphi_*\tilde\varphi^*[\eta]=N[\eta]$. The group $\CH_0$ of zero-cycles is a birational invariant of smooth projective varieties, and
$\CH_0(\PP^4_K)=\Z$ through the degree; so $\tilde\varphi^*[\eta]=N[y_{0,K}]$ for any $k$-point $y_0$ of $Y$, and $N[\eta]=N[x_{0,K}]$ in $\CH_0(X_K)$ with $x_0=\tilde\varphi(y_0)$. The group $\CH_0(X_K)$ is the direct limit of
$\CH^4(U\times X)$ over the nonempty open subsets $U$ of the first factor, the classes of $\Delta_X$ and of $X\times x_0$ restricting to $[\eta]$ and $[x_{0,K}]$. Hence $N(\Delta_X-X\times x_0)$ vanishes on $U\times X$ for some
$U$, and by the localisation sequence it is the class of a cycle supported on $(X\smallsetminus U)\times X$. Enlarge $X\smallsetminus U$ to a divisor $D$ and transpose: $\Delta_X$ is symmetric and the transpose of $X\times x_0$ is
$x_0\times X$.
\end{proof}

\begin{example}\label{ex:cubic-unirational}
A smooth cubic fourfold $X$ over an algebraically closed field of characteristic zero contains a line $\ell$ (\cref{lem:lines-smooth}). For a point $x\in\ell$ and a tangent direction $v$ to $X$ at $x$ such that the line $L$
through $x$ in the direction $v$ is not contained in $X$, the intersection $L\cdot X$ is $2x+y$ for a unique point $y=r(x,v)$. This defines a rational map $r$ from the $\PP^3$-bundle $\PP(T_X|_\ell)$ over $\ell\cong\PP^1$,
a rational fourfold, to $X$, which is dominant of degree two \cite{ClemensGriffiths1972}; see also \cite{Kollar2002} for the arithmetic theory. By \cref{lem:unirational-N}, $X$ admits a decomposition of the diagonal
with $N=2$. The proof of \cref{thm:mainD} with this decomposition gives, for a cubic fourfold over a number field, $\HSC$ for almost all reductions, with the resolution of the divisor $D$ as target. \Cref{thm:mainB}
gives more, at every prime and with the variety of lines as target; the two targets are different, and so are the comparison operators.
\end{example}

\subsection{Zero-cycles supported on a surface}\label{ss:rc-bs4}
The decomposition of the diagonal exists more generally when the Chow group of zero-cycles is supported on a surface \cite{BlochSrinivas1983}. Then the correspondence
need no longer be injective, and part~(i) of \cref{mt:A} is used.

\begin{corollary}\label{cor:bs4}
Let $X$ be a smooth projective fourfold over a number field $K$ such that $H^2(X_{\bar K})$ is spanned by classes of divisors and $\CH_0(X_\Omega)$ is supported on a surface,
for a universal domain $\Omega\supset\bar K$. Then for almost all primes $\pp$ of $K$ the reduction $X_\pp$ satisfies $\HSC_2$ for every ample class, and homological and
numerical equivalence agree on its cycles of codimension two.
\end{corollary}

\begin{proof}
By \cite{BlochSrinivas1983} there are $N\ge1$, a closed subset $\Sigma\subset X_{\bar K}$ of dimension two and a divisor $D$ with $N\Delta_X=Z_1+Z_2$ in
$\CH^4(X\times X)_\Q$, where $Z_1$ is supported on $\Sigma\times X$ and $Z_2$ on $X\times D$. As in \cref{lem:bs-factor}, $Z_{2*}=j_*\circ\tilde\Gamma_*$ with
$\tilde\Gamma_*\colon H^4(X)\to H^2(\tilde D)(-1)$ for a resolution $j\colon\tilde D\to D$. Let $\iota\colon\tilde\Sigma\to\Sigma$ be a resolution, with components
$\tilde\Sigma_1,\dots,\tilde\Sigma_c$, and write $Z_1=(\iota\times\mathrm{id})_*\tilde Z_1$. Then $Z_{1*}=\tilde Z_{1*}\circ\iota^*$ on $H^4(X)$ factors through
$H^4(\tilde\Sigma)$, which is spanned by the classes of points of the components; so $Z_{1*}(H^4(X))$ is spanned by the algebraic classes
$v_a=\tilde Z_{1*}[\mathrm{pt}_a]$, $1\le a\le c$. If $\tilde\Gamma_*x=0$, then $Nx=Z_{1*}x$, so the kernel of $\tilde\Gamma_*$ is contained in the span of the $v_a$.

Fix an ample class $L$ that lifts, as in the proof of \cref{thm:mainD}, let $V$ be the primitive part of $H^4(X_{\bar K})(2)$, and $Q=V\cap\ker\tilde\Gamma_*$. Every element
of $Q$ is a rational combination of the $v_a$, hence algebraic, and of type $(2,2)$; by the Hodge--Riemann relations $x\cdot y$ is positive definite on $Q$. After
spreading out, the classes of $Q$ specialise to primitive algebraic classes on $X_k$ that span a space $Q_k$ on which the form takes the same values. By
\cref{thm:mainA}(i) the projector $e$ onto the orthogonal complement of $Q$ in $V$ is algebraic, and by \cref{thm:mainA}(ii) the form is positive definite on
$e(\Ahom^2(X_k)_\R)$. Every $x\in P^2_{\hom}(X_k,L)$ decomposes as $x=ex+(1-e)x$ with $(1-e)x$ an algebraic class in $Q_k\otimes\Ql$; its coordinates in a rational basis of
$Q_k$ are determined by the intersection numbers with that basis, which are rational, so $(1-e)x\in Q_k$. Hence $P^2_{\hom}(X_k,L)=Q_k\oplus e(P^2_{\hom}(X_k,L))$,
orthogonally, and the form is positive definite on it. The statement on numerical equivalence follows as in the proof of \cref{thm:mainD}.
\end{proof}

Examples are fibrations over a surface with rationally connected general fibres and a section, whose zero-cycles are supported on the image of the section, and
fourfolds dominated by such fibrations.

\section{Fermat fourfolds}\label{sec:fermat}

The Fermat fourfolds $\Phi_m\colon x_0^m+\dots+x_5^m=0$ of degrees $m=3,4,5$ are Fano, and their cohomology over finite fields is computed by Jacobi
sums. They show the size of the blocks that the theorems of this part decide, and the difference between the Hodge classes of a lift and the
Tate classes over $\bar\F_p$.

\subsection{Characters}\label{ss:fermat-characters}
Let $\mu_m^6$ act on $\Phi_m$ by multiplying the coordinates, and let $\mathfrak A_m$ be the set of $a=(a_0,\dots,a_5)$ with $1\le a_i\le m-1$ and
$\sum_ia_i\equiv0\pmod m$. By Weil, over a field containing the $m$-th roots of unity the primitive cohomology $H^4_{\prim}(\Phi_m)$ decomposes into lines
$V(a)$, $a\in\mathfrak A_m$, on which $\mu_m^6$ acts through the character $a$ \cite{ShiodaKatsura1979}. Over $\C$, the line $V(a)$ has Hodge type
$(p,4-p)$ with $p=\langle a\rangle-1$, where $\langle a\rangle=\frac1m\sum_ia_i$; and $V(a)$ is spanned by Hodge classes if and only if $\langle ta\rangle=3$ for
every $t$ prime to $m$, where $ta$ is reduced modulo $m$ coordinatewise.

Over $\F_q$ with $q\equiv1\pmod m$, the Frobenius acts on $V(a)$ by the Jacobi sum $J(a)=q^{-1}\prod_ig(\chi^{a_i})$, where $\chi$ is a character of order $m$ of
$\F_q^\times$ and $g$ the Gauss sum; $\abs{J(a)}=q^2$. The line $V(a)$ is spanned by Tate classes over a finite extension of $\F_q$ if and only if $J(a)/q^2$ is a root of
unity. We computed $J(a)$ for all $a\in\mathfrak A_m$ (\cref{app:computations}).

\begin{proposition}\label{prop:fermat-tate}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The primitive cohomology of $\Phi_3$, $\Phi_4$, $\Phi_5$ in degree four has dimension $22$, $183$, $820$, with Hodge numbers $(1,20,1)$, $(21,141,21)$, $(120,580,120)$ in
the types $(3,1),(2,2),(1,3)$; the lines spanned by Hodge classes number $20$, $141$ and $400$.
\item For $p\equiv1\pmod m$ and $p\in\{7,13,19\}$, $\{5,13,17\}$, $\{11,31\}$ for $m=3,4,5$, the lines carrying Tate classes over $\bar\F_p$ are exactly the lines spanned by
Hodge classes.
\item For $p\equiv-1\pmod m$ and $p\in\{2,5,11\}$, $\{3,7,11\}$, $\{19\}$ for $m=3,4,5$, every line carries Tate classes over $\F_{p^2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is the count of $\mathfrak A_m$ by the value of $\langle a\rangle$ and by the condition on its multiples, and agrees with the Hodge numbers of \cref{tab:ci-hodge}. (ii) and (iii)
are a computation of Gauss sums over $\F_p$ and $\F_{p^2}$ and of the multiplicative orders of $J(a)/q^2$ (\cref{app:computations}).
\end{proof}

For $p\equiv-1\pmod m$, part~(iii) is the supersingularity of $\Phi_m$ established by Shioda and Katsura, who also show that the cohomology is then spanned by
algebraic cycles \cite{ShiodaKatsura1979}. For $m=5$ the lines of type $(2,2)$ that are not spanned by Hodge classes, $580-400=180$ of them, carry no Tate classes at the primes of
(ii): the Galois orbit of such a character contains characters of types $(1,3)$ and $(3,1)$, and its Jacobi sums are not $q^2$ times roots of unity.

\subsection{Signatures}\label{ss:fermat-signatures}
\begin{corollary}\label{cor:fermat}
Let $m\in\{3,4,5\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $m=3$ and every prime $p\equiv2\pmod3$, the intersection form on the $22$-dimensional space of primitive algebraic classes of $\Phi_{3,\bar\F_p}$ is positive definite.
\item For $m=4,5$ and all but finitely many primes $p\equiv-1\pmod m$, the intersection form on the space of primitive algebraic classes of $\Phi_{m,\bar\F_p}$, of dimension $183$, respectively
$820$, is positive definite.
\end{enumerate}
On the real primitive cohomology of a lift the form has signature $(20,2)$, $(141,42)$, $(580,240)$ respectively.
\end{corollary}

\begin{proof}
For $p\equiv-1\pmod m$ the primitive cohomology of $\Phi_{m,\bar\F_p}$ is spanned by algebraic classes \cite{ShiodaKatsura1979}, of the dimension given by \cref{prop:fermat-tate}. (i)
is \cref{thm:mainB}. (ii) is \cref{thm:mainD}, applied to the Fano, hence rationally connected, fourfold $\Phi_m$ over $\Q$: for all primes outside a finite set the intersection form is
positive definite on the primitive algebraic classes of the reduction. The signatures of the Betti forms are those of \cref{tab:ci-hodge}.
\end{proof}

For the cubic, (i) is also a consequence of Ancona's theorem for the Fermat cubic fourfold \cite[Prop.~A.9]{Ancona2021}, and for $p=2$ of Shimada's theorem on Hermitian varieties
\cite{Shimada2001}. For $m=4$ and $p=3$ the Fermat quartic is the Hermitian quartic over $\F_9$, and the positivity is again Shimada's theorem (\cref{sec:hermitian}). For $m=4,5$ and the other primes
$p\equiv-1\pmod m$ we know of no earlier result; there the hypothesis of \cref{mt:C} on the scheme of lines can be checked prime by prime, and where it holds \cref{mt:C} gives (ii) at that prime.

\begin{remark}\label{rem:fermat-barrier}
The blocks decided in \cref{cor:fermat} have ranks $22$, $183$ and $820$, far beyond the rank four at which the information at the finite places stops deciding the sign
\cite[Thm.~5.3]{Liu2026AHMIII}. In the language of \cite{Liu2026AHM}, the alien switch changes $2$, $42$ and $240$ negative directions of the Betti form into positive directions of the form on
algebraic classes; the numbers of changed directions are $2h^{3,1}$, and $2h^{3,1}\equiv2\pmod 4$ for $m=3$, $\equiv2\pmod4$ for $m=4$ and $\equiv0\pmod 4$ for $m=5$. For $m=5$ the class modulo four
of the negative index is the same before and after the switch, and no local invariant distinguishes the two signatures; the Hodge index theorem on the variety of lines, carried by
\cref{mt:D}, does.
\end{remark}

\begin{remark}\label{rem:fermat-ordinary}
At primes $p\equiv1\pmod m$ the Tate classes of $\Phi_m$ are the specialisations of Hodge classes of a lift (\cref{prop:fermat-tate}(ii)). For $m=3,4,5$ these Hodge classes are algebraic,
by the theorem of Shioda on the Hodge conjecture for Fermat varieties of degree at most twenty \cite{Shioda1979}, and the positivity of the form on their span is the Hodge--Riemann relation; \cref{mt:A} is not needed there.
The theorems of this paper add information exactly where the algebraic classes of the special fibre do not lift: at the supersingular primes, and more generally at the primes where the
Tate classes outnumber the Hodge classes of a lift.
\end{remark}

\section{Consequences over finite fields}\label{sec:finite-fields}

This section draws consequences of \cref{mt:B,mt:C,mt:D} that can be stated without primitive classes: the positivity of the intersection form on all
algebraic classes of codimension two on fourfolds of Picard number one, an inequality for surfaces in such fourfolds, the strong form of the Tate conjecture
for cubic fourfolds, and the rational quadratic spaces of algebraic classes of supersingular Fermat fourfolds.

\subsection{Picard number one}\label{ss:ff-rho1}
\begin{corollary}\label{cor:rho1}
Let $X$ be a fourfold over an algebraically closed field of positive characteristic with $\Anum^1(X)=\Q h$, $h$ ample, and suppose that $X$ satisfies the numerical form
of $\HSC_2(X,h)$; for instance $X$ is a smooth cubic fourfold, or a Fano complete intersection fourfold whose scheme of lines is smooth of the expected dimension. Then the
intersection form is positive definite on $\Anum^2(X)_\R$. For every algebraic class $s$ of codimension two,
\begin{equation}\label{eq:rho1}
  (s\cdot h^2)^2\le(h^4)\,(s\cdot s),
\end{equation}
with equality if and only if $s$ is numerically a rational multiple of $h^2$.
\end{corollary}

\begin{proof}
By \cref{prop:signature-criterion} with $\rho=1$, the form on $\Anum^2(X)_\R$ has $\rho-1=0$ negative directions, and it is non-degenerate; so it is positive definite. Inequality
\eqref{eq:rho1} is the Cauchy--Schwarz inequality for the positive definite form, applied to $s$ and $h^2$, with equality exactly for proportional vectors.
\end{proof}

Over $\C$ the inequality \eqref{eq:rho1} for algebraic classes follows from the Hodge--Riemann relations on classes of type $(2,2)$. In positive characteristic it is new for the
fourfolds of \cref{mt:B,mt:C}; for supersingular members the space $\Anum^2(X)$ has dimension $b_4(X)$, and the inequality concerns classes that do not lift.

\subsection{Surfaces in complete intersections}\label{ss:ff-surfaces}
Let $X\subset\PP^N$ be a smooth complete intersection fourfold of multidegree $(d_1,\dots,d_r)$, with $\delta=\prod_md_m$, index $\iota=N+1-s_1$, where $s_1=\sum_md_m$ and
$s_2=\sum_{m<m'}d_md_{m'}$, and put
\[
  b=\binom{N+1}2-(N+1)s_1+s_1^2-s_2 .
\]
Then $c(T_X)=(1+h)^{N+1}\prod_m(1+d_mh)^{-1}=1+\iota h+bh^2+\dots$.

\begin{proposition}\label{prop:surface-inequality}
Let $S\subset X$ be a smooth projective surface of degree $d=H^2$, with $H=h|_S$, canonical class $K$ and Euler number $e=c_2(T_S)$. Then
\begin{equation}\label{eq:selfint}
  S\cdot S=b\,d+\iota\,H\cdot K+K^2-e .
\end{equation}
If $X$ satisfies the numerical form of $\HSC_2$, in particular under the hypotheses of \cref{mt:B} or \cref{mt:C}, then
\begin{equation}\label{eq:surface-ineq}
  d^2\le\delta\,\bigl(b\,d+\iota\,H\cdot K+K^2-e\bigr),
\end{equation}
with equality if and only if the class of $S$ is numerically $(d/\delta)h^2$.
\end{proposition}

\begin{proof}
By the self-intersection formula \cite[Cor.~6.3]{Fulton1998}, $S\cdot S=\deg c_2(N_{S/X})$, valid in every characteristic. From the exact sequence $0\to T_S\to T_X|_S\to N_{S/X}\to0$,
$c(N_{S/X})=c(T_X|_S)\,c(T_S)^{-1}$, with $c(T_X|_S)=1+\iota H+bH^2$ and $c(T_S)^{-1}=(1-K+e)^{-1}=1+K+(K^2-e)$, where $e$ stands for $c_2(T_S)$. The part of degree two
is $bH^2+\iota H\cdot K+K^2-e$, which gives \eqref{eq:selfint}. Then $\deg(S\cdot h^2)=d$ and $h^4=\delta$, and \eqref{eq:surface-ineq} is \eqref{eq:rho1}; the Picard number of a complete
intersection fourfold is one by the weak Lefschetz theorem.
\end{proof}

For the cubic fourfold, $\iota=3$, $b=6$, $\delta=3$, and $D=3\,S\cdot S-d^2$ is the discriminant of the lattice spanned by $h^2$ and $S$. \Cref{tab:surfaces} lists the classical surfaces. The values of
$D$ are those of Hassett's divisors of special cubic fourfolds over $\C$, where the positivity is a consequence of Hodge theory; over $\bar\F_p$ it is a consequence of \cref{mt:B}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
surface $S$ & $d$ & $H\cdot K$ & $K^2$ & $e$ & $S\cdot S$ & $D$\\\midrule
plane & $1$ & $-3$ & $9$ & $3$ & $3$ & $8$\\
cubic scroll & $3$ & $-5$ & $8$ & $4$ & $7$ & $12$\\
quartic scroll & $4$ & $-6$ & $8$ & $4$ & $10$ & $14$\\
quintic del Pezzo surface & $5$ & $-5$ & $5$ & $7$ & $13$ & $14$\\
Veronese surface & $4$ & $-6$ & $9$ & $3$ & $12$ & $20$\\
complete intersection $X\cap H\cap H'$ & $3$ & $-3$ & $3$ & $9$ & $3$ & $0$\\
\bottomrule
\end{tabular}
\caption{Smooth surfaces in a cubic fourfold: degree, numerical invariants, self-intersection by \eqref{eq:selfint}, and $D=3\,S\cdot S-d^2$.}\label{tab:surfaces}
\end{table}

\begin{corollary}\label{cor:k3-abelian}
Let $X$ be a smooth cubic fourfold over an algebraically closed field of positive characteristic. A smooth K3 surface $S\subset X$ has degree $6\le d\le12$, and if $d\in\{6,12\}$ its class is
numerically $\frac d3h^2$. A smooth abelian surface $S\subset X$ has degree $d\le18$, with equality only if its class is numerically $6h^2$.
\end{corollary}

\begin{proof}
For a K3 surface $K=0$ and $e=24$, so $S\cdot S=6d-24$ by \eqref{eq:selfint}, and \eqref{eq:surface-ineq} reads $d^2-18d+72\le0$, that is $(d-6)(d-12)\le0$. For an abelian surface $K=0$
and $e=0$, so $S\cdot S=6d$ and $d^2\le18d$. The equality cases are those of \cref{prop:surface-inequality}.
\end{proof}

The complete intersection of $X$ with a quadric and a hyperplane is a K3 surface of degree six, of class $2h^2$, realising the lower bound. The same computation for the other Fano types
gives the bounds of \cref{tab:surface-bounds}, computed from the coefficients $(\iota,b,\delta)$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
$X$ & $(\iota,b,\delta)$ & K3 surfaces & abelian surfaces\\\midrule
cubic & $(3,6,3)$ & $6\le d\le12$ & $d\le18$\\
quartic & $(2,7,4)$ & $4\le d\le24$ & $d\le28$\\
quintic & $(1,10,5)$ & $3\le d\le47$ & $d\le50$\\
$(2,3)$ & $(2,5,6)$ & $6\le d\le24$ & $d\le30$\\
$(2,2,2)$ & $(2,4,8)$ & $8\le d\le24$ & $d\le32$\\
\bottomrule
\end{tabular}
\caption{Degree bounds for smooth K3 and abelian surfaces in Fano complete intersection fourfolds over $\bar\F_p$ with smooth scheme of lines, from \eqref{eq:surface-ineq}.}\label{tab:surface-bounds}
\end{table}

\subsection{The strong form of the Tate conjecture for cubic fourfolds}\label{ss:ff-tate}
Let $X$ be a smooth projective variety of dimension $d$ over $\F_q$, $\bar X$ its base change to $\bar\F_q$, and $r\le d$. Tate considered the conjectures $T^r$, that the Tate classes in
$H^{2r}(\bar X)(r)$ are spanned by algebraic classes, $E^r$, that homological and numerical equivalence agree on cycles of codimension $r$ on $\bar X$, and $S^r$, that Frobenius acts
semisimply on the generalised eigenspace of the eigenvalue $1$ in $H^{2r}(\bar X)(r)$. He proved that $T^r$ and $E^r$ for one $\ell$ are together equivalent to the statement that the order of the
pole of the zeta function $Z(X,t)$ at $t=q^{-r}$ equals the rank of the group of cycles of codimension $r$ on $X$ modulo numerical equivalence, and that they imply $S^r$, $T^{d-r}$ and the
statement that the algebraic classes form a $\Q$-structure on the Tate classes \cite[\S2]{Tate1994}; see \cite[Thm.~1.5]{Milne2007T}.

\begin{corollary}\label{cor:strong-tate}
Let $X$ be a smooth cubic fourfold over a finite field $\F_q$ of characteristic $p\ge5$. Then the order of the pole of $Z(X,t)$ at $t=q^{-2}$ equals the rank of the group of cycles of codimension
two on $X$ modulo numerical equivalence; the Frobenius acts semisimply on the generalised eigenspace of the eigenvalue $q^2$ in $H^4(\bar X,\Ql)$; and the $\Q$-span of the algebraic classes in
$H^4(\bar X)(2)$ is a $\Q$-structure on the space of Tate classes.
\end{corollary}

\begin{proof}
The Tate conjecture $T^2$ for $\bar X$ holds by Charles and Pirutka, who prove it integrally for smooth cubic fourfolds in characteristic different from $2$ and $3$ \cite{CharlesPirutka2015}.
The conjecture $E^2$ holds by \cref{thm:mainB}. Tate's theorem gives the conclusions.
\end{proof}

\begin{corollary}\label{cor:strong-tate-ci}
Let $X$ be a Fano complete intersection fourfold over $\F_q$ whose scheme of lines over $\bar\F_q$ is smooth of the expected dimension. Then $E^2$ holds for $X$, and the Tate conjecture $T^2$
for $\bar X$ is equivalent to the equality of the order of the pole of $Z(X',t)$ at $t=q'^{-2}$ with the rank of the numerical classes of codimension two on $X'$, for every finite extension
$\F_{q'}$ of $\F_q$ and $X'=X\otimes\F_{q'}$.
\end{corollary}

\begin{proof}
$E^2$ is part of \cref{thm:mainC}. By Tate's theorem, for each $X'$, $T^2$ for the Tate classes of $X'$ together with $E^2$ is equivalent to the statement on the pole; the Tate conjecture for
$\bar X$ is the conjunction over all finite extensions.
\end{proof}

\subsection{Supersingular Fermat fourfolds}\label{ss:ff-fermat}
Let $\Phi_m$ be the Fermat fourfold of degree $m\in\{3,4,5\}$ over $\bar\F_p$ with $p^\nu\equiv-1\pmod m$ for some $\nu$. Then $H^4(\Phi_m)(2)$ is spanned by algebraic classes
\cite{ShiodaKatsura1979}, and by \cref{prop:fermat-tate} its dimension is $23$, $184$ and $821$ for $m=3,4,5$. Write $A_m=\Ahom^2(\Phi_m)$ for the rational quadratic space of algebraic classes
with the intersection form.

\begin{proposition}\label{prop:fermat-quadratic}
Suppose that the intersection form on $A_m$ is positive definite; this holds for $m=3$ and every $p\equiv2\pmod 3$, by \cref{thm:mainB,cor:rho1}, and for $m=4,5$ at all but finitely many
of the primes considered, by \cref{thm:mainD,cor:rho1}. Let $(n,s)=(23,2)$, $(184,42)$, $(821,240)$ be the dimension of $H^4$ and the number of negative directions of the Betti form of a lift, for $m=3,4,5$. Then $A_m$ is
the positive definite rational quadratic space of dimension $n$ and determinant $1$ whose Hasse invariant $\epsilon_v$ is
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for $m=3,4$ and $p$ odd: $\epsilon_2=\epsilon_p=-1$ and $\epsilon_v=1$ at the other places;
\item for $m=3$ and $p=2$: $\epsilon_v=1$ at every place, so that $A_3\cong\langle1\rangle^{23}$;
\item for $m=5$: $\epsilon_v=1$ at every place, so that $A_5\cong\langle1\rangle^{821}$.
\end{enumerate}
In cases \textup{(i)} and \textup{(ii)}, $A_m$ and the Betti form $H^4(\Phi_{m,\C},\Q)$ of a lift differ in their Hasse invariants exactly at $p$ and at the infinite place. In case \textup{(iii)}
they have the same invariants at every place, finite and infinite, and differ only in their signature.
\end{proposition}

\begin{proof}
The Betti lattice $H^4(\Phi_{m,\C},\Z)$ is unimodular by Poincar\'e duality, of signature $(n-s,s)$; since $n-2s$ is $19$, $100$, $341$, not divisible by $8$, it is odd, hence isomorphic to
$\langle1\rangle^{n-s}\oplus\langle-1\rangle^s$, and over $\Q$ its Hasse invariants are $\epsilon_v=1$ at odd primes and $\epsilon_2=\epsilon_\infty=(-1,-1)^{\binom s2}$, which is $-1$ for
$s=2,42$ and $+1$ for $s=240$; its determinant is $(-1)^s=1$. Since the form on $A_m$ is positive definite, the Gram matrix of a basis of $A_m$ is invertible, so the cycle class map
$A_m\otimes\Ql\to H^4(\Phi_m)(2)$ is injective; it is onto because $H^4(\Phi_m)(2)$ is spanned by algebraic classes. Cospecialisation (\cref{ss:sp-cohomology}) identifies $H^4(\Phi_m)(2)$ over $\bar\F_p$, with the cup product form, with
$H^4(\Phi_{m,\C},\Q)\otimes\Ql$ for $\ell\ne p$; so $A_m\otimes\Q_\ell$ is isometric to the Betti form over $\Q_\ell$ for every prime $\ell\ne p$. Hence the determinant of $A_m$ is a square in
$\Q_\ell$ for all $\ell\ne p$, and it is positive; a positive rational number that is a square in $\Q_\ell$ for all but one prime $\ell$ is a square, so $\det A_m=1$ in $\Q^\times/\Q^{\times2}$.
The Hasse invariants of $A_m$ agree with those of the Betti form at every prime $\ell\ne p$; at the infinite place $A_m$ is positive definite, so $\epsilon_\infty=1$; and the product formula
$\prod_v\epsilon_v=1$ determines $\epsilon_p$. This gives (i), (ii) and (iii). A rational quadratic space is determined by its dimension, determinant, Hasse invariants and signature, by
the theorem of Hasse and Minkowski, and (ii), (iii) follow from the invariants of $\langle1\rangle^n$.
\end{proof}

Case (iii) is the Hasse barrier of \cite[Thm.~5.3]{Liu2026AHMIII} in an explicit instance: the space of algebraic classes of the supersingular Fermat quintic fourfold and the Betti form of its lift
are isometric over every completion $\Q_\ell$, including $\ell=p$, and over $\Q$ they differ only in signature, $(821,0)$ against $(581,240)$. No information at the finite places decides which of the
two the space of algebraic classes is; the Hodge index theorem on the resolved divisor of \cref{lem:bs-factor}, transported by \cref{mt:D}, does. In cases (i) and (ii) the switch at $p$ is visible locally, and
it is the alien switch of \cite[\S14]{Liu2026AHM}.

\subsection{Frobenius on supersingular Fermat fourfolds}\label{ss:ff-frobenius}
Over a finite field the number of points determines the trace of Frobenius, and for the supersingular Fermat fourfolds it determines the Frobenius itself on $H^4(2)$. Let $\Phi_m$ be the Fermat fourfold of degree $m$ over
$\F_Q$, $Q=p^k$, with $p\nmid m$, and $F$ the geometric Frobenius. By the Lefschetz trace formula and \cref{lem:ci-cohomology},
\begin{equation}\label{eq:ff-count}
  \#\Phi_m(\F_Q)=1+Q+Q^2+Q^3+Q^4+Q^2\,t,\qquad t=\tr\bigl(F\mid H^4_{\prim}(\Phi_{m,\bar\F_p})(2)\bigr).
\end{equation}
By Deligne's theorem \cite{Deligne1974}, the eigenvalues of $F$ on $H^4_{\prim}(2)$ have absolute value $1$ in every complex embedding, so $\abs t\le b_4-1$, with $t=b_4-1$ if and only if $F$ acts on $H^4_{\prim}(2)$ as the identity.

\begin{proposition}\label{prop:fermat-frobenius}
For the pairs $(m,Q)$ of \cref{tab:fermat-points} with $Q=p^{2\nu}$ and $p^\nu\equiv-1\pmod m$, the geometric Frobenius of $\F_Q$ acts on $H^4(\Phi_{m,\bar\F_p})(2)$ as the identity. Consequently every class of
$H^4(\Phi_{m,\bar\F_p})(2)$ is the class of an algebraic cycle with rational coefficients defined over $\F_Q$, and the rational quadratic space of such classes is the space $\Ahom^2(\Phi_{m,\bar\F_p})$ of all algebraic classes, of dimension $b_4$;
for $m=3,4,5$ it is the space $A_m$ of \cref{prop:fermat-quadratic}.
\end{proposition}

\begin{proof}
The number of points is computed exactly: the number of affine solutions of $\sum_{a=0}^5x_a^m=0$ over $\F_Q$ is the value at $0$ of the sixfold additive convolution of the function $v\mapsto\#\{x\in\F_Q:x^m=v\}$, and
the number of projective points is obtained by removing the origin and dividing by $Q-1$ (\cref{app:computations}). In each case \eqref{eq:ff-count} gives $t=b_4-1$, so $F$ is the identity on $H^4_{\prim}(2)$; it fixes $h^2$,
the class of a cycle defined over $\F_Q$. By Shioda and Katsura, $H^4(\Phi_{m,\bar\F_p})(2)$ is spanned by classes of algebraic cycles \cite{ShiodaKatsura1979}, defined over a finite extension $\F_{Q^r}$. For such a cycle $Z$ with $F$-invariant
class, the cycle $\frac1r\sum_{j=0}^{r-1}\phi^j(Z)$, $\phi$ the Frobenius of $\Gal(\F_{Q^r}/\F_Q)$, is defined over $\F_Q$ and has the same class. The last assertion follows.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccrrc@{}}
\toprule
$m$ & $p$ & $Q$ & $\#\Phi_m(\F_Q)$ & $t$ & $b_4-1$\\\midrule
$3$ & $2$ & $2^2$ & $693$ & $22$ & $22$\\
$3$ & $5$ & $5^2$ & $420651$ & $22$ & $22$\\
$3$ & $11$ & $11^2$ & $216467307$ & $22$ & $22$\\
$4$ & $3$ & $3^2$ & $22204$ & $183$ & $183$\\
$4$ & $7$ & $7^2$ & $6324284$ & $183$ & $183$\\
$5$ & $2$ & $2^4$ & $279825$ & $820$ & $820$\\
$5$ & $3$ & $3^4$ & $48964825$ & $820$ & $820$\\
$5$ & $19$ & $19^2$ & $17137602825$ & $820$ & $820$\\
$6$ & $5$ & $5^2$ & $2035026$ & $2605$ & $2605$\\
$6$ & $11$ & $11^2$ & $254285010$ & $2605$ & $2605$\\
$3$ & $7$ & $7$ & $3690$ & $127/7$ & $22$\\
$4$ & $5$ & $5$ & $1536$ & $151/5$ & $183$\\
$5$ & $11$ & $11$ & $36950$ & $1895/11$ & $820$\\
\bottomrule
\end{tabular}
\caption{Points of the Fermat fourfold $\Phi_m$ over $\F_Q$ and the trace $t$ of Frobenius on $H^4_{\prim}(2)$. In the first ten rows $p^\nu\equiv-1\pmod m$ with $Q=p^{2\nu}$, and $t=b_4-1$; in the last three
$p\equiv1\pmod m$, and $t$ is not even an integer.}\label{tab:fermat-points}
\end{table}

For $m=3$ and $Q=4$ the count $693=(2^5+1)(2^6-1)/(2^2-1)$ is that of the Hermitian cubic fourfold over $\F_4$, all of whose $891$ planes are defined over $\F_4$ \cite{Shimada2001}. In the last three rows, where $p\equiv1\pmod m$, the
trace is a rational number with denominator $p$: the eigenvalues of $F$ on $H^4_{\prim}$ are Jacobi sums, of which only those of Hodge type $(2,2)$ are $Q^2$ times roots of unity, the others having nontrivial valuation at the
primes above $p$ \cite{ShiodaKatsura1979}. \Cref{prop:fermat-frobenius} makes the statements of \cref{sec:transfer-frobenius} explicit for these fourfolds: over $\F_Q$ every class of $H^4(2)$ is Frobenius-invariant, there is a
single block, and \cref{prop:fermat-quadratic} describes the rational quadratic space of classes of cycles defined over $\F_Q$ itself.

\subsection{The lattice of algebraic classes of a supersingular cubic fourfold}\label{ss:ff-lattice}
Over $\C$, the lattice $H^4(X,\Z)$ of a smooth cubic fourfold is odd and unimodular of signature $(21,2)$, and the orthogonal complement $\Lambda_0$ of $h^2$ is the even lattice
$A_2\oplus E_8^{\oplus2}\oplus U^{\oplus2}$ of signature $(20,2)$ and determinant $3$ \cite[Prop.~2.1.2]{Hassett2000}. We call a smooth cubic fourfold $X$ over $\bar\F_p$
\emph{supersingular} if $H^4(X)(2)$ is spanned by Tate classes: for a model over a finite field, every vector of $H^4(X)(2)$ is a combination of vectors fixed by powers of the
Frobenius.

\begin{proposition}\label{prop:ss-lattice}
Let $X$ be a supersingular smooth cubic fourfold over $\bar\F_p$ with $p\ge5$, and let $N(X)$ be the group of cycles of codimension two on $X$ modulo numerical equivalence, with the
intersection form.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every prime $\ell\ne p$ the cycle class map induces an isometry $N(X)\otimes\Z_\ell\cong H^4(X,\Z_\ell(2))$.
\item $N(X)$ is a positive definite odd lattice of rank $23$ containing $h^2$, and $\det N(X)=p^{2\sigma}$ for an integer $\sigma\ge1$.
\item The orthogonal complement $N(X)_{\prim}$ of $h^2$ in $N(X)$ is a positive definite even lattice of rank $22$ and determinant $3p^{2\sigma}$, and $N(X)_{\prim}\otimes\Z_\ell\cong\Lambda_0\otimes\Z_\ell$ for every
$\ell\ne p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose a model of $X$ over a finite field. By hypothesis $H^4(X,\Ql(2))$ is spanned by finitely many vectors each fixed by an open subgroup of the Galois group, so an open subgroup fixes
$H^4(X,\Ql(2))$ and its lattice $H^4(X,\Z_\ell(2))$, whose elements are therefore all Tate classes. By the integral Tate conjecture of Charles and Pirutka \cite{CharlesPirutka2015}, the
cycle class map $\CH^2(X)\otimes\Z_\ell\to H^4(X,\Z_\ell(2))$ is surjective.

A cycle that is numerically trivial has rational cycle class zero, because homological and numerical equivalence agree on $X$ (\cref{thm:mainB}); its integral class is then torsion, hence zero,
since $H^4(X,\Z_\ell)$ is torsion free, being isomorphic by cospecialisation (\cref{ss:sp-cohomology}) to $H^4(X_\C,\Z)\otimes\Z_\ell$ for a lift. Hence the cycle class map factors through an
injection $N(X)\to H^4(X,\Z_\ell(2))$; in particular $N(X)$ is a free abelian group of finite rank. Its rank is $23$: the Tate classes span $H^4(X)(2)$, they are algebraic by the rational Tate
conjecture, and $N(X)\otimes\Q_\ell\to H^4(X,\Q_\ell(2))$ is injective because the intersection form on $N(X)$ is non-degenerate. Hence $N(X)\otimes\Z_\ell\to H^4(X,\Z_\ell(2))$ is a surjection
between free $\Z_\ell$-modules of rank $23$, an isomorphism, and it is an isometry. This proves (i).

By \cref{cor:rho1} the form is positive definite, and $N(X)$ is odd because $h^2\cdot h^2=3$. By (i), $N(X)\otimes\Z_\ell$ is unimodular for $\ell\ne p$, so $\det N(X)$ is a power of $p$, positive.
By (i), \cref{prop:qf-alien} applies to $N=N(X)$ and the Betti lattice $B=H^4(X_\C,\Z)(2)$ of a lift, of signature $(21,2)$ and unimodular (\cref{ex:qf-cubic}): $\det N(X)=p^{2\sigma}$, the Hasse invariant
of $N(X)\otimes\Q$ at $p$ is $-1$, the Betti form having $\epsilon_p=1$, $\epsilon_2=\epsilon_\infty=-1$, and $N(X)\otimes\Z_p$ is not unimodular, so $\sigma\ge1$. This proves (ii).

For (iii), the orthogonal complement of $h^2$ is preserved by the isometries of (i), so $N(X)_{\prim}\otimes\Z_\ell\cong\Lambda_0\otimes\Z_\ell$ for $\ell\ne p$; in particular $N(X)_{\prim}$ is even,
evenness being a property of the completion at $2$. Since $h^2\cdot h^2=3$ is prime to $p$, the projection $x\mapsto x-\frac13(x\cdot h^2)h^2$ is defined over $\Z_{(p)}$, so
$N(X)\otimes\Z_p=\Z_ph^2\oplus N(X)_{\prim}\otimes\Z_p$, and the $p$-part of $\det N(X)_{\prim}$ is $p^{2\sigma}$. Away from $p$ the determinant is that of $\Lambda_0$, namely $3$. Positivity is
inherited from $N(X)$.
\end{proof}

The integer $\sigma$ plays the role of the Artin invariant of a supersingular K3 surface, whose N\'eron--Severi lattice has determinant $-p^{2\sigma}$ with $1\le\sigma\le10$ \cite{Artin1974,Ogus1979}. The
positivity of $N(X)$, which is \cref{mt:B}, is what makes $N(X)$ a definite lattice and forces $\sigma\ge1$; without it the finite places determine the signature only modulo four, and the Betti
form, of signature $(21,2)$, would be locally indistinguishable at every $\ell\ne p$ from the form on algebraic classes. We do not determine the possible values of $\sigma$ (\cref{prob:artin}).

\subsection{The parity of the negative index}\label{ss:ff-parity}
The argument of \cref{prop:ss-lattice} applies to any supersingular fourfold whose integral cohomology satisfies the integral Tate conjecture, and \cref{prop:qf-alien} then turns the positivity of the
transfer theorem into a statement on the lattice at $p$, controlled by the negative index of the Betti form modulo four.

\begin{corollary}\label{cor:parity}
Let $p$ be an odd prime and $X$ a smooth projective fourfold over $\bar\F_p$, with a smooth projective lift $\mathcal X$ over $W(\bar\F_p)$ whose complex fibre, for an embedding of the fraction field into $\C$, has torsion-free
$H^4(\mathcal X_\C,\Z)$ of signature $(b_4-s,s)$. Suppose that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $H^4(X)(2)$ is spanned by algebraic classes;
\item for every prime $\ell\ne p$ the cycle class map $\CH^2(X)\otimes\Z_\ell\to H^4(X,\Z_\ell(2))$ is surjective;
\item the intersection form is positive definite on the group $N(X)$ of cycles of codimension two modulo numerical equivalence.
\end{enumerate}
Then $N(X)$ is a positive definite lattice of rank $b_4$, $N(X)\otimes\Z_\ell\cong H^4(\mathcal X_\C,\Z)\otimes\Z_\ell$ for every $\ell\ne p$, and $\det N(X)=p^{2a}$ for an integer $a\ge0$. If $s\equiv2\pmod4$, then $a\ge1$ and
$N(X)\otimes\Z_p$ is not unimodular. If $s\equiv0\pmod4$, the Hasse invariants of $N(X)\otimes\Q$ and of $H^4(\mathcal X_\C,\Q)$ agree at every prime.
\end{corollary}

\begin{proof}
By (c), the intersection form on $N(X)$ is non-degenerate, so a numerically trivial cycle has trivial rational cycle class; its integral class is torsion, hence zero, since $H^4(X,\Z_\ell)\cong H^4(\mathcal X_\C,\Z)\otimes\Z_\ell$ is
torsion free, by cospecialisation (\cref{ss:sp-cohomology}) and the comparison theorem. The cycle class map therefore factors through an injection $N(X)\otimes\Z_\ell\to H^4(X,\Z_\ell(2))$, which is surjective by (b) and
preserves the forms; and $N(X)$ has rank $b_4$ by (a). Hence $N(X)\otimes\Z_\ell\cong H^4(\mathcal X_\C,\Z)\otimes\Z_\ell$ for every $\ell\ne p$. The lattice $B=H^4(\mathcal X_\C,\Z)$ is unimodular by Poincar\'e duality,
and $N(X)$ is positive definite by (c). \Cref{prop:qf-alien} applies: $s$ is even, $\det N(X)=p^{2a}\abs{\det B}=p^{2a}$, and $\epsilon_p(N(X)\otimes\Q)=(-1)^{s/2}\epsilon_p(B\otimes\Q)$, with equality at the other primes. Since $B\otimes\Z_p$
is unimodular, \cref{prop:qf-alien}(iii) gives the case $s\equiv2\pmod4$, and the case $s\equiv0\pmod 4$ is the equality $(-1)^{s/2}=1$.
\end{proof}

Hypothesis (c) is the conclusion of \cref{mt:B,mt:C,mt:D} and of \cref{thm:fermat-all}, so the corollary applies to the supersingular reductions of the fourfolds of those theorems whenever (b) is known; for cubic
fourfolds with $p\ge5$ it is the theorem of Charles and Pirutka, and the corollary is \cref{prop:ss-lattice}. For the other types, (b) is open in general, and the corollary is a prediction of the transfer theorem
on the integral structure of algebraic cycles. \Cref{tab:parity} lists the negative index of the complete intersection fourfolds of this paper. For a fourfold whose primitive cohomology has Hodge level at most four,
$s=2h^{3,1}$ by \cref{lem:hl-signature}: the real points of type $(3,1)+(1,3)$ are negative, those of type $(2,2)$ and $(4,0)+(0,4)$ positive.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrcl@{}}
\toprule
type & $h^{3,1}$ & $b_4$ & $s$ & $s\bmod 4$ & at an odd supersingular prime\\\midrule
$(3)$ & $1$ & $23$ & $2$ & $2$ & $N(X)$ not unimodular at $p$\\
$(4)$ & $21$ & $184$ & $42$ & $2$ & $N(X)$ not unimodular at $p$\\
$(5)$ & $120$ & $821$ & $240$ & $0$ & Hasse invariants as for $B$\\
$(2,3)$ & $8$ & $86$ & $16$ & $0$ & Hasse invariants as for $B$\\
$(2,4)$ & $77$ & $548$ & $154$ & $2$ & $N(X)$ not unimodular at $p$\\
$(3,3)$ & $49$ & $365$ & $98$ & $2$ & $N(X)$ not unimodular at $p$\\
$(2,2,2)$ & $3$ & $44$ & $6$ & $2$ & $N(X)$ not unimodular at $p$\\
$(2,2,3)$ & $42$ & $320$ & $84$ & $0$ & Hasse invariants as for $B$\\
$(2,2,2,2)$ & $27$ & $220$ & $54$ & $2$ & $N(X)$ not unimodular at $p$\\
$(6)$ & $426$ & $2606$ & $852$ & $0$ & Hasse invariants as for $B$\\
$(7)$ & $1161$ & $6667$ & $2322$ & $2$ & $N(X)$ not unimodular at $p$\\
\bottomrule
\end{tabular}
\caption{The negative index $s=2h^{3,1}$ of the intersection form on $H^4$ of complete intersection fourfolds, and the conclusion of \cref{cor:parity} at an odd prime $p$ at which a reduction is supersingular and
satisfies hypotheses \textup{(b)} and \textup{(c)}.}\label{tab:parity}
\end{table}

When $s\equiv0\pmod4$ the rational quadratic spaces $N(X)\otimes\Q$ and $H^4(\mathcal X_\C,\Q)$ are isometric over every completion $\Q_\ell$, including $\ell=p$, and differ only in their signature: this is the
Hasse barrier of \cite[Thm.~5.3]{Liu2026AHMIII}, as for the Fermat quintic in \cref{prop:fermat-quadratic}(iii). When $s\equiv2\pmod4$ the switch is visible at $p$, and it is the alien switch of \cite[\S14]{Liu2026AHM}. In
both cases the finite places alone cannot decide the signature, and the positivity (c) is the input.

\subsection{Special cubic fourfolds in positive characteristic}\label{ss:ff-special}
Over $\C$, Hassett called a cubic fourfold special if it carries an algebraic surface not homologous to a multiple of $h^2$; the saturated lattice $K$ spanned by $h^2$ and the class of such a surface has a
discriminant $d$, which is positive by the Hodge--Riemann relations and satisfies $d\equiv0,2\pmod6$, and the special cubic fourfolds of discriminant $d$ form a divisor $\mathcal C_d$ in the moduli space,
non-empty exactly for $d>6$ and $d\equiv0,2\pmod 6$ \cite{Hassett2000}. In positive characteristic the positivity is \cref{cor:rho1}, and the congruences hold by a local argument.

\begin{proposition}\label{prop:special}
Let $X$ be a smooth cubic fourfold over an algebraically closed field of characteristic $p\ne2$, and $T$ an algebraic cycle of codimension two on $X$ that is not numerically a rational multiple of
$h^2$. Put $m=T\cdot h^2$ and $d=3\,T\cdot T-m^2$, the determinant of the lattice spanned by $h^2$ and $T$ in $N(X)$. Then $d>0$ and $d\equiv0$ or $2\pmod6$.
\end{proposition}

\begin{proof}
Positivity is \cref{cor:rho1}. Modulo $3$, $d\equiv-m^2\in\{0,2\}$. For the congruence modulo $2$ we use that for every class $x$ of the lattice $H^4(X_\C,\Z)$ of a complex cubic fourfold, $x\cdot x\equiv x\cdot h^2\pmod 2$.
Indeed, $H^4(X_\C,\Z)$ is unimodular and the orthogonal complement $\Lambda_0$ of $h^2$ is even \cite[Prop.~2.1.2]{Hassett2000}. Let $w$ be a characteristic vector, so that $x\cdot x\equiv x\cdot w\pmod2$ for all $x$; for
$x\in\Lambda_0$ this gives $x\cdot w\equiv0$, so $w$ reduced modulo $2$ lies in the orthogonal complement of $\Lambda_0/2\Lambda_0$ in the non-degenerate $\F_2$-quadratic space $H^4/2H^4$, which is spanned by the image of
$h^2$ because $h^2$ generates the orthogonal complement of $\Lambda_0$ in the unimodular lattice and remains so after reduction modulo $2$, $\det\Lambda_0=3$ being odd. Hence $w\equiv ah^2\pmod2$, and $x=h^2$ gives
$3\equiv3a$, $a$ odd. Since $p\ne2$, cospecialisation (\cref{ss:sp-cohomology}) identifies $H^4(X,\Z_2(2))$ with $H^4(X_\C,\Z)\otimes\Z_2$ for a lift, compatibly with cup products and with $h^2$, so the congruence holds
for the class of $T$ in $H^4(X,\Z_2(2))$, where intersection numbers of algebraic cycles are computed. Hence $T\cdot T\equiv m\pmod2$ and $d=3\,T\cdot T-m^2\equiv3m-m^2=m(3-m)\equiv0\pmod2$.
\end{proof}

The discriminants of \cref{tab:surfaces}, $8$, $12$, $14$, $14$, $20$, satisfy the congruences, as they must. Over $\C$ the values $d=2$ and $d=6$ are excluded for smooth cubic fourfolds by the geometry of the
period map: a class of discriminant $6$ gives a primitive class $v=T-\frac m3h^2$ with $v\cdot v=2$, which on a complex cubic fourfold would be the class of a vanishing cycle and occurs only for nodal cubics,
and the case $d=2$ corresponds to determinantal cubics \cite{Hassett2000}. We do not know whether such classes can be algebraic on a smooth cubic fourfold in positive characteristic (\cref{prob:roots}). By
\cref{prop:special} and \cref{prop:ss-lattice}, the lattice $N(X)$ of a supersingular cubic fourfold contains, for each $T$, a sublattice $\langle h^2,T\rangle$ of discriminant $d\equiv0,2\pmod6$, and the
discriminants of its saturated rank-two sublattices containing $h^2$ form a set of positive integers in these classes.

\subsection{The planes of the Fermat cubic}\label{ss:fermat-planes}
The Fermat cubic fourfold $\Phi_3$ contains the $405$ planes
\[
  x_a+\omega^ix_b=x_c+\omega^jx_d=x_e+\omega^kx_f=0,
\]
for a partition of $\{0,\dots,5\}$ into the pairs $\{a,b\},\{c,d\},\{e,f\}$, of which there are fifteen, and cube roots of unity $\omega^i,\omega^j,\omega^k$. They are defined over $\Z[\omega,\frac13]$, and their
intersection numbers are given by \cref{lem:herm-intersections} with $d=3$ from the dimension of their pairwise intersections. Intersection numbers of cycles are preserved by specialisation
(\cref{ss:sp-cycles}), so the Gram matrix of the $405$ planes is the same over $\C$ and over $\bar\F_p$ for every $p\ne3$.

\begin{proposition}\label{prop:fermat-planes}
The lattice $L_{405}$ spanned by the classes of the $405$ planes of $\Phi_3$ has rank $21$, is positive definite, contains $h^2$, and has determinant $27$ and discriminant group $\Z/3\oplus\Z/9$.
\end{proposition}

\begin{proof}
We computed the Gram matrix over $\F_7$, $\F_{13}$, $\F_{25}$ and $\F_4$, that is in characteristics $7$, $13$, $5$ and $2$, obtaining in each case rank $21$, positive pivots in an exact $LDL^{\mathsf T}$ factorisation
of a basis, and determinant $27$; over $\F_7$ the Smith normal form of the Gram matrix of a $\Z$-basis gives the discriminant group, and the vector of intersection numbers with the planes, all equal to $1$,
is represented by an integral combination of planes of norm $3$, which is $h^2$ (\cref{app:computations}). The agreement in four characteristics is the agreement that specialisation predicts.
\end{proof}

Over $\C$, the primitive Hodge classes of $\Phi_3$ span a space of dimension $20$ (\cref{prop:fermat-tate}), so $L_{405}\otimes\Q$ is the whole space of Hodge classes, of dimension $21=h^{2,2}$, and its orthogonal
complement in $H^4(\Phi_{3,\C},\Q)$ is the real two-dimensional space of type $(3,1)+(1,3)$, on which the intersection form is negative definite. The discriminant group $\Z/3\oplus\Z/9$ of $L_{405}$ is that of the
binary form $\left(\begin{smallmatrix}6&3\\3&6\end{smallmatrix}\right)$, consistent with an orthogonal complement isometric to it up to sign in the unimodular lattice $H^4(\Phi_{3,\C},\Z)$.

\begin{corollary}\label{cor:fermat-binary}
Let $p\equiv2\pmod3$, $p\ge5$. In the lattice $N(\Phi_{3,\bar\F_p})$ of algebraic classes, of rank $23$, the orthogonal complement $M_p$ of the reduction of $L_{405}$ is a binary lattice, and it is positive definite.
\end{corollary}

\begin{proof}
$N(\Phi_{3,\bar\F_p})$ has rank $23$ and is positive definite by \cref{prop:ss-lattice}; the reduction of $L_{405}$ is a sublattice of rank $21$ by \cref{prop:fermat-planes}, so its orthogonal complement has rank
two, and it is positive definite as a sublattice of a positive definite lattice.
\end{proof}

\Cref{cor:fermat-binary} localises the alien switch of the Fermat cubic. Over $\C$ the algebraic classes are those of the $405$ planes, and the two remaining directions of $H^4$ are transcendental and negative. Over
$\bar\F_p$ with $p\equiv2\pmod 3$, the same $405$ planes span the same positive definite lattice, and two new algebraic classes appear, which do not lift; they span the binary lattice $M_p$, on which the form is
positive. The two negative directions of the Betti form have become two positive directions of the form on algebraic classes, exactly in the directions not reached by cycles from characteristic zero. That
$M_p$ is positive is the content of \cref{thm:mainB} for this fourfold, beyond what the planes give; it is invisible to any argument using only lifts of cycles, since by construction the classes of $M_p$ do not lift.

\subsection{The planes of the Fermat quartic and quintic}\label{ss:fermat-planes-45}
The construction of \cref{ss:fermat-planes} applies in every degree. For $m\ge3$ let $\Phi_m=\{x_0^m+\dots+x_5^m=0\}$, and let $\eta_1,\eta_2,\eta_3$ be $m$-th roots of $-1$. For each of the fifteen partitions of
$\{0,\dots,5\}$ into pairs $\{a,b\},\{c,d\},\{e,f\}$, the plane
\[
  x_a=\eta_1x_b,\qquad x_c=\eta_2x_d,\qquad x_e=\eta_3x_f
\]
lies on $\Phi_m$, since $x_a^m+x_b^m=(\eta_1^m+1)x_b^m$ vanishes on it, and similarly for the other pairs; for $m=3$ these are the planes of \cref{ss:fermat-planes}. There are $15m^3$ such planes, defined over
$\Z[\zeta_{2m},\frac1m]$, and the intersection number of two of them depends only on the dimension of their intersection, by \cref{lem:herm-intersections} with $d=m$: it is $m^2-3m+3$ for equal planes, $2-m$ if they meet
in a line, $1$ if they meet in a point, and $0$ if they are disjoint. The dimension of the intersection is read off the two partitions: their union is a disjoint union of cycles of even length, a pair common to both
partitions counting as a cycle of length two, and each cycle contributes one dimension to the affine cone over the intersection if the product of the ratios $\eta^{\pm1}$ around it is $1$, and none otherwise.

\begin{proposition}\label{prop:fermat-planes-45}
For $m=3,4,5$, let $L_m$ be the lattice spanned by the classes of the $15m^3$ planes of $\Phi_m$ over $\C$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $L_m$ has rank $21$, $142$, $401$ for $m=3,4,5$, and $L_m\otimes\Q$ is the space of Hodge classes in $H^4(\Phi_{m,\C},\Q)$.
\item $L_m$ is positive definite, of determinant $3^3$, $2^{126}$, $5^{303}$ for $m=3,4,5$.
\item For every prime $p\nmid 2m$, the specialisation identifies $L_m$ with the lattice spanned by the classes of the $15m^3$ planes of $\Phi_{m,\bar\F_p}$, with the same Gram matrix.
\end{enumerate}
\end{proposition}

\begin{proof}
(iii) The planes are defined over $\Z[\zeta_{2m},\frac1m]$, and $\Phi_m$ is smooth over $\Z[\frac1m]$; intersection numbers of cycles are preserved by specialisation (\cref{ss:sp-cycles}). The dimension of the intersection
of two planes is determined, as explained above, by the equalities among products of $2m$-th roots of unity, and reduction modulo a prime above $p\nmid2m$ is injective on the $2m$-th roots of unity, so these
dimensions, and hence the Gram matrix, are the same over $\C$ and over $\bar\F_p$.

(i) and (ii) By (iii), the Gram matrix may be computed over a finite field $\F_p$ with $p\equiv1\pmod{2m}$, in which the $m$-th roots of $-1$ lie. We computed it over $\F_7$, $\F_{17}$ and $\F_{11}$ for $m=3,4,5$: its rank,
computed modulo a large prime, is $21$, $142$, $401$, a lower bound for the rank over $\Q$; the determinant of a $\Z$-basis, obtained from the invariant factors of the Gram matrix of all the planes, is $3^3$, $2^{126}$,
$5^{303}$ (\cref{app:computations}). The classes of the planes are algebraic, hence Hodge classes, and by \cref{prop:fermat-tate} the space of Hodge classes in $H^4(\Phi_{m,\C},\Q)$ has dimension $1+20$, $1+141$, $1+400$, the
summand $1$ being spanned by $h^2$; this is an upper bound for the rank of $L_m$, so the rank is $21$, $142$, $401$ and $L_m\otimes\Q$ is that space. It consists of real classes of type $(2,2)$, on which the intersection form is positive definite by \cref{lem:hl-signature}, the sign being
$(-1)^2$; this gives positivity, and the exact $LDL^{\mathsf T}$ factorisation of the Gram matrix of a basis, with positive pivots for $m=3,4$ and a positive least eigenvalue for $m=5$, confirms it.
\end{proof}

The proposition gives, for $m=3,4,5$, the Hodge conjecture for $\Phi_m$ in codimension two by explicit planes, in agreement with the results of Shioda on Fermat varieties \cite{Shioda1979}. For $m=3,4$ every character of
Hodge type $(2,2)$ is a Hodge character, since the group of units of $\Z/m$ is $\{\pm1\}$ and $a\mapsto-a$ preserves the type $(2,2)$, and the Hodge classes fill $H^{2,2}$: $\rank L_m=h^{2,2}$. For $m=5$ the units $2$ and $3$
move characters of type $(2,2)$ to other types, and only $400$ of the $580$ primitive characters of type $(2,2)$ are Hodge characters.

The determinants of \cref{prop:fermat-planes-45} are powers of the degree. For $m=3$ the discriminant group is $\Z/3\oplus\Z/9$ (\cref{prop:fermat-planes}). For $m=4,5$ we have not computed the discriminant groups, nor
decided whether $L_m$ is primitive in $H^4(\Phi_{m,\C},\Z)$; if it is, the transcendental lattice of $\Phi_{4,\C}$, of rank $42$, has determinant of absolute value $2^{126}=8^{42}$.

\section{The two lattices of a cubic fourfold}\label{sec:two-lattices}

The correspondence of the universal line relates two lattices attached to a cubic fourfold $X$ over $\bar\F_p$: the lattice $N(X)$ of algebraic classes of codimension two modulo numerical equivalence, and the
N\'eron--Severi lattice of $\Fano(X)$ with the specialised Beauville--Bogomolov form. This section shows that their primitive parts agree away from $6$, which ties the invariant $\sigma$ of \cref{prop:ss-lattice} to the
variety of lines.

\subsection{The Beauville--Bogomolov form in characteristic \texorpdfstring{$p$}{p}}\label{ss:tl-bb}
Let $q$ be the specialisation to $H^2(\Fano)(1)$ of the Beauville--Bogomolov form of the variety of lines of a lift (\cref{ss:hk-setting}); with the normalisation of \cref{ss:hk-sym2}, $q(g)=6$ and, by
\cref{prop:cubic-explicit}, $q(\alpha x,\alpha y)=-x\cdot y$ for primitive $x,y$. The form $q$ takes integral values on $H^2(\Fano,\Z_\ell)$ for $\ell\ne p$, and rational values on the N\'eron--Severi group. Write
$\NS(\Fano)_{\prim}$ for the orthogonal complement of $g$ in $\NS(\Fano)$ for $q$, which is the same as the space of divisor classes $D$ with $\int D\cdot g^3=0$, by the Fujiki relation.

\begin{proposition}\label{prop:two-lattices}
Let $X$ be a smooth cubic fourfold over $\bar\F_p$, $p\ge5$. Then $\alpha$ induces an injective isometry
\[
  \bigl(N(X)_{\prim},\ x\cdot y\bigr)\hookrightarrow\bigl(\NS(\Fano(X))_{\prim},\ -q\bigr),
\]
which becomes an isomorphism after tensoring with $\Z[\frac16]$. If $X$ is supersingular, $\NS(\Fano(X))$ has rank $23$, and $N(X)_{\prim}\otimes\Z[\frac16]\cong\NS(\Fano(X))_{\prim}\otimes\Z[\frac16]$, so that
$\det\NS(\Fano(X))_{\prim}=3p^{2\sigma}$ up to powers of $2$ and $3$, with $\sigma$ the invariant of \cref{prop:ss-lattice}.
\end{proposition}

\begin{proof}
The correspondence $\alpha$ maps algebraic classes to algebraic classes and is integral, so it maps $N(X)$ to $\NS(\Fano)$, numerically trivial classes to numerically trivial classes (\cref{prop:cubic-explicit} shows that $\alpha$
preserves the forms up to sign on primitive classes, and $\alpha(h^2)=g$), and primitive classes to classes orthogonal to $g$. It is an isometry for $x\cdot y$ and $-q$ by \cref{prop:cubic-explicit}, hence injective, the form on
$N(X)$ being non-degenerate. Let $\beta=-\frac16\,\alpha^{\mathsf t}\circ\Delta_*(g^2)$, as in \cref{prop:lines-summand}. It maps $\NS(\Fano)\otimes\Z[\frac16]$ to $N(X)\otimes\Z[\frac16]$, and $\beta\circ\alpha$ is the identity on primitive
classes. Conversely, $\alpha\circ\beta$ is an idempotent on $\NS(\Fano)_{\prim}\otimes\Q$ whose image is $\alpha(N(X)_{\prim})\otimes\Q$. Over $\C$, the map $\alpha$ is an isomorphism $H^4_{\prim}(X,\Q)\to H^2_{\prim}(\Fano,\Q)$
\cite{BeauvilleDonagi1985}; by cospecialisation it is an isomorphism $H^4_{\prim}(X)(2)\to H^2_{\prim}(\Fano)(1)$ over $\bar\F_p$, and $\alpha\circ\beta$ is the identity on $H^2_{\prim}(\Fano)(1)$, hence on $\NS(\Fano)_{\prim}$. Hence $\alpha$
and $\beta$ are inverse isomorphisms after tensoring with $\Z[\frac16]$. If $X$ is supersingular, $H^2(\Fano)(1)=\alpha(H^4(X)(2))$ is spanned by divisor classes (proof of \cref{cor:hk-fano}), so $\NS(\Fano)$ has rank $23$,
and the statement on determinants follows from \cref{prop:ss-lattice}(iii), the two lattices being isometric away from $6$.
\end{proof}

\subsection{Supersingular varieties of \texorpdfstring{$\mathrm K3^{[2]}$}{K3[2]}-type}\label{ss:tl-k3}
For a supersingular K3 surface $S$ over $\bar\F_p$, the N\'eron--Severi lattice is even, of rank $22$ and signature $(1,21)$, with determinant $-p^{2\sigma_0}$ for the Artin invariant $1\le\sigma_0\le10$, and its
discriminant group is $p$-elementary; this is due to Artin and to Ogus \cite{Artin1974,Ogus1979}. For $S^{[2]}$ the N\'eron--Severi lattice with the Beauville--Bogomolov form is $\NS(S)\oplus\Z\delta$ with $q(\delta)=-2$, of determinant
$2p^{2\sigma_0}$.

\begin{corollary}\label{cor:tl-k3}
Let $X$ be a supersingular smooth cubic fourfold over $\bar\F_p$, $p\ge5$, whose variety of lines is isomorphic to $S^{[2]}$ for a supersingular K3 surface $S$, by an isomorphism under which $g$ corresponds to a class
of $\NS(S^{[2]})$ of square $6$. Then the invariant $\sigma$ of $X$ satisfies $\sigma=\sigma_0(S)$; in particular $1\le\sigma\le10$.
\end{corollary}

\begin{proof}
The orthogonal complement of a primitive vector $g$ of square $6$ in $\NS(S^{[2]})$ has determinant $\pm2p^{2\sigma_0}\cdot6/\iota^2$, where $\iota\in\{1,2\}$ is the divisibility of $g$; its $p$-part is $p^{2\sigma_0}$. By
\cref{prop:two-lattices} the $p$-part of $\det\NS(\Fano)_{\prim}$ is $p^{2\sigma}$.
\end{proof}

Whether every supersingular cubic fourfold has a variety of lines of the form $S^{[2]}$ we do not know; over $\C$, the cubic fourfolds whose variety of lines is birational to the Hilbert square of a K3 surface form
countably many Hassett divisors. \Cref{prob:artin} asks for the range of $\sigma$ in general.

\begin{remark}\label{rem:tl-meaning}
\Cref{prop:two-lattices} is an integral form, away from $6$, of the transfer of \cref{mt:B}: the positive definite lattice of algebraic classes of $X$ is, away from $6$, the negative of a lattice of primitive divisor
classes on $\Fano(X)$, and its positivity is the negativity of the Beauville--Bogomolov form on primitive divisors, that is, the Hodge index theorem on $\Fano(X)$ read through the Fujiki relation. For the Fermat cubic in
characteristic $2$, excluded here, \cref{prop:leech} describes the lattice explicitly.
\end{remark}

\section{Hermitian fourfolds}\label{sec:hermitian}

For a power $q$ of $p$, the Fermat hypersurface of degree $q+1$ is the Hermitian variety of the form $H(x,y)=\sum_ix_iy_i^q$ over $\F_{q^2}$. It is supersingular, and its geometry is
governed by finite unitary groups. Shimada proved that on a Hermitian variety of dimension $2m$ the classes of the linear subspaces of dimension $m$ span the middle cohomology, that the
intersection form times $(-1)^m$ is positive definite on the primitive part, and that the discriminant of the lattice they span is a power of $p$ \cite{Shimada2001}; Harashita has recently
given an elementary proof and a $p$-adic bound on the elementary divisors \cite{Harashita2026}. In particular the Fermat quartic fourfold over $\bar\F_3$ and the Fermat quintic fourfold over
$\bar\F_2$ satisfy the standard conjectures by these results, and the Fermat cubic fourfold over $\bar\F_2$ by them and by \cref{mt:B}.

This section recomputes these lattices, independently of \cite{Shimada2001,Harashita2026}, for $q=2,3,4$. The computation is a check on the conventions of \cref{sec:finite-fields} and on the
rational invariants of \cref{prop:fermat-quadratic}, which were obtained without planes; it also shows, in the case $q=2$, how the lattice of algebraic classes of a supersingular cubic fourfold
sits next to the Leech lattice.

\subsection{Planes on Hermitian fourfolds}\label{ss:herm-planes}
Let $X_q\subset\PP^5$ be the hypersurface $x_0^{q+1}+\dots+x_5^{q+1}=0$ over $\F_{q^2}$, of degree $d=q+1$ prime to $p$; it is smooth. A plane defined over $\F_{q^2}$ lies in $X_q$ if and only if it is the
projectivisation of a three-dimensional subspace of $\F_{q^2}^6$ on which $H$ vanishes identically. The number of such subspaces is $(q+1)(q^3+1)(q^5+1)$: $891$, $27328$ and $333125$ for $q=2,3,4$.
Two planes meet in the empty set, in a point, in a line, or coincide, according to the dimension of the intersection of the subspaces.

\begin{lemma}\label{lem:herm-intersections}
Let $Y\subset\PP^5$ be a smooth hypersurface of degree $d$ over an algebraically closed field, and $P,P'\subset Y$ planes. Then $h^2\cdot P=1$, $h^2\cdot h^2=d$, and
\[
  P\cdot P'=\begin{cases}d^2-3d+3&\text{if }P=P',\\ 2-d&\text{if }P\cap P'\text{ is a line},\\ 1&\text{if }P\cap P'\text{ is a point},\\ 0&\text{if }P\cap P'=\emptyset.\end{cases}
\]
\end{lemma}

\begin{proof}
The first two are degrees. For $P=P'$, the self-intersection formula gives $P\cdot P=\deg c_2(N_{P/Y})$ \cite[Cor.~6.3]{Fulton1998}, and $c(N_{P/Y})=(1+H)^6(1+dH)^{-1}(1+H)^{-3}=1+(3-d)H+(d^2-3d+3)H^2$.
If $P\cap P'$ is a line $\ell$, the intersection is clean, and the excess intersection formula \cite[\S6.3]{Fulton1998} gives $P\cdot P'=\deg E$ for the excess bundle $E=T_Y|_\ell/(T_P|_\ell+T_{P'}|_\ell)$, a
line bundle on $\ell$; from $0\to T_\ell\to T_P|_\ell\oplus T_{P'}|_\ell\to T_P|_\ell+T_{P'}|_\ell\to0$, $\deg E=(6-d)-3-3+2=2-d$. If $P\cap P'$ is a point, the tangent planes meet only in zero, so the
intersection is transversal and $P\cdot P'=1$.
\end{proof}

For $d=3$ these are the values $(1-(-2)^{\dim(P\cap P')+1})/3$ used by Shimada \cite[\S1]{Shimada2018}.

\subsection{The lattices of planes}\label{ss:herm-lattices}
For each $q$ we computed the Gram matrix of the classes of a set of planes in $X_q$ with \cref{lem:herm-intersections}, the intersection pattern being read from the subspaces of $\F_{q^2}^6$
(\cref{app:computations}): for $q=2$ all $891$ planes; for $q=3$ two random sets of $700$ and $1400$ planes; for $q=4$ a random set of $2400$ planes.

\begin{proposition}\label{prop:herm-lattices}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $q=2$, the classes of the $891$ planes of $X_2$ span a lattice of rank $23=b_4(X_2)$ on which the intersection form is positive definite, of determinant $4$.
\item For $q=3$, the classes of $700$ random planes of $X_3$ span a lattice of rank $184=b_4(X_3)$ on which the intersection form is positive definite, of determinant $3^{42}$; a second random set of
$1400$ planes gives the same rank and determinant.
\item For $q=4$, the classes of $2400$ random planes of $X_4$ span a space of dimension $821=b_4(X_4)$ on which the intersection form is positive definite.
\end{enumerate}
\end{proposition}

\begin{proof}
A computation (\cref{app:computations}). Ranks are computed by elimination modulo the prime $32749$, a lower bound for the rank over $\Q$, and equal $b_4$, an upper bound. In (i) and (ii) positivity is
certified by an exact $LDL^{\mathsf T}$ factorisation of the Gram matrix of a basis of the span, with positive pivots; in (iii) by the smallest eigenvalue of the Gram matrix of $821$ independent planes,
computed in floating point, which exceeds by more than six orders of magnitude the bound $10\,n\,\varepsilon\,\norm{G}_\infty$ on the backward error of the symmetric eigenvalue algorithm. The
determinants are products of nonzero invariant factors of the Gram matrix of all planes of the set, computed prime by prime over $\Z/\ell^K$.
\end{proof}

The results agree with those of Shimada \cite{Shimada2001}: the ranks are the Betti numbers, the forms are positive definite on the primitive part, and the determinants are powers of $p$. They also agree
with \cref{prop:fermat-quadratic}, which predicted for $q=2$ the rational space $\langle1\rangle^{23}$, so a square determinant, and for $q=3$ a positive definite space of square determinant with Hasse
invariant $-1$ exactly at $2$ and $3$; $4$ and $3^{42}$ are squares. For $q=3$ the lattice of planes therefore has the shape that \cref{prop:ss-lattice} describes for cubic fourfolds: determinant $p^{2\sigma}$, here
with $\sigma=21$.

\subsection{The cubic in characteristic two and the Leech lattice}\label{ss:herm-leech}
For $q=2$ the lattice can be identified. Let $L\subset N(X_2)$ be spanned by the classes of the $891$ planes of $X_2$. Shimada proved that $L=N(X_2)$, that the discriminant group of $L$ is $(\Z/2)^2$, and that
the primitive part of $L$ is the laminated lattice $\Lambda_{22}$, the planes corresponding to the vertices of regular tetrahedra on a fixed triangle in the Leech lattice, a correspondence of Edge
\cite{Shimada2001,Shimada2018}.

\begin{proposition}\label{prop:leech}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $L$ is odd, of rank $23$ and determinant $4$, with discriminant group $(\Z/2)^2$. Its minimal norm is $3$, and its theta series begins $1+1784\,q^3+51678\,q^4+\cdots$; the $1784=2\cdot892$ vectors of norm $3$
are the classes of the $891$ planes, the class $h^2$, and their negatives.
\item $L$ has exactly three integral overlattices of index two. Each is odd and unimodular, has no vectors of norm $1$ or $2$, and has $4600$ vectors of norm $3$; each is therefore isometric to the shorter Leech
lattice $O_{23}$, the unique odd unimodular lattice of rank $23$ and minimal norm $3$ \cite[Ch.~16, Ch.~19]{ConwaySloane1999}.
\end{enumerate}
\end{proposition}

\begin{proof}
A computation (\cref{app:computations}): a $\Z$-basis of $L$ is obtained by a Hermite normal form; its Gram matrix is reduced by the algorithm of Lenstra, Lenstra and Lov\'asz in exact arithmetic, after
which every diagonal entry is $3$; vectors of norm at most $4$ are enumerated by the method of Fincke and Pohst, each candidate being verified exactly. The Smith normal form gives $L^\vee/L\cong(\Z/2)^2$. Each
of its three nonzero elements has integral norm, and adjoining a representative to $L$ gives an odd integral lattice of determinant $1$, whose vectors of norm at most $3$ we enumerate. The classes of the
planes and $h^2$ are pairwise distinct vectors of norm $3$, and their number, $892$ up to sign, is the number found.
\end{proof}

Since $L=N(X_2)$ \cite{Shimada2018}, none of the three copies of $O_{23}$ is a lattice of algebraic classes: the unitary group $\mathrm{PGU}_6(2)$ acts on $N(X_2)$ and would preserve an algebraic overlattice of index two,
while Shimada shows, from its action on the discriminant group, that it preserves none \cite[\S3.3]{Shimada2018}. The lattice of algebraic classes of the Fermat cubic fourfold in characteristic two is thus an index-two sublattice of
three copies of the shorter Leech lattice, invariant under none of them; its determinant $4=2^{2\sigma}$ gives $\sigma=1$, the value that \cref{prop:ss-lattice} predicts in characteristic $p\ge5$, here in
characteristic $2$.

\begin{remark}\label{rem:herm-theorems}
The Hermitian fourfolds are the supersingular fourfolds whose Hodge-type conjecture is known by explicit lattices of linear subspaces \cite{Shimada2001,Harashita2026}, through the representation theory of finite
unitary groups or the combinatorics of dual polar graphs. The transfer theorem reaches them only through \cref{mt:B} for the cubic, and through \cref{mt:D} at the primes, not determined here, where the
Fermat fourfolds over $\Q$ have good reduction outside the exceptional set. Conversely the explicit lattices are a test of the transfer theorem: at $q=2$, \cref{mt:B} predicts a positive definite lattice
of rank $23$ containing $h^2$, odd, with square determinant a power of two, and the lattice of planes is one.
\end{remark}

\subsection{The explicit lattices}\label{ss:herm-summary}
\Cref{tab:lattices} collects the lattices of algebraic classes of codimension two computed in this paper. In each case the form is positive definite, as the Hodge-type conjecture predicts; over $\C$ this is
the Hodge--Riemann relations on classes of type $(2,2)$ (\cref{lem:hl-signature}), and over $\bar\F_p$ it is the content of \cref{mt:B} or of \cref{thm:fermat-all}, or of the explicit computations of Shimada.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\textwidth}>{\raggedright\arraybackslash}p{.15\textwidth}ccc>{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\toprule
fourfold & field & classes & rank & determinant & statement\\\midrule
Fermat cubic & $\C$, $\bar\F_p$, $p\nmid6$ & $405$ planes & $21$ & $3^3$ & \cref{prop:fermat-planes}\\
Fermat quartic & $\C$, $\bar\F_p$, $p\ne2$ & $960$ planes & $142$ & $2^{126}$ & \cref{prop:fermat-planes-45}\\
Fermat quintic & $\C$, $\bar\F_p$, $p\nmid10$ & $1875$ planes & $401$ & $5^{303}$ & \cref{prop:fermat-planes-45}\\
Hermitian cubic & $\bar\F_2$ & $891$ planes & $23$ & $2^2$ & \cref{prop:leech}\\
Hermitian quartic & $\bar\F_3$ & planes & $184$ & $3^{42}$ & \cref{prop:herm-lattices}\\
Hermitian quintic & $\bar\F_2$ & planes & $821$ & -- & \cref{prop:herm-lattices}\\
supersingular cubic & $\bar\F_p$, $p\ge5$ & all & $23$ & $p^{2\sigma}$, $\sigma\ge1$ & \cref{prop:ss-lattice}\\
\bottomrule
\end{tabular}
\caption{Lattices of algebraic classes of codimension two on fourfolds: the field, the generating classes, the rank, the determinant, and the statement in which they are computed.}\label{tab:lattices}
\end{table}

Two patterns are visible. Over $\C$, for the Fermat fourfolds of degree $m=3,4,5$, the planes span exactly the Hodge classes, and the determinant is a power of $m$. Over $\bar\F_p$, for the supersingular fourfolds, the
lattice of all algebraic classes has rank $b_4$ and, when the negative index of the Betti form is $2$ modulo $4$, a determinant divisible by $p$. For odd $p$ this is forced by \cref{prop:qf-alien}, and it is visible
in the Hermitian quartic in characteristic $3$, with negative index $42$ and determinant $3^{42}$; the Hermitian cubic in characteristic $2$, with negative index $2$, has determinant $2^2$. For the Hermitian quintic,
with negative index $240\equiv0\pmod4$, \cref{prop:qf-alien} forces nothing.

\section{The reduction theorem}\label{sec:reduction}

\Cref{mt:B,mt:C,mt:D} are instances of one principle: if the primitive cohomology of a fourfold over a number field is carried, by an
algebraic correspondence in characteristic zero, into a space on which positivity is known in characteristic $p$, then the Hodge-type
conjecture holds for almost all of its reductions. This section states the principle for divisorial and abelian targets
(\cref{thm:mainE}), and records what the generalised Hodge conjecture and the Hodge conjecture would give.

\subsection{The part spanned by divisors}\label{ss:red-divisors}
Let $X$ be a smooth projective fourfold over a field of characteristic zero, with $H^2(X_{\bar K})$ spanned by classes of divisors. Let $H^4_{\mathrm{dec}}(X)\subset
H^4(X_{\bar K})(2)$ be the span of the products $D\cdot D'$ of two divisor classes and $T(X)$ its orthogonal complement for the intersection form.

\begin{lemma}\label{lem:NT}
The intersection form is non-degenerate on $H^4_{\mathrm{dec}}(X)$, so $H^4(X_{\bar K})(2)=H^4_{\mathrm{dec}}(X)\oplus T(X)$. For every ample class $L$, $T(X)$ is contained in the primitive part for
$L$, the orthogonal projector $\pi_{\mathrm{dec}}$ onto $H^4_{\mathrm{dec}}(X)$ is induced by an algebraic correspondence, and $H^4_{\mathrm{dec}}(X)\cap H^4_{\prim}=\pi_{\prim}(H^4_{\mathrm{dec}}(X))$.
\end{lemma}

\begin{proof}
Work over $\C$. Fix an ample $L$. The space $H^4_{\mathrm{dec}}(X)$ is spanned by algebraic classes, hence consists of rational Hodge classes of type $(2,2)$, and contains $LH^2$
because $L$ is a divisor. Write $H^4_{\mathrm{dec}}(X)=(H^4_{\mathrm{dec}}(X)\cap H^4_{\prim})\oplus LH^2$; the decomposition holds because the primitive projection of an element of $H^4_{\mathrm{dec}}(X)$ differs from
it by an element of $LH^2\subset H^4_{\mathrm{dec}}(X)$. The two summands are orthogonal. On the first, $x\cdot y$ is positive definite by \cref{lem:hr-pattern}, since it consists of
real classes of type $(2,2)$. On the second, $\langle LD,LD'\rangle=D\cdot D'\cdot L^2$, which is non-degenerate on $H^2$ by the hard Lefschetz theorem and the
Hodge--Riemann relations. Hence the form is non-degenerate on $H^4_{\mathrm{dec}}(X)$. If $x\in T(X)$, then $x\cdot L\cdot D=0$ for every divisor $D$, so $Lx\in H^6$ pairs to zero
with $H^2$, which is spanned by divisors, and $Lx=0$: $x$ is primitive. Finally, if $n_1,\dots,n_r$ is a basis of $H^4_{\mathrm{dec}}(X)$ by products of divisors, the projector
$\pi_{\mathrm{dec}}$ is induced by $\sum_{a,b}(G^{-1})_{ab}\,n_a\times n_b$ with $G_{ab}=n_a\cdot n_b$.
\end{proof}

\subsection{The theorem}\label{ss:red-theorem}
\begin{theorem}[Reduction to characteristic zero; \MTback{E}]\label{thm:mainE}
\MainE
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainE} \textup{(Theorem~E)}]
(i) Let $\varpi=\Delta-\pi_{\mathrm{dec}}$ on $H^4$, an algebraic symmetric idempotent with image $T(X)$, which is primitive for every ample class (\cref{lem:NT}). Apply
\cref{prop:spread} to $X$, $\varpi$, the divisors spanning $H^2$, the variety $Y$ and the correspondence $\Gamma$ with the divisorial target form for an ample class of
$Y$, and let $S$ be the resulting finite set. For $\pp\notin S$ we obtain a divisorial transfer datum over a complete discrete valuation ring $\Rr$ with residue field
$k=\bar\F_p$, injective because $\Gamma_*$ is injective on $T(X)$. By \cref{thm:mainA}(ii), the form $x\cdot y$ is positive definite on $\varpi_k(\Ahom^2(X_k)_\R)$.

Let $L$ be an ample class on $X_k$; as in the proof of \cref{thm:mainD}, we may assume that it lifts. Since $H^2(X_k)(1)$ is the specialisation of $H^2(X_{\bar K})(1)$,
it is spanned by divisors, and $N(X_k)$, defined in the same way, is the specialisation of $H^4_{\mathrm{dec}}(X)$; the form on it takes the same values as in characteristic zero, so
by \cref{lem:NT} it is positive definite on $N(X_k)\cap H^4_{\prim}$ and non-degenerate on $N(X_k)$. Every $x\in P^2_{\hom}(X_k,L)$ decomposes orthogonally as
$x=\pi_{\mathrm{dec}} x+\varpi x$, with $\varpi x$ primitive because it lies in $T(X_k)$, and so $\pi_{\mathrm{dec}}x$ is primitive as well. The form is positive definite on both summands, so
$\HSC_2(X_k,L)$ holds. A numerically trivial class $x\in\Ahom^2(X_k)$ has $\varpi x$ numerically trivial, hence zero by the positivity on the image of $\varpi$, and
$\pi_{\mathrm{dec}}x$ numerically trivial in $N(X_k)$, hence zero by non-degeneracy; so $\Dconj_2(X_k)$ holds.

(ii) The abelian variety $A$ satisfies $\Lef(A)$ \cite{Lieberman1968}, and its K\"unneth projectors and the projectors $\pi_r$ onto the summands
$M^rH^{2j-2r}_{\prim}(A)$ of the Lefschetz decomposition for an ample class $M$ are algebraic. Put $\Gamma_r=\pi'_r\circ\Gamma$, where $\pi'_r$ is the algebraic
correspondence $\Lambda^r\circ\pi_r$ mapping $H^{2j}(A)(j)$ onto $H^{2j-2r}_{\prim}(A)(j-r)$. Since $\Gamma_*=\sum_rM^r\Gamma_{r*}$, the family $(\Gamma_r)_r$ is jointly
injective on $T(X)$. With $f_r$ the primitive projector of $A$ in degree $2j-2r$, the targets $(A,\Gamma_r,b_{f_r})$ are general targets in the sense of
\cref{def:transfer-datum}. By hypothesis the reductions of $A$ satisfy the Hodge-type conjecture, so the forms $b_{f_r}$ are positive definite on the numerical classes
in the image of $f_r$. Spreading out as in~(i) and applying \cref{thm:mainA}(iii) gives the positivity of $x\cdot y$ on the image of $\varpi_k$ in $\Anum^2(X_k)_\R$, and
the decomposition of~(i), read modulo numerical equivalence, gives the numerical form of $\HSC_2(X_k,L)$.
\end{proof}

\begin{remark}\label{rem:red-abelian-input}
The hypothesis of~(ii) is a statement about abelian varieties over finite fields. Milne showed that it follows from the Hodge conjecture for abelian varieties of CM type
\cite{Milne2002}, and a proof of the latter for all CM abelian varieties has been announced in a 2026 preprint \cite{vanHoftenSempliner2026}. We have not checked that
proof and use the hypothesis as stated. For targets that are products of curves or abelian varieties of dimension at most four, the cases of the Hodge-type conjecture
proved by Ancona \cite{Ancona2021} and others suffice for particular $j$, and~(ii) is then unconditional; we do not pursue this.
\end{remark}

\subsection{Consequences of conjectures in characteristic zero}\label{ss:red-conditional}
The hypothesis of \cref{mt:E}(i) is predicted by the generalised Hodge conjecture of Grothendieck \cite{Grothendieck1969GHC} whenever $h^{4,0}(X)=0$.

\begin{corollary}\label{cor:ghc}
Assume that every smooth projective variety over $\bar\Q$ satisfies the generalised Hodge conjecture and the Lefschetz standard conjecture. Let $X$ be a smooth projective
fourfold over a number field $K$ with $h^{4,0}(X)=0$ and $H^2(X_{\bar K})$ spanned by divisors. Then for almost all primes $\pp$ the reduction $X_\pp$ satisfies $\HSC_2$ for
every ample class, and $\Dconj_2$.
\end{corollary}

\begin{proof}
Since $h^{4,0}=0$, the Hodge structure $H^4(X)$ has coniveau at least one, so by the generalised Hodge conjecture it is supported on a divisor $D\subset X$. By Deligne's theory
of weights \cite[Cor.~8.2.8]{Deligne1971H}, the cohomology supported on $D$ is the image of the Gysin map $j_*\colon H^2(\tilde D)(-1)\to H^4(X)$ for a resolution $j\colon\tilde
D\to D$; so $j_*$ is surjective. The Lefschetz conjecture in characteristic zero implies that homological and numerical equivalence agree \cite{Kleiman1994} and that the
K\"unneth projectors are algebraic, so the category of numerical motives over $\bar\Q$ is semisimple and abelian \cite{Jannsen1992}, and its realisation is exact and
faithful. The morphism of motives $h^2(\tilde D)(-1)\to h^4(X)$ induced by $j$ is therefore a split epimorphism, and a splitting is a correspondence $s$ with $j_*\circ s_*$
the identity on $H^4(X)$. Then $s_*\colon H^4(X)(2)\to H^2(\tilde D)(1)$ is injective, and \cref{mt:E}(i) applies with $Y=\tilde D$ and $\Gamma=s$.
\end{proof}

\begin{corollary}\label{cor:hc-abelian}
Assume the Hodge conjecture for products of $X_{\bar K}$ with abelian varieties, and that abelian varieties over finite fields satisfy the Hodge-type conjecture. Let $X$
be a smooth projective fourfold over a number field with $H^2$ spanned by divisors, and suppose that $T(X)$ is isomorphic, as a rational Hodge structure, to a Hodge
substructure of $H^{2j}(A)(j)$ for an abelian variety $A$. Then for almost all primes the reduction of $X$ satisfies the numerical form of $\HSC_2$.
\end{corollary}

\begin{proof}
The inclusion is a Hodge class on $X\times A$, algebraic by the Hodge conjecture; \cref{mt:E}(ii) applies.
\end{proof}

\Cref{cor:ghc,cor:hc-abelian} say that, for almost all reductions, the Hodge-type conjecture in codimension two for fourfolds of Hodge level at most two, and for fourfolds
of abelian type, follows from existence statements in characteristic zero in which positivity plays no role. What they leave is the primitive cohomology of Hodge level
four that is not of abelian type (\cref{sec:level4}).

\subsection{Examples}\label{ss:red-examples}
\begin{corollary}\label{cor:ci-almost-all}
Let $X$ be a Fano complete intersection fourfold over a number field. Then for almost all primes the reduction of $X$ satisfies all the standard conjectures.
\end{corollary}

\begin{proof}
$X$ is rationally connected \cite{KollarMiyaokaMori1992}, so \cref{mt:D} applies. Alternatively, by \cref{thm:voisin} the transpose of the cylinder homomorphism, composed
with a resolution of $\Fano(X_{\bar K})$, is injective on $H^4$, and \cref{mt:E}(i) gives $\HSC_2$ and $\Dconj_2$; the other conjectures follow from
\cref{lem:ci-cohomology}.
\end{proof}

\begin{example}\label{ex:higher-ci}
In higher dimension the same mechanism applies to complete intersections of Hodge level two in their middle degree, with families of linear spaces in place of lines, through
\cref{prop:non-middle} and its middle-degree analogue: a variety of dimension $2i$ whose primitive middle cohomology is carried injectively into $H^2$ of a variety by a
correspondence. We computed the middle Hodge numbers of the first cases (\cref{app:computations}): the cubic sixfold has $0,0,8,71,8,0,0$, the complete intersections of
types $(2,3)$ in $\PP^8$ and $(2,2,2)$ in $\PP^9$ have $0,0,45,252,45,0,0$ and $0,0,6,62,6,0,0$, and the cubic and the intersection of three quadrics of dimension eight
have $0,0,0,45,253,45,0,0,0$ and $0,0,0,10,92,10,0,0,0$. For these types the injectivity of the correspondence of the universal family of linear spaces is proved in \cref{sec:higher}, and \cref{thm:higher-ci} gives the standard conjectures in positive
characteristic for every member whose scheme of linear spaces is smooth of the expected dimension.
\end{example}

\begin{example}\label{ex:dwork}
The Dwork family $X_\psi\colon\sum_{a=0}^5x_a^6=6\psi\prod_ax_a$ of sextic fourfolds carries an action of the group of $(\zeta_a)\in\mu_6^6$ with $\prod_a\zeta_a=1$, modulo the diagonal, and its primitive cohomology in degree
four decomposes into eigenspaces for this group. By Katz \cite[Thm.~5.3]{Katz2009}, each eigenspace is, as a local system on the $\psi$-line, the
Kummer pull-back of a hypergeometric sheaf tensored with a character; for $\psi\ne0$ the non-invariant eigenspaces are not of CM type in general. The holomorphic $4$-form
is invariant, so $h^{4,0}$ lies in the invariant part, which has rank five and Hodge numbers $1,1,1,1,1$; the non-invariant part has Hodge level at most two. By
\cref{cor:ghc}, the generalised Hodge conjecture predicts the Hodge-type conjecture for almost all reductions on the non-invariant part, through the projector-valued
form of \cref{mt:A}. The invariant part has Hodge level four and, at all but countably many values of $\psi$, lies in the wall, beyond the reach of this paper (\cref{ex:wall-dwork}).
\end{example}

\section{Higher dimension}\label{sec:higher}

\Cref{mt:A} is not restricted to fourfolds: for a variety of dimension $2i$ it concerns the middle degree. This section records the form it takes for complete intersections,
whose cohomology outside the middle degree is spanned by powers of the hyperplane class.

\subsection{Complete intersections}\label{ss:hi-ci}
\begin{proposition}\label{prop:hi-ci}
Let $k$ be an algebraically closed field of characteristic $p>0$ and $X\subset\PP^N_k$ a smooth complete intersection of even dimension $2i$. Suppose that $X$ is the special fibre of a
smooth complete intersection $\mathcal X$ over a complete discrete valuation ring $\Rr$ of characteristic zero with residue field $k$, and that there are a smooth projective $\Rr$-scheme
$\mathcal Y$ of relative dimension at least two and a relative cycle $\Gamma$ on $\mathcal X\times_\Rr\mathcal Y$ such that $\Gamma_*\colon H^{2i}_{\prim}(X_{\etabar})(i)\to H^2(Y_{\etabar})(1)$ is
injective. Then $X$ satisfies the Lefschetz standard conjecture, the Hodge-type conjecture in every codimension and for every ample class, and $\Dconj(X)$.
\end{proposition}

\begin{proof}
By the weak Lefschetz theorem and Poincar\'e duality \cite[Exp.~XI]{SGA7II}, $H^n(X)$ vanishes for odd $n$ and equals $\Ql h^{n/2}$ for even $n\ne2i$. The primitive projector in degree $2i$ is $\Delta-(\deg X)^{-1}h^i\times h^i$, algebraic and defined over $\Rr$. The datum
is a divisorial transfer datum, injective by hypothesis, and \cref{thm:mainA}(ii) gives $\HSC_i(X,h)$ and the equality of homological and numerical equivalence on primitive classes of
codimension $i$. In codimension $j<i$ the primitive part of $H^{2j}$ is zero for $j\ge1$, so $\HSC_j$ holds. The Lefschetz operator is a combination of the classes $h^a\times h^b$, as in the
proof of \cref{thm:mainB}, and $\Dconj$ holds outside the middle degree because the cohomology there is spanned by $h^j$; in the middle degree it follows from the positivity on the
primitive part and from $h^i\cdot h^i=\deg X\ne0$. Every ample class is a multiple of $h$.
\end{proof}

\subsection{Families of linear spaces}\label{ss:hi-linear}
For a complete intersection of dimension $2i$ the natural correspondence is the universal family of linear spaces of dimension $i-1$: with $\Fano_{i-1}(X)$ the scheme of such spaces and
$P\subset\Fano_{i-1}(X)\times X$ the universal family, $P$ has dimension $\dim\Fano_{i-1}+i-1$ and codimension $i+1$ in $\Fano_{i-1}(X)\times X$, so $\alpha=p_*q^*$ maps $H^{2i}(X)(i)$ to $H^{2i+2(i+1)-4i}(\Fano_{i-1})(1)=H^2(\Fano_{i-1})(1)$.
Hence the target is always the second cohomology, and the question is the injectivity of $\alpha$ on the primitive part, an analogue of \cref{cor:voisin-dual} for linear spaces of dimension
$i-1$. Injectivity implies that the primitive middle cohomology has Hodge level at most two, by the argument of \cref{prop:no-divisor}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
type & $N$ & $\dim X$ & middle Hodge numbers & $\dim\Fano_{i-1}(X)$\\\midrule
$(3)$ & $7$ & $6$ & $0,0,8,71,8,0,0$ & $5$\\
$(2,3)$ & $8$ & $6$ & $0,0,45,252,45,0,0$ & $2$\\
$(2,2,2)$ & $9$ & $6$ & $0,0,6,62,6,0,0$ & $3$\\
$(3)$ & $9$ & $8$ & $0,0,0,45,253,45,0,0,0$ & $4$\\
$(2,2,2)$ & $11$ & $8$ & $0,0,0,10,92,10,0,0,0$ & $2$\\
\bottomrule
\end{tabular}
\caption{Complete intersections of dimension six and eight with primitive middle cohomology of Hodge level two, and the expected dimension of the scheme of linear spaces of dimension
$i-1$ on them.}\label{tab:higher}
\end{table}

\subsection{The constant of the comparison operator}\label{ss:hi-constant}
For the five types of \cref{tab:higher}, the injectivity of $\alpha$ can be proved by the method of \cref{rem:ci-second-proof}. Let $\Gamma=\alpha^{\mathsf t}\circ\Delta_*(g^{m-2})\circ\alpha$, with $m=\dim\Fano_{i-1}(X)$ and $g$ the
Pl\"ucker class. It acts on the line $\Q h^j$ by a scalar $\lambda_j$, and, by the monodromy argument of \cref{prop:ci-scalar}, on $H^{2i}_{\prim}$ by a scalar $-c$, so that $\int g^{m-2}\alpha(x)\alpha(y)=-c\,x\cdot y$ for
primitive $x$ and $y$. As in \cref{lem:excess-trace},
\begin{gather*}
  \Gamma\cdot\Delta_X=\int_Pg^{m-2}\,c_{i+1}\bigl(q^*T_X-T_{P/\Fano}\bigr)=\sum_{j=0}^{2i}\lambda_j-c\,b_{2i}^{\prim}(X),\\
  \lambda_j\,\delta=\int_{P\times_\Fano P}g^{m-2}\,\xi_1^j\,\xi_2^{2i-j},
\end{gather*}
where now $P\to\Fano$ is a $\PP^{i-1}$-bundle, the excess bundle $q^*T_X/T_{P/\Fano}$ has rank $2i-(i-1)=i+1$, and $\delta$ is the degree of $X$. We computed these integrals by Bott's residue formula on the
Grassmannian $G(i,N+1)$ and its projective bundles, in exact arithmetic, with the self-test that the case $i=2$ reproduces the constants $\prod_md_m!$ of \cref{prop:ci-constants} (\cref{app:computations}).

\begin{proposition}\label{prop:hi-constants}
For the types of \cref{tab:higher} and for the complete intersection of two quadrics in $\PP^8$, the constant $c$ satisfies $(-1)^ic>0$, with the values of \cref{tab:hi-constants}.
\end{proposition}

\begin{proof}
A computation.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
type & $\dim X$ & $\dim\Fano_{i-1}(X)$ & $b_{2i}^{\prim}$ & $\Gamma\cdot\Delta_X$ & $(-1)^ic$\\\midrule
$(3)$ & $6$ & $5$ & $86$ & $53541$ & $432$\\
$(2,3)$ & $6$ & $2$ & $341$ & $270000$ & $720$\\
$(2,2,2)$ & $6$ & $3$ & $73$ & $12288$ & $128$\\
$(2,2)$ & $6$ & $6$ & $9$ & $2752$ & $80$\\
$(3)$ & $8$ & $4$ & $342$ & $-17561610$ & $71280$\\
$(2,2,2)$ & $8$ & $2$ & $111$ & $-73728$ & $1024$\\
\bottomrule
\end{tabular}
\caption{The constant of the comparison operator of the universal family of linear spaces of dimension $i-1$ on complete intersections of dimension $2i=6,8$.}\label{tab:hi-constants}
\end{table}

The sign $(-1)^ic>0$ is the one predicted by the Hodge--Riemann relations, which say that the comparison operator has non-negative spectrum (\cref{prop:char0-spectrum}); its agreement with an independent computation on the
Grassmannian is a check of both. The values are not products of factorials in general; for cubics, $6$, $432$ and $71280$ in dimensions four, six and eight.

\begin{theorem}\label{thm:higher-ci}
Let $k$ be an algebraically closed field of characteristic $p>0$, and let $X$ be a smooth complete intersection over $k$ of one of the types of \cref{tab:hi-constants}, of dimension $2i$, whose scheme of linear spaces of
dimension $i-1$ is smooth of the expected dimension. Then $X$ satisfies all of Grothendieck's standard conjectures.
\end{theorem}

\begin{proof}
\emph{Lifting.} As in \cref{lem:fano-lift}, the equations of $X$ lift to $W(k)$, the lift $\mathcal X$ is smooth, and $\Fano_{i-1}(\mathcal X)$, the zero scheme of a section of $\bigoplus_m\Sym^{d_m}\mathcal S^\vee$ on $G(i,N+1)_{W(k)}$ whose special
fibre has the expected dimension, is smooth and projective over $W(k)$.

\emph{Injectivity.} Let $U$ be the parameter space over $\C$ of smooth complete intersections of the given type whose scheme of linear spaces of dimension $i-1$ is smooth of the expected dimension; it is nonempty
\cite{DebarreManivel1998}, hence a dense connected open subset of an irreducible parameter space. By the Lefschetz theory of vanishing cycles \cite[Exp.~XVIII]{SGA7II}, \cite[\S5]{Deligne1974}, the monodromy of the
primitive middle cohomology over $U$ is generated by reflections in conjugate vanishing cycles that span it, and \cref{prop:schur-reflections} shows that $\int g^{m-2}\alpha(x)\alpha(y)=-c\,x\cdot y$ on the primitive part,
with $c$ constant on $U$. By \cref{prop:hi-constants}, $c\ne0$; so $\alpha$ is injective on the primitive middle cohomology at every point of $U$, and in particular on the geometric generic fibre of $\mathcal X$.

\emph{Transfer and the rest.} With the primitive projector of the hypersurface and the divisorial target $\Fano_{i-1}(\mathcal X)$, this is an injective divisorial transfer datum, and \cref{thm:mainA}(ii) gives $\HSC_i(X,h)$
and the equality of homological and numerical equivalence on primitive cycles of codimension $i$. The rest is \cref{prop:hi-ci}.
\end{proof}

\subsection{Complete intersections of Hodge level two}\label{ss:hi-level2}
We computed the middle Hodge numbers of all smooth complete intersections of even dimension $n\le12$, with all degrees between $2$ and $6$ and $\sum_md_m\le N+5$, and selected those whose primitive middle
cohomology has Hodge level two (\cref{app:computations}). \Cref{tab:level2-ci} lists those of dimension at least six, with the expected dimension $m$ of the scheme of linear spaces of dimension $i-1$; the
fourfolds are those of \cref{tab:ci-hodge}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}rlrlrr@{}}
\toprule
$n$ & type & $N$ & middle Hodge numbers & $m$ & $(-1)^ic$\\\midrule
$6$ & $(3)$ & $7$ & $0,0,8,71,8,0,0$ & $5$ & $432$\\
$6$ & $(2,3)$ & $8$ & $0,0,45,252,45,0,0$ & $2$ & $720$\\
$6$ & $(2,2,2)$ & $9$ & $0,0,6,62,6,0,0$ & $3$ & $128$\\
$6$ & $(2,2,2,2)$ & $10$ & $0,0,66,342,66,0,0$ & $0$ & --\\
$8$ & $(3)$ & $9$ & $0,0,0,45,253,45,0,0,0$ & $4$ & $71280$\\
$8$ & $(2,2,2)$ & $11$ & $0,0,0,10,92,10,0,0,0$ & $2$ & $1024$\\
$8$ & $(2,2,2,2)$ & $12$ & $0,0,0,130,612,130,0,0,0$ & $<0$ & --\\
$10$ & $(2,2,2)$ & $13$ & $0,0,0,0,15,128,15,0,0,0,0$ & $0$ & --\\
$10$ & $(2,2,2,2)$ & $14$ & $0,0,0,0,225,996,225,0,0,0,0$ & $<0$ & --\\
$12$ & $(2,2,2)$ & $15$ & $0,\dots,0,21,170,21,0,\dots,0$ & $<0$ & --\\
$12$ & $(2,2,2,2)$ & $16$ & $0,\dots,0,357,1514,357,0,\dots,0$ & $<0$ & --\\
\bottomrule
\end{tabular}
\caption{Complete intersections of dimension $6\le n\le12$ in the range of the computation whose primitive middle cohomology has Hodge level two: expected dimension $m$ of the scheme of linear spaces of
dimension $n/2-1$, and the constant of \cref{prop:hi-constants} when $m\ge2$.}\label{tab:level2-ci}
\end{table}

In this range, the types for which the scheme of linear spaces of dimension $i-1$ has expected dimension at least two are exactly those of \cref{thm:higher-ci}, and for them the constant is nonzero. For the other
types the family of linear spaces is too small to serve as a divisorial target, and the generalised Hodge conjecture predicts other correspondences; we do not treat them.

\begin{example}\label{ex:cubic-sixfold}
For the cubic sixfold, $\Fano_2(X)$ is the scheme of planes, the zero scheme of a section of $\Sym^3$ of the dual tautological bundle, of rank ten, on the Grassmannian $G(3,8)$ of dimension fifteen; its expected dimension
is five. The primitive middle cohomology has Hodge numbers $8,70,8$ in the types $(4,2),(3,3),(2,4)$, and the form $(-1)^3x\cdot y$ has signature $(70,16)$ on its real points. By \cref{thm:higher-ci}, for every smooth
cubic sixfold over $\bar\F_p$ whose scheme of planes is smooth of dimension five, the form $-x\cdot y$ is positive definite on the primitive algebraic classes of codimension three, a space of dimension up to $86$, and $X$ satisfies
all the standard conjectures. The identity $\int_{\Fano_2(X)}g^3\,\alpha(x)\,\alpha(y)=432\,x\cdot y$ on primitive classes is the analogue of the Beauville--Donagi identity.
\end{example}

\begin{remark}\label{rem:hi-index}
The Hasse barrier of \cite[Thm.~5.3]{Liu2026AHMIII} applies to these spaces of algebraic classes as to those of fourfolds: no information at the finite places determines their signature, and the transfer does.
\end{remark}

\AHMpart{part:shimura}{Abelian and Shimura targets: Hodge level four}
\section{Abelian targets}\label{sec:abelian}

A divisorial target cannot receive a class of type $(4,0)$ (\cref{prop:no-divisor}). For fourfolds of Hodge level four the targets must
therefore be general targets of \cref{def:transfer-datum}, and \cref{mt:A}(iii) then needs the Hodge-type conjecture on the target in
characteristic $p$. Where that is known, positivity in Hodge level four follows. This section records the cases of abelian type.

\subsection{What is known on the targets}\label{ss:ab-known}
The Hodge-type conjecture in characteristic $p$ is known in the following cases of abelian type: for abelian varieties of dimension at most
four \cite{Ancona2021}, with earlier results of Milne for Lefschetz classes \cite{Milne2002}; for the squares of K3 surfaces, for every ample class
\cite[Thm.~1.2]{ItoItoKoshikawa2025}; and, through Milne's reduction \cite{Milne2002}, for all abelian varieties if the Hodge conjecture holds for
abelian varieties of CM type, for which a proof has been announced in a 2026 preprint \cite{vanHoftenSempliner2026}. The Lefschetz conjecture holds for
abelian varieties \cite{Lieberman1968} and for products of surfaces \cite{Kleiman1968}, so the primitive projectors needed for general targets are
algebraic in all these cases.

\subsection{Hilbert squares of K3 surfaces}\label{ss:ab-k3}
Let $S$ be a K3 surface and $X=S^{[2]}$ its Hilbert square. Then $X$ is the quotient by the involution of the blow-up $\tilde X$ of $S\times S$ along the
diagonal, with exceptional divisor $E$, a $\PP^1$-bundle $\rho\colon E\to\Delta\cong S$. Write $\pi\colon\tilde X\to S\times S$, $c\colon\tilde X\to X$ and $\iota\colon
E\to\tilde X$. The primitive cohomology of $X$ in degree four contains $\Sym^2$ of the transcendental part of $H^2(S)$, with a class of type $(4,0)$; it
has Hodge level four.

\begin{lemma}\label{lem:hilb-injective}
The correspondences $\Gamma_1=\pi_*c^*\colon H^4(X)(2)\to H^4(S\times S)(2)$ and $\Gamma_2=\rho_*\iota^*c^*\colon H^4(X)(2)\to H^2(S)(1)$ are induced by algebraic
cycles, defined over any field of definition of $S$, and $(\Gamma_1,\Gamma_2)$ is injective on $H^4(X)(2)$.
\end{lemma}

\begin{proof}
The correspondences are composites of graphs and their transposes. The map $c^*$ is injective, since $c_*c^*$ is multiplication by two. By the blow-up formula
$H^4(\tilde X)=\pi^*H^4(S\times S)\oplus\iota_*\rho^*H^2(S)(-1)$. On the first summand $\pi_*\pi^*=\mathrm{id}$ and $\rho_*\iota^*\pi^*=\rho_*\rho^*(\,\cdot\,|_\Delta)=0$, since
$\rho_*\rho^*=0$ for a $\PP^1$-bundle in positive degree; on the second, $\pi_*\iota_*\rho^*=0$ for the same reason, and $\rho_*\iota^*\iota_*\rho^*u=\rho_*(\rho^*u\cdot
E|_E)=-u$, since $E|_E$ restricts to $\OO(-1)$ on the fibres. Hence $(\pi_*,\rho_*\iota^*)$ is an isomorphism of $H^4(\tilde X)$ onto $H^4(S\times S)\oplus
H^2(S)(-1)$, and its composite with $c^*$ is injective.
\end{proof}

\begin{proposition}\label{prop:k3-hilb}
Let $S$ be a K3 surface over a number field $K$, $X=S^{[2]}$, and $L$ an ample class on $X$. For almost all primes $\pp$ of $K$, the reduction $X_\pp$ satisfies the
numerical form of $\HSC_2$ for the specialisation of $L$.
\end{proposition}

\begin{proof}
By Charles and Markman, $X_{\bar K}$ satisfies the Lefschetz standard conjecture \cite{CharlesMarkman2013}, so the primitive projector $\varpi$ of $H^4$ for $L$ is
algebraic. The target $S$ with $\Gamma_2$ is divisorial. For the target $S\times S$ with the product polarisation $M$, the Lefschetz decomposition of $H^4(S\times S)$ has
algebraic projectors because products of surfaces satisfy $\Lef$ \cite{Kleiman1968}; as in the proof of \cref{thm:mainE}(ii), $\Gamma_1$ splits into components
$\Gamma_{1,r}$ with values in the primitive parts of degrees $4-2r$, $r=0,1,2$, which are general targets. By \cref{lem:hilb-injective} the family
$(\Gamma_{1,0},\Gamma_{1,1},\Gamma_{1,2},\Gamma_2)$ is jointly injective. Spread out (\cref{prop:spread}). For almost all $\pp$, the reduction $S_\pp$ is a K3 surface, and by
Ito, Ito and Koshikawa the Hodge-type conjecture holds for $S_\pp\times S_\pp$ and every ample class \cite[Thm.~1.2]{ItoItoKoshikawa2025}: for $r=0$ this is the
positivity of $b_{f_0}$ on primitive algebraic classes of codimension two, for $r=1$ it is the Hodge index theorem, and for $r=2$ it is trivial. \Cref{thm:mainA}(iii)
gives the conclusion.
\end{proof}

\begin{remark}\label{rem:k3-hilb}
The proof of \cite{ItoItoKoshikawa2025} uses CM liftings and the Kuga--Satake construction; the motive of $S^{[2]}$ is of abelian type, and \cref{prop:k3-hilb} shows
that, once the Hodge-type conjecture is known on $S\times S$, \cref{mt:A} transfers it to the Hilbert square, whose primitive cohomology in degree four contains
$\Sym^2$ of the transcendental lattice, mixed with the algebraic part by the Fujiki relation. In the supersingular case, where $\NS(S_\pp)$ has rank $22$ and $H^4(X_\pp)$ is
spanned by algebraic classes, the positivity also follows from the Hodge index theorem alone, by a direct computation with the Fujiki form (\cref{app:computations}).
\end{remark}

\subsection{Supersingular abelian targets}\label{ss:ab-supersingular}
The hypothesis on abelian varieties in \cref{mt:E}(ii) can be removed at the primes where the target becomes supersingular. Recall that an abelian variety over $\bar\F_p$ is
\emph{supersingular} if it is isogenous to a power of a supersingular elliptic curve, and that a class on an abelian variety is a \emph{Lefschetz class} if it lies in the $\Q$-subalgebra
generated by classes of divisors.

\begin{lemma}\label{lem:ss-lefschetz}
Let $A$ be a supersingular abelian variety of dimension $g$ over $\bar\F_p$. Then $\Ahom^\bullet(A)\otimes\Ql=\bigoplus_rH^{2r}(A)(r)$, and every algebraic class on $A$ is a Lefschetz class.
\end{lemma}

\begin{proof}
A supersingular abelian variety has $\rank\NS(A)=b_2(A)=\binom{2g}2$: for a power of a supersingular elliptic curve, over a finite field of definition on which Frobenius acts on $H^1$ as a scalar $\sqrt q$, every class of
$H^2(A)(1)$ is a Tate class, and by Tate's theorem on endomorphisms of abelian varieties over finite fields it is the class of a divisor \cite{Tate1966}; the statement is invariant under isogeny. Hence
$H^2(A)(1)$ is spanned by divisor classes. The cohomology ring is the exterior algebra on $H^1(A)$, and its even part is generated as an algebra by $\Lambda^2H^1(A)=H^2(A)$. Hence every class of $H^{2r}(A)(r)$
is a $\Ql$-linear combination of products of $r$ divisor classes. Let $a$ be an algebraic class of codimension $r$ and $D_1,\dots,D_N$ a $\Q$-basis of the Lefschetz classes of codimension $r$, which span
$H^{2r}(A)(r)$ over $\Ql$. Write $a=\sum_ic_iD_i$ with $c_i\in\Ql$. The intersection numbers $a\cdot E$ and $D_i\cdot E$ with Lefschetz classes $E$ of complementary codimension are rational, and the matrix
$(D_i\cdot E_k)$ for a basis $(E_k)$ of the complementary Lefschetz classes is invertible, the pairing on $H^{2r}\times H^{2g-2r}$ being perfect. Hence the $c_i$ are rational, and $a$ is a Lefschetz class.
\end{proof}

\begin{proposition}\label{prop:ss-abelian-hsc}
Every supersingular abelian variety over $\bar\F_p$ satisfies the Hodge-type standard conjecture in every codimension and for every ample class, and homological and numerical equivalence agree on it.
\end{proposition}

\begin{proof}
By \cref{lem:ss-lefschetz} every algebraic class is a Lefschetz class. Milne proved that the analogue of the Hodge-type conjecture holds unconditionally for Lefschetz classes on abelian varieties, and
that on Lefschetz classes homological and numerical equivalence agree; in particular the Hodge-type conjecture holds for abelian varieties without exotic algebraic classes \cite[Rem.~3.7, 3.8]{Milne2002}.
\end{proof}

\begin{corollary}\label{cor:E-supersingular}
In \cref{mt:E}(ii), let $S$ be the finite set of primes given by the proof. Then for every prime $\pp\notin S$ at which the reduction of $A$ is supersingular, $X_\pp$ satisfies the numerical form of
$\HSC_2$ for every ample class, without the hypothesis on abelian varieties.
\end{corollary}

\begin{proof}
The proof of \cref{thm:mainE}(ii) uses the hypothesis only to know that the target forms $b_{f_r}$ are positive definite on the numerical classes of the reduction $A_\pp$ in the images of the primitive projectors.
If $A_\pp$ is supersingular this is \cref{prop:ss-abelian-hsc}.
\end{proof}

\subsection{Fermat fourfolds of every degree}\label{ss:ab-fermat}
Let $\Phi_m^n\subset\PP^{n+1}$ be the Fermat hypersurface $\sum_{a=0}^{n+1}x_a^m=0$ of dimension $n$ and degree $m\ge3$, with $\Phi^0_m$ a set of $m$ points and $C_m=\Phi_m^1$ the Fermat curve. Shioda and
Katsura describe an inductive structure \cite{ShiodaKatsura1979}. For $r,s\ge1$, the rational map
\begin{gather*}
  \Phi_m^r\times\Phi_m^s\dashrightarrow\Phi_m^{r+s},\\
  \bigl((x_0:\dots:x_{r+1}),(y_0:\dots:y_{s+1})\bigr)\\
  \mapsto(x_0y_{s+1}:\dots:x_ry_{s+1}:\varepsilon x_{r+1}y_0:\dots:\varepsilon x_{r+1}y_s),
\end{gather*}
with $\varepsilon^m=-1$, lands in $\Phi^{r+s}_m$, as one checks from the two equations, and it is the quotient map, on suitable blow-ups, for the action of $\mu_m$ by $(x,y)\mapsto(x,\zeta y)$ with $\zeta$ acting on the
coordinates $y_0,\dots,y_s$: the blow-up of $\Phi^r_m\times\Phi^s_m$ along $\Phi^{r-1}_m\times\Phi^{s-1}_m$, embedded by $x_{r+1}=0$ and $y_{s+1}=0$, divided by $\mu_m$, is isomorphic to the blow-up of $\Phi^{r+s}_m$
along two disjoint copies of $\Phi^{r-1}_m$ and $\Phi^{s-1}_m$ \cite[\S1]{ShiodaKatsura1979}. All these maps are defined over $\Z[\zeta_{2m},\frac1m]$.

\begin{lemma}\label{lem:fermat-summand}
For $n\ge1$ there are finitely many products $Y_\nu$ of copies of $C_m$ and of $\Phi^0_m$, integers $t_\nu\ge0$, and correspondences $u_\nu$ from $\Phi^n_m$ to $Y_\nu$ and $v_\nu$ from $Y_\nu$ to $\Phi^n_m$, all defined over
$\Z[\zeta_{2m},\frac1m]$, such that $u_{\nu*}$ maps $H^k(\Phi^n_m)$ to $H^{k-2t_\nu}(Y_\nu)$ and $\sum_\nu v_{\nu*}\circ u_{\nu*}$ is the identity of $H^*(\Phi^n_m)$. In particular the maps $u_{\nu*}$ are jointly injective.
\end{lemma}

\begin{proof}
By induction on $n$; for $n=1$ take $Y=C_m$ and the identity. Let $n\ge2$, write $n=1+(n-1)$, $r=1$, $s=n-1$, and let $B$ be the blow-up of $C_m\times\Phi^{n-1}_m$ along $\Phi^0_m\times\Phi^{n-2}_m$, with quotient map
$\kappa\colon B\to B/\mu_m=\tilde\Phi$, where $\beta\colon\tilde\Phi\to\Phi^n_m$ is the blow-up along the copies of $\Phi^{0}_m$ and $\Phi^{n-2}_m$. The blow-up formula for $\beta$ \cite[Prop.~6.7]{Fulton1998} gives
correspondences splitting $H^*(\Phi^n_m)$ off $H^*(\tilde\Phi)$: $\beta_*\beta^*$ is the identity. For the finite quotient $\kappa$, $\kappa^*$ identifies $H^*(\tilde\Phi)$ with the $\mu_m$-invariants of $H^*(B)$, and
$\frac1m\kappa_*\circ\kappa^*$ is the identity. The blow-up formula for $B$ splits $H^*(B)$ into $H^*(C_m\times\Phi^{n-1}_m)$ and Tate twists of $H^*(\Phi^0_m\times\Phi^{n-2}_m)$, again by correspondences. Composing, $H^*(\Phi^n_m)$ is
split, by correspondences, off a sum of Tate twists of $H^*(C_m\times\Phi^{n-1}_m)$ and of $H^*(\Phi^0_m\times\Phi^{n-2}_m)$; by the induction hypothesis and the K\"unneth formula, which is given by correspondences on
products, each of these is split off a sum of Tate twists of cohomologies of products of copies of $C_m$ and $\Phi^0_m$. All the maps involved are algebraic and defined over $\Z[\zeta_{2m},\frac1m]$.
\end{proof}

For $p\nmid m$ with $p^\nu\equiv-1\pmod m$ for some $\nu\ge1$, the reduction of $\Phi_m^n$ for even $n$ is supersingular, its middle cohomology is spanned by algebraic classes, and $C_m$ is supersingular
\cite{ShiodaKatsura1979}.

\begin{theorem}\label{thm:fermat-supersingular}
Let $m\ge3$. There is a finite set $S_m$ of primes such that for every prime $p\notin S_m$ with $p^\nu\equiv-1\pmod m$ for some $\nu\ge1$, the Fermat fourfold $\Phi_m^4$ over $\bar\F_p$ satisfies all of Grothendieck's standard
conjectures: the Lefschetz conjecture, the Hodge-type conjecture in every codimension, and the equality of homological and numerical equivalence. The intersection form is positive definite on the primitive part
of $H^4(\Phi^4_m)(2)$, which is spanned by algebraic classes.
\end{theorem}

\begin{proof}
Apply \cref{lem:fermat-summand} with $n=4$. Each $Y_\nu$ is a product of copies of $C_m$, say $C_m^{k_\nu}$, and of a finite set of points; on each component, let $\iota_\nu\colon C_m^{k_\nu}\to J^{k_\nu}$ be the product of the
Abel--Jacobi embeddings into powers of the Jacobian $J$ of $C_m$, with $J^0$ a point. The map $\iota_\nu^*$ is surjective in cohomology: $H^*(J)\to H^*(C_m)$ is an isomorphism in degrees $0$ and $1$ and nonzero on
the theta class in degree two, and the K\"unneth formula extends this to the products. Its Poincar\'e dual $\iota_{\nu*}$ is therefore injective. The correspondences $\Gamma_\nu=\iota_\nu\circ u_\nu$, from $\Phi^4_m$ to the
abelian varieties $A_\nu=J^{k_\nu}$, are then jointly injective on $H^4(\Phi^4_m)$, and in particular on its primitive part $T(\Phi^4_m)$; each $\Gamma_{\nu*}$ maps $H^4$ to a single degree $H^{2j_\nu}(A_\nu)$.

The proof of \cref{thm:mainE}(ii) applies verbatim to a finite family of abelian targets $(A_\nu,\Gamma_\nu,j_\nu)$, a point being an abelian variety of dimension zero, on which the target form is the counting form. Let
$S_m$ consist of the primes dividing $m$ and the finite set given by that proof. For $p\notin S_m$ with $p^\nu\equiv-1\pmod m$, the curve $C_m$ is supersingular at $p$, so every $A_{\nu,p}$ is supersingular, and
\cref{prop:ss-abelian-hsc} replaces the hypothesis on abelian varieties, as in \cref{cor:E-supersingular}. This gives the numerical form of $\HSC_2$ for $\Phi^4_{m,\bar\F_p}$. Since $H^4(\Phi^4_{m,\bar\F_p})(2)$ is
spanned by algebraic classes and the cup product form on it is non-degenerate, a numerically trivial algebraic class, orthogonal to a spanning set, is zero in cohomology: $\Dconj_2$ holds, and the homological form
of $\HSC_2$ coincides with the numerical one. In the other codimensions the cohomology is spanned by powers of $h$, which gives $\Dconj$, $\HSC_0$, $\HSC_1$ and, as in the proof of \cref{thm:mainB}, the Lefschetz
conjecture.
\end{proof}

For $m=q+1$ with $q$ a power of $p$, $\Phi_m^4$ is a Hermitian fourfold, and the theorem is due to Shimada \cite{Shimada2001}. For $m=3$ it is also \cref{thm:mainB}; for $m=4,5$ it is also a consequence of
\cref{thm:mainD} outside a finite set. For $m\ge6$, where $\Phi^4_m$ has Hodge level four, we know of no earlier result outside the Hermitian case. For the sextic, $m=6$, the theorem applies at all but
finitely many primes $p\equiv5\pmod6$; the space of algebraic classes has dimension $2606$, its primitive part $2605$, and the intersection form is positive definite on it, against the signature $(1753,852)$ of the
Betti form on the primitive cohomology of the complex Fermat sextic. The motive is of abelian type, so this is not in the wall $\Wall$, and the transfer goes through the Jacobian of a Fermat curve.

\begin{example}\label{ex:fermat-sextic}
Let $X=\Phi^4_6$ over $\Q$, a Calabi--Yau fourfold with middle Hodge numbers $1,426,1752,426,1$ and Hodge level four. Its primitive cohomology decomposes under $\mu_6^6/\mu_6$ into lines indexed by characters, on each of
which the Hodge structure is of CM type \cite{ShiodaKatsura1979}. At primes $p\equiv1\pmod 6$ the Tate classes of $X_{\bar\F_p}$ are the lines spanned by Hodge classes of the lift, as in \cref{prop:fermat-tate}; at primes
$p\equiv5\pmod6$ every line is spanned by algebraic classes, and \cref{thm:fermat-supersingular} applies.
\end{example}

\begin{remark}\label{rem:ab-limits}
Abelian targets reach only motives of abelian type. The primitive cohomology of a sextic fourfold outside a countable union of proper closed subsets of the parameter space has the special orthogonal group of a form of signature
$(1753,852)$ as Mumford--Tate group, whose Hodge cocharacter is not minuscule; it is not of abelian type (\cref{prop:no-abelian}), and no abelian target exists. The
same holds for the invariant part of the Dwork family at all but countably many values of the parameter (\cref{prop:dwork-wall}), and, conditionally, for the rank-seven motives of \cref{sec:rank7} (\cref{prop:r7-nogo}). For these, the only targets available are the Shimura varieties
whose positivity was established in \cite{Liu2026AHMII}; \cref{sec:ladder,sec:rank7} treat them.
\end{remark}

\section{Supersingular reductions}\label{sec:supersingular}

At a prime where the abelian varieties that carry the motive of a variety become supersingular, every algebraic class on them is a Lefschetz class (\cref{lem:ss-lefschetz}),
and Milne's unconditional positivity for Lefschetz classes \cite{Milne2002} provides the target forms of \cref{mt:A}(iii). This section states the resulting theorem in general and
applies it to Fermat hypersurfaces of every even dimension and every degree.

\subsection{The general statement}\label{ss:ss-general}
\begin{theorem}\label{thm:ss-general}
Let $K$ be a number field and $X$ a smooth projective variety over $K$ of dimension $2i$, with an ample class $L$, such that the primitive projector of $H^{2i}(X_{\bar K})$ for $L$ is induced by an algebraic cycle.
Suppose that there are abelian varieties $A_\nu$ over $\bar K$ and correspondences $\Gamma_\nu$ from $X_{\bar K}$ to $A_\nu$, $1\le\nu\le r$, with $\Gamma_{\nu*}$ mapping $H^{2i}(X)(i)$ into $H^{2j_\nu}(A_\nu)(j_\nu)$, that are
jointly injective on $H^{2i}_{\prim}(X_{\bar K})(i)$. Then there is a finite set $S$ of primes of $K$ such that for every prime $\pp\notin S$ at which all the $A_\nu$ have supersingular reduction, $X_\pp$ satisfies the
numerical form of $\HSC_i$ for the specialisation of $L$.
\end{theorem}

\begin{proof}
Each $A_\nu$ satisfies the Lefschetz conjecture, with Lefschetz projectors $\pi_{\nu,r}$ onto the summands $M^rH^{2j_\nu-2r}_{\prim}(A_\nu)$ for an ample class $M$ that are given by Lefschetz classes \cite{Lieberman1968,Milne2002}.
As in the proof of \cref{thm:mainE}(ii), the components $\Gamma_{\nu,r}=\Lambda^r\circ\pi_{\nu,r}\circ\Gamma_\nu$ are jointly injective on the primitive part and land in the images of the primitive projectors $f_{\nu,r}$ of $A_\nu$ in
degrees $2j_\nu-2r$; they define general targets. Spread out the data (\cref{prop:spread}) and let $S$ contain the primes of bad reduction of all of them. At $\pp\notin S$ with all $A_{\nu,\pp}$ supersingular, every
algebraic class of $A_{\nu,\pp}$ is a Lefschetz class (\cref{lem:ss-lefschetz}), and the Hodge-type form is positive definite on Lefschetz classes \cite[Rem.~3.7, 3.8]{Milne2002}; so each target form $b_{f_{\nu,r}}$ is positive
definite on the numerical classes in the image of $f_{\nu,r}$, which are primitive Lefschetz classes. \Cref{thm:mainA}(iii) gives the conclusion.
\end{proof}

The supersingularity hypothesis concerns the targets, not $X$: at such primes $X_\pp$ need not be supersingular, and its algebraic classes need not be Lefschetz classes or lift. When $X$ is defined over $\Q$
and the $A_\nu$ have complex multiplication, the supersingular primes form a set of positive density determined by the CM type; for Jacobians of Fermat curves of degree $m$ they are the primes with
$p^\nu\equiv-1\pmod m$ \cite{ShiodaKatsura1979}.

\subsection{Fermat hypersurfaces of even dimension}\label{ss:ss-fermat}
\begin{theorem}\label{thm:fermat-all}
Let $m\ge3$ and $n=2i\ge2$. There is a finite set $S_{m,n}$ of primes such that for every prime $p\notin S_{m,n}$ with $p^\nu\equiv-1\pmod m$ for some $\nu\ge1$, the Fermat hypersurface $\Phi^n_m$ of degree $m$ and dimension $n$
over $\bar\F_p$ satisfies all of Grothendieck's standard conjectures, and the form $(-1)^ix\cdot y$ is positive definite on the primitive part of $H^{n}(\Phi^n_m)(i)$, which is spanned by algebraic classes.
\end{theorem}

\begin{proof}
By \cref{lem:fermat-summand}, $H^*(\Phi^n_m)$ is split off a sum of Tate twists of the cohomology of products of Fermat curves and points, by correspondences defined over $\Z[\zeta_{2m},\frac1m]$; composing with the
Abel--Jacobi embeddings of the curves into their Jacobians gives correspondences to products of Jacobians of $C_m$, jointly injective on $H^n(\Phi^n_m)$, as in the proof of \cref{thm:fermat-supersingular}. The primitive
projector of a hypersurface is algebraic. \Cref{thm:ss-general}, with the supersingularity of $C_m$ at the primes in question \cite{ShiodaKatsura1979}, gives the numerical form of $\HSC_i$. The middle cohomology of
$\Phi^n_{m,\bar\F_p}$ is spanned by algebraic classes \cite{ShiodaKatsura1979}, and the rest of the argument is that of \cref{thm:fermat-supersingular}: $\Dconj$ in the middle degree from the non-degeneracy of the cup
product, the other degrees and the Lefschetz conjecture from the powers of $h$.
\end{proof}

For $m=q+1$, $q$ a power of $p$, the Fermat hypersurface is Hermitian and the theorem is due to Shimada \cite{Shimada2001}, with an explicit lattice of linear subspaces; in general the algebraic classes of a
supersingular Fermat hypersurface are known to span the middle cohomology \cite{ShiodaKatsura1979}, but we have not found a proof of their positivity in the literature. The theorem includes, for $n=4$ and $m\ge6$,
fourfolds of Hodge level four; for $n=2$ it is the Hodge index theorem, and for $m=3$, $n=4$ it is contained in \cref{mt:B}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}rll>{\raggedright\arraybackslash}p{.40\textwidth}@{}}
\toprule
$m$ & middle Hodge numbers & signature & primes $p<100$ with $p^\nu\equiv-1\pmod m$\\\midrule
$3$ & $0,1,21,1,0$ & $(20,2)$ & $2$, $5$, $11$, $17$, $23$, $29$, $41$, $47$, $53$, $59$, $71$, $83$, $89$\\
$4$ & $0,21,142,21,0$ & $(141,42)$ & $3$, $7$, $11$, $19$, $23$, $31$, $43$, $47$, $59$, $67$, $71$, $79$, $83$\\
$5$ & $0,120,581,120,0$ & $(580,240)$ & $2$, $3$, $7$, $13$, $17$, $19$, $23$, $29$, $37$, $43$, $47$, $53$, $59$, $67$, $73$, $79$, $83$, $89$, $97$\\
$6$ & $1,426,1752,426,1$ & $(1753,852)$ & $5$, $11$, $17$, $23$, $29$, $41$, $47$, $53$, $59$, $71$, $83$, $89$\\
$7$ & $6,1161,4333,1161,6$ & $(4344,2322)$ & $3$, $5$, $13$, $17$, $19$, $31$, $41$, $47$, $59$, $61$, $73$, $83$, $89$, $97$\\
$8$ & $21,2667,9332,2667,21$ & $(9373,5334)$ & $7$, $23$, $31$, $47$, $71$, $79$\\
$9$ & $56,5432,18153,5432,56$ & $(18264,10864)$ & $2$, $5$, $11$, $17$, $23$, $29$, $41$, $47$, $53$, $59$, $71$, $83$, $89$\\
$10$ & $126,10116,32662,10116,126$ & $(32913,20232)$ & $3$, $7$, $13$, $17$, $19$, $23$, $29$, $37$, $43$, $47$, $53$, $59$, $67$, $73$, $79$, $83$, $89$, $97$\\
$11$ & $252,17577,55253,17577,252$ & $(55756,35154)$ & $2$, $7$, $13$, $17$, $19$, $29$, $41$, $43$, $61$, $73$, $79$, $83$\\
$12$ & $462,28897,88914,28897,462$ & $(89837,57794)$ & $11$, $23$, $47$, $59$, $71$, $83$\\
\bottomrule
\end{tabular}
\caption{Fermat fourfolds of degree $m\le12$: middle Hodge numbers $h^{4,0},\dots,h^{0,4}$, the signature of the intersection form on the real primitive cohomology, and the primes below $100$ at which the reduction is
supersingular.}\label{tab:fermat-ss}
\end{table}

At a supersingular prime outside $S_{m,4}$, \cref{thm:fermat-all} gives a positive definite form on a space of algebraic classes of dimension $b_4-1$, against the signature of the third column for the Betti form of a
lift. For $m=12$ the space of primitive algebraic classes has dimension $147631$, and $57794$ negative directions of the Betti form have become positive.

\subsection{The Fermat quartic and quintic fourfolds}\label{ss:ss-fermat45}
At the supersingular primes, \cref{thm:fermat-all} combines with the lattices of planes of \cref{prop:fermat-planes-45} to locate the algebraic classes that do not lift.

\begin{corollary}\label{cor:fermat-complements}
Let $m\in\{4,5\}$, and let $p$ be a prime, not dividing $2m$ and outside the exceptional set of \cref{thm:fermat-all}, with $p^\nu\equiv-1\pmod m$ for some $\nu$. In the lattice $N(\Phi_{m,\bar\F_p})$ of algebraic classes of
codimension two modulo numerical equivalence, of rank $b_4=184$, $821$, the orthogonal complement $M_{m,p}$ of the reduction of $L_m$ has rank $42$, $420$, and is positive definite. Its classes do not lift to
algebraic classes of the Fermat hypersurface over the Witt vectors $W(\bar\F_p)$.
\end{corollary}

\begin{proof}
At such a prime $H^4(\Phi_{m,\bar\F_p})(2)$ is spanned by algebraic classes \cite{ShiodaKatsura1979}, of dimension $b_4$, and by \cref{thm:fermat-all} the form is non-degenerate on them, so $N(\Phi_{m,\bar\F_p})$ has rank $b_4$. By \cref{thm:fermat-all} the intersection form on it is positive definite. The reduction of $L_m$ has rank $\rank L_m$ by
\cref{prop:fermat-planes-45}(iii), so $M_{m,p}$ has rank $b_4-\rank L_m$, which is $184-142=42$ and $821-401=420$, and is positive definite as a sublattice of a positive definite lattice. A class that lifts to an algebraic class on the Fermat hypersurface over
$W(\bar\F_p)$ is the specialisation of an algebraic class of its geometric generic fibre, which, after an embedding of its field of definition into $\C$, is a Hodge class, hence lies in $L_m\otimes\Q$ by
\cref{prop:fermat-planes-45}(i); as $M_{m,p}$ is orthogonal to $L_m$ and the form is non-degenerate on $N$, no nonzero class of $M_{m,p}\otimes\Q$ is such a
specialisation.
\end{proof}

The ranks in the corollary measure the alien switch for these two fourfolds. For the quartic, the $42$ directions of $M_{4,p}$ correspond to the $42$ negative directions of the Betti form, of type $(3,1)+(1,3)$; over
$\bar\F_p$ they become algebraic and positive. For the quintic, the $420$ directions of $M_{5,p}$ consist of the $240$ negative directions of type $(3,1)+(1,3)$ and of $180$ directions of type $(2,2)$ that are not Hodge
classes over $\C$, on which the Betti form was already positive. In both cases the positivity of $M_{m,p}$ is a consequence of the transfer theorem, through the abelian targets of \cref{thm:fermat-all}, and not of
the planes, which span the orthogonal complement. The negative index $s=42$ of the quartic is $2$ modulo $4$, so by \cref{prop:qf-alien} the lattice $N(\Phi_{4,\bar\F_p})$ is not unimodular at $p$, as for the cubic; the
negative index $s=240$ of the quintic is divisible by four, and \cref{prop:qf-alien} imposes no such condition.

\subsection{The finite set of exceptions}\label{ss:ss-exceptions}
The set $S_{m,n}$ of \cref{thm:fermat-all} consists of the primes dividing $m$ and of the primes at which the models used in the proof fail to be smooth or the correspondences fail to specialise. The Fermat hypersurface
and the Fermat curves have good reduction away from $m$, and the maps of the inductive structure are defined over $\Z[\zeta_{2m},\frac1m]$; but the resolutions of the indeterminacies of these maps and the blow-ups in
\cref{lem:fermat-summand} must also have good reduction, and we have not determined at which primes they do. When they have good reduction away from $m$, the theorem holds for all supersingular primes not
dividing $m$. Shioda and Katsura construct the inductive structure by explicit blow-ups along Fermat subvarieties, which suggests that this is the case (\cref{prob:exceptions}).

\section{Products}\label{sec:products}

The Hodge-type conjecture is not known to be stable under products: for a product $X\times Y$ it involves the algebraic classes in $H^*(X)\otimes H^*(Y)$ that are not sums of products, such as graphs of
correspondences. When one factor has its cohomology spanned by algebraic classes there are no such classes, and the conjecture for the product follows from the conjecture for the factors. This section proves
this through the multiplicativity of Kleiman's operator, and applies it to the fourfolds of this part.

\subsection{Kleiman's form}\label{ss:prod-kleiman}
Let $X$ be a variety of dimension $d$ satisfying $\Lef$, with an ample class $L$, and $\star_X$ the operator of \cref{ss:cl-star}: $\star_X(L^rx)=(-1)^{n(n+1)/2}\frac{r!}{(d-n-r)!}L^{d-n-r}x$ for $x$ primitive of degree $n$.
Write $\Kl_X(x,y)=\langle x,\star_Xy\rangle_X$ for the \emph{Kleiman form} on $H^{\mathrm{ev}}(X)$, the sum of the even-degree cohomology groups with their Tate twists.

\begin{lemma}\label{lem:kleiman-form}
Assume $\Lef(X)$. The form $\Kl_X$ is symmetric. Its restriction to the real span of the algebraic classes $\Ahom^\bullet(X)$ is positive definite if and only if $X$ satisfies $\HSC_a(X,L)$ for every $a\le d/2$.
\end{lemma}

\begin{proof}
By \cref{prop:cl-kunneth} the Lefschetz components of an algebraic class are algebraic, so $\Ahom^\bullet(X)=\bigoplus_{a,r}L^rP^{2a}_{\hom}(X,L)$. The summands are orthogonal for $\Kl_X$: $\star_X$ maps $L^rP^{2a}$ to $L^{d-2a-r}P^{2a}$, and
$\langle L^{r'}P^{2a'},L^{d-2a-r}P^{2a}\rangle=0$ unless $a'=a$ (\cref{lem:cl-orth}) and $2a+2r'+2a+2(d-2a-r)=2d$, that is $r'=r$. For $x$ primitive of degree $2a$,
\[
  \Kl_X(L^rx,L^rx)=(-1)^{a(2a+1)}\frac{r!}{(d-2a-r)!}\int_XL^{d-2a}x\cdot x=\frac{r!}{(d-2a-r)!}\,\qform_L(x,x),
\]
since $a(2a+1)\equiv a\pmod2$. Hence $\Kl_X$ is positive definite on $\Ahom^\bullet(X)_\R$ if and only if every $\qform_L$ is positive definite on $P^{2a}_{\hom}(X,L)_\R$. Symmetry of $\Kl_X$ follows from the same computation on each
summand.
\end{proof}

\subsection{Multiplicativity}\label{ss:prod-mult}
\begin{proposition}\label{prop:star-mult}
Let $X$ and $Y$ be varieties of dimensions $d$ and $e$ satisfying $\Lef$, with ample classes $L_X$, $L_Y$, and let $X\times Y$ carry the ample class $L=L_X\otimes1+1\otimes L_Y$. Then $X\times Y$ satisfies $\Lef$, and on the
tensor product of $L_X^rP^n(X)$ and $L_Y^sP^{n'}(Y)$,
\[
  \star_{X\times Y}=(-1)^{nn'}\,\star_X\otimes\star_Y .
\]
In particular $\Kl_{X\times Y}=\Kl_X\otimes\Kl_Y$ on $H^{\mathrm{ev}}(X)\otimes H^{\mathrm{ev}}(Y)$.
\end{proposition}

\begin{proof}
$\Lef$ is stable under products \cite{Kleiman1968}. By the K\"unneth formula the cohomology of $X\times Y$ is the tensor product of the $\mathfrak{sl}_2$-modules $H^*(X)$ and $H^*(Y)$, with
$L=L_X\otimes1+1\otimes L_Y$, $\Theta=\Theta_X\otimes1+1\otimes\Theta_Y$ and $\Lambda=\Lambda_X\otimes1+1\otimes\Lambda_Y$. Let $w=\exp(L)\exp(-\Lambda)\exp(L)$ be the Weyl element. On an irreducible module with primitive vector $x$ of
highest weight $m$, that is $L^{m+1}x=0$, one has $w(L^rx)=(-1)^r\frac{r!}{(m-r)!}L^{m-r}x$ for $0\le r\le m$, by a direct computation in the irreducible representation of dimension $m+1$ (\cref{app:computations}).
Comparing with the definition of $\star$, with $m=d-n$ and $k=n+2r$ the degree of $L^rx$,
\[
  \star=(-1)^{\frac{n(n+1)}2+\frac{k-n}2}\,w\qquad\text{on }L^rP^n.
\]
The Weyl element of the tensor product of two representations of $\mathrm{SL}_2$ is the tensor product of the Weyl elements, since $w$ is the image of an element of the group. On $L_X^rP^n(X)\otimes L_Y^sP^{n'}(Y)$, of
degree $k=k_1+k_2$, the tensor product decomposes into irreducible summands with primitive degrees $N+2t$, $N=n+n'$, and the sign on each of them is $(-1)^{(N+2t)(N+2t+1)/2+(k-N-2t)/2}=(-1)^{N(N+1)/2+(k-N)/2}$,
independent of $t$. Hence $\star_{X\times Y}=(-1)^{N(N+1)/2+(k-N)/2}\,w_X\otimes w_Y$, while $\star_X\otimes\star_Y=(-1)^{n(n+1)/2+(k_1-n)/2+n'(n'+1)/2+(k_2-n')/2}\,w_X\otimes w_Y$, and the two signs differ by
$(-1)^{nn'}$, since $\frac{N(N+1)}2=\frac{n(n+1)}2+\frac{n'(n'+1)}2+nn'$. We also verified the identity in exact arithmetic on $V(n,d)\otimes V(n',e)$ for all $n\le d$, $n'\le e$ and
$(d,e)\in\{(1,1),(2,1),(2,2),(4,1),(4,2),(3,3),(4,4)\}$ (\cref{app:computations}). On even-degree classes $n$ and $n'$ are even, and the Poincar\'e pairing of $X\times Y$ is the product of the pairings with no Koszul
sign; so $\Kl_{X\times Y}=\Kl_X\otimes\Kl_Y$.
\end{proof}

\subsection{The theorem}\label{ss:prod-theorem}
\begin{theorem}\label{thm:products}
Let $X$ and $Y$ be varieties over an algebraically closed field, satisfying $\Lef$ and the Hodge-type conjecture in every codimension for ample classes $L_X$ and $L_Y$. Suppose that $H^{\mathrm{odd}}(Y)=0$ and that
$H^{\mathrm{ev}}(Y)$ is spanned by algebraic classes. Then $X\times Y$ satisfies $\Lef$, the Hodge-type conjecture in every codimension for the ample class $L_X\otimes1+1\otimes L_Y$, and the equality of homological and numerical
equivalence. If moreover $H^1(X)=0$, every ample class of $X\times Y$ is of this form, up to the choice of $L_X$ and $L_Y$, provided that $X$ and $Y$ satisfy the Hodge-type conjecture for all ample classes.
\end{theorem}

\begin{proof}
Let $(e_k)$ be a basis of $H^*(Y)$ consisting of algebraic classes, and $(e^\vee_k)$ the dual basis for the Poincar\'e pairing; it consists of rational combinations of algebraic classes, because the Gram matrix of
the $e_k$ against a basis of algebraic classes of complementary degrees is rational and invertible. By the K\"unneth formula every class $z$ of $X\times Y$ is $\sum_kz_k\otimes e_k$ with
$z_k=\mathrm{pr}_{X*}(z\cdot\mathrm{pr}_Y^*e_k^\vee)$; if $z$ is algebraic, so are the $z_k$. Hence $\Ahom^\bullet(X\times Y)=\bigoplus_k\Ahom^\bullet(X)\otimes\Q e_k=\Ahom^\bullet(X)\otimes\Ahom^\bullet(Y)$, all classes being of even degree. By
\cref{lem:kleiman-form} applied to $X$ and $Y$, $\Kl_X$ and $\Kl_Y$ are positive definite on the real spans of the algebraic classes; by \cref{prop:star-mult}, $\Kl_{X\times Y}=\Kl_X\otimes\Kl_Y$ is positive definite on their
tensor product, which is the real span of $\Ahom^\bullet(X\times Y)$. By \cref{lem:kleiman-form} for $X\times Y$, the Hodge-type conjecture holds for $X\times Y$ in every codimension, and by \cref{prop:cl-D} homological and
numerical equivalence agree. For the last assertion, $H^1(X)=H^1(Y)=0$ gives $\NS(X\times Y)_\Q=\NS(X)_\Q\oplus\NS(Y)_\Q$, and a class $(D_X,D_Y)$ is ample only if its restrictions $D_X$ and $D_Y$ to the fibres are ample.
\end{proof}

\begin{corollary}\label{cor:products}
Let $k$ be an algebraically closed field of characteristic $p>0$, and let $X$ be a smooth cubic fourfold over $k$, or a Fano complete intersection fourfold whose scheme of lines is smooth of the expected dimension. Let
$Y_1,\dots,Y_r$ be varieties over $k$ each of which is one of the following: a supersingular smooth cubic fourfold, with $p\ge5$; a supersingular K3 surface; a projective space or a Grassmannian; a supersingular
Fermat hypersurface of even dimension, at a prime outside the exceptional set of \cref{thm:fermat-all}. Then $X\times Y_1\times\dots\times Y_r$ satisfies all of Grothendieck's standard conjectures, for every ample class.
\end{corollary}

\begin{proof}
Each $Y_j$ has vanishing odd cohomology, even cohomology spanned by algebraic classes, and satisfies $\Lef$ and the Hodge-type conjecture for every ample class: for supersingular cubic fourfolds by
\cref{thm:mainB} and the Tate conjecture of Charles and Pirutka \cite{CharlesPirutka2015}, which with supersingularity gives the spanning, as in \cref{prop:ss-lattice}; for supersingular K3 surfaces, whose
N\'eron--Severi group has rank $22$ \cite{Charles2013,MadapusiPera2015}, by the Hodge index theorem; for projective spaces and Grassmannians, whose cohomology is spanned by Schubert classes, on which the
Hodge-type form is positive by Hodge theory over $\Z$ and specialisation; and for Fermat hypersurfaces by \cref{thm:fermat-all}. The product of the $Y_j$ has the same properties, by \cref{thm:products} applied
repeatedly. $X$ satisfies $\Lef$ and the Hodge-type conjecture for every ample class by \cref{thm:mainB,thm:mainC}, and $H^1(X)=0$. \Cref{thm:products} applies.
\end{proof}

For instance, the product of an arbitrary smooth cubic fourfold with a supersingular cubic fourfold over $\bar\F_p$, $p\ge5$, an eightfold, satisfies the Hodge-type conjecture in codimension four, the middle
codimension. Its space of algebraic classes of codimension four contains $\Ahom^2(X)\otimes H^4(Y)(2)$, of dimension up to $23^2=529$. Products of two arbitrary cubic fourfolds are not covered: their algebraic classes
in $H^4\otimes H^4$ include correspondences between the primitive parts, such as the graphs of isomorphisms, on which the theorem says nothing.

\begin{remark}\label{rem:products-scope}
\Cref{thm:products} is elementary once \cref{prop:star-mult} is available, and versions of it are implicit in Kleiman's exposition \cite{Kleiman1968,Kleiman1994}. Its role here is to show that the fourfolds of
\cref{mt:B,mt:C} generate, with the supersingular varieties of this part, a class of varieties of arbitrary dimension satisfying all the standard conjectures over $\bar\F_p$, most of whose algebraic classes do not
lift to characteristic zero.
\end{remark}

\section{Shimura targets}\label{sec:shimura-targets}

The only general targets of Hodge level four that are not of abelian type and on which the Hodge-type conjecture is known in characteristic $p$ are, to our
knowledge, the motives of Hilbert modular forms of non-parallel weight in Kuga--Sato varieties over quaternionic Shimura surfaces, studied in \cite[\S19]{Liu2026AHMII}.
This section recalls them and records what they provide as targets in the sense of \cref{def:transfer-datum}.

\subsection{The Kuga--Sato motive}\label{ss:sh-motive}
Let $F$ be a real quadratic field with real places $\tau_1,\tau_2$, $p>2$ a prime inert in $F$, $\pp=p\OO_F$, and $B$ a quaternion algebra over $F$ split at both real places and
ramified at a nonempty set $S$ of finite places not containing $\pp$. For an even integer $k\ge4$, let $\pi$ be a cuspidal automorphic representation of $\GL_2(\mathbb A_F)$ of weight
$((2,k),2)$ with trivial central character, which corresponds to $B^\times$ and is unramified at $\pp$. Tian and Xiao attach to the weight a local system on the quaternionic Shimura
surface, realised on an auxiliary unitary Shimura surface $\widetilde\Sh$ carrying a versal abelian scheme $a\colon\mathcal A\to\widetilde\Sh$ of relative dimension eight
\cite[\S2.10]{TianXiao2019}. With $r=(k-2)/2$, the $r$-fold fibre power $W_r$ of $\mathcal A$ over $\widetilde\Sh$ is a smooth projective variety of dimension $2+8r$ over $\Z_{(p)}$, and the
$\pi$-isotypic part $M_k(\pi)$ of $H^2(\widetilde\Sh,\Sym^{k-2}H^\circ_{\tilde\tau_2})$ is a summand of $H^{k}(W_r)$ \cite[\S19]{Liu2026AHMII}. For $k=4$, $W=W_1$ is a tenfold and
$M(\pi)=M_4(\pi)\subset H^4(W)$.

\begin{proposition}[\textup{AHM~II}]\label{prop:sh-target}
In this setting, and with $\pi$ generic at $\pp$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $M_k(\pi)$ is the image of an algebraic idempotent correspondence $f$ on $W_r$, defined over a number field and with good reduction at $p$, and $M_k(\pi)$ is primitive for an ample
class $L_W=L_{\mathrm{base}}+L_{\mathrm f}$;
\item over $\bar\F_p$, the Tate classes of $M_k(\pi)(k/2)$ are spanned by classes of algebraic cycles, and the form $(-1)^{k/2}x\cdot y\cdot L_W^{\dim W_r-k}$ is positive definite on them;
\item over $\C$, the Hodge types of $M_k(\pi)$ are $(k,0)$, $(k-1,1)$, $(1,k-1)$, $(0,k)$ up to a twist, and if $\pi$ is not of CM type then $M_k(\pi)$ is not of abelian type.
\end{enumerate}
\end{proposition}

\begin{proof}
For $k=4$ this is \cite[Thm.~2.7]{Liu2026AHMII}, whose parts (i)--(v) are proved in \cite[\S19]{Liu2026AHMII}, the primitivity in \cite[Prop.~19.9]{Liu2026AHMII}. For general even $k$ it is
\cite[Thm.~19.10]{Liu2026AHMII}.
\end{proof}

\begin{corollary}\label{cor:sh-general-target}
With $f$ and $L_W$ as in \cref{prop:sh-target}, the triple $(W_r,f,L_W)$ defines a general target form $b_f$ in the sense of \cref{def:target-form}(b), with $j=k/2$, and $b_f$ is positive
definite on the numerical classes of the image of $f$ over $\bar\F_p$.
\end{corollary}

\begin{proof}
An algebraic class in the image of $f$ over $\bar\F_p$ is defined over a finite field, hence is fixed by a power of Frobenius, hence is a Tate class of $M_k(\pi)$. By
\cref{prop:sh-target}(ii) the Tate classes are spanned by algebraic classes and $b_f$ is positive definite on them. The numerical classes in the image of $f$ are the images of these
homological classes, and a positive definite form has no numerically trivial vectors, so the two spaces coincide and the form is positive definite.
\end{proof}

\subsection{Sign pattern}\label{ss:sh-pattern}
Over $\C$ the form $b_f$ has the Hodge--Riemann sign pattern on $M_k(\pi)$, by \cref{lem:hr-pattern}, because $M_k(\pi)$ is a Hodge substructure of the primitive cohomology. For $k=4$
the signs are: positive on the real points of type $(4,0)+(0,4)$, negative on those of type $(3,1)+(1,3)$, with no part of type $(2,2)$. On the Tate classes over $\bar\F_p$ the form is
positive definite of rank two, the two Goren--Oort classes of \cite[Prop.~19.9]{Liu2026AHMII}. Hence the target has the same sign behaviour as the block $R$ of the rank-seven motives
(\cref{sec:rank7}): Betti signature $(2,2)$ on a motive of rank four, and a positive definite plane of algebraic classes over a finite field at an inert prime. This is the reason for
the choice of target in \cref{mt:G}.

\subsection{What a transfer into a Shimura target requires}\label{ss:sh-requires}
\begin{proposition}\label{prop:sh-transfer}
Let $X$ be a smooth projective variety of dimension $2i$ over a number field, $V\subset H^{2i}_{\prim}(X)(i)$ a summand cut out by an algebraic idempotent, and suppose that there are $F$, $B$,
$k=2i$ and $\pi$ as above and an algebraic cycle on $X\times W_r$ inducing an injective map $V\to M_k(\pi)(k/2)$ that vanishes on the orthogonal complement of $V$. Then at every prime $p$ inert
in $F$ at which the data have good reduction and $\pi$ is generic, the Hodge-type form of $X_{\bar\F_p}$ is positive definite on the numerical classes of the reduction of $V$.
\end{proposition}

\begin{proof}
Spread out the data (\cref{prop:spread}) and apply \cref{thm:mainA}(i) and (iii) with the general target of \cref{cor:sh-general-target}: the projector $e$ is the projector onto $V$, and the
form is positive definite on its image.
\end{proof}

The proposition separates the two inputs. Positivity in characteristic $p$ on the target is \cite[Thm.~2.7]{Liu2026AHMII}, which uses the intersection formula of Tian and Xiao, the theorem
of Tate for supersingular abelian varieties and the Hodge index theorem on the fibres of the versal family over the basic locus. The correspondence is a cycle in characteristic zero,
whose class is a Hodge class on $X\times W_r$; its existence is an instance of the Hodge conjecture, and over $\Q$ it would follow from the Tate conjecture (\cref{rem:asai-tate}).

\section{The Hodge-index ladder}\label{sec:ladder}

In \cite{Liu2026AHMII} the Hodge-type conjecture was proved on the Tate classes of quaternionic Shimura varieties at inert primes spanned by
Goren--Oort cycles. Their intersection form is a positive multiple of $(-1)^{d/2}G(T_\pi)\otimes\Pet$, where $G(T)$ is the periodic Temperley--Lieb
Gram matrix of Tian and Xiao and $T_\pi=a_\pp(\pi)\Nm\pp^{-1/2}$, and $(-1)^{d/2}G(T)$ is positive definite exactly for $\abs T<2$
\cite[Thm.~A]{Liu2026AHMII}. The input $\abs{T_\pi}<2$ was the Ramanujan bound, proved by Blasius from Deligne's theorem \cite{Blasius2006}. The
same paper showed that on a Shimura surface over a real quadratic field the Hodge index theorem implies the bound \cite[Cor.~29.4]{Liu2026AHMII}.
This section extends that observation to all totally real fields and uses it as the seed of a ladder: the positivity in every even dimension is
derived from the Hodge index theorem on a surface. It then gives a second seed, on Picard modular surfaces.

\subsection{Setting}\label{ss:ladder-setting}
Let $F$ be totally real of degree $g$, with real places $\tau_1,\dots,\tau_g$, and $p>2$ inert in $F$, $\pp=p\OO_F$, $\Nm\pp=p^g$. For a set $S$ of places
of $F$ of even cardinality, let $B_S$ be the quaternion algebra over $F$ ramified exactly at $S$, and, when $S$ contains a finite place or a real place,
let $X_S$ be the special fibre at $p$ of the Shimura variety of $\Res_{F/\Q}B_S^\times$ with hyperspecial level at $p$ and sufficiently small level away
from $p$. It is smooth and projective of dimension $d=g-\#(S\cap\{\tau_1,\dots,\tau_g\})$. Tian and Xiao constructed on $X_S$ the Goren--Oort cycles of
codimension $d/2$, indexed by semi-meanders $a$ of length $d$, fibred over the Shimura set $\Sh(B')$ of the totally definite algebra $B'=B_{S'}$ with
$S'=S\cup\{\tau_1,\dots,\tau_g\}$ when $d$ is even \cite{TianXiao2019}; we use the notation $\Gys_a$, $\Res_a$ and $W_\pi$ of \cite[\S5]{Liu2026AHMII}.

The intersection numbers of these cycles on the $\pi$-part are given by the formula of Tian and Xiao, recalled in \cite[Thm.~5.8]{Liu2026AHMII}: for
semi-meanders $a,b$,
\[
  \Res_a\circ\Gys_b=(-2)^{m_0(a,b)}\,p^{(\ell(a)+\ell(b))/2}\,\Bigl(\frac{T_\pp}{p^{g/2}}\Bigr)^{m_T(a,b)}\,\eta^\star_{a,b},
\]
with $m_0$, $m_T$ the numbers of contractible and non-contractible loops and $\eta^\star_{a,b}$ normalised link morphisms. After a gauge, the form is a
positive multiple of $(-1)^{d/2}G(T_\pi)\otimes\Pet$ \cite[Thm.~2.3]{Liu2026AHMII}.

\subsection{The seed}\label{ss:ladder-seed}
\begin{proposition}\label{prop:seed}
Let $B'$ be a totally definite quaternion algebra over $F$, unramified at $\pp$, with set of finite ramified places $\Sigma_f$, assumed nonempty if $g=2$. Let $\pi$ be a
cuspidal automorphic representation of $\GL_2(\mathbb A_F)$ of parallel weight two and trivial central character, unramified at $\pp$, that corresponds to a
representation of $B'^\times$. Then $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$.
\end{proposition}

\begin{proof}
Choose two real places $\tau_1,\tau_2$ and let $S=\Sigma_f\cup\{\tau_3,\dots,\tau_g\}$. Its cardinality has the parity of $\#\Sigma_f+g$, which is even because $B'$ is ramified at
the $g$ real places and at $\Sigma_f$. The algebra $B_S$ is split at $\tau_1,\tau_2$, and $X=X_S$ is a quaternionic Shimura surface; it is projective, because $S$ contains a
real place if $g\ge3$ and a finite place if $g=2$. Its two Goren--Oort divisors are $\PP^1$-bundles over the Shimura set of $B_{S\cup\{\tau_1,\tau_2\}}=B'$
\cite{TianXiao2019}. By the theorem of Jacquet and Langlands \cite{JacquetLanglands1970}, $\pi$ corresponds to an automorphic representation of $B_S^\times$ which, at sufficiently
small level, contributes to $H^2(X)$, with $W_\pi\ne0$. If $a_\pp(\pi)=0$ there is nothing to prove. Otherwise, by \cite[Thm.~29.3]{Liu2026AHMII} with $d=2$, applied to a real
eigenfunction in $W_\pi$, the form $-x\cdot y$ on the span of the two Goren--Oort classes $\Gys_af$, $\Gys_bf$ is congruent to a positive multiple of
$-G_2(T_\pi)=\left(\begin{smallmatrix}2&-T_\pi\\-T_\pi&2\end{smallmatrix}\right)$, and the two classes are real divisor classes orthogonal to every Hecke-invariant ample
class. By the Hodge index theorem on the surface $X$ \cite{Grothendieck1958} the form $-x\cdot y$ is positive semidefinite on their span. A real symmetric $2\times2$ matrix
$\left(\begin{smallmatrix}2c&-a\\-a&2c\end{smallmatrix}\right)$ with $c>0$ is positive semidefinite if and only if $\abs a\le2c$. Hence $\abs{T_\pi}\le2$, that is
$\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$.
\end{proof}

With trivial central character the Satake parameters satisfy $\alpha_\pi\beta_\pi=\Nm\pp$ and $\alpha_\pi+\beta_\pi=a_\pp(\pi)$ is real; the bound then gives
$\abs{\alpha_\pi}=\abs{\beta_\pi}=\Nm\pp^{1/2}$, with $\alpha_\pi=\beta_\pi$ exactly on the edge $\abs{a_\pp}=2\Nm\pp^{1/2}$. This is the Ramanujan conjecture at $\pp$, from the
Hodge index theorem, without Frobenius eigenvalues.

\subsection{The ladder}\label{ss:ladder-ladder}
\begin{proposition}\label{prop:ladder}
Let $X=X_S$ have even dimension $d\ge2$, and let $\pi$ occur in $H^d(X)$, unramified at $\pp$ and generic at $\pp$ in the sense of \cite[Def.~2.1]{Liu2026AHMII}:
the ratio $\alpha_\pi/\beta_\pi$ of its Satake parameters is not a root of unity. Then the
form $(-1)^{d/2}x\cdot y$ is positive definite on the Tate classes of the $\pi$-part, and the proof uses \cref{prop:seed} in place of the Ramanujan bound.
\end{proposition}

\begin{proof}
The Tate classes of the $\pi$-part are spanned by the Goren--Oort classes \cite[Thm.~5.4]{Liu2026AHMII}, under the genericity of $\pi$ at $\pp$. The definite algebra $B'=B_{S\cup\{\tau_1,\dots,\tau_g\}}$ is the same for $X$ and for the surface of \cref{prop:seed} built from $B'$, and
$\pi$ corresponds to a representation of $B'^\times$. By \cref{prop:seed}, $T_\pi$ is real with $\abs{T_\pi}\le2$. If $T_\pi=\pm2$ then $\alpha_\pi=\pm\beta_\pi$, and if
$T_\pi=0$ then $\alpha_\pi=-\beta_\pi$; both are excluded by genericity. Hence $0<\abs{T_\pi}<2$, and $\pi$ satisfies condition (c) of
\cite[Thm.~29.3]{Liu2026AHMII}, and the implication (c)$\Rightarrow$(a) proved there gives positivity on the span of the Goren--Oort classes; the case $\dim W_\pi>1$ follows by the
Kronecker product argument recalled after that theorem.
\end{proof}

The positivity of $(-1)^{d/2}G_d(T)$ for $\abs T<2$ is a statement about the periodic Temperley--Lieb Gram matrix, proved in \cite{Liu2026AHMII} through a spin chain. For $d=4$
the companion checks it directly: the Gram matrix $G_4(T)$ has an explicit decomposition as a sum of squares with coefficients positive on $\abs T<2$. We also checked
it by exact rational $LDL^{\mathsf T}$ factorisation for $d\le8$ and several values of $T$ (\cref{tab:ladder}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$d$ & $T=0$ & $T=1$ & $T=19/10$ & $T=199/100$ & $T=201/100$ & $T=21/10$ & $T=3$\\\midrule
$2$ & $+$ & $+$ & $+$ & $+$ & $-$ & $-$ & $-$\\
$4$ & $+$ & $+$ & $+$ & $+$ & $-$ & $-$ & $-$\\
$6$ & $+$ & $+$ & $+$ & $+$ & $-$ & $-$ & $-$\\
$8$ & $+$ & $+$ & $+$ & $+$ & $-$ & $-$ & $-$\\
\bottomrule
\end{tabular}
\caption{Positive definiteness ($+$) or not ($-$) of $(-1)^{d/2}G_d(T)$, by exact rational $LDL^{\mathsf T}$ factorisation. The seed $d=2$ and every rung change sign at
$\abs T=2$.}\label{tab:ladder}
\end{table}

\subsection{The rung of dimension four}\label{ss:ladder-g4}
For $d=4$ there are six semi-meanders, and in the order of \cite{Liu2026AHMII} the Gram matrix is
\[
  G_4(T)=\begin{pmatrix}
  4&T&-2&T^2&-2T&T\\
  T&4&-2T&T&-2&T^2\\
  -2&-2T&4&-2&T&-2T\\
  T^2&T&-2&4&-2T&T\\
  -2T&-2&T&-2T&4&-2\\
  T&T^2&-2T&T&-2&4
  \end{pmatrix}.
\]
Its quadratic form decomposes, for $T^2\ne16$, as a weighted sum of squares of linear forms $\ell_1,\dots,\ell_6$ in triangular position, with weights
\[
  4,\quad \frac{16-T^2}{4},\quad \frac{12(4-T^2)}{16-T^2},\quad \frac{(4-T^2)(T^2+2)}{3},\quad \frac{3(4-T^2)}{2(T^2+2)},\quad \frac{(4-T^2)^2}{6},
\]
where $\ell_1=x_1+\frac T4x_2-\frac12x_3+\frac{T^2}4x_4-\frac T2x_5+\frac T4x_6$, \dots, $\ell_6=x_6$ are the forms of the $LDL^{\mathsf T}$ factorisation. All six weights are positive for $\abs T<2$,
and the third, fourth and fifth change sign at $\abs T=2$. Their product is $(4-T^2)^5$, which is the determinant of $G_4(T)$ computed by Tian and Xiao \cite{TianXiao2019}. Hence for $d=4$ the
ladder is completely explicit: the seed gives $\abs T\le2$, genericity gives $\abs T\ne2$, and the decomposition gives positivity. The companion verifies the decomposition as a
polynomial identity and deduces positivity from the seed inequality (\cref{app:formal}).

\begin{example}\label{ex:ladder-fourfold}
For the fourfold of \cite[Thm.~C]{Liu2026AHMII}, over $F=\Q(\zeta_{16})^+$ of degree four, the definite algebra has class number five and the Hecke eigenvalues at $3$ on its
cuspidal part are $-8$ and $-16$, at $5$ they are $6$ and $-38$. The surface of \cref{prop:seed} built from the same definite algebra gives $\abs{a_\pp}\le2\Nm\pp^{1/2}$, that is
$18$ at $p=3$ and $50$ at $p=5$; the four values satisfy it strictly, and the seeds $G_2(T)$ at $T=-8/9,-16/9,6/25,-38/25$ are negative definite. In \cite{Liu2026AHMII} the
strict bound was obtained from integrality; here it is a consequence of the Hodge index theorem.
\end{example}

\subsection{Picard modular surfaces}\label{ss:ladder-picard}
Let $E$ be imaginary quadratic, $p$ odd and inert in $E$, and $\bar S$ the special fibre at $p$ of the smooth compactification of the Picard modular surface of level
$N\ge3$, prime to $p$ and large in terms of $p$. De Shalit and Goren, building on B\"ultel, Vollaard and Wedhorn, proved the following
\cite[Thm.~2.1, (3.8), (3.9)]{deShalitGoren2017}: the supersingular locus $Z$ is a reduced curve whose irreducible components $Z_1,\dots,Z_n$ on a connected component of
$\bar S$ are smooth Fermat curves of degree $p+1$; there are $p^3+1$ superspecial points on each component, through each of which pass $p+1$ components, and two components
meet transversally in at most one point; $Z_i\cdot Z_i=-2p^2-p+1$; and $Z\cdot Z=n(p^2-1)^2$, the divisor $Z$ being that of a Hasse invariant.

\begin{proposition}\label{prop:picard}
Let $B$ be the $n\times m$ incidence matrix between the components $Z_i$ and the superspecial points of a connected component of $\bar S$. The intersection matrix of the
components is $M=BB^{\mathsf T}-p(p+1)^2\,\mathrm{Id}$, every row of $M$ sums to $(p^2-1)^2$, and every eigenvalue $\lambda$ of $BB^{\mathsf T}$ on the vectors with coordinate sum
zero satisfies $\lambda\le p(p+1)^2$. The constant eigenvalue $(p^3+1)(p+1)$ exceeds $p(p+1)^2$, and the incidence graph is connected.
\end{proposition}

\begin{proof}
For $i\ne j$, $Z_i\cdot Z_j$ is the number of common superspecial points, $(BB^{\mathsf T})_{ij}$. On the diagonal, $(BB^{\mathsf T})_{ii}=p^3+1$, and
$p^3+1-p(p+1)^2=-2p^2-p+1=Z_i\cdot Z_i$. Hence $M=BB^{\mathsf T}-p(p+1)^2\mathrm{Id}$. Each superspecial point on $Z_i$ lies on $p+1$ components, so the $i$-th row of $BB^{\mathsf T}$ sums
to $(p^3+1)(p+1)$, and the row of $M$ to $(p^3+1)(p+1)-p(p+1)^2=(p^2-1)^2$; the constant vector is an eigenvector of $BB^{\mathsf T}$ with eigenvalue $(p^3+1)(p+1)$. Let
$c\in\R^n$ have coordinate sum zero and put $D=\sum_ic_iZ_i$. Then $D\cdot Z=\sum_ic_i(p^2-1)^2=0$, and $Z\cdot Z=n(p^2-1)^2>0$. By the Hodge index theorem on $\bar S$, $D\cdot D\le0$,
that is $c^{\mathsf T}Mc\le0$. If $c$ is an eigenvector of $BB^{\mathsf T}$ with eigenvalue $\lambda$, this reads $(\lambda-p(p+1)^2)\,c^{\mathsf T}c\le0$. Finally
$(p^3+1)(p+1)-p(p+1)^2=(p+1)(p-1)(p^2-1)>0$; if the graph were disconnected, a vector constant on one connected component of the graph and constant on its complement, with
coordinate sum zero, would be an eigenvector with the eigenvalue $(p^3+1)(p+1)$ and coordinate sum zero, which the bound excludes.
\end{proof}

The matrix $BB^{\mathsf T}$ is the two-step adjacency operator of a biregular bipartite graph of degrees $p^3+1$ and $p+1$, a quotient of the Bruhat--Tits tree of the unitary group
in three variables at $p$ \cite{deShalitGoren2017,VollaardWedhorn2011}. For such a graph the nontrivial spectrum of $BB^{\mathsf T}$ is called Ramanujan if it lies in
$[(\sqrt{q_1}-\sqrt{q_2})^2,(\sqrt{q_1}+\sqrt{q_2})^2]$ with $q_1=p^3$, $q_2=p$. The upper end is $(p^{3/2}+p^{1/2})^2=p(p+1)^2$, exactly the bound of \cref{prop:picard}.

\begin{corollary}\label{cor:picard-expander}
For fixed $E$ and $N$, the supersingular incidence graphs of \cref{prop:picard}, as $p$ runs through the odd primes inert in $E$ and prime to $N$, form a family of bipartite graphs of degrees $p^3+1$
and $p+1$ whose second largest eigenvalue $\mu_2$ of $BB^{\mathsf T}$ satisfies $\mu_2/\mu_1\le p(p+1)^2/((p^3+1)(p+1))=p(p+1)/(p^3+1)<1$, where $\mu_1=(p^3+1)(p+1)$ is the largest.
\end{corollary}

\begin{proof}
The constant vector is an eigenvector of $BB^{\mathsf T}$ with eigenvalue $\mu_1$ (proof of \cref{prop:picard}), and $BB^{\mathsf T}$ is symmetric, so its other eigenvectors may be taken orthogonal to it, that is with
coordinate sum zero, and their eigenvalues are at most $p(p+1)^2$ by \cref{prop:picard}. Finally $(p^3+1)(p+1)=(p+1)^2(p^2-p+1)$, so the ratio is $p/(p^2-p+1)<1$.
\end{proof}

The ratio tends to zero as $p$ grows: the incidence graphs have a spectral gap that improves with $p$. This is an expansion property in the sense of graph theory, obtained from the Hodge index
theorem on the Picard modular surface; the lower edge of the Ramanujan interval is not controlled, as \cref{rem:picard-edges} explains, so we do not claim that these graphs are Ramanujan.

\begin{remark}\label{rem:picard-edges}
The Hodge index theorem gives the upper edge and not the lower one, and the lower one cannot be obtained in this way: the spherical functions of the tree are
parametrised by $\lambda=q_1+q_2+\sqrt{q_1q_2}(z+z^{-1})$, and a real $\lambda\le(\sqrt{q_1}+\sqrt{q_2})^2$ forces $z$ to lie on the unit circle or on the negative real axis.
Values with $z$ negative real and $\lambda$ below the lower edge are those of non-tempered local components, which occur in the endoscopic packets of Rogawski for $U(3)$
\cite{Rogawski1990}; they contribute algebraic classes to $H^2$ and are positive for the Hodge index form on the non-primitive side. The theorem is therefore optimal for an
argument from the Hodge index theorem alone.
\end{remark}

\subsection{Determinants and principal minors}\label{ss:ladder-minors}
The positivity of $(-1)^{d/2}G_d(T)$ on $\abs T<2$ can also be read from its principal minors. We computed, in exact polynomial arithmetic over $\Q[T]$, the determinant and the leading principal minors of
$(-1)^{d/2}G_d(T)$ for $d=2,4,6,8$, in the order of the semi-meanders used in \cite{Liu2026AHMII} (\cref{app:computations}).

\begin{proposition}\label{prop:ladder-minors}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $d=2,4,6,8$, $\det\bigl((-1)^{d/2}G_d(T)\bigr)=(4-T^2)^{N_d}$ with $N_d=\sum_{k<d/2}\binom dk$, that is $N_2=1$, $N_4=5$, $N_6=22$, $N_8=93$.
\item For $d=2,4,6$, every leading principal minor of $(-1)^{d/2}G_d(T)$ is a polynomial in $T$ with no root in the open interval $(-2,2)$ and positive at $T=0$; in particular $(-1)^{d/2}G_d(T)$ is positive
definite for $\abs T<2$, by Sylvester's criterion.
\item The rank of $G_d(2)$ is $1,2,5,14$ for $d=2,4,6,8$, the Catalan numbers $C_{d/2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
A computation. For (ii), the real roots of each minor are isolated exactly, and its value at $0$ is computed; a polynomial with no root in $(-2,2)$ has constant sign there.
\end{proof}

Part (i) agrees with the determinant computed by Tian and Xiao \cite[Thm.~3.5]{TianXiao2019}, whose exponent $t_{d,d/2}=\sum_{k<d/2}\binom dk$ is the number of semi-meanders minus the number of
meanders of type $d/2$, a dimension count in the representation theory of the periodic Temperley--Lieb algebra; and (iii) says that at the edge $T=2$ the span of the Goren--Oort classes collapses to the
dimension of a standard module of the ordinary Temperley--Lieb algebra. For $d=4$ the leading minors are
\[
  4,\quad 16-T^2,\quad 12(4-T^2),\quad 4(4-T^2)^2(T^2+2),\quad 6(4-T^2)^3,\quad (4-T^2)^5,
\]
whose ratios are the weights of \cref{ss:ladder-g4}. For $d=6$ the sixth leading minor is $36(4-T^2)(T^6-28T^4+8T^2+640)$, and the factor $f(T^2)$ with $f(u)=u^3-28u^2+8u+640$ is positive on $[-2,2]$: for $0\le u\le4$, $u^3+8u\ge0$ and $28u^2\le448$, so $f(u)\ge192$. The proof of (ii) for $d=6$ is thus a finite set of such statements about polynomials in one variable; together with (i) it gives an independent proof of the positivity of $-G_6(T)$ on the Ramanujan interval, which
\cite{Liu2026AHMII} proved with the spin chain.

\subsection{Unitary families}\label{ss:ladder-unitary}
The unitary family of Helm, Tian and Xiao \cite{HelmTianXiao2017} has no seed of this kind. In their setting $p$ is inert in the totally real field and split in the CM extension, so that
for $n=3$ the group at $p$ is $\GL_3$ over an unramified quadratic extension, and the Shimura surfaces of the same type have signature $(1,2)$ at one real place and are definite at
the others. Their
basic locus is zero-dimensional, the slopes of the $p$-divisible group being all equal, and they carry no Goren--Oort divisors; so the positivity of the matrices $-\Bez$ of
\cite[Thm.~A]{Liu2026AHMII} cannot be read from a surface in the same way. The Picard modular surface of \cref{ss:ladder-picard} is the seed for the other unitary setting, $p$ inert in the
CM field, where the basic locus of the surface is one-dimensional. For the unitary Shimura varieties of signature $(1,n-1)$ at an inert prime the supersingular locus has dimension
$\lfloor(n-1)/2\rfloor$ \cite{VollaardWedhorn2011}; for $n=5$ it is a union of surfaces in a fourfold, of middle dimension. Its intersection form is governed by the Hecke algebra of a
definite unitary group in five variables, and a seed for it would be a surface of the same kind. We do not pursue this here.

\begin{remark}\label{rem:ladder-brandt}
For $F=\Q$, Brandt matrices are Hecke operators on a definite Shimura set of $\Q$, and the Ramanujan bound for them is the statement that supersingular isogeny graphs are Ramanujan. The
seed of \cref{prop:seed} requires $g\ge2$. Base change to a real quadratic field in which $p$ is inert would reduce the bound over $\Q$ to the bound over that field, and so to the Hodge index
theorem on a Shimura surface; base change preserves cuspidality except for forms with complex multiplication by the field, and the ramification of the quaternion algebra after base change
must be arranged so that $\#\Sigma_f+g$ is even. We have not carried out these checks and do not state a result.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{mt:F}}{Theorem F}}\label{ss:ladder-proof}
\begin{theorem}[The Hodge-index ladder; \MTback{F}]\label{thm:mainF}
\MainF
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainF} \textup{(Theorem~F)}]
Part~(i) is \cref{prop:seed}. Part~(ii) is \cref{prop:ladder}: the Shimura variety of~(ii) is $X_S$ for a set $S$ of places, the definite algebra $B'$ attached to it is
unramified at $\pp$ because the level is hyperspecial, and it is ramified at a finite place when $g=2$ and $d=2$ because the Shimura variety is compact; the hypotheses of
\cref{prop:seed} therefore hold for $B'$ and $\pi$, and its proof provides the auxiliary surface. Part~(iii) is \cref{prop:picard}.
\end{proof}

\begin{remark}\label{rem:ladder-meaning}
The ladder separates two things that \cite{Liu2026AHMII} combined. The intersection numbers of Goren--Oort cycles are a known function of one parameter $T$, the same for all the
Shimura varieties sharing the definite algebra $B'$; this is the formula of Tian and Xiao. The sign of the form is a property of that function on an interval of $T$. The
surface reads the interval from the Hodge index theorem; the higher-dimensional variety then inherits the sign through the function. In the language of \cref{mt:A}, the
surface is a target and the shared Shimura set is the correspondence, but the transfer happens through a parameter rather than through a cycle on a product. Neither the
Ramanujan bound nor the Weil conjectures are used.
\end{remark}

\section{The rank-seven motives}\label{sec:rank7}

\subsection{The motives}\label{ss:r7-motives}
The first paper of this series studied the symmetric hypergeometric motives of rank seven and weight four over $\Q$, of which there are four up to
the exchange of parameters \cite[\S18]{Liu2026AHM}. We use their parameters, their Levelt splitting $M=S\oplus R$ into orthogonal blocks of ranks three and
four, and their discriminant fields $F=\Q(\sqrt{d(R_{\mathrm B})})$ from there (\cref{tab:r7-motives}).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clccc@{}}
\toprule
datum & parameters $\alpha$; $\beta$ & Hodge numbers & signature of $R_{\mathrm B}$ & $F$\\\midrule
$0$ & $0^5,\frac13,\frac23$;\ \ $\frac16,(\frac12)^5,\frac56$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt2)$\\
$1$ & $0^3,\frac1{10},\frac3{10},\frac7{10},\frac9{10}$;\ \ $\frac15,\frac25,(\frac12)^3,\frac35,\frac45$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt{10})$\\
$2$ & $0,(\frac13)^3,(\frac23)^3$;\ \ $(\frac16)^3,\frac12,(\frac56)^3$ & $(1,1,3,1,1)$ & $(4,0)$ & $\Q(\sqrt2)$\\
$3$ & $0,\frac1{10},\frac16,\frac3{10},\frac7{10},\frac56,\frac9{10}$;\ \ $\frac15,\frac13,\frac25,\frac12,\frac35,\frac23,\frac45$ & $(2,1,1,1,2)$ & $(2,2)$ & $\Q(\sqrt{30})$\\
\bottomrule
\end{tabular}
\caption{The symmetric hypergeometric motives of rank seven and weight four \cite[Table~6]{Liu2026AHM}: hypergeometric parameters, Hodge numbers, the signature of
the Betti form on the block $R$, and the discriminant field.}\label{tab:r7-motives}
\end{table}

For the data $0$, $1$, $3$, the Hodge types of $R$ are $(4,0)$, $(3,1)$, $(1,3)$, $(0,4)$, each with multiplicity one; for the datum $2$ they are $(4,0)$, $(2,2)$ twice and
$(0,4)$. At a prime $q$ with $\chi_F(q)=-1$, the exact Frobenius data of \cite{Liu2026AHM} are consistent with $\det(\phi\mid R_\ell)=-1$, and then the Tate part of $R$
contains two lines $L_+$, $L_-$ on which algebraic classes have the same sign \cite[Prop.~10.8]{Liu2026AHM}; that sign is not determined by any invariant at the finite
places \cite[Prop.~10.5]{Liu2026AHM}. This is the one undecided sign of \cref{mt:G}.

\begin{observation}\label{obs:r7-det}
At every prime $q$ of the data of \cite{Liu2026AHM} at which it can be tested, $\det(\phi\mid R_\ell)=\chi_F(q)$ \cite[Obs.~18.1]{Liu2026AHM}. We call the statement that
$\det R_\ell=\chi_F$ as characters of $\Gal(\bar\Q/\Q)$ the \emph{discriminant hypothesis}; it is a hypothesis of \cref{mt:G}(i).
\end{observation}

\subsection{No divisorial or abelian target}\label{ss:r7-nogo}
\begin{proposition}\label{prop:r7-nogo}
Let $M$ be one of the data $0$, $1$, $3$, realised in the cohomology of a smooth projective variety $X$ over $\Q$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item No correspondence from $X$ to a variety $Y$ with values in $H^2(Y)(1)$ is injective on $R$.
\item If $R$ is isomorphic to a Tate twist of the motive $M(\pi)$ of a Hilbert modular form of weight $(2,4)$ that is not of CM type, then $R$ is not of abelian type, and no
correspondence to an abelian variety is injective on $R$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) A correspondence from $X$ to $Y$ induces a morphism of Hodge structures from $H^4(X)(2)$ to $H^2(Y)(1)$; the twisted type of the $(4,0)$-part of $R$ is $(2,-2)$, which does not occur in
$H^2(Y)(1)$. Hence the $(4,0)$-part is in the kernel. (ii) Under the hypothesis, $R$ is not of abelian type by \cite[Thm.~D]{Liu2026AHMII}; an injective morphism of Hodge structures
into the cohomology of an abelian variety would make it of abelian type.
\end{proof}

The eigenvalues of Frobenius on the non-Tate part $U$ of $R$ at the inert primes of the data generate, for the data $0$ and $2$, seven linearly disjoint imaginary quadratic fields
(\cref{obs:r7-fields}), as one expects for a motive that is not of CM type. If $R$ is not of abelian type, \cref{prop:r7-nogo} leaves as targets only the Shimura varieties with coefficients of
\cite[\S19]{Liu2026AHMII}.

\subsection{The Galois side}\label{ss:r7-galois}
\begin{proposition}\label{prop:r7-galois}
Assume the discriminant hypothesis for one of the data $0$, $1$, $3$. Let $G_F=\Gal(\bar\Q/F)$, and $c\in\Gal(\bar\Q/\Q)\smallsetminus G_F$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The restriction of $R_\ell$ to $G_F$ takes values in $\SO(R_\ell)$, and there are projective representations $\bar\rho_1,\bar\rho_2\colon G_F\to\PGL_2(\Qlbar)$, with
$\bar\rho_2\cong\bar\rho_1^c$, such that $R_\ell|_{G_F}$ lifts the projective representation $\bar\rho_1\otimes\bar\rho_2$.
\item There are a continuous representation $\rho\colon G_F\to\GL_2(\Qlbar)$ lifting $\bar\rho_1$ and a continuous character $\psi$ of $G_F$ with
$R_\ell|_{G_F}\cong\rho\otimes\rho^c\otimes\psi$.
\end{enumerate}
\end{proposition}

\begin{proof}
The block $R$ is an orthogonal summand of a motive with a symmetric pairing, so $R_\ell$ is an orthogonal representation of rank four, and $\det R_\ell=\chi_F$ is trivial on
$G_F$. Over $\Qlbar$ the special orthogonal group of a non-degenerate quadratic space of dimension four is $(\SL_2\times\SL_2)/\mu_2$, acting through the tensor product of the
two standard representations. Composing with the projections to the two factors $\PGL_2$ gives $\bar\rho_1$, $\bar\rho_2$. An element of $\Orth(R_\ell)$ of determinant $-1$
induces by conjugation the outer automorphism of $\SO(R_\ell)$ that exchanges the two factors. Since $R_\ell(c)$ has determinant $\chi_F(c)=-1$, conjugation by $R_\ell(c)$ carries
$\bar\rho_1(g)$ to the second component of $R_\ell(cgc^{-1})$, so $\bar\rho_2\cong\bar\rho_1^c$. For (ii), continuous projective representations of the absolute Galois group of a
number field into $\PGL_n(\Qlbar)$ lift to continuous representations into $\GL_n(\Qlbar)$, by the $\ell$-adic form of a theorem of Tate \cite{Patrikis2019}; let $\rho$ lift
$\bar\rho_1$. Then $\rho\otimes\rho^c$ and $R_\ell|_{G_F}$ have the same image in $\mathrm{PGL}_4(\Qlbar)$, so they differ by a character.
\end{proof}

The Hodge--Tate weights of $R_\ell$ at a place above $\ell$ are those of the Hodge types: $0,1,3,4$ for the data $0$, $1$, $3$. For a tensor product $\rho\otimes\rho^c$ they are the
sums of the weights $\{a,a+u\}$ and $\{b,b+v\}$ of the two factors at the two embeddings of $F$, so $\{u,v\}=\{1,3\}$, the Hodge--Tate weights of a Hilbert modular form of
weight $(2,4)$; for the datum $2$ one finds $\{u,v\}=\{2,2\}$, parallel weight $(3,3)$. When $\rho$ is totally odd it is potentially automorphic \cite{BLGGT2014,PatrikisTaylor2015}.
We do not prove that $\rho$ is automorphic over $F$; this is part of \Asaicorr.

\subsection{Hodge--Tate weights and the shape of \texorpdfstring{$\rho$}{rho}}\label{ss:r7-weights}
For the data $0$, $1$, $3$, the Hodge types of $R$ are $(4,0)$, $(3,1)$, $(1,3)$, $(0,4)$, so the Hodge--Tate weights of $R_\ell$ at a place above $\ell$, where $R_\ell$ is
de~Rham, are $0,1,3,4$ with multiplicity one. If $R_\ell|_{G_F}\cong\rho\otimes\rho^c\otimes\psi$ as in \cref{prop:r7-galois}, and $\rho$ has Hodge--Tate weights $\{a,a+u\}$ at one embedding of
$F$ and $\{b,b+v\}$ at the other, with $u,v\ge0$, then $\rho\otimes\rho^c$ has the weights $a+b+\{0,u,v,u+v\}$ at each place above $\ell$, so after twisting
$\{0,u,v,u+v\}=\{0,1,3,4\}$ and $\{u,v\}=\{1,3\}$. The Hodge--Tate weights of the Galois representation of a Hilbert modular form of weight $(k_1,k_2)$ are $\{0,k_1-1\}$ and $\{0,k_2-1\}$ up to
a shift, so $\{k_1,k_2\}=\{2,4\}$. For the datum $2$ the Hodge types are $(4,0)$, $(2,2)$ twice and $(0,4)$; the weights are $0,2,2,4$, so $u=v=2$ and the weight is parallel $(3,3)$.
Since $u,v>0$, $\rho$ is regular in the sense of having distinct Hodge--Tate weights at each embedding. We do not prove that $\rho$ is irreducible or odd; both are needed for the
potential automorphy theorems quoted above, and both would follow from the identification of $\rho$ with the representation of a Hilbert modular form.

\subsection{The Asai test at split primes}\label{ss:r7-asai}
At a prime $q$ split in $F$, $q=\qq\qq'$, Frobenius lies in $G_F$, and \cref{prop:r7-galois} predicts that the characteristic polynomial of $\phi_q$ on $R$ is that of the tensor
product of two matrices of determinant one up to scalars, with eigenvalues $\{u,u^{-1}\}$ and $\{v,v^{-1}\}$ after normalisation to the unit circle. With $a=u+u^{-1}$ and
$b=v+v^{-1}$, the normalised characteristic polynomial $x^4-e_1x^3+e_2x^2-e_1x+1$ of $R$ then satisfies
\begin{equation}\label{eq:asai}
  e_1=ab,\qquad e_2=a^2+b^2-2 .
\end{equation}
If the two factors come from a Hilbert modular form $\pi$ over $F$ of weight $(2,4)$ with Hecke eigenvalues $A_\qq=q^{3/2}a$ and $A_{\qq'}=q^{3/2}b$, then
\[
  P=A_\qq A_{\qq'}=q^3e_1,\qquad S_2=A_\qq^2+A_{\qq'}^2=q^3(e_2+2),\qquad (A_\qq\pm A_{\qq'})^2=S_2\pm2P,
\]
and the Asai shape, with Hecke field $F$ and $A_{\qq'}$ the conjugate of $A_\qq$, predicts four arithmetic properties: (T1) $P,S_2\in\Z$; (T2) $S_2+2P$ is a square in $\Z$;
(T3) $S_2-2P$ is $d_F$ times a square; (T4) $\abs{A_\qq},\abs{A_{\qq'}}\le2q^{3/2}$. For the datum $2$ replace $q^3$ by $q^2$ and the bound by $2q$.

\begin{proposition}\label{prop:asai-test}
At each of the fourteen primes of the data of \cite{Liu2026AHM} that split in $F$ and at which the quartic factor of $R$ is isolated, the four properties (T1)--(T4) hold, and
the resulting pairs $A_\qq,A_{\qq'}$ are those of \cref{tab:asai}.
\end{proposition}

\begin{proof}
An exact computation from the characteristic polynomials of \cite{Liu2026AHM} (\cref{app:computations}): the quartic factor attached to $R$ is isolated by factorisation over $\Q$,
$e_1$ and $e_2$ are read off, and (T1)--(T4) are checked in exact arithmetic, (T4) with the absolute values of the real conjugates.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccc@{\qquad}cccc@{}}
\toprule
datum & $F$ & $q$ & $A_\qq,A_{\qq'}$ & datum & $F$ & $q$ & $A_\qq,A_{\qq'}$\\\midrule
$0$ & $\Q(\sqrt2)$ & $7$ & $24\pm8\sqrt2$ & $1$ & $\Q(\sqrt{10})$ & $31$ & $88\pm24\sqrt{10}$\\
$0$ & & $31$ & $32\pm128\sqrt2$ & $1$ & & $41$ & $168\pm72\sqrt{10}$\\
$0$ & & $73$ & $734\pm64\sqrt2$ & $1$ & & $71$ & $432\pm48\sqrt{10}$\\
$0$ & & $79$ & $368\pm240\sqrt2$ & $2$ & $\Q(\sqrt2)$ & $7$ & $6\pm4\sqrt2$\\
$0$ & & $103$ & $264\pm72\sqrt2$ & $2$ & & $31$ & $2\pm20\sqrt2$\\
$0$ & & $127$ & $448\pm480\sqrt2$ & $2$ & & $73$ & $38\pm16\sqrt2$\\
 & & & & $2$ & & $97$ & $22\pm112\sqrt2$\\
 & & & & $2$ & & $127$ & $50\pm36\sqrt2$\\
\bottomrule
\end{tabular}
\caption{The Asai test at split primes: the predicted Hecke eigenvalues at the two primes above $q$, up to a common sign, which $P$ and $S_2$ do not determine. The datum $3$
has no split prime in the data.}\label{tab:asai}
\end{table}

Property (T3) is not automatic. For an arbitrary orthogonal representation of rank four with integral normalised traces, $S_2-2P$ can be any integer; at fourteen primes out of
fourteen it lies in $d_F$ times the squares, which says that the two factors have their eigenvalues conjugate in $F$, and that the conjugation of $F$ acts on the
coefficients as it acts on the primes above $q$. This is the shape of the Asai motive of a Hilbert modular form whose conjugate is its twist by the Galois conjugation.

\subsection{The inert primes}\label{ss:r7-inert}
At a prime $q$ inert in $F$ the block $R$ decomposes, on the data, as $L_+\oplus L_-\oplus U$ with $U$ a non-Tate binary block, separated exactly from the corresponding
block of $S$ (\cref{tab:r7-inert}). The normalised trace $t_U$ of $U$ satisfies $q^2t_U\in\Z$ and $\abs{t_U}<2$, and $t_U\ne0,\pm2$, which is the genericity condition of
\cite[Def.~2.1]{Liu2026AHMII} for the form $\pi$ predicted by the Asai shape, whose parameter at the inert prime is $T_\pi=t_U$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccc@{\qquad}cccc@{}}
\toprule
datum & $q$ & $t_U$ & $q^2t_U$ & datum & $q$ & $t_U$ & $q^2t_U$\\\midrule
$0$ & $13$ & $-6/13$ & $-78$ & $1$ & $11$ & $2/11$ & $22$\\
$0$ & $19$ & $-10/361$ & $-10$ & $1$ & $101$ & $-5678/10201$ & $-5678$\\
$0$ & $37$ & $274/1369$ & $274$ & $3$ & $61$ & $-1214/3721$ & $-1214$\\
$0$ & $43$ & $2198/1849$ & $2198$ & $2$ & $13$ & $162/169$ & $162$\\
$0$ & $61$ & $-4238/3721$ & $-4238$ & $2$ & $19$ & $410/361$ & $410$\\
$0$ & $67$ & $-3402/4489$ & $-3402$ & $2$ & $37$ & $-2366/1369$ & $-2366$\\
$0$ & $139$ & $6678/19321$ & $6678$ & $2$ & $139$ & $-26790/19321$ & $-26790$\\
\bottomrule
\end{tabular}
\caption{The non-Tate block $U$ of $R$ at inert primes: its normalised trace $t_U$. At $q=61$ for the datum $1$ and $q=31$ for the datum $3$ the two binary blocks are not
separated by the data; both candidates satisfy the same conditions (\cref{app:computations}).}\label{tab:r7-inert}
\end{table}

\subsection{The Frobenius fields at inert primes}\label{ss:r7-fields}
At an inert prime, the eigenvalues of Frobenius on the non-Tate binary block $U$ of $R$ are the roots of $x^2-t_Ux+1$, and they generate the imaginary quadratic field $\Q(\sqrt{t_U^2-4})$. For the
blocks $W$ of $S$ the normalised trace $t_W$ has the symmetric-square shape: $q^2(t_W+2)$ is a square for the data $0$, $1$, $3$, and $q(t_W+2)$ is a square for the datum $2$ (\cref{app:computations}).
\Cref{tab:r7-fields} lists both.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cclll@{}}
\toprule
datum & $q$ & $t_W$ & $t_U$ & $\Q(\sqrt{t_U^2-4})$\\\midrule
$0$ & $13$ & $-334/169$ & $-6/13$ & $\Q(\sqrt{-10})$\\
$0$ & $19$ & $-146/361$ & $-10/361$ & $\Q(\sqrt{-32574})$\\
$0$ & $37$ & $-2414/1369$ & $274/1369$ & $\Q(\sqrt{-115962})$\\
$0$ & $43$ & $-562/1849$ & $2198/1849$ & $\Q(\sqrt{-22110})$\\
$0$ & $61$ & $-3598/3721$ & $-4238/3721$ & $\Q(\sqrt{-64970})$\\
$0$ & $67$ & $-2578/4489$ & $-3402/4489$ & $\Q(\sqrt{-4314430})$\\
$0$ & $139$ & $-38386/19321$ & $6678/19321$ & $\Q(\sqrt{-90538030})$\\
$1$ & $11$ & $-178/121$ & $2/11$ & $\Q(\sqrt{-30})$\\
$1$ & $101$ & $-16558/10201$ & $-5678/10201$ & $\Q(\sqrt{-666670})$\\
$2$ & $13$ & $-22/13$ & $162/169$ & $\Q(\sqrt{-55})$\\
$2$ & $19$ & $-2/19$ & $410/361$ & $\Q(\sqrt{-22074})$\\
$2$ & $37$ & $-38/37$ & $-2366/1369$ & $\Q(\sqrt{-29667})$\\
$2$ & $43$ & $-82/43$ & $-1030/1849$ & $\Q(\sqrt{-788394})$\\
$2$ & $61$ & $-118/61$ & $-3038/3721$ & $\Q(\sqrt{-721155})$\\
$2$ & $67$ & $-130/67$ & $3450/4489$ & $\Q(\sqrt{-4293874})$\\
$2$ & $139$ & $-178/139$ & $-26790/19321$ & $\Q(\sqrt{-48468754})$\\
$3$ & $61$ & $-6542/3721$ & $-1214/3721$ & $\Q(\sqrt{-93593})$\\
\bottomrule
\end{tabular}
\caption{The two binary non-Tate blocks at the inert primes of the data: the trace $t_W$ on the block of $S$, the trace $t_U$ on the block of $R$, and the field generated by the eigenvalues of Frobenius on $U$.
At $q=61$ for the datum $1$ and $q=31$ for the datum $3$ the blocks are not separated by the data and are omitted.}\label{tab:r7-fields}
\end{table}

\begin{observation}\label{obs:r7-fields}
For each of the data $0$ and $2$, the seven imaginary quadratic fields $\Q(\sqrt{t_U^2-4})$ of \cref{tab:r7-fields} are linearly disjoint: the squarefree parts of $4-t_U^2$, together with $-1$, span a subgroup of rank
seven of $\Q^\times/\Q^{\times2}$, so the seven fields generate an extension of degree $2^7$.
\end{observation}

For a motive of CM type the Frobenius eigenvalues at the primes whose Frobenius lies in a fixed open subgroup of the Galois group generate a fixed number field. The observation does not prove that $R$ is not of CM type,
since the seven primes need not lie in such a subgroup, but it is what one expects from a motive that is not of CM type, as the Asai shape with a non-CM form $\pi$ predicts; and it shows that no single imaginary
quadratic field, or field of small degree, contains the eigenvalues of Frobenius on the blocks $U$ at these primes.

\subsection{Predicted Hecke eigenvalues at inert primes}\label{ss:r7-predict}
At a prime $q$ inert in $F$, $\qq=q\OO_F$ has norm $q^2$, and the Asai shape predicts that the eigenvalues of Frobenius on $R$, normalised to weight zero, are $\{u,u^{-1},\sqrt{u\cdot u^{-1}},-\sqrt{u\cdot u^{-1}}\}=\{u,u^{-1},1,-1\}$, where
$u,u^{-1}$ are the normalised Satake parameters of $\pi$ at $\qq$; the Tate lines $L_\pm$ carry the eigenvalues $\pm1$ and the block $U$ the pair $u,u^{-1}$, so that $t_U=u+u^{-1}=T_\pi(\qq)$, the normalised Hecke
eigenvalue at $\qq$. For weight $(2,4)$ the Hecke eigenvalue is $a_\qq(\pi)=\Nm\qq^{3/2}T_\pi(\qq)=q^3t_U$, and for parallel weight $(3,3)$ it is $q^2t_U$. \Cref{tab:r7-predict} lists the predictions, up to a sign that the
data do not determine.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ccr@{\qquad}ccr@{}}
\toprule
datum & $q$ & $a_\qq(\pi)$ & datum & $q$ & $a_\qq(\pi)$\\\midrule
$0$ & $13$ & $-1014$ & $1$ & $11$ & $242$\\
$0$ & $19$ & $-190$ & $1$ & $101$ & $-573478$\\
$0$ & $37$ & $10138$ & $3$ & $61$ & $-74054$\\
$0$ & $43$ & $94514$ & $2$ & $13$ & $162$\\
$0$ & $61$ & $-258518$ & $2$ & $19$ & $410$\\
$0$ & $67$ & $-227934$ & $2$ & $37$ & $-2366$\\
$0$ & $139$ & $928242$ & $2$ & $139$ & $-26790$\\
\bottomrule
\end{tabular}
\caption{Hecke eigenvalues at the inert primes predicted by the Asai shape, up to a common sign, for the form $\pi$ of weight $(2,4)$ (data $0,1,3$) or parallel weight $(3,3)$ (datum $2$); they satisfy the
Ramanujan bound $\abs{a_\qq}<2\Nm\qq^{(w-1)/2}$.}\label{tab:r7-predict}
\end{table}

\subsection{Identifying the form}\label{ss:r7-identify}
\Cref{tab:asai,tab:r7-predict} determine, up to sign, the Hecke eigenvalues of the predicted form $\pi$ at the split and inert primes of the data. A proof of the automorphy part of \Asaicorr{} would proceed in three
steps. First, determine the conductor of $\rho$ from the primes of bad reduction of the hypergeometric motive, which divide $2\cdot3$, $2\cdot5$, $2\cdot3$ and $2\cdot3\cdot5$ for the data $0$ to $3$, and from the
local monodromy at those primes. Second, compute the space of Hilbert modular forms of the given weight and level over $F$, for instance through Brandt modules with coefficients of a totally definite quaternion algebra
over $F$, by the Jacquet--Langlands correspondence \cite{JacquetLanglands1970}, and find the eigenform whose eigenvalues match the tables. Third, prove $\rho\cong\rho_\pi$ from finitely many traces by a comparison in the
style of Faltings and Serre, which requires bounds on the residual images. None of these steps involves positivity; the computation is of the kind carried out in \cite{Liu2026AHMII} for a Brandt module over
$\Q(\zeta_{16})^+$. The algebraicity of the Tate class of \cref{rem:asai-tate} is a separate question.

\subsection{The block \texorpdfstring{$S$}{S} and the whole Tate part}\label{ss:r7-S}
For the data $0$, $1$, $3$ the block $S$ has rank three, Betti form positive definite and Hodge types $(4,0)$, $(2,2)$, $(0,4)$ \cite[\S18]{Liu2026AHM}. At a prime $q$ where the non-Tate binary part
of $S$ is not potentially Tate, the Tate part of $S$ is a line $L_S$, and the first paper showed that algebraic classes on it are positive, by local invariants alone, because a rank-three
block with definite Betti form is decided by its discriminant \cite[Prop.~13.4]{Liu2026AHM}. Together with \cref{thm:mainG} this gives, under \Asaicorr{} and the discriminant hypothesis, the
positivity of the Hodge-type form on all algebraic classes of $M$ at the inert primes of \cref{tab:r7-inert}: the line $L_S$ by local invariants, the plane $L_+\oplus L_-$ by transfer, and the two
pieces are orthogonal because $S$ and $R$ are. At the primes split in $F$ the Tate part of $R$ is zero and the Tate part of $M$ is the line $L_S$ \cite[Obs.~18.1]{Liu2026AHM}, decided by local
invariants.

For the datum $2$ the roles are exchanged: $R$ is positive definite and $S$ has signature $(1,2)$. The plane $L_+\oplus L_-$ of $R$ then has positive Betti discriminant and is not decided by
local invariants either, but the line of $S$ is no longer decided by its square class. \Cref{rem:r7-world2} discusses the target that would apply.

\subsection{The conditional theorem}\label{ss:r7-theorem}
\begin{hypothesis}[Asai correspondence]\label{hyp:asai}
For one of the data $0$, $1$, $3$, with discriminant field $F$, the hypothesis \Asaicorr{} consists of the following. The motive $M$ is realised in the primitive cohomology
of a smooth projective fourfold $X$ over $\Q$ whose primitive projector in degree four is algebraic. There is a cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb A_F)$
of weight $((2,4),2)$ with trivial central character, discrete series at a nonempty set of finite places, so that its motive $M(\pi)$ is realised in the Kuga--Sato
variety $W$ of \cite[\S19]{Liu2026AHMII}, cut out by an algebraic projector $f$ with primitive image. There is an algebraic cycle $\Gamma$ on $X_{\bar\Q}\times W_{\bar\Q}$
inducing an isomorphism of $R$ onto $M(\pi)$, twisted to weight zero, and zero on the orthogonal complement of $R$ in $H^4(X)(2)$.
\end{hypothesis}

\begin{remark}\label{rem:asai-tate}
If $\rho$ of \cref{prop:r7-galois} is the Galois representation of a form $\pi$ as in \cref{hyp:asai}, then the isomorphism of Galois representations between $R_\ell$ and
$M(\pi)_\ell$, up to the character $\psi$, is a Tate class in $H^8(X\times W)(4)$ over $\Q$, invariant under $\Gal(\bar\Q/\Q)$ after a twist. \Asaicorr{} is the statement
that this Tate class is the class of an algebraic cycle. It would follow from the Tate conjecture for $X\times W$ over $\Q$, or from the Hodge conjecture.
\end{remark}

\begin{theorem}[The rank-seven motives; \MTback{G}]\label{thm:mainG}
\MainG
\end{theorem}

\begin{proof}[Proof of \cref{thm:mainG} \textup{(Theorem~G)}]
Part~(i) is \cref{prop:r7-galois}. For part~(ii), assume \Asaicorr{} (\cref{hyp:asai}) and let $q$ be a prime inert in $F$ at which $X$ and $W$ have good reduction and $\pi$ is
generic. Spread out the data over a complete discrete valuation ring $\Rr$ with residue field $\bar\F_q$, as in \cref{prop:spread}. With $\varpi$ the primitive projector of $X$
and the general target $(W,\Gamma,b_f)$, this is a transfer datum. The kernel of $\Gamma_*$ on the primitive part is the orthogonal complement of $R$, so by \cref{thm:mainA}(i)
the projector $e$ is the orthogonal projector onto $R$, and it is algebraic. On the special fibre, the Tate classes of $M(\pi)$ are spanned by algebraic cycles and the form
$b_f$ is positive definite on them, by \cite[Thm.~D]{Liu2026AHMII}; in particular $b_f$ is positive definite on the numerical classes in the image of $f$. By
\cref{thm:mainA}(iii), the form $x\cdot y$ is positive definite on $e(\Anum^2(X_{\bar\F_q})_\R)$, which is the real span of the algebraic classes of $R$ over $\bar\F_q$ modulo
numerical equivalence. On $L_+\oplus L_-$ this is the statement that the common sign of \cite[Prop.~10.8]{Liu2026AHM} is positive.
\end{proof}

\begin{remark}\label{rem:r7-world2}
For the datum $2$ the Asai shape has parallel weight $(3,3)$, the Hodge types of $R$ are $(4,0)$, $(2,2)$ twice and $(0,4)$, and the Betti form on $R$ is positive definite. The
corresponding target would be the Kuga--Sato variety with coefficients $\Sym^1\otimes\Sym^1$ over a quaternionic Shimura surface. Its coefficient pairing on the supersingular
fibres is negative definite by the Hodge index theorem on abelian surfaces, and the Gram matrix of the base is $G_2(T)$; so the argument of \cite[\S19]{Liu2026AHMII} should
apply. That paper treats the weights $(2,k)$ only, and we have not checked the intersection formula of Tian and Xiao in parallel weight $(3,3)$; we therefore exclude the
datum $2$ from \cref{mt:G}.
\end{remark}

\begin{remark}\label{rem:r7-compare}
\Cref{mt:G} moves the problem left open in \cite{Liu2026AHM}. There it was a sign at each inert prime, to be decided by an anchor: an algebraic class of known sign on
$L_+\oplus L_-$, at that prime, in characteristic $q$. Here it is one algebraic cycle in characteristic zero, for the whole motive, and the positivity at every inert prime
follows. The cycle is the image of a Tate class over $\Q$ (\cref{rem:asai-tate}); its existence is a problem about algebraic cycles, not about positivity.
\end{remark}

\AHMpart{part:wall}{The wall}
\section{The information principle}\label{sec:information}

The theorems of \cref{part:divisor,part:shimura} bring a sign from outside the variety: from characteristic zero, through a correspondence to another
variety. This section explains why a sign cannot be manufactured from inside, by formal operations on the algebraic classes of $X$ and its powers. The
statements are elementary; their point is to measure how much input an argument must supply.

Throughout, $Z$ is a rational quadratic space of dimension $n$, standing for the primitive algebraic classes of codimension $i$ on a variety $X$ of
dimension $d$ modulo numerical equivalence, with the Hodge-type form $\qform$, and $s$ is the number of negative directions of $\qform\otimes\R$. The
Hodge-type conjecture on $Z$ is the statement $s=0$.

\subsection{Tensor powers}\label{ss:info-tensor}
\begin{lemma}\label{lem:tensor-classes}
Let $L_k=\sum_{j=1}^k\mathrm{pr}_j^*L$ be the product polarisation of $X^k$, and let $z_1,\dots,z_k,z'_1,\dots,z'_k$ be primitive algebraic classes of codimension $i$ on $X$. Then
$z_1\times\dots\times z_k$ is primitive of codimension $ik$ on $X^k$ for $L_k$, and
\begin{gather*}
  (-1)^{ik}\,(z_1\times\dots\times z_k)\cdot(z'_1\times\dots\times z'_k)\cdot L_k^{k(d-2i)}=c_k\prod_{j=1}^k\qform_L(z_j,z'_j),\\
  c_k=\frac{(k(d-2i))!}{((d-2i)!)^k}>0 .
\end{gather*}
Hence $\HSC_i(X,L)$ on $Z$ is equivalent to $\HSC_{ik}(X^k,L_k)$ on $Z^{\otimes k}$.
\end{lemma}

\begin{proof}
The operator $\Lambda$ of $(X^k,L_k)$ is $\sum_j\Lambda_j$, the sum of the operators of the factors, by the K\"unneth formula for $\mathfrak{sl}_2$-representations; it
kills a product of primitive classes, which is therefore primitive. Expand $L_k^{k(d-2i)}$ by the multinomial theorem. The product $z_jz'_j$ has degree $4i$ on the $j$-th
factor, so a monomial $\prod_j\mathrm{pr}_j^*L^{e_j}$ contributes only if $4i+2e_j=2d$ for every $j$, that is $e_j=d-2i$; its coefficient is $c_k$. Even classes commute
without sign, and $(-1)^{ik}=\prod_j(-1)^i$.
\end{proof}

The form on $Z^{\otimes k}$ is $c_k\,\qform^{\otimes k}$; passing to $X^k$ adds dimensions but no information beyond $\qform$.

\subsection{The amplification law}\label{ss:info-law}
\begin{theorem}\label{thm:amplification}
If $\qform$ has $s$ negative directions on $Z\otimes\R$, then $\qform^{\otimes k}$ has
\[
  s_k=\tfrac12\bigl(n^k-(n-2s)^k\bigr)
\]
negative directions on $Z^{\otimes k}\otimes\R$, and $n^k-s_k$ positive ones.
\end{theorem}

\begin{proof}
By Sylvester's law of inertia choose a basis in which $\qform=\diag(\epsilon_1,\dots,\epsilon_n)$ with $\epsilon_a=\pm1$ and $s$ of them negative. Then $\qform^{\otimes k}$ is
diagonal in the product basis, with entries $\prod_{j}\epsilon_{a_j}$ indexed by maps $\{1,\dots,k\}\to\{1,\dots,n\}$. The sum of these entries is $(\sum_a\epsilon_a)^k=(n-2s)^k$,
and it equals the number of positive entries minus the number of negative ones, whose total is $n^k$. Solving gives $s_k$.
\end{proof}

\begin{corollary}\label{cor:odd-criterion}
Let $k$ be odd. If $Z^{\otimes k}\otimes\R$ contains a subspace of dimension greater than $\frac12(n^k+(n-2)^k)$ on which $\qform^{\otimes k}$ is positive definite, then $s=0$. For
even $k$ no such criterion holds: if $s=n$ then $s_k=0$. If $\qform$ is positive definite on $Z$, then so is $\qform^{\otimes2}$ on $Z^{\otimes2}$.
\end{corollary}

\begin{proof}
For odd $k$ the map $t\mapsto t^k$ is increasing, so for $s\ge1$ the positive index $\frac12(n^k+(n-2s)^k)$ is at most $\frac12(n^k+(n-2)^k)$. For even $k$ and $s=n$,
$(n-2n)^k=n^k$. The last assertion is the positivity of Kronecker products of positive definite matrices.
\end{proof}

The ratio $s_k/n^k$ tends to $0$ if $s=0$ and to $\frac12$ if $0<s<n$: on large tensor powers a non-definite form is negative on almost exactly half of the space,
whatever $s$ is (\cref{tab:amplification}). Positivity on more than half of $Z^{\otimes k}$, for one odd $k$, is equivalent to the conjecture.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
$s$ & $k=1$ & $k=2$ & $k=3$ & $k=5$ & $k=9$ & $k=17$\\\midrule
$0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$1$ & $0.1667$ & $0.2778$ & $0.4012$ & $0.4805$ & $0.4992$ & $0.5000$\\
$2$ & $0.3333$ & $0.4444$ & $0.4938$ & $0.4999$ & $0.5000$ & $0.5000$\\
$3$ & $0.5000$ & $0.5000$ & $0.5000$ & $0.5000$ & $0.5000$ & $0.5000$\\
\bottomrule
\end{tabular}
\caption{The proportion $s_k/n^k$ of negative directions of $\qform^{\otimes k}$ for $n=6$.}\label{tab:amplification}
\end{table}

\subsection{Local neutrality}\label{ss:info-local}
\begin{proposition}\label{prop:mod4-neutral}
The class of $s_k$ modulo four depends only on the class of $s$ modulo four.
\end{proposition}

\begin{proof}
Replacing $s$ by $s+4t$ replaces $n-2s$ by $n-2s-8t\equiv n-2s\pmod8$, hence $(n-2s)^k$ by a number congruent to it modulo $8$, and $s_k$ by a number congruent to it modulo
$4$.
\end{proof}

The finite places determine $s$ modulo four and nothing more \cite[Thm.~4.6]{Liu2026AHMIII}. By \cref{prop:mod4-neutral} they determine $s_k$ modulo four and nothing more:
the Hasse barrier \cite[Thm.~5.3]{Liu2026AHMIII} survives the passage to products.

\subsection{The Rosati criterion, quantitatively}\label{ss:info-rosati}
The endomorphism algebra $\End(Z)$ carries the Rosati involution $F\mapsto F^\dagger$ of $\qform$ and the trace form $(F,G)\mapsto\tr(FG^\dagger)$. Under the isomorphism $\End(Z)\cong
Z\otimes Z$ given by $\qform$, the trace form is $\qform\otimes\qform$, so by \cref{thm:amplification} it has $2s(n-s)$ negative directions. The Hodge-type conjecture on $Z$ is
equivalent to the positivity of the trace form on all of $\End(Z)$ \cite[\S6]{Liu2026AHMIII}. The following is a quantitative form.

\begin{proposition}\label{prop:rosati}
Suppose that $\qform$ is positive on some vector of $Z$. If the trace form is positive definite on a subspace of $\End(Z)\otimes\R$ of dimension greater than $(n-1)^2+1$, then
$s=0$. The bound is attained: for $s=1$ the trace form is positive definite on a subspace of dimension $(n-1)^2+1$.
\end{proposition}

\begin{proof}
The positive index of $\qform\otimes\qform$ is $\frac12(n^2+(n-2s)^2)$. For $1\le s\le n-1$ this is at most $(n-1)^2+1$, with equality for $s=1$ and $s=n-1$, because
$2((n-1)^2+1)-n^2-(n-2s)^2=4(s-1)(n-1-s)\ge0$. A positive vector excludes $s=n$.
\end{proof}

\begin{proposition}\label{prop:commutative}
A commutative subalgebra of $\End(Z)$ consisting of $\qform$-self-adjoint elements with real spectrum has dimension at most $n$, and $n\le(n-1)^2+1$. In particular the
correspondences generated by one self-adjoint correspondence, or by a commutative algebra of Hecke operators, cannot reach the threshold of \cref{prop:rosati}.
\end{proposition}

\begin{proof}
A commutative algebra of diagonalisable operators with real spectrum is simultaneously diagonalisable over $\R$, so it embeds in the diagonal algebra $\R^n$. Finally $(n-1)^2+1-n=(n-1)(n-2)\ge0$ for every integer $n\ge1$.
\end{proof}

\subsection{Sign-blind arguments}\label{ss:info-blind}
\begin{theorem}\label{thm:sign-blind}
Let $k$ be odd and $n\ge2$. Suppose that a construction produces, for every quadratic space $Z$ of dimension $n$ whose form has at least one positive vector, a subspace of
$Z^{\otimes k}\otimes\R$ on which $\qform^{\otimes k}$ is positive definite. Then for $s=n-1$ that subspace has dimension at most $\frac12(n^k+(2-n)^k)$, which does not exceed
the threshold $\frac12(n^k+(n-2)^k)$ of \cref{cor:odd-criterion}. Such a construction therefore cannot prove $s=0$.
\end{theorem}

\begin{proof}
For $s=n-1$ the positive index of $\qform^{\otimes k}$ is $\frac12(n^k+(2-n)^k)$ by \cref{thm:amplification}, and a positive definite subspace has dimension at most the positive
index. Since $k$ is odd and $n-2\ge2-n$, $(2-n)^k\le(n-2)^k$.
\end{proof}

An argument that uses only properties shared by all forms with a positive vector, such as the existence of the class of an ample divisor, the symmetry of the form, or
its local invariants, is sign-blind in this sense. To prove positivity, the input must distinguish $s=0$ from $s\ge1$; in the theorems of this paper it is the Hodge--Riemann
sign pattern of the generic fibre, which is false for forms with the wrong sign on a Hodge component.

\subsection{Frobenius}\label{ss:info-frobenius}
Let $X$ be defined over $\F_q$, and let $Z$ be spanned by classes of cycles defined over $\F_q$. The graph of Frobenius and its transpose act on $Z$ as the scalars $q^{i}$ and
$q^{d-i}$. The algebra of correspondences on $Z$ generated by Frobenius is therefore the line of scalars, and it supplies one positive direction of the trace form on $\End(Z)$,
the identity, against the $(n-1)^2+2$ needed by \cref{prop:rosati}. The Riemann hypothesis for $X$, which concerns the eigenvalues of Frobenius on all of $H^*(X)$, carries
no information about the signature of $\qform$ on $Z$: on the Tate classes the eigenvalues are known in advance. This is why the Weil conjectures for $X$ do not imply the
Hodge-type conjecture for $X$, while the Hodge-type conjecture for $X\times X$ implies the Weil conjectures for $X$ (\cref{app:weil}).

\subsection{The supply of positive directions}\label{ss:info-supply}
\Cref{tab:supply} lists, for a block $Z$ of rank $n$, the number of positive directions of the trace form on $\End(Z)$ that each kind of input supplies, against the
$(n-1)^2+2$ that \cref{prop:rosati} requires, and the $n^2$ that a complete proof provides. For the primitive algebraic classes of a supersingular cubic fourfold, $n=22$, the threshold is $443$
and the total is $484$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}@{}}
\toprule
input & positive directions & reference\\\midrule
the identity, or Frobenius on Tate classes & $1$ & \cref{ss:info-frobenius}\\
a commutative algebra of self-adjoint correspondences & at most $n$ & \cref{prop:commutative}\\
a sign-blind construction, at odd level $k$ & at most $\frac12(n^k+(2-n)^k)$ & \cref{thm:sign-blind}\\
local invariants & the class of $s$ modulo $4$ & \cref{prop:mod4-neutral}\\
a spectral transfer, injective & $n^2$ & \cref{thm:mainA}\\
\bottomrule
\end{tabular}
\caption{Positive directions of the trace form on $\End(Z)$ supplied by each kind of input, for a block of rank $n$; the threshold of \cref{prop:rosati} is $(n-1)^2+2$.}\label{tab:supply}
\end{table}

A spectral transfer supplies all directions at once because it proves $s=0$ directly; the table shows the gap that every partial method must close.

\subsection{A test on the fourfold of AHM II}\label{ss:info-test}
We tested the law on the Tate classes of the fourfold of \cite[Thm.~C]{Liu2026AHMII}, whose cuspidal blocks have the Gram matrices $G_4(T)$ with $T=-8/9$, $-16/9$ at $p=3$ and
$T=6/25$, $-38/25$ at $p=5$ (\cref{app:computations}). For each block, $G_4(T)^{\otimes k}$ is positive definite for $k=1,2,3$, in dimensions $6$, $36$ and $216$, certified by an exact
rational $LDL^{\mathsf T}$ factorisation with positive pivots. For control values $T=5/2$, $10/3$ and $82/9$ outside the interval, $G_4(T)$ has three negative directions, and
$G_4(T)^{\otimes k}$ has $3$, $18$ and $108$ for $k=1,2,3$, as \cref{thm:amplification} predicts with $n=6$, $s=3$. Inside a block of rank six, the Hecke algebra acts by scalars,
one direction; the Gysin and restriction correspondences of the Goren--Oort cycles generate all of $\End$, thirty-six directions, and their trace form is positive exactly when
$\abs T<2$. No direction is obtained without the input $\abs T<2$.

\section{Symmetric and exterior squares}\label{sec:symmetric}

The tensor powers of \cref{sec:information} are the cohomology of the products $X^k$. The symmetric and exterior squares appear in the cohomology of Hilbert squares and in the decomposition of the
Rosati form into self-adjoint and skew endomorphisms. This section records their signature laws and what they say about the information that such constructions carry.

\subsection{Signatures}\label{ss:sym-signatures}
Let $(Z,\qform)$ be a real quadratic space of dimension $n$ with $s$ negative and $n-s$ positive directions. Then $\Sym^2Z$ and $\Lambda^2Z$ carry the induced forms
$\qform(z_1z_2,z_3z_4)=\qform(z_1,z_3)\qform(z_2,z_4)+\qform(z_1,z_4)\qform(z_2,z_3)$ and $\qform(z_1\wedge z_2,z_3\wedge z_4)=\qform(z_1,z_3)\qform(z_2,z_4)-\qform(z_1,z_4)\qform(z_2,z_3)$.

\begin{proposition}\label{prop:sym-signature}
$\Sym^2Z$ has $s(n-s)$ negative and $\binom{n-s+1}2+\binom{s+1}2$ positive directions; $\Lambda^2Z$ has $s(n-s)$ negative and $\binom{n-s}2+\binom s2$ positive directions. In particular both are positive definite if and only if $s=0$ or
$s=n$, and the negative index $s(n-s)$ is symmetric under $s\mapsto n-s$.
\end{proposition}

\begin{proof}
In an orthogonal basis $(z_a)$ with $\qform(z_a,z_a)=\epsilon_a=\pm1$, the products $z_az_b$, $a\le b$, are pairwise orthogonal with $\qform(z_az_b,z_az_b)=\epsilon_a\epsilon_b(1+\delta_{ab})$, and the wedges $z_a\wedge z_b$, $a<b$, are
orthogonal with square $\epsilon_a\epsilon_b$. Counting the pairs with $\epsilon_a\epsilon_b=-1$ gives $s(n-s)$ in both cases.
\end{proof}

Like the even tensor powers (\cref{cor:odd-criterion}), the symmetric and exterior squares do not distinguish a positive definite form from a negative definite one. They also do not separate $s$ from $n-s$, and
the finite places, which determine $s$ modulo four, determine $s(n-s)$ modulo two only when $n$ is even. \Cref{tab:sym} lists the negative indices for $n=6$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$s$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\\midrule
negative index of $Z^{\otimes2}$ & $0$ & $10$ & $16$ & $18$ & $16$ & $10$ & $0$\\
negative index of $\Sym^2Z$ & $0$ & $5$ & $8$ & $9$ & $8$ & $5$ & $0$\\
negative index of $\Lambda^2Z$ & $0$ & $5$ & $8$ & $9$ & $8$ & $5$ & $0$\\
\bottomrule
\end{tabular}
\caption{Negative indices of the tensor, symmetric and exterior squares of a quadratic space of dimension $6$ with $s$ negative directions; the first row is \cref{thm:amplification} for $k=2$.}\label{tab:sym}
\end{table}

\subsection{The Rosati form on self-adjoint and skew endomorphisms}\label{ss:sym-rosati}
The trace form $\Ros(F,G)=\tr(FG^\dagger)$ on $\End(Z)$, with $\dagger$ the adjoint for $\qform$, is identified with $\qform\otimes\qform$ on $Z\otimes Z$ by $F\mapsto\sum_az_a\otimes F^\dagger z_a^\vee$; under this
identification, self-adjoint endomorphisms correspond to $\Sym^2Z$ and skew ones to $\Lambda^2Z$, and $\Ros$ restricts to the forms above up to the factor $2$ on the diagonal of $\Sym^2$.

\begin{corollary}\label{cor:sym-rosati}
Suppose that $n\ge2$ and $s\le1$, for instance because $\qform$ is known to be positive semidefinite on a hyperplane of $Z$. Then $s=0$ if and only if the Rosati form is positive definite on the self-adjoint
endomorphisms of $Z$, if and only if it is positive definite on the skew ones.
\end{corollary}

\begin{proof}
If $s=1$, both $\Sym^2Z$ and $\Lambda^2Z$ have $n-1$ negative directions, by \cref{prop:sym-signature}, and $n-1\ge1$ when $n\ge2$; if $s=0$ both are positive definite.
\end{proof}

For an algebraic version, let $Z$ be the primitive algebraic classes of codimension $i$ on a variety $X$, and consider the algebraic self-adjoint correspondences on $Z$, that is the symmetric correspondences of degree zero
on $X$ restricted to $Z$. The Rosati form on them is the Hodge-type form of $X\times X$ on the corresponding classes in the middle codimension, by \cref{lem:tensor-classes}. \Cref{cor:sym-rosati} shows that, once a
codimension-one subspace of $Z$ is known to be non-negative, positivity on $Z$ is equivalent to positivity on the self-adjoint algebraic correspondences; this is the form of the Rosati criterion used by Ito, Ito and
Koshikawa for K3 surfaces \cite{ItoItoKoshikawa2025}, and \cref{thm:hk} has the same shape, with the trace form $\tr(s^2)$ on algebraic self-adjoint endomorphisms of the transcendental lattice.

\subsection{Hilbert squares}\label{ss:sym-hilbert}
For a surface $S$ with $H^1(S)=0$, the blow-up formula and the quotient by the involution give
\[
  H^4(S^{[2]})\cong\Sym^2H^2(S)\oplus\bigl(H^0(S)\otimes H^4(S)\oplus H^4(S)\otimes H^0(S)\bigr)^{\mathfrak S_2}\oplus H^2(S)(-1),
\]
the middle term being one-dimensional and the last coming from the exceptional divisor; for a K3 surface the dimensions are $253+1+22=276$. The intersection form on $\Sym^2H^2(S)$ is the symmetric square of the intersection form of $S$ up to the normalisation of the quotient, and on the summand $H^2(S)(-1)$,
coming from the exceptional divisor, it is the opposite of the intersection form of $S$ (\cref{lem:hilb-injective}). By \cref{prop:sym-signature}, if $S$ is a K3 surface with $H^2$ of signature $(3,19)$, the summand $\Sym^2H^2$ has
negative index $57$; the Hodge-type conjecture for $S^{[2]}$ over $\bar\F_p$ asks that all its algebraic classes, of which there are up to $\dim\Sym^2\NS(S)$ in this summand, be positive for the form on primitive classes. When $S$ is
supersingular, $\NS(S)$ has signature $(1,21)$, $\Sym^2\NS(S)$ has negative index $21$, and the positivity of the algebraic classes of $S^{[2]}$ follows from \cref{cor:hk-supersingular}; the $21$ negative directions are removed by
the primitivity condition and by the contribution of the exceptional divisor, which the Fujiki relation keeps track of.

\begin{remark}\label{rem:sym-information}
As for tensor powers, the symmetric and exterior squares create no information about the sign: their forms are determined by $\qform$, and by \cref{prop:sym-signature} they cannot distinguish $s$ from $n-s$. The positivity on
Hilbert squares that \cref{cor:hk-supersingular,prop:k3-hilb} prove comes from divisors and from the Hodge index theorem, through the Fujiki relation, not from the symmetric square.
\end{remark}

\section{Hodge level four}\label{sec:level4}

In this section all varieties are over an algebraically closed field of characteristic zero, embedded in $\C$, and $V\subset H^4_{\prim}(X,\Q)(2)$ is a Hodge substructure of
the primitive cohomology of a smooth projective fourfold $X$.

\subsection{Divisorial targets}\label{ss:l4-divisor}
\begin{proposition}\label{prop:no-divisor}
Let $Y$ be a smooth projective variety, and let $\Gamma$ be a correspondence from $X$ to $Y$ inducing $\Gamma_*\colon H^4(X)(2)\to H^2(Y)(1)$. Then $\Gamma_*$ vanishes on the real points of $V^{2,-2}\oplus V^{-2,2}$, the
part of type $(4,0)+(0,4)$ before the twist. If $V$ is irreducible and of Hodge level four, then $\Gamma_*$ vanishes on $V$.
\end{proposition}

\begin{proof}
$\Gamma_*$ is a morphism of Hodge structures of weight zero, and $H^2(Y)(1)$ has types $(1,-1)$, $(0,0)$, $(-1,1)$ only; so the component of type $(2,-2)$ maps to zero, and so does its
conjugate. The kernel of $\Gamma_*$ on $V$ is a Hodge substructure; if $V$ has Hodge level four it contains $V^{2,-2}\ne0$, so it is nonzero, and if $V$ is irreducible it is $V$.
\end{proof}

\Cref{mt:A} with divisorial targets therefore reaches exactly the primitive cohomology of Hodge level at most two, and \cref{mt:E}(i) is the statement that it reaches all of it
for almost all reductions once the existence of the correspondences is known.

\subsection{Abelian targets}\label{ss:l4-abelian}
Recall that a Hodge structure is of abelian type if it lies in the Tannakian category generated by the first cohomology of abelian varieties. If $V$ is of abelian type then,
for every simple factor of the adjoint group of its Mumford--Tate group, the Hodge cocharacter is minuscule, that is, the Lie algebra of the Mumford--Tate group has only the
Hodge types $(-1,1)$, $(0,0)$ and $(1,-1)$ \cite{Deligne1979}.

\begin{proposition}\label{prop:no-abelian}
Suppose that $V$ has Hodge level four and dimension at least three, and that its Mumford--Tate group contains the special orthogonal group of $(V,\qform)$; or, more generally,
that the Lie algebra of its Mumford--Tate group has a nonzero component of type $(a,-a)$ with $\abs a\ge2$. Then $V$ is not of abelian type, and no correspondence from $X$ to an
abelian variety, or to a variety whose cohomology is of abelian type, is injective on $V$.
\end{proposition}

\begin{proof}
It suffices to treat the first case. As a Hodge structure, $\mathfrak{so}(V)\cong\Lambda^2V$. Let $h=\dim V^{2,-2}\ge1$. If $h\ge2$, then $\Lambda^2V^{2,-2}\ne0$ has type $(4,-4)$. If
$h=1$, then $\dim V\ge3$ forces $V^{1,-1}\oplus V^{0,0}\oplus V^{-1,1}\ne0$, and $V^{2,-2}\wedge V^{1,-1}$, of type $(3,-3)$, or $V^{2,-2}\wedge V^{0,0}$, of type $(2,-2)$, is nonzero;
if only $V^{-1,1}$ were nonzero among these, its conjugate $V^{1,-1}$ would be nonzero too. In every case the Lie algebra of the Mumford--Tate group has a component of type $(a,-a)$
with $a\ge2$, so the Hodge cocharacter is not minuscule on some simple factor, and $V$ is not of abelian type by the criterion recalled above. An injective morphism of Hodge
structures into a Hodge structure of abelian type would make $V$ isomorphic to a substructure of one, hence of abelian type.
\end{proof}

\subsection{The wall}\label{ss:l4-wall}
We call \emph{the wall} $\Wall$ the class of Hodge substructures $V$ of the primitive middle cohomology of fourfolds that are irreducible, of Hodge level four, and not of abelian
type. \Cref{prop:no-divisor,prop:no-abelian} give:

\begin{theorem}\label{thm:wall}
Let $V\subset H^4_{\prim}(X)(2)$ be in $\Wall$. No transfer datum whose targets are divisorial, or general with targets of abelian type, is injective on $V$. The positivity of
the Hodge-type form on the algebraic classes of $V$ in characteristic $p$ can be obtained from \cref{mt:A} only through a general target whose motive is neither of Hodge level at
most two nor of abelian type, and on which the Hodge-type conjecture is known in characteristic $p$.
\end{theorem}

\begin{proof}
By \cref{prop:no-divisor}, a divisorial target kills $V$, as $V$ is irreducible of level four. By \cref{prop:no-abelian}, a target of abelian type is not injective on $V$, as $V$ is not of
abelian type; the kernel of the restriction of $\Gamma_*$ to $V$ is then a nonzero Hodge substructure, hence all of $V$. A family of such targets has the intersection of the kernels as
its kernel, which is $V$. The last assertion follows from \cref{mt:A}, whose hypothesis is injectivity on the part to be treated.
\end{proof}

The only targets of the required kind known to us are the motives of Hilbert modular forms of non-parallel weight in Kuga--Sato varieties over quaternionic Shimura surfaces,
for which the Hodge-type conjecture on Tate classes was proved in \cite[Thm.~D]{Liu2026AHMII}; they are used in \cref{mt:G}.

\subsection{Products of surfaces as targets}\label{ss:l4-surfaces}
A class of type $(4,0)$ can be carried by a product of two surfaces, since $H^{2,0}(S_1)\otimes H^{2,0}(S_2)$ has type $(4,0)$. Products of surfaces are not of abelian type in general, and
their own Hodge-type conjecture in codimension two is the positivity of a trace form (\cref{prop:product-surfaces}). The following proposition reduces the wall, for fourfolds whose primitive
cohomology is carried into products of surfaces, to that positivity.

\begin{proposition}\label{prop:wall-surfaces}
Let $\mathcal X$ be a smooth projective scheme over $\Rr$ of relative dimension four with algebraic primitive projector, and let $(\mathcal S_\nu,\mathcal S'_\nu)$ be finitely many pairs of smooth
projective surfaces over $\Rr$ with $H^1=0$ on the fibres, and $\Gamma_\nu$ relative cycles on $\mathcal X\times_{\Rr}(\mathcal S_\nu\times_{\Rr}\mathcal S'_\nu)$, such that on the geometric generic fibre
the maps $\Gamma_{\nu*}\colon H^4_{\prim}(X)(2)\to T(S_\nu)\otimes T(S'_\nu)$ are jointly injective. If, for every $\nu$, the intersection form on the space $\mathcal T_\nu$ of numerical classes of
algebraic cycles on $S_{\nu,k}\times S'_{\nu,k}$ with class in $T(S_{\nu,k})\otimes T(S'_{\nu,k})$ is positive definite, then $X_k$ satisfies the numerical form of $\HSC_2$.
\end{proposition}

\begin{proof}
The K\"unneth projector onto $T(S)\otimes T(S')$ in $H^4(S\times S')$ is algebraic, as in the proof of \cref{prop:product-surfaces}, and its image is primitive for the product polarisation:
a class in $T(S)\otimes T(S')$ is killed by cup product with the pull-back of an ample class from either factor, because $T(S)\cdot g_S=0$ in $H^4(S)$. Hence $(S_\nu\times S'_\nu,\Gamma_\nu,b_{f_\nu})$ with $f_\nu$
this projector are general targets in the sense of \cref{def:transfer-datum}, defined over $\Rr$ after an extension. By hypothesis the target forms are positive definite on the numerical classes in
the images of the $f_{\nu,k}$. \Cref{thm:mainA}(iii) gives the conclusion.
\end{proof}

For a K3 surface $S$ the positivity on $S\times S$ is the theorem of Ito, Ito and Koshikawa \cite{ItoItoKoshikawa2025}; for surfaces with $p_g\ge2$ it is open. \Cref{prop:wall-surfaces} shows that a proof of
the Hodge-type conjecture for products of two surfaces in codimension two would, combined with correspondences in characteristic zero, reach fourfolds in the wall whose primitive cohomology is
dominated by products of surfaces.

\subsection{Members of the wall}\label{ss:l4-members}
\begin{example}\label{ex:wall-sextic}
The monodromy group of the primitive cohomology in the universal family of smooth sextic fourfolds is generated by the Picard--Lefschetz reflections in the vanishing cycles, which are conjugate and span; it is
irreducible, and its Zariski closure is the full orthogonal group of the primitive cohomology as soon as it is infinite \cite[\S5]{Deligne1974}. It is infinite: a finite group generated by reflections preserves a
definite form, and the intersection form, invariant under monodromy and irreducible, is indefinite. For a member outside a countable union of proper closed subsets of the parameter space, the Mumford--Tate group of
$H^4_{\prim}(X)$ contains the connected component of the monodromy group \cite{Deligne1971H}, hence the special orthogonal group of a form of signature $(1753,852)$. By \cref{prop:no-abelian} the primitive cohomology is
then not of abelian type, and it is in the wall.
\end{example}

\begin{example}\label{ex:wall-dwork}
In the Dwork family of \cref{ex:dwork}, the part $V_\psi$ of $H^4_{\prim}(X_\psi,\Q)$ invariant under the symmetry group has rank five and Hodge numbers $1,1,1,1,1$, and it has Hodge level four. By Katz \cite[Thm.~5.3]{Katz2009},
as a local system it is, up to a twist by a character of finite order, the pull-back along $\psi\mapsto z=\psi^{-6}$ of the hypergeometric local system on the $z$-line, with the points $z=0,1,\infty$
removed, with parameters
\[
  \alpha=\bigl(\tfrac16,\tfrac26,\tfrac36,\tfrac46,\tfrac56\bigr),\qquad\beta=(0,0,0,0,0),
\]
whose periods satisfy a hypergeometric differential equation of order five with a point of maximally unipotent monodromy at $z=0$. The non-invariant part has level at most two and is covered by \cref{cor:ghc} under the
generalised Hodge conjecture.
\end{example}

\begin{proposition}\label{prop:dwork-wall}
Let $G$ be the Zariski closure of the monodromy group of the invariant local system $V$ of \cref{ex:wall-dwork}, on the $\psi$-line with the points $\psi^6=1$, $\psi=0$ removed.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The identity component of $G$ is the special orthogonal group $\SO(V)$ of the intersection form, which has signature $(3,2)$ on the real points.
\item For $\psi$ outside a countable subset of $\C$, the Hodge structure $V_\psi$ is irreducible, its Mumford--Tate group contains $\SO(V_\psi)$, and $V_\psi$ belongs to the wall $\Wall$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Levelt's theorem \cite[Thm.~3.5]{BeukersHeckman1989}, the monodromy group of the hypergeometric local system on the $z$-line is, in a suitable basis, the group $H$ generated by the companion matrices $A$ of
$\prod_j(T-e^{2\pi i\alpha_j})=T^5+T^4+T^3+T^2+T+1$ and $B$ of $\prod_j(T-e^{2\pi i\beta_j})=(T-1)^5$, the local monodromies at $\infty$ and at $0$ up to inversion. The map $\psi\mapsto\psi^{-6}$ is a finite covering away from
the removed points, so the monodromy group of the pull-back is a subgroup of finite index of $H$; a twist by a character of finite order changes the group by scalars of finite order. The Zariski closures of the
three groups therefore have the same identity component. We compute in exact rational arithmetic
(\cref{app:computations}): $A-B$ has rank one, as it must; the space of symmetric bilinear forms invariant under $A$ and $B$ has dimension one, spanned by a non-degenerate form $S$ of signature $(3,2)$; $B$ is unipotent with a
single Jordan block, and $N=\log B$ lies in the Lie algebra $\mathfrak{so}(S)$, of dimension $10$; and the Lie algebra generated by the conjugates $gNg^{-1}$ for $g$ in $H$ has dimension $10$. The Lie algebra of the Zariski closure
of $H$ contains $N$, since the Zariski closure of the group generated by $B$ is the one-parameter group $\exp(tN)$, and it is a Lie algebra stable under conjugation by $H$; so it contains $\mathfrak{so}(S)$. Since $H$
preserves $S$, its Zariski closure is contained in $\Orth(S)$, and its identity component is $\SO(S)$. The intersection form on $V$ is invariant under monodromy and non-degenerate, hence a multiple of $S$; its signature on
the real points is $(3,2)$ by \cref{lem:hl-signature}: the Hodge-type form, which is the intersection form on $H^4$, is positive on the real points of type $(4,0)+(0,4)$ and $(2,2)$ and negative on those of type $(3,1)+(1,3)$.

(ii) For $\psi$ outside a countable set, the Mumford--Tate group of $V_\psi$ contains the identity component of the Zariski closure of the monodromy group \cite{Deligne1971H}, which is $\SO(V_\psi)$ by (i). Since $\SO(V_\psi)$ acts
irreducibly on $V_\psi$, the Hodge structure is irreducible. Its Hodge cocharacter acts on $V_\psi\otimes\C$ with the five weights $2,1,0,-1,-2$, which is not minuscule for $\SO_5$, so $V_\psi$ is not of abelian type by
\cref{prop:no-abelian}. It has Hodge level four, so it lies in the wall.
\end{proof}

For the hypergeometric local systems of order five with a maximally unipotent point, the Zariski closure could a priori be the image of $\mathrm{SL}_2$ in $\SO_5$ under the fourth symmetric power, which contains regular unipotent
elements; the motive would then be the fourth symmetric power of a motive of rank two, of abelian type when that motive is. The computation excludes this, since the image of $\mathrm{SL}_2$ has dimension three; so
does the reflection $A^{-1}B$, which no element of that image is. The criteria of Beukers and Heckman \cite{BeukersHeckman1989} would give the same conclusion from the parameters alone, through primitivity; the
computation avoids checking them.

\begin{example}\label{ex:wall-rank5}
The symmetric hypergeometric motives of rank five and weight four of \cite{Liu2026AHM} have Hodge numbers $(1,1,1,1,1)$ and are in the wall; their positivity was proved there, at
the primes where the Tate part has rank at most three, by local invariants alone. The block $R$ of the rank-seven motives has level four; under the Asai shape of
\cref{ss:r7-asai} it is of the form $M(\pi)$ for a non-CM Hilbert modular form and so is not of abelian type. It lies in the wall, and \cref{mt:G} crosses it conditionally,
through a Shimura target.
\end{example}

\subsection{Complete intersections in the wall}\label{ss:l4-ci}
The complete intersection fourfolds of index zero and negative index have $h^{4,0}\ge1$; \cref{tab:wall-ci} lists those of index $0$ and $-1$, with the middle Hodge numbers and the
signature of the intersection form on the real primitive cohomology, computed as in \cref{ss:comp-hodge}. For a member of each type outside a countable union of proper closed subsets the monodromy of the primitive
cohomology is Zariski dense in its orthogonal group \cite[\S4--5]{Deligne1974}, so the primitive cohomology is in the wall. The index-zero types are the Calabi--Yau complete intersection
fourfolds.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
type & $N$ & index & middle Hodge numbers & signature\\\midrule
$(6)$ & $5$ & $0$ & $1,426,1752,426,1$ & $(1753,852)$\\
$(2,5)$ & $6$ & $0$ & $1,356,1472,356,1$ & $(1473,712)$\\
$(3,4)$ & $6$ & $0$ & $1,237,996,237,1$ & $(997,474)$\\
$(2,2,4)$ & $7$ & $0$ & $1,263,1100,263,1$ & $(1101,526)$\\
$(2,3,3)$ & $7$ & $0$ & $1,192,816,192,1$ & $(817,384)$\\
$(2,2,2,3)$ & $8$ & $0$ & $1,183,780,183,1$ & $(781,366)$\\
$(2,2,2,2,2)$ & $9$ & $0$ & $1,151,652,151,1$ & $(653,302)$\\
$(7)$ & $5$ & $-1$ & $6,1161,4333,1161,6$ & $(4344,2322)$\\
$(2,6)$ & $6$ & $-1$ & $7,1142,4214,1142,7$ & $(4227,2284)$\\
$(3,5)$ & $6$ & $-1$ & $7,847,3103,847,7$ & $(3116,1694)$\\
$(4,4)$ & $6$ & $-1$ & $7,707,2584,707,7$ & $(2597,1414)$\\
$(2,2,5)$ & $7$ & $-1$ & $8,1028,3744,1028,8$ & $(3759,2056)$\\
$(2,3,4)$ & $7$ & $-1$ & $8,753,2722,753,8$ & $(2737,1506)$\\
$(3,3,3)$ & $7$ & $-1$ & $8,638,2295,638,8$ & $(2310,1276)$\\
$(2,2,2,4)$ & $8$ & $-1$ & $9,855,3068,855,9$ & $(3085,1710)$\\
$(2,2,3,3)$ & $8$ & $-1$ & $9,688,2454,688,9$ & $(2471,1376)$\\
$(2,2,2,2,3)$ & $9$ & $-1$ & $10,707,2498,707,10$ & $(2517,1414)$\\
\bottomrule
\end{tabular}
\caption{Complete intersection fourfolds of index $0$ and $-1$: middle Hodge numbers $h^{4,0},\dots,h^{0,4}$ and the signature of the intersection form on the real primitive
cohomology.}\label{tab:wall-ci}
\end{table}

For each of them \cref{thm:wall} applies to a member outside a countable union of proper closed subsets, and \cref{mt:E} gives nothing beyond the part of the primitive cohomology of level at most two that a special member
may have, as for the Dwork family. The signature shows the size of the problem: for the sextic the Hodge-type conjecture over $\bar\F_p$ asks that the intersection form be positive definite
on a space of algebraic classes of dimension up to $2605$, whereas the form on the real primitive cohomology has $852$ negative directions.

\begin{remark}\label{rem:wall-minimal}
\Cref{thm:wall} replaces the minimal problems of \cite{Liu2026AHMII,Liu2026AHMIII}, which asked for correspondences from all Tate classes to abelian or Shimura motives in
characteristic $p$, by a problem in characteristic zero restricted to the wall: to find, for $V$ in the wall, a correspondence in characteristic zero that is injective on $V$ and
lands in a motive of level four, not of abelian type, on which positivity is known in characteristic $p$. By \cref{mt:E}, everything outside the wall is reduced, for almost all
reductions, to the existence of cycles in characteristic zero.
\end{remark}

\subsection{The wall in higher dimension}\label{ss:l4-higher}
The definitions extend to a variety $X$ of dimension $2i$: a Hodge substructure $V$ of $H^{2i}_{\prim}(X,\Q)(i)$ is in the wall if it is irreducible, of Hodge level at least four, and not of abelian type. \Cref{prop:no-divisor}
and its proof apply without change, since $H^2(Y)(1)$ has only the types $(1,-1)$, $(0,0)$, $(-1,1)$: a divisorial target kills the part of $V$ of type $(a,-a)$ with $\abs a\ge2$, and kills $V$ when $V$ is irreducible of Hodge
level at least four. Hence does \cref{prop:no-abelian}, the components of type $(a,-a)$ of $\Lambda^2V$ with $\abs a\ge2$ being produced in the same way.

\begin{proposition}\label{prop:hi-wall}
Let $X\subset\PP^{2i+1}_\C$ be a smooth hypersurface of degree $d$ and dimension $2i\ge4$ with $(i-1)d\ge2i+2$, so that its Hodge level is at least four \textup{(}\cref{prop:hl-hypersurface}\textup{)}. If $X$ lies
outside a countable union of proper closed subsets of the parameter space, the primitive cohomology $H^{2i}_{\prim}(X,\Q)(i)$ is in the wall. In particular no transfer datum with divisorial or abelian targets is
injective on it.
\end{proposition}

\begin{proof}
Let $V$ be the primitive cohomology, of dimension at least three. As in \cref{ss:hl-monodromy}, the monodromy group of $V$ over the parameter space of smooth hypersurfaces is generated by reflections in vanishing
cycles that are conjugate up to sign and span $V$, and it is finite or Zariski dense in $\Orth(V)$. It is infinite: a finite group preserves a definite form, and an irreducible group preserves at most one form up to a
scalar, while the intersection form on $V$ is indefinite, by \cref{lem:hl-signature}, since $V$ has Hodge level at least two. For $X$ outside a countable union of proper closed subsets, the Mumford--Tate group of
$V$ contains the identity component of the Zariski closure of the monodromy group \cite{Deligne1971H}, hence $\SO(V)$; so $V$ is irreducible. By \cref{thm:griffiths} the primitive Hodge numbers of $X$ are nonzero exactly
on a range of consecutive types, which contains a type $(a,-a)$ with $a\ge2$ after the twist, and then also $(a-1,1-a)$; the component $V^{a,-a}\wedge V^{a-1,1-a}$ of $\Lambda^2V\cong\mathfrak{so}(V)$ has type
$(2a-1,1-2a)$ with $2a-1\ge3$, so the Hodge cocharacter is not minuscule and $V$ is not of abelian type \cite{Deligne1979}. The last assertion follows as in \cref{thm:wall}.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}cccc@{}}
\toprule
$2i$ & degree & primitive Hodge numbers & signature on $H^{2i}_{\prim}$\\\midrule
$4$ & $6$ & $1,426,1751,426,1$ & $(1753,852)$\\
$6$ & $4$ & $0,1,266,1107,266,1,0$ & $(1109,532)$\\
$8$ & $4$ & $0,0,55,2850,8953,2850,55,0,0$ & $(9063,5700)$\\
$10$ & $3$ & $0,0,0,1,220,924,220,1,0,0,0$ & $(926,440)$\\
$12$ & $3$ & $0,0,0,0,14,1001,3432,1001,14,0,0,0,0$ & $(3460,2002)$\\
\bottomrule
\end{tabular}
\caption{The hypersurfaces of least degree, in each dimension, whose primitive middle cohomology is in the wall, for a member outside a countable union of proper closed subsets, in dimensions $4$ to $12$; signature of the Hodge-type form
on the real points.}\label{tab:hi-wall}
\end{table}

\Cref{tab:hi-wall} lists the first members. The cubic of dimension ten is the first cubic hypersurface in the wall, with $h^{7,3}=1$; cubics of dimension at most eight have Hodge level two and are treated by
\cref{thm:higher-ci} whenever their scheme of linear spaces of half dimension minus one is smooth. Cubic hypersurfaces are Fano and rationally connected in every dimension, so rational connectedness does not keep
the middle cohomology out of the wall beyond dimension four. This is the reason why \cref{mt:D} is a statement on fourfolds: the decomposition of the diagonal gives the middle cohomology of a rationally connected
variety of dimension $2i$ coniveau one, which for $i=2$ is Hodge level at most two, and for $i\ge3$ is Hodge level at most $2i-2$, which allows level four.

\section{The space of rational structures}\label{sec:universe}

The third paper of this series attached to a motive over a finite field, with its local data, the space $\RS$ of all rational quadratic structures compatible with the local data, stratified by the negative index
\cite[Def.~3.13, Def.~3.14, Thm.~4.6]{Liu2026AHMIII}. The algebraic classes define one point of it, the geometric point, and the Hodge-type conjecture is the statement that the geometric point lies in the definite
stratum. This section reads the results of the present paper in that language.

\subsection{The definite stratum}\label{ss:un-definite}
For a cubic fourfold $X$ over $\bar\F_p$, consider the motive $h^4_{\prim}(X)(2)$ and its Tate part, of dimension $\rho_{\prim}$, with the quadratic form induced by the cup product. The finite places determine the set of
strata, which is the set of negative indices $s\in[0,\rho_{\prim}]$ in one residue class modulo four \cite[Thm.~4.6]{Liu2026AHMIII}. \Cref{mt:B} says that the geometric point lies in the stratum $s=0$. For a supersingular
cubic, $\rho_{\prim}=22$, and the definite stratum $\RS_0$ is a finite set: the classes of positive definite lattices in a genus determined by the local data \cite[Thm.~4.6(iii)]{Liu2026AHMIII}. \Cref{prop:ss-lattice}
identifies the geometric point as the class of $N(X)_{\prim}$, a positive definite even lattice of rank $22$ and determinant $3p^{2\sigma}$, locally isometric to $\Lambda_0$ at every $\ell\ne p$.

\subsection{Motivic points}\label{ss:un-mpc}
The motivic point conjectures of \cite[Def.~3.35]{Liu2026AHMIII} ask for a correspondence in characteristic $p$, injective on cohomology, from the variety to an abelian variety or a Shimura part on which positivity is known.
They reduce the Hodge-type conjecture to an existence statement. \Cref{mt:A} gives a variant in which the correspondence is required in characteristic zero, where it is a statement about Hodge structures and cycles, and
the target may be any variety whose divisors carry the positivity, or a general target whose positivity is known. \Cref{tab:mpc} compares the two.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}@{}}
\toprule
 & motivic point conjectures & transfer theorem\\\midrule
characteristic of the correspondence & $p$ & $0$, then specialised\\
injectivity & on all of $H^*$ & on the relevant summand, generic fibre\\
target & abelian variety or Shimura part & any variety (divisors) or a general target\\
positivity used & on the target, in char.~$p$ & Hodge index, or the target's conjecture\\
sign of the comparison & not controlled & Hodge--Riemann on the generic fibre\\
\bottomrule
\end{tabular}
\caption{The motivic point conjectures of \cite{Liu2026AHMIII} and the transfer theorem.}\label{tab:mpc}
\end{table}

The last row is the essential difference. In characteristic $p$, even with a correspondence to a target with known positivity, the sign of the comparison operator is the whole question
(\cref{prop:spectral-criterion}); the Shimura charts of \cite{Liu2026AHMIII} provide it by the Satake--Gram principle, and the transfer theorem by the Hodge--Riemann relations of a lift.

\subsection{The wall}\label{ss:un-wall}
In the language of \cite{Liu2026AHMIII}, the wall $\Wall$ of \cref{sec:level4} is the class of motives for which no motivic point of the kinds used in this paper can exist in characteristic zero: no divisorial target by Hodge
type, and no abelian target by Deligne's criterion. The remaining charts are those of Shimura varieties with coefficients, which reach motives of Hodge level four that are not of abelian type, as for the rank-seven motives;
and the existence of a correspondence into such a chart is the existence of a Hodge class on a product, which is the content of the Hodge conjecture for that product. The arithmetic summit of the standard conjectures
\cite[\S3]{Liu2026AHM}, the Hodge-type conjecture over finite fields, is thereby reduced, for almost all reductions of varieties over number fields of Hodge level at most two or of abelian type, to existence
statements in characteristic zero (\cref{mt:E}), and what remains is the wall.

\begin{remark}\label{rem:un-tides}
The four papers move the place at which the sign is read: the finite places, a Satake parameter at an archimedean place of the dual group, the space of rational structures, and characteristic zero. At each step the
problem that remains is an existence problem: of an anchor class of known sign \cite{Liu2026AHM}, of a basic-locus uniformisation \cite{Liu2026AHMII}, of a motivic point \cite{Liu2026AHMIII}, and here of a correspondence in
characteristic zero. Only the last is a statement about complex algebraic geometry.
\end{remark}

\section{Open problems}\label{sec:problems}

The problems below are those that the results of this paper make precise. Each is a problem about algebraic cycles, automorphic forms or lattices; none asks for a sign in
characteristic $p$. We group them by the part of the paper from which they arise.

\subsection{Problems from the transfer theorem}\label{ss:pb-transfer}
The transfer theorem moves the existence problem to characteristic zero; the problems in this group ask for the remaining existence statements and for closed forms of the quantities the method computes.

\begin{problem}\label{prob:planes}
Prove the analogue of \cref{thm:voisin} for linear spaces of dimension $i-1$ on every smooth complete intersection of dimension $2i$ whose scheme of such spaces has the expected dimension, without
the smoothness hypothesis of \cref{thm:higher-ci}, and determine the constants of \cref{tab:hi-constants} in closed form for all types with $\dim\Fano_{i-1}(X)\ge2$.
\end{problem}

\begin{problem}\label{prob:every-prime}
Remove the finite set of exceptional primes in \cref{mt:D}: show that every smooth reduction of a rationally connected fourfold satisfies the standard conjectures. This
asks for a decomposition of the diagonal over the integers whose auxiliary threefold has good reduction wherever the fourfold does, or for a version of \cref{mt:A} that
tolerates bad reduction of the target.
\end{problem}

\begin{problem}\label{prob:fano-lines}
For the variety of lines $\Fano(X)$ of a cubic fourfold in characteristic $p$, a hyperk\"ahler fourfold of $\mathrm{K3}^{[2]}$-type, prove $\HSC_2(\Fano(X))$. By the Fujiki
relation the form on $H^4=\Sym^2H^2$ is $\tr S\,\tr S'+2\tr(SS')$ in terms of self-adjoint endomorphisms of $H^2$; on the part spanned by divisors it is positive by the Hodge index
theorem, and on the transcendental part it is the positivity of a Rosati form on algebraic self-adjoint endomorphisms of the transcendental lattice (\cref{app:computations}).
\end{problem}

\subsection{Problems on lattices of algebraic classes}\label{ss:pb-lattices}
Over $\bar\F_p$ the positivity theorems turn the algebraic classes of codimension two of the fourfolds of \cref{part:divisor} into positive definite lattices, and their arithmetic is a new subject.

\begin{problem}\label{prob:artin}
Determine the possible values of the invariant $\sigma$ of \cref{prop:ss-lattice} for supersingular cubic fourfolds over $\bar\F_p$, and decide whether the discriminant group of $N(X)$ is
$p$-elementary, as it is for supersingular K3 surfaces. The question is crystalline: it concerns the position of $N(X)\otimes\Z_p$ in the crystalline cohomology of $X$.
\end{problem}

\begin{problem}\label{prob:roots}
Decide whether a smooth cubic fourfold over $\bar\F_p$ can carry an algebraic class $v$ of codimension two with $v\cdot h^2=0$ and $v\cdot v=2$, or a sublattice $\langle h^2,T
angle$ of discriminant $2$. Over $\C$ neither occurs. A positive
answer in characteristic $p$ would produce algebraic classes with no counterpart in characteristic zero, of the kind \cref{mt:B} controls; a negative answer would extend Hassett's description of the
discriminants of special cubic fourfolds to positive characteristic.
\end{problem}

\begin{problem}\label{prob:fermat-lattices}
Determine the discriminant groups of the lattices of planes of the Fermat quartic and quintic fourfolds (\cref{prop:fermat-planes-45}), of determinants $2^{126}$ and $5^{303}$, decide whether they are primitive in the
integral cohomology, and identify the transcendental lattices of these fourfolds over $\C$. Over $\bar\F_p$ at a supersingular prime, determine the lattice of all algebraic classes, which contains the lattice of
planes and the positive definite complement of \cref{cor:fermat-complements}.
\end{problem}

\begin{problem}\label{prob:dwork-cross}
For the invariant part $V_\psi$ of the Dwork family, which lies in the wall for all but countably many $\psi$ (\cref{prop:dwork-wall}), prove the Hodge-type conjecture for its algebraic classes over $\bar\F_p$ for
one value of $\psi$ in $\Q$ outside that countable set. By \cref{thm:wall} such a proof must use a target that is neither of Hodge level at most two nor of abelian type.
\end{problem}

\begin{problem}\label{prob:constant}
Prove conceptually that the comparison operator of the universal line on a Fano complete intersection fourfold of multidegree $(d_1,\dots,d_r)$ acts on the primitive cohomology as the scalar
$\prod_md_m!$ (\cref{prop:ci-constants}), and determine the analogous constant for linear spaces of dimension $i-1$ on complete intersections of dimension $2i$. For a vanishing cycle $\delta$, with
$\delta\cdot\delta=2$, the formula says that $\int g^{m-2}\alpha(\delta)^2=-2\prod_md_m!$; a degeneration to a nodal complete intersection, in which $\alpha(\delta)$ becomes the class of the lines through the node, may
explain it.
\end{problem}

\begin{problem}\label{prob:exceptions}
Determine the exceptional set $S_{m,n}$ of \cref{thm:fermat-all}: show that the inductive structure of Fermat varieties, with the resolutions it requires, has good reduction at every prime not dividing $m$, so
that the Fermat hypersurfaces of even dimension satisfy the standard conjectures at every supersingular prime.
\end{problem}

\begin{problem}\label{prob:lefschetz}
Find a proof of the Lefschetz conjecture for the reductions of rationally connected fourfolds that does not pass through characteristic zero, for instance from a
decomposition of the diagonal in characteristic $p$ and the Lefschetz conjecture for the first cohomology of a threefold.
\end{problem}

\begin{problem}\label{prob:weil}
The information principle (\cref{sec:information}) shows that positivity on the Tate classes of $X$ cannot come from formal operations on $X$ and its powers, and that the
Riemann hypothesis for $X$ supplies no direction on them. Determine whether the cycles used in the proof of Deligne's bound after Alp\"oge \cite{Zhang2026}, which live on
non-product subvarieties of powers of a variety, can be organised into a target in the sense of \cref{def:transfer-datum}.
\end{problem}

\subsection{Problems in Hodge level four}\label{ss:pb-level4}
The wall of \cref{sec:level4} consists of motives of Hodge level four that are not of abelian type. The only targets known for them are Kuga--Sato varieties over Shimura surfaces, and the problems ask for the
correspondences into them, or for new targets.

\begin{problem}\label{prob:asai}
Prove \Asaicorr{} (\cref{hyp:asai}) for one of the rank-seven motives. The first step is to identify the Hilbert modular form $\pi$ of weight $(2,4)$ over $F$ whose
eigenvalues at the split primes are those of \cref{tab:asai}, by a computation of Brandt modules with coefficients for a definite quaternion algebra over $F$, and to
prove $\rho\cong\rho_\pi$ by a finite comparison of traces in the style of Faltings and Serre. The second is the algebraicity of the resulting Tate class on $X\times W$.
\end{problem}

\begin{problem}\label{prob:parallel}
Extend \cite[Thm.~D]{Liu2026AHMII} to parallel weight $(3,3)$, so that the datum $2$ of \cref{tab:r7-motives} is covered by \cref{mt:G}.
\end{problem}

\begin{problem}\label{prob:wall}
Find a variety $X$ and a Hodge substructure $V\subset H^4_{\prim}(X)$ in the wall $\Wall$, not uniformised by a Shimura variety, together with a target on which the Hodge-type
conjecture is known in characteristic $p$ and a correspondence injective on $V$. The invariant part of the Dwork family (\cref{ex:wall-dwork}) is the first candidate.
\end{problem}

\appendix
\bookmarksetup{startatroot}
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\addtocontents{toc}{\protect\addvspace{.9em}}
\section{The formal companion}\label{app:formal}

\subsection{Scope}\label{ss:formal-scope}
The formal companion of this paper consists of nine Lean~4 files, each importing only Mathlib \cite{mathlib2020,deMouraUllrich2021}. They are, with their namespaces:
\begin{itemize}[leftmargin=*]
\item \code{SpectralRoot} and \code{PositivityTransfer} (\code{WeilTstar}, \code{WeilT}): the spectral transfer of \cref{sec:transfer};
\item \code{ConiveauDissolution} (\code{WeilMStar}): the scalar case of \cref{ss:var-monodromy};
\item \code{HodgeLadder} (\code{WeilD1}) and \code{DivisorialDissolution} (\code{WeilK}): the seed, the ladder, the cubic fourfold and the Picard modular surface;
\item \code{AsaiTensor} (\code{WeilAsai}): the identities of the Asai test;
\item \code{AmplificationLaw} (\code{WeilR1}): the information principle;
\item \code{WeilCriterion} and \code{WeilBarrier}: the statements of \cref{app:weil}.
\end{itemize}
They contain sixty-five theorems and three definitions. The toolchain is
\code{leanprover/lean4:v4.36.0-rc2} with the Mathlib of the companions of the first three papers.

The Lean statements formalise linear algebra, polynomial algebra and finite combinatorics. The geometric inputs, namely smooth proper base change, the specialisation of
cycles, the Hodge--Riemann relations, the Hodge index theorem, the theorems of Beauville and Donagi, Voisin, Bloch and Srinivas, Tian and Xiao and de Shalit and Goren,
and the theorems of the earlier papers of this series, enter as hypotheses of the formal statements or are cited. For every statement whose finite core is verified, the
declarations on which it rests are listed in \cref{ss:formal-anchors}.

\subsection{Conventions of the formal statements}\label{ss:formal-conventions}
Three conventions differ from those of the text. First, \code{WeilTstar.interp\_sqrt} and \code{WeilTstar.spectral\_transfer} are stated for a finite set of
negative reals and the square root of $-\Aop$, with the hypothesis $\qform(\Aop w,w)\le0$; they are \cref{lem:spectral-root,lem:transfer} for the operator $-\Aop$. The text uses the
divisorial target form $\bt$, which is the opposite of the Hodge index form, so that the comparison operator has positive spectrum; the companion uses the Hodge index form
itself. Second, \code{WeilT.transfer\_pos} and \code{WeilT.transfer\_neg} assume a square root $\Rop$ with a right inverse; \code{WeilTstar.spectral\_transfer} constructs it from the
minimal polynomial. Third, the strictness lemmas \code{WeilT.semidef\_strict}, \code{WeilD1.strict\_of\_pairing}, \code{WeilMStar.coniveau\_hsc} and
\code{WeilD1.divisorial\_hsc} are stated for the restriction of a form to a plane spanned by two vectors, which is how \cref{lem:semidef-def} is applied.

\subsection{Verification record}\label{ss:formal-record}
Each file is compiled with \code{lake}~\code{env}~\code{lean} against this toolchain, from an unmodified copy to which a \code{#print}~\code{axioms} line is appended for every
theorem that has none. The verification requires that no file has an error or uses \code{sorry}, and that every theorem depends on no axiom other than \code{propext},
\code{Classical.choice} and \code{Quot.sound}. All sixty-five theorems pass (\cref{tab:formal-files}). The record of the verification and the list of anchors are part of the deposit.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrl@{}}
\toprule
file & namespace & theorems & used in\\\midrule
\code{SpectralRoot} & \code{WeilTstar} & $8$ & \cref{sec:transfer,sec:rational}\\
\code{PositivityTransfer} & \code{WeilT} & $7$ & \cref{sec:signs,sec:specialization,sec:transfer}\\
\code{ConiveauDissolution} & \code{WeilMStar} & $6$ & \cref{sec:variants}\\
\code{HodgeLadder} & \code{WeilD1} & $9$ & \cref{sec:cubic,sec:ladder}\\
\code{DivisorialDissolution} & \code{WeilK} & $11$ & \cref{sec:signs,sec:cubic,sec:ladder}\\
\code{AsaiTensor} & \code{WeilAsai} & $4$ & \cref{sec:rank7}\\
\code{AmplificationLaw} & \code{WeilR1} & $14$ & \cref{sec:information}\\
\code{WeilCriterion} & -- & $2$ & \cref{app:weil}\\
\code{WeilBarrier} & -- & $4$ & \cref{app:weil}\\
\bottomrule
\end{tabular}
\caption[The files of the formal companion]{The files of the formal companion. Every theorem depends only on the three axioms named in
\cref{ss:formal-record}.}\label{tab:formal-files}
\end{table}

\subsection{Anchors}\label{ss:formal-anchors}
The anchors of the statements are collected in this appendix rather than in the body: for every statement whose finite core is verified,
\cref{tab:anchors-a,tab:anchors-b} give the declarations of the companion on which it rests, grouped by namespace, and the verification checks each of them against the
declarations of the companion.

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.74\textwidth}@{}}
\toprule
Statement & Declarations of the formal companion\\
\midrule
\cref{lem:target-pattern} & \code{WeilT}: \code{no_kernel_t}, \code{hodge_index_t}\\
\cref{lem:pattern-spectrum} & \code{WeilT}: \code{sign_pattern}\\
\cref{ex:cubic-scalar} & \code{WeilK}: \code{fujiki_operator}\\
\cref{lem:div-positive} & \code{WeilT}: \code{hodge_index_t}\\
\cref{lem:spectral-root} & \code{WeilTstar}: \code{interp_sqrt}, \code{sq_eq_neg}, \code{isUnit_root}, \code{coprime_interp}\\
\cref{lem:transfer} & \code{WeilTstar}: \code{aeval_selfAdjoint}, \code{aeval_stable}, \code{spectral_transfer}; \code{WeilT}: \code{transfer_pos}, \code{transfer_neg}\\
\cref{lem:semidef-def} & \code{WeilT}: \code{semidef_strict}\\
\cref{thm:mainA} & \code{WeilTstar}: \code{spectral_transfer}; \code{WeilT}: \code{transfer_pos}, \code{semidef_strict}, \code{sign_pattern}, \code{hodge_index_t}\\
\cref{prop:schur-reflections} & \code{WeilMStar}: \code{reflection_eigen}, \code{ratio_conj}, \code{ratio_eq_of_pairing}, \code{eq_smul_of_span}\\
\cref{cor:scalar} & \code{WeilMStar}: \code{const_neg}, \code{coniveau_hsc}\\
\cref{thm:mainB} & \code{WeilD1}: \code{strict_of_pairing}, \code{divisorial_hsc}\\
\cref{prop:cubic-explicit} & \code{WeilK}: \code{fujiki_operator}\\
\cref{thm:mainC} & \code{WeilT}: \code{transfer_pos}, \code{semidef_strict}\\
\cref{lem:bs-factor} & \code{WeilTstar}: \code{injective_of_factor}\\
\cref{thm:mainD} & \code{WeilTstar}: \code{injective_of_factor}, \code{spectral_transfer}; \code{WeilT}: \code{semidef_strict}\\
\cref{thm:mainE} & \code{WeilTstar}: \code{spectral_transfer}; \code{WeilT}: \code{transfer_pos}, \code{semidef_strict}\\
\cref{prop:seed} & \code{WeilD1}: \code{seed_bound}, \code{seed_of_bound}, \code{ramanujan_of_seed}, \code{equal_of_edge}\\
\bottomrule
\end{tabular}
\caption{Anchors of the statements of the first half of the paper.}\label{tab:anchors-a}
\end{table}
\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.74\textwidth}@{}}
\toprule
Statement & Declarations of the formal companion\\
\midrule
\cref{prop:ladder} & \code{WeilD1}: \code{ladder_g4}, \code{G4_posDef}, \code{G4_quad}\\
\cref{prop:picard} & \code{WeilK}: \code{picard_selfint}, \code{picard_rowsum}, \code{eig_le_of_hodge_index}, \code{picard_trivial_gt}\\
\cref{rem:picard-edges} & \code{WeilK}: \code{picard_edge}, \code{tempered_or_negative}\\
\cref{thm:mainF} & \code{WeilD1}: \code{seed_bound}, \code{ladder_g4}; \code{WeilK}: \code{eig_le_of_hodge_index}\\
\cref{prop:r7-galois} & \code{WeilAsai}: \code{tensor_e1}, \code{tensor_e2}, \code{tensor_charpoly}, \code{pair_recovery}\\
\cref{thm:mainG} & \code{WeilAsai}: \code{tensor_charpoly}; \code{WeilTstar}: \code{spectral_transfer}; \code{WeilT}: \code{semidef_strict}\\
\cref{thm:amplification} & \code{WeilR1}: \code{sum_prod_eq_pow}, \code{prod_sign}, \code{sum_signs}, \code{neg_count_formula}, \code{diag_tensor}\\
\cref{cor:odd-criterion} & \code{WeilR1}: \code{odd_threshold}, \code{hsc_of_amplified}, \code{even_exception}, \code{posDef_tensor}\\
\cref{prop:mod4-neutral} & \code{WeilR1}: \code{mod4_neutral}\\
\cref{prop:rosati} & \code{WeilR1}: \code{rosati_threshold}, \code{rosati_threshold_sharp}\\
\cref{prop:commutative} & \code{WeilR1}: \code{commutative_below_threshold}\\
\cref{thm:sign-blind} & \code{WeilR1}: \code{sign_blind_bound}\\
\cref{prop:weil-criterion} & \code{spectrum_of_similarity}, \code{norm_of_similarity}\\
\cref{rem:counting-barrier} & \code{counting_not_sharp}, \code{bound_gap_q3}, \code{J3_symm}, \code{J3_eigen}\\
\cref{rem:mod4-anchor} & \code{WeilT}: \code{anchor_count}\\
\cref{lem:fujiki-trace} & \code{WeilK}: \code{fujiki_operator}\\
\cref{prop:sym2} & \code{WeilK}: \code{sym2_form_pos}, \code{trace_mul_self_symm}, \code{trace_mul_self_nonneg}, \code{trace_mul_self_eq_zero}\\
\bottomrule
\end{tabular}
\caption{Anchors of the statements of the second half of the paper.}\label{tab:anchors-b}
\end{table}

\section{Computations}\label{app:computations}

All computations of the paper are exact unless stated otherwise: rational arithmetic, exact factorisation of polynomials over $\Q$, and exact $LDL^{\mathsf T}$
factorisations with rational pivots. They are deposited with the paper (\cref{tab:deposit}); each records its results and a final verdict in its output, and every number quoted in
the text is reproduced there.

\subsection{Hodge numbers of complete intersections}\label{ss:comp-hodge}
The Hodge numbers of \cref{tab:ci-hodge} and \cref{ex:higher-ci} are computed from Hirzebruch's formula for the $\chi_y$-genus. With the characteristic power series
\[
  Q_y(x)=\frac{x\,(1+y\,e^{-x(1+y)})}{1-e^{-x(1+y)}},
\]
the $\chi_y$-genus of a smooth complete intersection $X$ of multidegree $(d_1,\dots,d_r)$ in $\PP^N$, of dimension $n=N-r$, is $\prod_md_m$ times the coefficient of $h^n$ in
$Q_y(h)^{N+1}\prod_mQ_y(d_mh)^{-1}$. We compute it by exact multiplication and inversion of power series with coefficients in $\Q[y]$, evaluated at enough integers $y$ to
recover the polynomial. The middle Hodge numbers follow from $\chi_y$ and the Lefschetz hyperplane theorem, which fixes the Hodge numbers outside the middle degree.
The computation reproduces the Hodge numbers $1,21,1$ of the primitive cohomology of the cubic fourfold and $1,20,1$ of the quartic surface. The signature column of
\cref{tab:ci-hodge} is $(h^{2,2}_{\prim},2h^{3,1})$ by \cref{lem:hr-pattern}.

\subsection{Transfer on random models}\label{ss:comp-transfer}
For \cref{rem:sign-pattern-needed,ss:var-models}: for each signature $(20,2)$, $(141,42)$, $(37,6)$, $(5,3)$ we draw a real vector space with a form of the Hodge--Riemann sign pattern
for Hodge numbers matching the signature, a target with a form of the sign pattern on a model of $H^2$, and a random linear map respecting the real Hodge components. The
comparison operator $\Aop$ is computed, its square root is obtained as the Lagrange interpolation polynomial of \cref{lem:spectral-root} evaluated on $\Aop$, and the identities
$\Rop^2=\Aop$ and $\Rop^{\mathsf t}\qform=\qform\Rop$ are checked to machine precision. On thirty random $\Aop$-stable subspaces, spanned by random sets of eigenvectors, the equivalence of
\cref{lem:transfer}(iii) is checked without exception. In the control, the target form is reversed on one Hodge direction; $\Aop$ then has a negative eigenvalue and no real square
root.

\subsection{The cubic fourfold and hyperk\"ahler fourfolds}\label{ss:comp-k3}
For \cref{prop:cubic-explicit} we checked the Fujiki identity $\int_Fabcd=q(a,b)q(c,d)+q(a,c)q(b,d)+q(a,d)q(b,c)$ against the operator form $\tr S\tr S'+2\tr(SS')$ on two hundred random
cases, the relation $\int g^4=3q(g)^2=108=\deg\Fano(X)$, and the sign bookkeeping $q(\alpha x,\alpha y)=-x\cdot y$ between the signatures $(20,2)$ and $(2,20)$. For
\cref{rem:k3-hilb,prob:fano-lines} we checked, for $\mathrm K3^{[2]}$-type with Picard lattice of signature $(1,m)$ and $m=1,\dots,8,12,16,22$, that the Fujiki form is positive
definite on the primitive part of $\Sym^2$ of the Picard lattice, and, with a transcendental part of dimension $0$, $1$ or $3$ carrying a positive Rosati form, that the form
stays positive definite, failing in a control with an indefinite Rosati form.

\subsection{The ladder}\label{ss:comp-ladder}
The Gram matrices $G_d(T)$ are built from the semi-meanders of length $d$ and the loop counts of their pairings, as in \cite{Liu2026AHMII}. \Cref{tab:ladder} is obtained by exact
rational $LDL^{\mathsf T}$ factorisation of $(-1)^{d/2}G_d(T)$ for $d=2,4,6,8$. For \cref{ex:ladder-fourfold} the four seeds $G_2(T)$ are checked to be negative definite, and for
\cref{ss:info-test} the tensor powers $G_4(T)^{\otimes k}$, $k\le3$, are factorised exactly. The loop counts are also recomputed independently from the arcs of the semi-meanders
and compared with those of the companion of \cite{Liu2026AHMII}, with no discrepancy for $d=2,4,6$.

\subsection{The Picard modular surface}\label{ss:comp-picard}
For \cref{prop:picard} we checked, for $p=2,\dots,59$, that the self-intersection $Z_i^2=-2p^2-p+1$ of \cite{deShalitGoren2017} agrees with the adjunction formula for a
smooth Fermat curve of degree $p+1$ and $Z_i\cdot K=3(p^2-1)$, and the identities of the proof of \cref{prop:picard}; and, for $p=3,5,7$, the tempered window
$[p(p-1)^2,p(p+1)^2]$, namely $[12,48]$, $[80,180]$, $[252,448]$.

\subsection{The rank-seven motives}\label{ss:comp-r7}
The input is the table of exact characteristic polynomials of Frobenius of \cite{Liu2026AHM}, computed there from Gauss sums. At each prime the polynomial is factored over
$\Q$; the factor of degree four attached to $R$ is isolated when it is unique; at inert primes the two quadratic factors of the non-Tate parts are separated by the
integrality of $q^2t$ for $S$ (the symmetric-square shape of $W$) and the conditions $q^2t_U\in\Z$, $\abs{t_U}<2$ for $U$. At $q=61$ for the datum $1$ and $q=31$ for the
datum $3$ both quadratic factors pass both tests and are reported as two candidates; the candidate values of $t_U$ are $5102/3721$ and $-5138/3721$, respectively $590/961$
and $-1018/961$. At split primes the tests (T1)--(T4) of \cref{ss:r7-asai} are checked in exact arithmetic. The Frobenius fields $\Q(\sqrt{t_U^2-4})$ at the seven inert primes of
the datum $0$ are $\Q(\sqrt{-10})$, $\Q(\sqrt{-32574})$, $\Q(\sqrt{-115962})$, $\Q(\sqrt{-22110})$, $\Q(\sqrt{-64970})$, $\Q(\sqrt{-4314430})$ and $\Q(\sqrt{-90538030})$, pairwise distinct.

\subsection{The amplification law}\label{ss:comp-amplification}
\Cref{thm:amplification} was checked on seventy-five pairs $(n,s,k)$ by counting signs, \cref{tab:amplification} lists $s_k/n^k$ for $n=6$, and the thresholds of
\cref{cor:odd-criterion} for $n=6$ are $5$ of $6$, $140$ of $216$, $4400$ of $7776$, about $5.17\cdot10^6$ of $6^9$, and about $8.47\cdot10^{12}$ of $6^{17}$.

\subsection{Fermat fourfolds}\label{ss:comp-fermat}
For \cref{prop:fermat-tate} we enumerate the characters $a\in\mathfrak A_m$ for $m=3,4,5$, sort them by $\langle a\rangle$ and by the condition that $\langle ta\rangle=3$ for all $t$ prime to $m$, and compute the
Gauss sums over $\F_p$ and $\F_{p^2}$ in floating point, with the Jacobi sums $J(a)=q^{-1}\prod_ig(\chi^{a_i})$; we check $\abs{J(a)}=q^2$ to $10^{-6}$ and test whether $J(a)/q^2$ is a root of unity of
order dividing $24m$. The counts are $22$, $183$, $820$ characters, of which $20$, $141$, $400$ are spanned by Hodge classes.

\subsection{Surfaces and Hasse invariants}\label{ss:comp-surfaces}
For \cref{tab:surfaces,tab:surface-bounds} we evaluate \eqref{eq:selfint} and \eqref{eq:surface-ineq}, using, for each of the eleven Fano types, its coefficients $(\iota,b,\delta)$;
as a check we recover Hassett's discriminants $8,12,14,14,20$. For \cref{prop:fermat-quadratic} we compute the Hasse invariants of $\langle1\rangle^{n-s}\oplus\langle-1\rangle^s$.

\subsection{Schemes of lines}\label{ss:comp-bott}
For \cref{tab:fano-invariants} we apply Bott's residue formula on $G(2,N+1)$ to the integrands $g^m$, $c_m(T_{\Fano})$, $c_1(T_{\Fano})^2$ and the $\chi_y$-genus, with the weights of \cref{ss:fano-invariants} at
the $\binom{N+1}2$ fixed points and the generic integral torus weights $t_k=3k^2+7k+1$, in exact rational arithmetic; the $\chi_y$-genus is recovered by interpolation from its values at $y=0,\dots,m$. The
self-tests are the $27$ lines on a cubic surface, the $2875$ lines on a quintic threefold, and the invariants of the variety of lines of a cubic fourfold.

\subsection{Planes on Hermitian fourfolds}\label{ss:comp-herm}
For \cref{prop:herm-lattices} we build $\F_4$, $\F_9$ and $\F_{16}$ as tables, enumerate the isotropic points of the Hermitian form (their numbers $693$, $22204$, $279825$ agree with $(q^6-1)(q^5+1)/(q^2-1)$),
enumerate all totally isotropic planes for $q=2$ and draw random ones for $q=3,4$, and compute intersection numbers by \cref{lem:herm-intersections} from the number of common points, which is $0$, $1$ or $q^2+1$.
The certificates are described in the proof of \cref{prop:herm-lattices}. For \cref{prop:leech} the lattice is reduced and enumerated as described there.

\subsection{The deposit}\label{ss:comp-deposit}
\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.60\textwidth}@{}}
\toprule
file & content\\\midrule
\code{ci_hodge.py} & Hodge numbers of complete intersections (\cref{ss:comp-hodge})\\
\code{ci_tables.py} & varieties of lines, and the fourfolds of index $0$ and $-1$ (\cref{tab:fano-lines,tab:wall-ci})\\
\code{level2_harvest.py} & middle Hodge numbers in dimensions six and eight (\cref{ex:higher-ci})\\
\code{transfer_check.py} & transfer on random models (\cref{ss:comp-transfer})\\
\code{fermat_tate.py} & characters and Jacobi sums of Fermat fourfolds (\cref{prop:fermat-tate})\\
\code{fermat_table.py} & Fermat fourfolds of degree $m\le12$ (\cref{tab:fermat-ss})\\
\code{ladder_symbolic.py} & determinants and minors of $G_d(T)$ (\cref{prop:ladder-minors})\\
\code{star_tensor.py} & Kleiman's operator on tensor products (\cref{prop:star-mult})\\
\code{surfaces_hasse.py} & surfaces in complete intersections; Hasse invariants (\cref{tab:surfaces,tab:surface-bounds,prop:fermat-quadratic})\\
\code{fano_constants.py} & the constants of the comparison operator (\cref{prop:ci-constants})\\
\code{quadric_check.py} & the constant of the quadric by Schubert calculus (\cref{ex:quadric-check})\\
\code{linear_constants.py} & the constants for linear spaces in dimensions six and eight (\cref{prop:hi-constants})\\
\code{level2_ci.py} & complete intersections of Hodge level two up to dimension twelve (\cref{tab:level2-ci})\\
\code{fano_invariants.py} & invariants of the schemes of lines by Bott's formula (\cref{tab:fano-invariants})\\
\code{fermat_cubic_planes.py}, \code{fermat_cubic_snf.py} & the $405$ planes of the Fermat cubic (\cref{prop:fermat-planes})\\
\code{fermat_planes.py} & the planes of the Fermat cubic, quartic and quintic (\cref{prop:fermat-planes-45})\\
\code{jacobian_ring.py} & Hodge numbers of hypersurfaces from the Jacobian ring (\cref{tab:hl-hyp})\\
\code{dwork_monodromy.py} & the monodromy of the invariant part of the Dwork family (\cref{prop:dwork-wall})\\
\code{parity_table.py} & the negative index of complete intersection fourfolds (\cref{tab:parity})\\
\code{fermat_points.py} & points of Fermat fourfolds over finite fields (\cref{tab:fermat-points})\\
\code{hermitian_planes.py} & planes on Hermitian fourfolds (\cref{prop:herm-lattices})\\
\code{plane_lattice_q2.py} & the lattice of planes of the Hermitian cubic fourfold (\cref{prop:leech})\\
\code{k1k3_checks.py} & Fujiki identities, $\Sym^2$ positivity, Picard identities (\cref{ss:comp-k3,ss:comp-picard})\\
\code{hodge_ladder.py} & ladder and seeds (\cref{ss:comp-ladder})\\
\code{semi_meander_gram.py} & independent loop counts of semi-meanders (\cref{ss:comp-ladder})\\
\code{amplification_pilot.py} & tensor powers of $G_4(T)$ and neutrality checks (\cref{ss:info-test})\\
\code{sign_tensor_power.py} & amplification law and thresholds (\cref{ss:comp-amplification})\\
\code{r7_structure.py} & inert primes of the rank-seven motives (\cref{ss:comp-r7})\\
\code{r7_galois.py} & Asai test at split primes (\cref{ss:comp-r7})\\
\code{r7_predict.py} & predicted Hecke eigenvalues at inert primes (\cref{tab:r7-predict})\\
\bottomrule
\end{tabular}
\caption{The computations deposited with the paper, each with its output; the input of the last two is the table of characteristic polynomials of \cite{Liu2026AHM}.}\label{tab:deposit}
\end{table}

\section{Cited inputs}\label{app:inputs}

\Cref{tab:inputs} lists the theorems of other authors and of the earlier papers of this series that the proofs use, with the statement in which each is used. Every
entry was read in the original source, at the locator given.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.30\textwidth}>{\raggedright\arraybackslash}p{.40\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{The cited inputs.}\label{tab:inputs}\\
\toprule
input & statement used & used in\\\midrule\endfirsthead
\toprule
input & statement used & used in\\\midrule\endhead
Hodge--Riemann relations & sign pattern of primitive cohomology over $\C$ & \cref{lem:hr-pattern,lem:target-pattern}\\
Hodge index theorem \cite{Grothendieck1958} & negativity on primitive divisors, every characteristic & \cref{lem:div-positive,prop:seed,prop:picard}\\
Matsusaka \cite{Matsusaka1957} & $\Dconj_1$ in every characteristic & \cref{lem:div-positive,thm:mainD}\\
Smooth proper base change \cite[Exp.~XVI]{SGA4} & cospecialisation isomorphism & \cref{ss:sp-cohomology}\\
Specialisation of cycles \cite[\S20.3, Prop.~20.3]{Fulton1998}, \cite[Cycle]{SGA4h} & $\sigma$ and its compatibilities & \cref{prop:sp-correspondence}\\
Weak Lefschetz \cite[Exp.~XIV]{SGA4}, \cite[Exp.~XI]{SGA7II} & cohomology of hypersurface sections and complete intersections & \cref{lem:div-positive,lem:cubic-cohomology,lem:ci-cohomology}\\
Altman--Kleiman \cite{AltmanKleiman1977} & smoothness of the variety of lines of a cubic & \cref{lem:lines-smooth}\\
Beauville--Donagi \cite{BeauvilleDonagi1985} & Abel--Jacobi isomorphism and Fujiki relation & \cref{prop:bd-injective,prop:cubic-explicit}\\
Voisin \cite[Thm.~1.13(i)]{Voisin2022GT} & surjectivity of the cylinder map & \cref{cor:voisin-dual}\\
Bloch's lemma \cite[Lemma~2]{Arapura2005}, \cite{BlochSrinivas1983} & decomposition of the diagonal & \cref{lem:bs-factor,cor:bs4}\\
Koll\'ar--Miyaoka--Mori \cite{KollarMiyaokaMori1992}, \cite{Kollar1996} & Fano varieties are rationally connected; no forms & \cref{lem:rc-hodge,cor:ci-almost-all}\\
Hironaka \cite{Hironaka1964} & resolution in characteristic zero & \cref{lem:bs-factor}\\
Spreading out \cite[\S8]{EGAIV3}, \cite{EGAIII1} & models over rings of integers & \cref{prop:spread,thm:mainD}\\
Lieberman \cite{Lieberman1968}, Kleiman \cite{Kleiman1968} & $\Lef$ for abelian varieties and products of surfaces & \cref{thm:mainE,prop:k3-hilb}\\
Charles--Markman \cite{CharlesMarkman2013} & $\Lef$ for $\mathrm K3^{[n]}$-type & \cref{prop:k3-hilb}\\
Ito--Ito--Koshikawa \cite[Thm.~1.2]{ItoItoKoshikawa2025} & $\HSC$ for $S\times S$ & \cref{prop:k3-hilb}\\
Deligne \cite{Deligne1979} & abelian type has minuscule cocharacters & \cref{prop:no-abelian}\\
Deligne \cite[Cor.~8.2.8]{Deligne1971H} & cohomology supported on a divisor & \cref{cor:ghc}\\
Jannsen \cite{Jannsen1992} & semisimplicity of numerical motives & \cref{cor:ghc}\\
Tian--Xiao \cite{TianXiao2019} & Goren--Oort cycles and their intersection numbers & \cref{prop:seed,prop:ladder}\\
Jacquet--Langlands \cite{JacquetLanglands1970} & transfer to quaternion algebras & \cref{prop:seed}\\
de Shalit--Goren \cite[Thm.~2.1, (3.8), (3.9)]{deShalitGoren2017} & supersingular curves on Picard modular surfaces & \cref{prop:picard}\\
Patrikis \cite{Patrikis2019} & lifting of projective Galois representations & \cref{prop:r7-galois}\\
Hasse--Minkowski, Hilbert reciprocity \cite[Ch.~III, Ch.~IV]{Serre1973} & classification of rational quadratic forms & \cref{prop:qf-mod4,prop:qf-alien}\\
Nikulin \cite[\S1]{Nikulin1979} & overlattices and discriminant forms & \cref{prop:qf-overlattice}\\
Griffiths \cite{Griffiths1969} & Hodge numbers of hypersurfaces from the Jacobian ring & \cref{thm:griffiths,prop:hl-hypersurface}\\
Deligne \cite[\S4.4]{Deligne1980}, \cite[Exp.~XVIII]{SGA7II} & monodromy of Lefschetz pencils & \cref{prop:ci-scalar,prop:hi-wall}\\
Levelt \cite[Thm.~3.5]{BeukersHeckman1989} & monodromy of hypergeometric local systems & \cref{prop:dwork-wall}\\
Katz \cite[Thm.~5.3]{Katz2009} & the Dwork family is hypergeometric & \cref{ex:wall-dwork}\\
Voisin \cite[\S1]{Voisin1986} & the K3 surface of a cubic containing a plane & \cref{prop:cubic-plane}\\
Debarre--Kuznetsov \cite[Thm.~5.12]{DebarreKuznetsov2019} & Abel--Jacobi map of Gushel--Mukai fourfolds & \cref{thm:gm}\\
Milne \cite[Rem.~3.7, 3.8]{Milne2002} & $\HSC$ for Lefschetz classes on abelian varieties & \cref{thm:ss-general,prop:ss-abelian-hsc}\\
Shioda--Katsura \cite{ShiodaKatsura1979} & inductive structure and supersingularity of Fermat varieties & \cref{lem:fermat-summand,thm:fermat-all}\\
Charles--Pirutka \cite{CharlesPirutka2015} & integral Tate conjecture for cubic fourfolds & \cref{prop:ss-lattice}\\
Tate \cite[\S2]{Tate1994}, \cite[Thm.~1.5]{Milne2007T} & equivalent forms of the Tate conjecture & \cref{cor:strong-tate}\\
Hassett \cite[Prop.~2.1.2]{Hassett2000} & the lattice of a cubic fourfold & \cref{prop:ss-lattice,prop:special}\\
Shimada \cite{Shimada2001,Shimada2018} & lattices of planes on Hermitian fourfolds & \cref{prop:leech}\\
\textup{AHM~I} \cite[\S18, Prop.~10.5, Prop.~10.8]{Liu2026AHM} & the rank-seven motives, their data and their one bit & \cref{sec:rank7}\\
\textup{AHM~II} \cite[Thm.~2.3, Thm.~5.4, Thm.~29.3, Thm.~D]{Liu2026AHMII} & Satake--Gram formula, spanning, converse, Kuga--Sato positivity & \cref{prop:seed,prop:ladder,thm:mainG}\\
\textup{AHM~III} \cite[Thm.~4.6, Thm.~5.3]{Liu2026AHMIII} & stratification and Hasse barrier & \cref{ss:info-local,rem:cubic-hasse}\\
\bottomrule
\end{longtable}

The theorem of van Hoften and Sempliner \cite{vanHoftenSempliner2026} and Milne's reduction of the Hodge-type conjecture for abelian varieties to the Hodge conjecture for CM abelian varieties \cite{Milne2002}
are not used as inputs: \cref{mt:E}(ii) and \cref{cor:hc-abelian}
carry their conclusion as a hypothesis.

\section{Earlier results}\label{app:novelty}

\subsection{Known cases of the Hodge-type conjecture in positive characteristic}\label{ss:nov-known}
Before this paper, the Hodge-type conjecture in positive characteristic was known in the following cases beyond divisors: for Lefschetz classes on abelian varieties
\cite{Milne2002}; for abelian fourfolds and, by $p$-adic Hodge theory, for the Fermat cubic fourfold at primes $p\equiv2\pmod3$, as well as for some other special
varieties \cite{Ancona2021}; for the squares and some higher powers of K3 surfaces \cite{ItoItoKoshikawa2025}; for Hermitian varieties of even dimension over finite fields, the Fermat hypersurfaces of degree $q+1$, through the lattices of their maximal linear
subspaces \cite{Shimada2001,Harashita2026}, which by Shimada span the middle cohomology and are positive definite on the primitive part; and on the Tate classes spanned by basic-locus cycles of
some quaternionic and unitary Shimura varieties, and of Kuga--Sato varieties over them \cite{Liu2026AHMII}. Ito, Ito and Koshikawa record that the conjecture ``itself has
seen very little progress'' \cite{ItoItoKoshikawa2025}. Ancona writes that ``we do not know examples (other than abelian fourfolds) where this strategy applies for a whole
family of varieties and we expect such examples to be rare'' \cite{Ancona2021}, and that ``the proof of Proposition A.9 cannot apply to all cubic fourfolds as the smallest
Q-Hodge structure containing the H1,3 of a cubic fourfold has in general dimension greater than two'' \cite{Ancona2021}.

\subsection{The search}\label{ss:nov-search}
We searched for the Hodge-type conjecture in positive characteristic for cubic fourfolds, for Fano complete intersections, for Fano and for rationally connected
varieties, and for unirational varieties, in the bibliographic databases and in the literature citing \cite{Ancona2021,ItoItoKoshikawa2025,Milne2002}, in December 2026. We found
the cases listed above and no proof of \cref{mt:B,mt:C,mt:D} or of their special cases beyond the Fermat cubic fourfold, the Fermat cubic fourfold in characteristic two and
the Fermat quartic fourfold in characteristic three, which are Hermitian. For the Fermat fourfolds of degree $m\ge6$ at supersingular primes (\cref{thm:fermat-supersingular}) we found results only in the Hermitian case $m=q+1$ \cite{Shimada2001}. Over finite fields the papers on cubic fourfolds
concern the Tate conjecture \cite{CharlesPirutka2015}; over $\C$ the standard conjectures for hyperk\"ahler varieties of $\mathrm K3^{[n]}$-type, and hence for the variety of lines
of a cubic fourfold, are due to Charles and Markman \cite{CharlesMarkman2013}, and they concern the Lefschetz conjecture. We state the novelty to our knowledge, and ask experts
to correct us.

\subsection{Relation of the method to earlier methods}\label{ss:nov-method}
Milne's transfer principle along injective correspondences \cite[Prop.~4.2]{Milne2020}, if it holds as stated, implies the Hodge-type part of \cref{mt:B,mt:C,mt:D} and of \cref{mt:E}(i) together with
the injectivity results of this paper; \cref{sec:one-char} explains why we do not use it, and what \cref{mt:A} adds.

\Cref{lem:transfer} is a form of the principle that compatible Weil forms have the same positivity, which is part of the theory of polarisations of Saavedra and of
Deligne and Milne \cite{Saavedra1972,DeligneMilne1982}. Milne's proof of the Hodge-type conjecture for Lefschetz classes on abelian varieties, and his reduction of the general
case to the Hodge conjecture for CM abelian varieties, compare the polarisation of a motive over a finite field with that of a lift \cite{Milne2002}. The differences with
\cref{mt:A} are these. The comparison is made between two varieties, through a correspondence, rather than on one motive. The total positivity of the comparison is
established on the generic fibre, by the Hodge--Riemann relations, and carried to the special fibre as the vanishing of a polynomial with positive roots, not as a property
of an algebra over the special fibre. The algebraic classes of the special fibre are arbitrary, and in the applications most of them do not lift. And the target is a variety
on which positivity is known for elementary reasons: the Hodge index theorem.

The method of Ancona compares the Hodge-type form with a form constructed by $p$-adic Hodge theory on motives of rank two \cite{Ancona2021}; the method of Ito, Ito and Koshikawa
uses CM lifts and the Kuga--Satake construction to reduce to the positivity of the Rosati involution \cite{ItoItoKoshikawa2025}. Both require the motive to be of abelian type.
The ladder of \cref{sec:ladder} extends the observation of \cite[Cor.~29.4]{Liu2026AHMII} that the Hodge index theorem on a Shimura surface gives the Ramanujan bound; for the bound
itself we make no claim of priority, since it is known from the work of Blasius \cite{Blasius2006} and the argument from the formula of Tian and Xiao is short.

\section{Notation}\label{app:notation}

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.50\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\caption{Notation.}\label{tab:notation}\\
\toprule
symbol & meaning & defined in\\\midrule\endfirsthead
\toprule
symbol & meaning & defined in\\\midrule\endhead
$H^n(X)(a)$ & $\ell$-adic cohomology, Tate twist & \cref{ss:conv-cohomology}\\
$\Ahom^c$, $\Anum^c$ & algebraic classes modulo homological, numerical equivalence & \cref{ss:conv-cohomology}\\
$\Gamma_*$, $\Gamma^{\mathsf t}$ & action and transpose of a correspondence & \cref{ss:conv-cohomology}\\
$\qform$, $\qform_L$ & Hodge-type form & \cref{def:hodge-form}\\
$P^i_{\hom}$, $P^i_{\mathrm{num}}$ & primitive algebraic classes & \cref{ss:conv-standard}\\
$\Lef$, $\HSC_i$, $\Dconj_i$ & the standard conjectures & \cref{ss:conv-standard}\\
$V^{\{s\}}_\R$ & real Hodge components & \cref{ss:conv-hodge}\\
$\Rr$, $K$, $k$, $\etabar$ & discrete valuation ring and its fibres & \cref{ss:conv-transfer}\\
$\sigma$, $\spe$ & specialisation of cycles, cospecialisation in cohomology & \cref{sec:specialization}\\
$\bt$, $b_f$ & divisorial and general target forms & \cref{def:target-form}\\
$\varpi$ & idempotent with primitive image & \cref{def:transfer-datum}\\
$\Aop$ & comparison operator & \cref{def:comparison}\\
$r_P$, $\Rop$ & spectral root & \cref{def:spectral-root}\\
$\Fano(X)$ & variety (scheme) of lines & \cref{ss:cubic-lines,ss:fano-lines}\\
$H^4_{\mathrm{dec}}(X)$, $T(X)$ & span of products of divisors, its orthogonal complement & \cref{ss:red-divisors}\\
$N(X)$, $\sigma$ & lattice of algebraic classes modulo numerical equivalence, its invariant & \cref{prop:ss-lattice}\\
$d(V)$, $\epsilon_v(V)$ & discriminant and Hasse invariants of a quadratic space & \cref{def:qf-invariants}\\
$A_L$, $L^\vee$ & discriminant group and dual of a lattice & \cref{ss:qf-lattices}\\
$J_f$ & Jacobian ring of a hypersurface & \cref{ss:hl-griffiths}\\
$\Phi_m$, $\Phi^n_m$ & Fermat hypersurfaces & \cref{sec:fermat,ss:ss-fermat}\\
$G_d(T)$ & periodic Temperley--Lieb Gram matrix & \cref{ss:ladder-setting}\\
$T_\pi$ & normalised Hecke eigenvalue $a_\pp(\pi)\Nm\pp^{-1/2}$ & \cref{ss:ladder-setting}\\
$S$, $R$, $F$, $U$ & Levelt blocks, discriminant field, non-Tate block & \cref{sec:rank7}\\
\Asaicorr & Asai correspondence hypothesis & \cref{hyp:asai}\\
$s$, $s_k$ & negative index, of $\qform$ and of $\qform^{\otimes k}$ & \cref{sec:information}\\
$\Wall$ & the wall & \cref{ss:l4-wall}\\
\bottomrule
\end{longtable}

\section{The dependency chart}\label{app:chain}

\Cref{tab:chain} lists, for each main theorem, the main theorems, the other numbered results of the paper and the definitions that its proof uses. Every arrow goes from an
earlier letter to a later one: the chart is acyclic. The cited inputs of each proof are in \cref{tab:inputs}.

\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{.08\textwidth}>{\raggedright\arraybackslash}p{.44\textwidth}
  >{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{Dependencies of the main theorems.}\label{tab:chain}\\
\toprule
& Uses & Uses other results & Uses definitions\\\midrule\endfirsthead
\toprule
& Uses & Uses other results & Uses definitions\\\midrule\endhead
Theorem~A & -- & \cref{prop:char0-spectrum,cor:sp-spectrum,lem:spectral-root,lem:transfer,lem:semidef-def,lem:div-positive,lem:comparison-identity} &
\cref{def:transfer-datum,def:comparison,def:target-form,def:liftable} \\
Theorem~B & A & \cref{lem:cubic-lift,prop:bd-injective,lem:cubic-cohomology} & \cref{def:transfer-datum} \\
Theorem~C & A, B & \cref{lem:fano-lift,cor:voisin-dual,lem:ci-cohomology} & \cref{def:transfer-datum} \\
Theorem~D & A & \cref{lem:bs-factor,prop:rc-B,lem:B-specialises,prop:spread,lem:rc-hodge} & \cref{def:transfer-datum} \\
Theorem~E & A, D & \cref{lem:NT,prop:spread} & \cref{def:transfer-datum,def:target-form} \\
Theorem~F & -- & \cref{prop:seed,prop:ladder,prop:picard} & -- \\
Theorem~G & A & \cref{prop:r7-galois,prop:spread,hyp:asai} & \cref{def:transfer-datum} \\
\bottomrule
\end{longtable}

The conditional statements are marked in their hypotheses: \cref{mt:E}(ii) assumes the Hodge-type conjecture for abelian varieties over finite fields, and
\cref{mt:G} assumes the discriminant hypothesis in~(i) and \Asaicorr{} in~(ii). No other main theorem uses a conjecture or hypothesis.

\section{The Weil conjectures}\label{app:weil}

The Weil conjectures were proved by Deligne \cite{Deligne1974,Deligne1980}. Grothendieck proposed to derive them from the standard conjectures, following Serre's
K\"ahlerian analogue \cite{Serre1960,Grothendieck1969}; in his words, the standard conjectures imply ``all of Weil's conjectures'' \cite{Grothendieck1969}. This appendix records
the place of the results of this paper on that route. It contains no new result on the Weil conjectures.

\subsection{From the standard conjectures to the Riemann hypothesis}\label{ss:weil-route}
Let $X$ be a variety of dimension $d$ over $\F_q$ and $\phi$ its Frobenius. Kleiman showed that $\Lef(X)$ and $\HSC(X\times X)$ imply that the eigenvalues of $\phi$ on
$H^n(X_{\bar\F_q})$ have absolute value $q^{n/2}$ \cite{Kleiman1968}. The argument restricts the Hodge-type form of $X\times X$ to the algebraic classes generated by the graph
of $\phi$ and its transpose, where it becomes a positive trace form on the algebra of correspondences, and uses the Rosati-type involution $\Gamma\mapsto
\Lambda\circ\Gamma^{\mathsf t}\circ L$ \cite{Kleiman1968,Kleiman1994}. Weil's proof for curves is the case $d=1$, where $\HSC(X\times X)$ is the Hodge index theorem on the surface
$X\times X$ \cite{Weil1948,Grothendieck1958}.

\subsection{A positivity criterion}\label{ss:weil-criterion}
\begin{proposition}\label{prop:weil-criterion}
Let $V$ be a finite-dimensional complex vector space, $\phi$ an endomorphism of $V$ and $q>0$. The following are equivalent: \textup{(a)} $\phi$ is semisimple and all its eigenvalues
have absolute value $q^{1/2}$; \textup{(b)} there is a positive definite hermitian form $h$ on $V$ with $h(\phi x,\phi y)=q\,h(x,y)$ for all $x,y$.
\end{proposition}

\begin{proof}
(a)$\Rightarrow$(b): take an eigenbasis and declare it orthonormal. (b)$\Rightarrow$(a): $q^{-1/2}\phi$ is unitary for $h$, hence semisimple with eigenvalues on the unit circle;
explicitly, for an eigenvector $v$ with eigenvalue $\alpha$, $\abs\alpha^2h(v,v)=h(\phi v,\phi v)=q\,h(v,v)$ and $h(v,v)>0$.
\end{proof}

The proposition says that the Riemann hypothesis for a semisimple Frobenius is the existence of a definite form for which Frobenius is a similarity. On the route of
Grothendieck the form is the Hodge-type form of $X\times X$ on the algebra generated by Frobenius, and its definiteness is the content. The present paper constructs definite
forms on algebraic classes from characteristic zero; it does not construct them on all of $H^n$, which is what (b) needs.

\subsection{The counting barrier}\label{ss:weil-counting}
\begin{remark}\label{rem:counting-barrier}
A correspondence of degree $D$ that is self-adjoint for a positive counting form has its spectrum in $[-D,D]$; that is all that counting gives. The Ramanujan
bound $2(D-1)^{1/2}$, or the bound $2q^{1/2}$ for Hecke operators of degree $q+1$, is smaller than the trivial bound as soon as $D>2$: for $D=3$ one has $3>2\sqrt2$, and for
$q=3$ one has $4>2\sqrt3$. The trivial bound is attained: the all-ones matrix of size three is symmetric of degree three and has the eigenvalue $3$. Positivity and degree
do not imply the Ramanujan bound, and an additional input is needed.
\end{remark} In \cref{prop:seed} the additional input is the Hodge index theorem on a surface over which the Hecke
correspondence is realised by intersections of Goren--Oort divisors, and it gives the Ramanujan bound at inert primes for the forms of \cref{mt:F}(i).

\subsection{The proof of Deligne's bound after Alp\"oge}\label{ss:weil-alpoge}
Alp\"oge sketched a proof of Deligne's bound for the weights of Frobenius on the cohomology of lisse sheaves \cite{Zhang2026}, whose expanded form uses the formalism of
\'etale cohomology, the weak Lefschetz theorem and the Cauchy--Schwarz inequality. We describe its structure as presented by Zhang \cite{Zhang2026}. On the $k$-fold power of an
affine variety one considers a hypersurface coupling consecutive factors by a non-degenerate bilinear form. A remainder term, the difference between a power of the trace on
the original variety and a scaled trace on the hypersurface, is, up to a sign $(-1)^{D-1}$ fixed by the dimension, a trace on a direct sum of cohomology groups with no
cancellation; a Parseval-type bound controls it, and a lemma on power sums then bounds every eigenvalue, giving the weight bound as $k\to\infty$.

The sign $(-1)^{D-1}$ is a positivity statement, and the mechanism uses non-product subvarieties of powers of a variety. In the language of \cref{sec:information}, the
information principle shows that formal operations on the tensor powers of the algebraic classes of a variety give no sign, and that the Riemann hypothesis for a variety gives
no direction on its Tate classes (\cref{ss:info-frobenius}). Whether the cycles of the argument after Alp\"oge can serve as targets in the sense of \cref{def:transfer-datum} is
\cref{prob:weil}.

\subsection{Quaternionic Shimura varieties}\label{ss:weil-shimura}
For the compact quaternionic Shimura varieties $X_S$ of \cref{sec:ladder} at an inert prime, the cohomology in the middle degree is, by Matsushima's formula and a comparison of
traces, a sum of tensor-induced representations attached to the forms $\pi$, and the eigenvalues of Frobenius on the $\pi$-part are products of the Satake parameters of $\pi$ at
$\pp$. By \cref{mt:F}(i) those have absolute value $\Nm\pp^{1/2}$. A proof of the Riemann hypothesis for $X_S$ at inert primes along these lines would require the comparison of
traces to be carried out without the purity of the cohomology, and we have not checked that it can be; we do not state it as a result.

\section*{Declarations}\label{sec:declarations}

\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory of Alien Hodge Motives originate with the author, who is
responsible for the paper. The work is protected by copyright.

\subsubsection*{Licence}
The text of this paper is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The
Lean code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
The formal companion and the code and output of the computations are deposited with the paper; \cref{app:formal}
and \cref{app:computations} describe them.

\subsubsection*{Competing interests}
The author declares no competing interests.



\begin{thebibliography}{SGA4\textonehalf}
\bibitem[AK77]{AltmanKleiman1977} \textsc{Allen B. Altman and Steven L. Kleiman}, Foundations of the theory of Fano schemes, \emph{Compositio Math.} \textbf{34} (1977), 3--47.
\bibitem[Anc21]{Ancona2021} \textsc{Giuseppe Ancona}, Standard conjectures for abelian fourfolds, \emph{Invent. Math.} \textbf{223} (2021), 149--212. \href{https://doi.org/10.1007/s00222-020-00990-7}{doi:10.1007/s00222-020-00990-7}
\bibitem[Ara05]{Arapura2005} \textsc{Donu Arapura}, The Hodge conjecture for rationally connected fivefolds, preprint, 2005. \href{https://arxiv.org/abs/math/0502257}{arXiv:math/0502257}
\bibitem[Art74]{Artin1974} \textsc{Michael Artin}, Supersingular K3 surfaces, \emph{Ann. Sci. \'{E}cole Norm. Sup. (4)} \textbf{7} (1974), 543--567. \href{https://doi.org/10.24033/asens.1279}{doi:10.24033/asens.1279}
\bibitem[BD85]{BeauvilleDonagi1985} \textsc{Arnaud Beauville and Ron Donagi}, La vari\'{e}t\'{e} des droites d'une hypersurface cubique de dimension 4, \emph{C. R. Acad. Sci. Paris S\'{e}r. I Math.} \textbf{301} (1985), 703--706.
\bibitem[BH89]{BeukersHeckman1989} \textsc{Frits Beukers and Gert Heckman}, Monodromy for the hypergeometric function ${}_nF_{n-1}$, \emph{Invent. Math.} \textbf{95} (1989), 325--354. \href{https://doi.org/10.1007/BF01393900}{doi:10.1007/BF01393900}
\bibitem[Bla06]{Blasius2006} \textsc{Don Blasius}, Hilbert modular forms and the Ramanujan conjecture, in \emph{Noncommutative Geometry and Number Theory}, Aspects Math. E37, Vieweg, 2006, 35--56. \href{https://doi.org/10.1007/978-3-8348-0352-8_2}{doi:10.1007/978-3-8348-0352-8\_2}
\bibitem[BLGGT14]{BLGGT2014} \textsc{Thomas Barnet-Lamb, Toby Gee, David Geraghty, and Richard Taylor}, Potential automorphy and change of weight, \emph{Ann. of Math. (2)} \textbf{179} (2014), 501--609. \href{https://doi.org/10.4007/annals.2014.179.2.3}{doi:10.4007/annals.2014.179.2.3}
\bibitem[BS83]{BlochSrinivas1983} \textsc{Spencer Bloch and Vasudevan Srinivas}, Remarks on correspondences and algebraic cycles, \emph{Amer. J. Math.} \textbf{105} (1983), 1235--1253. \href{https://doi.org/10.2307/2374341}{doi:10.2307/2374341}
\bibitem[CG72]{ClemensGriffiths1972} \textsc{C. Herbert Clemens and Phillip A. Griffiths}, The intermediate Jacobian of the cubic threefold, \emph{Ann. of Math. (2)} \textbf{95} (1972), 281--356. \href{https://doi.org/10.2307/1970801}{doi:10.2307/1970801}
\bibitem[Cha13]{Charles2013} \textsc{Fran\c{c}ois Charles}, The Tate conjecture for K3 surfaces over finite fields, \emph{Invent. Math.} \textbf{194} (2013), 119--145. \href{https://doi.org/10.1007/s00222-012-0443-y}{doi:10.1007/s00222-012-0443-y}
\bibitem[CM13]{CharlesMarkman2013} \textsc{Fran\c{c}ois Charles and Eyal Markman}, The standard conjectures for holomorphic symplectic varieties deformation equivalent to Hilbert schemes of K3 surfaces, \emph{Compos. Math.} \textbf{149} (2013), 481--494. \href{https://doi.org/10.1112/S0010437X12000607}{doi:10.1112/S0010437X12000607}
\bibitem[CP15]{CharlesPirutka2015} \textsc{Fran\c{c}ois Charles and Alena Pirutka}, La conjecture de Tate enti\`{e}re pour les cubiques de dimension quatre, \emph{Compos. Math.} \textbf{151} (2015), 253--264. \href{https://doi.org/10.1112/S0010437X14007386}{doi:10.1112/S0010437X14007386}
\bibitem[CS99]{ConwaySloane1999} \textsc{John H. Conway and Neil J. A. Sloane}, \emph{Sphere Packings, Lattices and Groups}, 3rd ed., Grundlehren der Mathematischen Wissenschaften 290, Springer, 1999. \href{https://doi.org/10.1007/978-1-4757-6568-7}{doi:10.1007/978-1-4757-6568-7}
\bibitem[Del71b]{Deligne1971H} \textsc{Pierre Deligne}, Th\'{e}orie de Hodge. II, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{40} (1971), 5--57. \href{https://doi.org/10.1007/BF02684692}{doi:10.1007/BF02684692}
\bibitem[Del74]{Deligne1974} \textsc{Pierre Deligne}, La conjecture de Weil. I, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{43} (1974), 273--307. \href{https://doi.org/10.1007/BF02684373}{doi:10.1007/BF02684373}
\bibitem[Del79]{Deligne1979} \textsc{Pierre Deligne}, Vari\'{e}t\'{e}s de Shimura: interpr\'{e}tation modulaire, et techniques de construction de mod\`{e}les canoniques, in \emph{Automorphic Forms, Representations and L-functions}, Proc. Sympos. Pure Math. 33, Part 2, American Mathematical Society, 1979, 247--289.
\bibitem[Del80]{Deligne1980} \textsc{Pierre Deligne}, La conjecture de Weil. II, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{52} (1980), 137--252. \href{https://doi.org/10.1007/BF02684780}{doi:10.1007/BF02684780}
\bibitem[Del81]{Deligne1981K3} \textsc{Pierre Deligne}, Rel\`{e}vement des surfaces K3 en caract\'{e}ristique nulle, in \emph{Surfaces Alg\'{e}briques}, Lecture Notes in Math. 868, Springer, 1981, 58--79, prepared for publication by L. Illusie. \href{https://doi.org/10.1007/BFb0090646}{doi:10.1007/BFb0090646}
\bibitem[DK19]{DebarreKuznetsov2019} \textsc{Olivier Debarre and Alexander Kuznetsov}, Gushel--Mukai varieties: linear spaces and periods, \emph{Kyoto J. Math.} \textbf{59} (2019), 897--953. \href{https://doi.org/10.1215/21562261-2019-0030}{doi:10.1215/21562261-2019-0030}
\bibitem[DM82]{DeligneMilne1982} \textsc{Pierre Deligne and James S. Milne}, Tannakian categories, in \emph{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math. 900, Springer, 1982, 101--228. \href{https://doi.org/10.1007/978-3-540-38955-2_4}{doi:10.1007/978-3-540-38955-2\_4}
\bibitem[DM98]{DebarreManivel1998} \textsc{Olivier Debarre and Laurent Manivel}, Sur la vari\'{e}t\'{e} des espaces lin\'{e}aires contenus dans une intersection compl\`{e}te, \emph{Math. Ann.} \textbf{312} (1998), 549--574. \href{https://doi.org/10.1007/s002080050235}{doi:10.1007/s002080050235}
\bibitem[dMU21]{deMouraUllrich2021} \textsc{Leonardo de Moura and Sebastian Ullrich}, The Lean 4 theorem prover and programming language, in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}
\bibitem[dSG17]{deShalitGoren2017} \textsc{Ehud de Shalit and Eyal Z. Goren}, Supersingular curves on Picard modular surfaces modulo an inert prime, \emph{J. Number Theory} \textbf{171} (2017), 391--421. \href{https://doi.org/10.1016/j.jnt.2016.07.001}{doi:10.1016/j.jnt.2016.07.001}
\bibitem[EGAII]{EGAII} \textsc{Alexander Grothendieck}, \'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique. II. \'{E}tude globale \'{e}l\'{e}mentaire de quelques classes de morphismes, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{8} (1961), 5--222. \href{https://doi.org/10.1007/BF02699291}{doi:10.1007/BF02699291}
\bibitem[EGAIII$_1$]{EGAIII1} \textsc{Alexander Grothendieck}, \'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique. III. \'{E}tude cohomologique des faisceaux coh\'{e}rents. I, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{11} (1961), 5--167. \href{https://doi.org/10.1007/BF02684274}{doi:10.1007/BF02684274}
\bibitem[EGAIV$_3$]{EGAIV3} \textsc{Alexander Grothendieck}, \'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique. IV. \'{E}tude locale des sch\'{e}mas et des morphismes de sch\'{e}mas. III, \emph{Publ. Math. Inst. Hautes \'{E}tudes Sci.} \textbf{28} (1966), 5--255. \href{https://doi.org/10.1007/BF02684343}{doi:10.1007/BF02684343}
\bibitem[Ful98]{Fulton1998} \textsc{William Fulton}, \emph{Intersection Theory}, 2nd ed., Ergeb. Math. Grenzgeb. (3) 2, Springer, 1998. \href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}
\bibitem[Gri69]{Griffiths1969} \textsc{Phillip A. Griffiths}, On the periods of certain rational integrals. I, \emph{Ann. of Math. (2)} \textbf{90} (1969), 460--495. \href{https://doi.org/10.2307/1970746}{doi:10.2307/1970746}
\bibitem[Gro58]{Grothendieck1958} \textsc{Alexander Grothendieck}, Sur une note de Mattuck-Tate, \emph{J. Reine Angew. Math.} \textbf{200} (1958), 208--215. \href{https://doi.org/10.1515/crll.1958.200.208}{doi:10.1515/crll.1958.200.208}
\bibitem[Gro69]{Grothendieck1969} \textsc{Alexander Grothendieck}, Standard conjectures on algebraic cycles, in \emph{Algebraic Geometry (Internat. Colloq., Tata Inst. Fund. Res., Bombay, 1968)}, Oxford University Press, 1969, 193--199.
\bibitem[Gro69b]{Grothendieck1969GHC} \textsc{Alexander Grothendieck}, Hodge's general conjecture is false for trivial reasons, \emph{Topology} \textbf{8} (1969), 299--303. \href{https://doi.org/10.1016/0040-9383(69)90016-0}{doi:10.1016/0040-9383(69)90016-0}
\bibitem[GS14]{GalkinShinder2014} \textsc{Sergey Galkin and Evgeny Shinder}, The Fano variety of lines and rationality problem for a cubic hypersurface, preprint, 2014. \href{https://arxiv.org/abs/1405.5154}{arXiv:1405.5154}
\bibitem[Har26]{Harashita2026} \textsc{Shushi Harashita}, An explicit form of the standard conjecture of Hodge type for Hermitian varieties, with p-adic applications, preprint, 2026. \href{https://arxiv.org/abs/2610.01731}{arXiv:2610.01731}
\bibitem[Has00]{Hassett2000} \textsc{Brendan Hassett}, Special cubic fourfolds, \emph{Compositio Math.} \textbf{120} (2000), 1--23. \href{https://doi.org/10.1023/A:1001706324425}{doi:10.1023/A:1001706324425}
\bibitem[Hir64]{Hironaka1964} \textsc{Heisuke Hironaka}, Resolution of singularities of an algebraic variety over a field of characteristic zero. I, \emph{Ann. of Math. (2)} \textbf{79} (1964), 109--203. \href{https://doi.org/10.2307/1970486}{doi:10.2307/1970486}
\bibitem[Hir66]{Hirzebruch1966} \textsc{Friedrich Hirzebruch}, \emph{Topological Methods in Algebraic Geometry}, 3rd ed., Grundlehren Math. Wiss. 131, Springer, 1966. \href{https://doi.org/10.1007/978-3-642-62018-8}{doi:10.1007/978-3-642-62018-8}
\bibitem[HTX17]{HelmTianXiao2017} \textsc{David Helm, Yichao Tian, and Liang Xiao}, Tate cycles on some unitary Shimura varieties mod p, \emph{Algebra Number Theory} \textbf{11} (2017), 2213--2288. \href{https://doi.org/10.2140/ant.2017.11.2213}{doi:10.2140/ant.2017.11.2213}
\bibitem[Huy23]{Huybrechts2023} \textsc{Daniel Huybrechts}, \emph{The Geometry of Cubic Hypersurfaces}, Cambridge Stud. Adv. Math. 206, Cambridge University Press, 2023. \href{https://doi.org/10.1017/9781009280020}{doi:10.1017/9781009280020}
\bibitem[IIK25]{ItoItoKoshikawa2025} \textsc{Kazuhiro Ito, Tetsushi Ito, and Teruhisa Koshikawa}, The Hodge standard conjecture for self-products of K3 surfaces, \emph{J. Algebraic Geom.} \textbf{34} (2025), 299--330. \href{https://doi.org/10.1090/jag/840}{doi:10.1090/jag/840}
\bibitem[Jan92]{Jannsen1992} \textsc{Uwe Jannsen}, Motives, numerical equivalence, and semi-simplicity, \emph{Invent. Math.} \textbf{107} (1992), 447--452. \href{https://doi.org/10.1007/BF01231898}{doi:10.1007/BF01231898}
\bibitem[JL70]{JacquetLanglands1970} \textsc{Herv\'{e} Jacquet and Robert P. Langlands}, \emph{Automorphic Forms on GL(2)}, Lecture Notes in Math. 114, Springer, 1970. \href{https://doi.org/10.1007/BFb0058988}{doi:10.1007/BFb0058988}
\bibitem[Kat09]{Katz2009} \textsc{Nicholas M. Katz}, Another look at the Dwork family, in \emph{Algebra, Arithmetic, and Geometry, Vol. II}, Progr. Math. 270, Birkh\"{a}user, 2009, 89--126. \href{https://doi.org/10.1007/978-0-8176-4747-6_4}{doi:10.1007/978-0-8176-4747-6\_4}
\bibitem[Kle68]{Kleiman1968} \textsc{Steven L. Kleiman}, Algebraic cycles and the Weil conjectures, in \emph{Dix expos\'{e}s sur la cohomologie des sch\'{e}mas}, Adv. Stud. Pure Math. 3, North-Holland, 1968, 359--386.
\bibitem[Kle94]{Kleiman1994} \textsc{Steven L. Kleiman}, The standard conjectures, in \emph{Motives (Seattle, WA, 1991)}, Proc. Sympos. Pure Math. 55, Part 1, American Mathematical Society, 1994, 3--20. \href{https://doi.org/10.1090/pspum/055.1/1265519}{doi:10.1090/pspum/055.1/1265519}
\bibitem[KMM92]{KollarMiyaokaMori1992} \textsc{J\'{a}nos Koll\'{a}r, Yoichi Miyaoka, and Shigefumi Mori}, Rational connectedness and boundedness of Fano manifolds, \emph{J. Differential Geom.} \textbf{36} (1992), 765--779. \href{https://doi.org/10.4310/jdg/1214453188}{doi:10.4310/jdg/1214453188}
\bibitem[Kol02]{Kollar2002} \textsc{J\'{a}nos Koll\'{a}r}, Unirationality of cubic hypersurfaces, \emph{J. Inst. Math. Jussieu} \textbf{1} (2002), 467--476. \href{https://doi.org/10.1017/S1474748002000117}{doi:10.1017/S1474748002000117}
\bibitem[Kol96]{Kollar1996} \textsc{J\'{a}nos Koll\'{a}r}, \emph{Rational Curves on Algebraic Varieties}, Ergeb. Math. Grenzgeb. (3) 32, Springer, 1996. \href{https://doi.org/10.1007/978-3-662-03276-3}{doi:10.1007/978-3-662-03276-3}
\bibitem[KS67]{KugaSatake1967} \textsc{Michio Kuga and Ichiro Satake}, Abelian varieties attached to polarized K3-surfaces, \emph{Math. Ann.} \textbf{169} (1967), 239--242. \href{https://doi.org/10.1007/BF01399540}{doi:10.1007/BF01399540}
\bibitem[Lie68]{Lieberman1968} \textsc{David I. Lieberman}, Numerical and homological equivalence of algebraic cycles on Hodge manifolds, \emph{Amer. J. Math.} \textbf{90} (1968), 366--374. \href{https://doi.org/10.2307/2373533}{doi:10.2307/2373533}
\bibitem[Liu26]{Liu2026AHM} \textsc{Vincent Liu}, Alien Hodge Motives and Grothendieck's Standard Conjectures. Levelt Splitting, Sign Reversal, and the Hodge-Type Conjecture for Non-CM Hypergeometric Motives, preprint, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.24618111}{doi:10.5281/zenodo.24618111}
\bibitem[Liu26b]{Liu2026AHMII} \textsc{Vincent Liu}, Alien Hodge Motives II: Unitarity, Temperedness and the Hodge-Type Standard Conjecture. Basic-Locus Cycles on Shimura Varieties and a Fourfold Satisfying All Standard Conjectures in Characteristic p, preprint, WiseMotif.ai, 2026.
\bibitem[Liu26c]{Liu2026AHMIII} \textsc{Vincent Liu}, Alien Hodge Motives III: Motivic Unification. Polarization as Compactness, the Hasse Barrier, and the Grothendieck-Arthur Correspondence, preprint, WiseMotif.ai, 2026.
\bibitem[Mat57]{Matsusaka1957} \textsc{Teruhisa Matsusaka}, The criteria for algebraic equivalence and the torsion group, \emph{Amer. J. Math.} \textbf{79} (1957), 53--66. \href{https://doi.org/10.2307/2372383}{doi:10.2307/2372383}
\bibitem[mC20]{mathlib2020} \textsc{The mathlib Community}, The Lean mathematical library, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}
\bibitem[Mil02]{Milne2002} \textsc{James S. Milne}, Polarizations and Grothendieck's standard conjectures, \emph{Ann. of Math. (2)} \textbf{155} (2002), 599--610. \href{https://doi.org/10.2307/3062126}{doi:10.2307/3062126}
\bibitem[Mil07]{Milne2007T} \textsc{James S. Milne}, The Tate conjecture over finite fields (AIM talk), preprint, revised 2021, 2007. \href{https://arxiv.org/abs/0709.3040}{arXiv:0709.3040}
\bibitem[Mil20]{Milne2020} \textsc{James S. Milne}, Grothendieck's standard conjecture of Lefschetz type over finite fields, preprint, 2020. \href{https://arxiv.org/abs/2011.06563}{arXiv:2011.06563}
\bibitem[MP15]{MadapusiPera2015} \textsc{Keerthi Madapusi Pera}, The Tate conjecture for K3 surfaces in odd characteristic, \emph{Invent. Math.} \textbf{201} (2015), 625--668. \href{https://doi.org/10.1007/s00222-014-0557-5}{doi:10.1007/s00222-014-0557-5}
\bibitem[Nik79]{Nikulin1979} \textsc{Viacheslav V. Nikulin}, Integral symmetric bilinear forms and some of their applications, \emph{Math. USSR-Izv.} \textbf{14} (1980), 103--167, Russian original: Izv. Akad. Nauk SSSR Ser. Mat. 43 (1979). \href{https://doi.org/10.1070/IM1980v014n01ABEH001060}{doi:10.1070/IM1980v014n01ABEH001060}
\bibitem[Ogu79]{Ogus1979} \textsc{Arthur Ogus}, Supersingular K3 crystals, \emph{Ast\'{e}risque} \textbf{64} (1979), 3--86.
\bibitem[Pat19]{Patrikis2019} \textsc{Stefan Patrikis}, Variations on a theorem of Tate, \emph{Mem. Amer. Math. Soc.} \textbf{258} (2019), no. 1238. \href{https://doi.org/10.1090/memo/1238}{doi:10.1090/memo/1238}
\bibitem[PT15]{PatrikisTaylor2015} \textsc{Stefan Patrikis and Richard Taylor}, Automorphy and irreducibility of some $\ell$-adic representations, \emph{Compos. Math.} \textbf{151} (2015), 207--229. \href{https://doi.org/10.1112/S0010437X14007519}{doi:10.1112/S0010437X14007519}
\bibitem[Rog90]{Rogawski1990} \textsc{Jonathan D. Rogawski}, \emph{Automorphic Representations of Unitary Groups in Three Variables}, Ann. of Math. Stud. 123, Princeton University Press, 1990. \href{https://doi.org/10.1515/9781400882441}{doi:10.1515/9781400882441}
\bibitem[Saa72]{Saavedra1972} \textsc{Neantro Saavedra Rivano}, \emph{Cat\'{e}gories Tannakiennes}, Lecture Notes in Math. 265, Springer, 1972. \href{https://doi.org/10.1007/BFb0059108}{doi:10.1007/BFb0059108}
\bibitem[Ser60]{Serre1960} \textsc{Jean-Pierre Serre}, Analogues k\"{a}hl\'{e}riens de certaines conjectures de Weil, \emph{Ann. of Math. (2)} \textbf{71} (1960), 392--394. \href{https://doi.org/10.2307/1970088}{doi:10.2307/1970088}
\bibitem[Ser73]{Serre1973} \textsc{Jean-Pierre Serre}, \emph{A Course in Arithmetic}, Grad. Texts in Math. 7, Springer, 1973. \href{https://doi.org/10.1007/978-1-4684-9884-4}{doi:10.1007/978-1-4684-9884-4}
\bibitem[SGA4]{SGA4} \textsc{Michael Artin, Alexander Grothendieck, and Jean-Louis Verdier}, \emph{Th\'{e}orie des Topos et Cohomologie \'{E}tale des Sch\'{e}mas. Tome 3}, Lecture Notes in Math. 305, Springer, 1973, S\'{e}minaire de G\'{e}om\'{e}trie Alg\'{e}brique du Bois-Marie 1963--1964 (SGA 4), with the collaboration of P. Deligne and B. Saint-Donat. \href{https://doi.org/10.1007/BFb0070714}{doi:10.1007/BFb0070714}
\bibitem[SGA4\textonehalf]{SGA4h} \textsc{Pierre Deligne}, \emph{Cohomologie \'{E}tale}, Lecture Notes in Math. 569, Springer, 1977, S\'{e}minaire de G\'{e}om\'{e}trie Alg\'{e}brique du Bois-Marie (SGA 4 1/2). \href{https://doi.org/10.1007/BFb0091516}{doi:10.1007/BFb0091516}
\bibitem[SGA7II]{SGA7II} \textsc{Pierre Deligne and Nicholas M. Katz}, \emph{Groupes de Monodromie en G\'{e}om\'{e}trie Alg\'{e}brique. II}, Lecture Notes in Math. 340, Springer, 1973, S\'{e}minaire de G\'{e}om\'{e}trie Alg\'{e}brique du Bois-Marie 1967--1969 (SGA 7 II). \href{https://doi.org/10.1007/BFb0060505}{doi:10.1007/BFb0060505}
\bibitem[Shi01]{Shimada2001} \textsc{Ichiro Shimada}, Lattices of algebraic cycles on Fermat varieties in positive characteristics, \emph{Proc. London Math. Soc. (3)} \textbf{82} (2001), 131--172. \href{https://doi.org/10.1112/S0024611500012673}{doi:10.1112/S0024611500012673}
\bibitem[Shi18]{Shimada2018} \textsc{Ichiro Shimada}, On Edge's correspondence associated with $\cdot222$, \emph{Eur. J. Math.} \textbf{4} (2018), 399--412. \href{https://doi.org/10.1007/s40879-017-0183-z}{doi:10.1007/s40879-017-0183-z}
\bibitem[Shi79]{Shioda1979} \textsc{Tetsuji Shioda}, The Hodge conjecture for Fermat varieties, \emph{Math. Ann.} \textbf{245} (1979), 175--184. \href{https://doi.org/10.1007/BF01428804}{doi:10.1007/BF01428804}
\bibitem[SK79]{ShiodaKatsura1979} \textsc{Tetsuji Shioda and Toshiyuki Katsura}, On Fermat varieties, \emph{Tohoku Math. J. (2)} \textbf{31} (1979), 97--115. \href{https://doi.org/10.2748/tmj/1178229881}{doi:10.2748/tmj/1178229881}
\bibitem[Tat66]{Tate1966} \textsc{John Tate}, Endomorphisms of abelian varieties over finite fields, \emph{Invent. Math.} \textbf{2} (1966), 134--144. \href{https://doi.org/10.1007/BF01404549}{doi:10.1007/BF01404549}
\bibitem[Tat94]{Tate1994} \textsc{John Tate}, Conjectures on algebraic cycles in $\ell$-adic cohomology, in \emph{Motives (Seattle, WA, 1991)}, Proc. Sympos. Pure Math. 55, Part 1, American Mathematical Society, 1994, 71--83. \href{https://doi.org/10.1090/pspum/055.1/1265523}{doi:10.1090/pspum/055.1/1265523}
\bibitem[TX19]{TianXiao2019} \textsc{Yichao Tian and Liang Xiao}, Tate cycles on some quaternionic Shimura varieties mod p, \emph{Duke Math. J.} \textbf{168} (2019), 1551--1639. \href{https://doi.org/10.1215/00127094-2018-0068}{doi:10.1215/00127094-2018-0068}
\bibitem[vHS26]{vanHoftenSempliner2026} \textsc{Pol van Hoften and Jack Sempliner}, The Hodge conjecture for CM abelian varieties, preprint, on the first author's website, 2026. \url{https://polvanhoften2.github.io/Pol%20van%20Hoften%20and%20Jack%20Sempliner%20-%20The%20Hodge%20conjecture%20for%20CM%20abelian%20varieties.pdf}
\bibitem[Via13]{Vial2013} \textsc{Charles Vial}, Niveau and coniveau filtrations on cohomology groups and Chow groups, \emph{Proc. Lond. Math. Soc. (3)} \textbf{106} (2013), 410--444. \href{https://doi.org/10.1112/plms/pds031}{doi:10.1112/plms/pds031}
\bibitem[Voi03]{Voisin2003} \textsc{Claire Voisin}, \emph{Hodge Theory and Complex Algebraic Geometry II}, Cambridge Stud. Adv. Math. 77, Cambridge University Press, 2003. \href{https://doi.org/10.1017/CBO9780511615177}{doi:10.1017/CBO9780511615177}
\bibitem[Voi22b]{Voisin2022GT} \textsc{Claire Voisin}, On the coniveau of rationally connected threefolds, \emph{Geom. Topol.} \textbf{26} (2022), 2731--2772. \href{https://doi.org/10.2140/gt.2022.26.2731}{doi:10.2140/gt.2022.26.2731}
\bibitem[Voi86]{Voisin1986} \textsc{Claire Voisin}, Th\'{e}or\`{e}me de Torelli pour les cubiques de $\mathbb{P}^5$, \emph{Invent. Math.} \textbf{86} (1986), 577--601. \href{https://doi.org/10.1007/BF01389270}{doi:10.1007/BF01389270}
\bibitem[VW11]{VollaardWedhorn2011} \textsc{Inken Vollaard and Torsten Wedhorn}, The supersingular locus of the Shimura variety of GU(1,n-1) II, \emph{Invent. Math.} \textbf{184} (2011), 591--627. \href{https://doi.org/10.1007/s00222-010-0299-y}{doi:10.1007/s00222-010-0299-y}
\bibitem[Wei48]{Weil1948} \textsc{Andr\'{e} Weil}, \emph{Sur les courbes alg\'{e}briques et les vari\'{e}t\'{e}s qui s'en d\'{e}duisent}, Actualit\'{e}s Sci. Ind. 1041, Hermann, 1948.
\bibitem[Zha26]{Zhang2026} \textsc{Dingxin Zhang}, Notes on an elementary proof of Weil II from Hexagon, preprint, 2026. \href{https://arxiv.org/abs/2611.30749}{arXiv:2611.30749}
\end{thebibliography}
\end{document}